\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 14, 2026}

\title[Large primitive prime factors of cyclotomic values]{Large primitive prime factors of cyclotomic values\\ and Stewart's 1977 conjecture}
\hypersetup{pdftitle={Large primitive prime factors of cyclotomic values and Stewart's 1977 conjecture},bookmarksdepth=2}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\pp}{\mathfrak p}
\newcommand{\calP}{\mathcal P}
\newcommand{\calM}{\mathcal M}
\newcommand{\calD}{\mathcal D}
\newcommand{\rd}{\mathrm{rd}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\gitbase}{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/lean}
\allowdisplaybreaks[3]
\newcommand{\proofbase}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory}
\newcommand{\ntsource}[2]{\href{\proofbase/#1.lean}{#2}}
\newcommand{\lfsource}[2]{\ntsource{Vojta/Unbounded/LinearForms/#1}{#2}}
\begin{document}

\begin{abstract}
Given a real Lehmer pair $(\alpha,\beta)$, put $B_n=\Phi_n(\alpha,\beta)$,
where $\Phi_n$ is the homogeneous cyclotomic polynomial and $\varphi$
denotes Euler's totient. Stewart asked whether an effectively computable
$C>0$ for that pair gives a prime divisor of $B_n$ larger than
$C\varphi(n)^2$ for every $n>2$. We compare the first and repeated powers of small
primitive primes in three ranges. For each fixed pair and almost all
indices, the distinct primitive primes up to $n^2(\log n)^{0.12590}$
contribute $o(\varphi(n))$ to $\log B_n$. Under rational $abc$, a
primitive prime of multiplicity one exceeds that cutoff for almost
all indices. Under a uniform three-point height inequality over
varying fields, the largest such prime is at least
$(5/32-o(1))\varphi(n)^2h$ uniformly in the pair, where
$h=\log\max(|\alpha|,|\beta|)$. A numerical bound for one height
constant suffices to compute an absolute $C$. Unconditionally, in
square boxes of side $H$ of integer bases or real Lehmer parameters,
all but $o(H^2)$ pairs have a primitive prime of size
$\gg\varphi(n)^2h$ simultaneously for $3\le n\le H(\log H)^{0.04}$.
For a prescribed pair we identify a sufficient condition that remains
open. An explicit bound for the excess contributed by repeated small
prime factors beyond a computable index would imply Stewart's inequality.
\end{abstract}

\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\setlength{\jot}{3pt}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Stewart's question}
Let $\alpha,\beta$ be distinct real numbers for which
\[
 S=(\alpha+\beta)^2,\qquad Q=\alpha\beta
\]
are nonzero coprime integers. We call such a pair a \emph{real Lehmer pair}.
Interchanging the entries if needed, put $M=|\alpha|>|\beta|$ and $h=\log M$.
We have $|\alpha|\ne|\beta|$ since $\alpha\ne\beta$ and $S\ne0$.
Write $\QQ$, $\ZZ$, $\mathbb R$ and $\mathbb C$ for the rationals,
integers, reals and complex numbers, respectively. All logarithms are
natural unless a base is indicated.
For a complex root of unity $\xi$ let $\ord(\xi)$ denote its
multiplicative order. For a positive integer $m$ and indeterminates
$X,Y$ write
\[
 \Phi_m(X,Y)=\prod_{\ord(\xi)=m}(X-\xi Y),\qquad
 B_n=\Phi_n(\alpha,\beta)\quad(n>2).
\]
By \namedref{Lemma}{lem:size}, $B_n$ is an integer greater than one. Let $P(b)$ denote the largest prime factor of an integer $b>1$, with $P(1)=1$.

Unless otherwise specified, $p,q$ denote rational primes and $n$
denotes an integer greater than two. We write $\ph(m)$ for Euler's totient, $\mu(m)$ for the M\"obius
function, $\tau(m)$ for the number of positive divisors and $\omega(m)$
for the number of distinct prime divisors. For integers $m\ge1$ and $b\ne0$ set
\[
 \rho(m)=m/\ph(m),\qquad \rad(b)=\prod_{p\mid b}p,\qquad
 \calD(m)=\log m-\log\rad(m).
\]
We use $\#\mathcal S$ or $|\mathcal S|$ for the cardinality of
a finite set $\mathcal S$. Empty sums and products have the values
zero and one, respectively. We use $(a,b)$ for a greatest common divisor in arithmetic conditions. Write $v_p(b)$ for the exponent of $p$ in $b$,
$p^a\parallel b$ for $v_p(b)=a$, and $y_+=\max(y,0)$.
We write $A\ll B$, equivalently $B\gg A$ or $A=O(B)$, for a bound
$|A|\le K B$ with a constant $K>0$ and $B\ge0$, with subscripts
recording dependencies, and $\asymp$ for bounds in both directions.
For real functions $A,B$ with $B>0$ we use $A=o(B)$ when $A/B\to0$ in the indicated limit. The notation $\log_2$ indicates a logarithm to base two.

A set of positive integers has natural density $d$ if the proportion
of its members up to $x$ tends to $d$ as $x\to\infty$.
A property holds for almost all $n$ if its exceptional set has
natural density zero. We call a sequence of errors $o(1)$ uniformly
over a family if the supremum of its absolute value over the family
tends to zero.

In 1977 Stewart \cite[pp.~428 and 430, (11)]{St77} asked whether
\begin{equation}\label{eq:stewart}
                 P(B_n)>C\ph(n)^2\qquad(n>2)
\end{equation}
holds for each prescribed pair with an effectively computable positive
constant. An absolute choice of $C$ would work for all pairs at once.
Stewart observed that the size of $B_n$ and a count of primes in
arithmetic progressions suffice if $B_n$ is squarefree. We ask how
much of the size of $B_n$ small primes can supply when their powers
are allowed to repeat.

For $p\nmid Q$ the entries are units at every prime of
$\QQ(\alpha,\beta)$ above $p$ by \namedref{Lemma}{lem:size} and
$\alpha\beta=Q$. Let $o_p$ be the multiplicative order of the
reduction of $\alpha/\beta$ at any such prime. After embedding the residue fields in an algebraic closure of the field of $p$ elements, any two reductions are equal or inverse to one another by \namedref{Lemma}{lem:order}. In particular $o_p$ is well defined. For coprime integers $a>b\ge1$ we have $o_p=\ord_p(a/b)$, the multiplicative order of $ab^{-1}$ modulo $p$, when $(\alpha,\beta)=(a,b)$.
A prime divisor of $B_n$ with $o_p=n$ is called \emph{primitive}
throughout this paper. It is \emph{simple} if $p\parallel B_n$. Put
\[
 \calP_n=\{p\nmid Q:o_p=n,\ p\parallel B_n\},\quad
 S_n^*=\sum_{p\in\calP_n}\log p,\quad P_n^*=\max(\calP_n\cup\{1\}).
\]

For a fixed pair and real cutoff $X\ge0$ put
\[
 \calM_n(X)=\sum_{\substack{p\le X,\ p\nmid Q\\o_p=n}}\log p.
\]

The sum is zero for $X<2$. We use \emph{logarithmic mass} for a sum
of logarithms of prime factors, with the multiplicities specified
in each formula. In sums with a condition on $o_p$ we always
restrict to primes $p\nmid Q$.

\step{From prime-factor mass to a large prime}
Fix $n>2$ and $X\ge0$. By \namedref{Lemma}{lem:order} the primitive
prime divisors of $B_n$ are precisely those coprime to $n$. Write
\begin{align*}
 J_n^{\mathrm{imp}}&=\sum_{p\mid n}v_p(B_n)\log p,\\
 \mathcal E_n(X)&=\sum_{\substack{p\mid B_n,\ p\nmid n\\p\le X}}
                         (v_p(B_n)-1)\log p,\qquad
 G_n(X)=\sum_{\substack{p\mid B_n,\ p\nmid n\\p>X}}v_p(B_n)\log p .
\end{align*}
Here $J_n^{\mathrm{imp}}$ measures the imprimitive factors, $\mathcal E_n(X)$ the
extra copies of the small primitive primes, and $G_n(X)$ the full
contribution of primitive primes above $X$. Unique factorization gives
\begin{equation}\label{eq:r17-mass-identity}
             \log B_n=J_n^{\mathrm{imp}}+\calM_n(X)+\mathcal E_n(X)+G_n(X).
\end{equation}
In particular, $G_n(X)>0$ is equivalent to the existence of a
primitive prime larger than $X$. For the existence of a simple primitive prime above $X$ a
sufficient inequality is $S_n^*>\calM_n(X)$, because every simple
prime at most $X$ contributes one summand to $\calM_n(X)$.

We use the identity in three settings. For a prescribed pair and
index the height argument bounds repeated factors. For a fixed pair
and varying index a sieve bounds the distinct small primes. In a
varying pair the congruences defining higher prime powers can be
counted over the parameters. In the last two settings it matters
which variable can be exceptional.

\subsection{Relation to earlier work}
By \emph{rational $abc$} we mean that, for every $0<\eta<1$, coprime positive integers $u+v=w$ satisfy
\begin{equation*}\tag{$\mathrm{abc}_{\QQ}$}\label{A}
 (1-\eta)\log w\le\log\rad(uvw)+O_\eta(1).
\end{equation*}

Stewart's unconditional theorem \cite[Theorem~1, (7) of the preprint]{St13} gives
$P(B_n)>n\exp(\log n/(104\log\log n))$ for sufficiently large $n$ in a setting that also allows complex pairs. For fixed integers $a>b>0$ and any $\eps>0$, Murty and Wong
\cite[Theorem~2]{MW} obtained $P(a^n-b^n)\gg_{a,b,\eps}n^{2-\eps}$
under rational $abc$. A prime counted there can belong to a
cyclotomic factor indexed by a proper divisor of $n$.

Murty and S\'eguin \cite[Theorem~1.1]{MS} address the single
cyclotomic factor. Fix an integer $a\ge2$ and write $\ord_p(a)$
for its order modulo $p$ when $p\nmid a$. Their assumption is that
some $K_a$ independent of $p$ satisfies $v_p(a^{\ord_p(a)}-1)\le K_a$
for all such primes. They obtain $P(\Phi_n(a,1))>C(a,K_a)\ph(n)^2$ with
$C(a,K_a)>0$. Our pointwise criterion in Section~\ref{sec:end}
instead bounds the sum of the extra copies below a specified cutoff.
It allows individual exponents to grow.

A closer comparison concerns the part of $\Phi_n(a,1)$ supported on primes dividing $a^n-1$ exactly once. Under rational $abc$, Chen and Ding \cite[Lemma~2.4]{CD}, also quoted in \cite[Lemma~2.3]{Ding}, bound this part below by $\gg_{a,\eps}a^{\ph(n)-\eps n}$ for fixed $a$. An error $\eps n$ can exceed the main term for arbitrarily large $n$ at fixed $\eps$. The twists used below make the loss proportional to $\eta\ph(n)$ for any fixed $0<\eta<1$, with a lower-order remainder uniform in the pair.

Jaswal's preprint \cite[Theorem~1.1 and p.~4]{Jaswal} gives an unconditional $n^{3/2-\eps}$ lower bound for almost all indices and explicitly includes the single cyclotomic factor. Its estimates control high valuations on average. Our unconditional sieve for a fixed pair counts each prime once. In Section~\ref{sec:depth12} we combine this sieve with the depth bounds of that preprint. For a fixed pair, the stronger estimates for $P_n^*$ use a separate lower bound for the simple part.

For varying coprime integer bases, Xie \cite[Theorem~4.1 and
Corollary~4.8]{Xie} controls smooth values in rectangles.
Section~\ref{unc:sec} revisits the layers of $p$-adic divisibility.
The comparison there concerns the coefficient of the prime count,
the passage to real Lehmer parameters in varying quadratic fields
and a simultaneous conclusion for an initial interval of indices.
The prime-counting step uses Iwaniec \cite[Theorem~6, (3.3)]{Iw} and the lifting
argument of \cite[Lemma~2.2]{Xie}.

The author's earlier work \cite[Theorem~1.1 and Proposition~10.2]{PM26} treats the rational residue
characteristic below primitive ideals of powers of an algebraic
number and their logarithmic mass with multiplicity. Here the main
question concerns the rational integer $B_n$ and the quadratic scale
at a prescribed index. Appendix~\ref{sec:bridge12} discusses how the
simple-prime and distinct-prime estimates change when the objects
are prime ideals.

\subsection{The height hypothesis and the uniform result}
For a number field $F$ with ring of integers $\OO_F$, write $f=[F:\QQ]$, let $\Delta_F$ be its discriminant, and put $\rd(F)=|\Delta_F|^{1/f}$. Write $\Nm\pp=\#(\OO_F/\pp)$ for the absolute norm of a nonzero prime ideal, and use additive valuations $v_\pp$ with value group $\ZZ$. Extend the absolute norm multiplicatively to nonzero fractional ideals.
For $x\in F^\times=F\setminus\{0\}$ the field norm
$\Nm_{F/\QQ}(x)$ is the product of its images under all embeddings,
counted once each. The first formula below defines $h_F(x)$ for
$x\in F^\times$. In the second we require $x\ne1$.
\begin{align*}
 h_F(x)&=\frac1f\left(\sum_{\sigma:F\hookrightarrow\mathbb C}\log\max(1,|\sigma x|)
       +\sum_{\pp}\max(0,-v_\pp(x))\log\Nm\pp\right),\\
 N_F^{(1)}(x)&=\frac1f
   \sum_{\substack{\pp:\ v_\pp(x)\ne0\\ \text{or } v_\pp(1-x)>0}}\log\Nm\pp .
\end{align*}
Both members of a complex conjugate pair of embeddings are included. Each prime ideal at which $[x:1]$ reduces to $0$, $1$ or $\infty$ counts once.

\begin{hypothesis}[Three-point inequality]\label{hyp:V}
For every $0<\eta<1$ there exists $C_\eta\ge1$, independent of $F$ and $x$, such that
\begin{equation*}\tag{V}\label{V}
 (1-\eta)h_F(x)\le N_F^{(1)}(x)+C_\eta f(1+\log\rd(F))
 \quad(x\in F\setminus\{0,1\}).
\end{equation*}
\end{hypothesis}
Taking $F=\QQ$ and $x=u/w$ in \eqref{V} gives \eqref{A}.

The essential quantifier is that the same $C_\eta$ works for all
fields. We shall use fields containing roots of unity of orders
depending on $n$. An unspecified constant for each fixed field cannot
be summed with the required uniformity. Section~\ref{sec:input}
derives \eqref{V} from two formulations in \cite{OAI} sharing an
input and records the verification status. We use these formulations as external hypotheses. All results labelled
unconditional are independent of them.

\begin{central}[Simple primitive mass under the height hypothesis]\label{th:main}
Assume \eqref{V}. As $n\to\infty$, uniformly over real Lehmer pairs,
\begin{equation}\label{eq:main}
 S_n^*=(1+o(1))\ph(n)h,\qquad
 P_n^*\ge(5/32-o(1))\ph(n)^2h .
\end{equation}
In the lower bound for $P_n^*$ the coefficient $5/32$ can be replaced by $5/16$ for each fixed pair, and uniformly over all pairs with rational ratio. For $(\alpha,\beta)=(2,1)$ and $n\not\equiv4\pmod 8$ it can be replaced by $5/8$.
\end{central}
Section~\ref{proof:uniform-main} gives the proof. Uniformity means that the supremum over the pairs of
$|S_n^*/(\ph(n)h)-1|$ tends to zero. In the rational case the constants therefore apply even when $a,b$ vary with $n$.

\begin{corollary}[The constant in Stewart's inequality]\label{cor:constant}
Under \eqref{V} an absolute $C>0$ exists in \eqref{eq:stewart}. Given a numerical upper bound for $C_{1/16}$ in \eqref{V}, such a $C$ is effectively computable. The existence assertion in \eqref{V} alone supplies no numerical value in this argument.
\end{corollary}

Section~\ref{sec:effective} gives the proof, including the effective
cutoff for the simple primitive prime.
For example, $\Phi_6(2,1)=3$ and $2$ has order two modulo $3$.
Thus the all-index conclusion concerns $P(B_n)$, while the
conclusion about a simple primitive prime holds beyond a threshold.
Table~\ref{tab:constants-new} gives computable choices under the
separate quantitative inputs.

\subsection{Almost all indices of a fixed pair}
For the sieve estimates in Sections~\ref{sec:sieve}--\ref{sec:split}
and~\ref{sec:depth12} and in Section~\ref{sec:adapt}, define the
constants $c>0$, $z$ and $\kappa$ by
\begin{equation}\label{eq:c}
 (1+c)\log(1+c)-c\log c=1,\quad z=1+c,\quad
 \kappa=c(1-\log c)=0.8740986395\ldots .
\end{equation}
The defining function increases from zero to infinity, with derivative $\log(1+1/c)$. For $\eps>0$ and $n$ sufficiently large put
\[
 X_1(n)=n^2(\log n)^{1-\kappa-\eps},
 \qquad X_2(n)=\frac{n^2\log n}{(\log\log n)^{\kappa+\eps}} .
\]
For coprime integers $a>b\ge1$ define the residual index $I_p=(p-1)/\ord_p(a/b)$ at $p\nmid ab$. The extra assumption for $X_2$ is the bound
\begin{equation*}\tag{$\mathrm{Split}$}\label{E}
 \#\{p\le U:p\nmid ab,\ m\mid I_p\}
 \ll_{a,b}\frac{U}{m\ph(m)\log U}+\sqrt U\log^2 U
\end{equation*}
uniformly for $U\ge3$ and integers $1\le m\le U$. We only use a subrange of these moduli. In \namedref{Proposition}{prop:grh} we derive \eqref{E} from the generalized Riemann hypothesis (GRH) for the specified Dedekind zeta functions.

\begin{theorem}[Small primes of a given order]\label{th:small}
Fix $\eps>0$. The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Unconditionally, for every fixed real Lehmer pair, $\calM_n(X_1(n))=o(\ph(n))$ for almost all $n$.
\item For any fixed coprime integers $a>b\ge1$ satisfying \eqref{E}, $\calM_n(X_2(n))=o(\ph(n))$ for almost all $n$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Consequences of rational $abc$]\label{th:abc}
Assume \eqref{A}. Uniformly over real Lehmer pairs,
$S_n^*=(1+o(1))\ph(n)h$ on a set of indices of density one, and along every sequence on which $n/\ph(n)$ is bounded. For every fixed pair and every $\eps>0$,
\[
 P_n^*> X_1(n)\qquad\text{for almost all }n .
\]
For fixed coprime integers $a>b\ge1$ satisfying \eqref{E}, the same conclusion holds with $X_2(n)$.
\end{theorem}
For each fixed $\eps$ the exceptional set in the last two conclusions
may depend on the pair. For a fixed real pair the corresponding
$X_2$ statements use a bound on the number of primes whose residual
index has a prime divisor in a specified interval. This is
\eqref{eq:bad-union} in Section~\ref{sec:split}. We give bounds on the number of exceptional
indices and allow $\eps$ to tend to zero in
\namedref{Corollary}{cor:sieve-moving} and
\namedref{Corollary}{cor:split-moving}. The exponent $0.12590$ in the abstract is less than $1-\kappa$, as verified in Section~\ref{sec:uncond}.

\subsection{Unconditional bounds with the pair varying}
In the box estimates $H$ denotes the side parameter and $L$ an
upper limit for the index. Both symbols are local to these estimates.
Take either the coprime integers $1\le b<a\le H$ or the coprime
parameters $1\le S\le H$, $1\le|Q|\le H$, $S>4Q$. In the first case
put $(\alpha,\beta)=(a,b)$. In the second, the parameters determine the
pair up to interchange and common sign, neither of which changes $B_n$.

\begin{central}[Primitive prime factors in two square boxes, unconditionally]\label{th:boxes-intro}
In each family the following assertions hold. All error terms
in parts \textup{(ii)} and \textup{(iii)} are uniform in $n$ over
the indicated interval outside the common exceptional set.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Let $H,n\to\infty$ independently and $1\le g(H)=o(\log H)$.
Outside $o(H^2)$ parameters,
\[
 \sum_{\substack{p>H^2\ph(n)g(H)\\o_p=n}}
       v_p(B_n)\log p=(1+o(1))\log B_n .
\]
In particular $P(B_n)>H^2\ph(n)g(H)$ there.
\item Let $H\to\infty$ and $3\le L=o(H)$. Outside a single set of
$o(H^2)$ parameters, for \emph{every} $3\le n\le L$ some prime $p$
of order $n$ satisfies
\[
 p\ge (c_0-o(1))\ph(n)^2h,\qquad
 c_0=5/16\ \text{in the first family},\quad c_0=5/32\ \text{in the second}.
\]
\item As $H\to\infty$, for $3\le L\le H(\log H)^{0.04}$ the simultaneous conclusion
of \textup{(ii)} holds with coefficients $5/16$ and $5/96$,
respectively. The exceptional set is common to all $n$ in the interval.
\end{enumerate}
\end{central}
Section~\ref{proof:boxes-main} proves all three assertions.
In part~\textup{(i)}, taking $H=\sqrt n$ and $g(H)=\sqrt{\log H}$ gives a cutoff
whose ratio to $\ph(n)^2$ is $(n/\ph(n))\sqrt{\log H}\to\infty$.
In all three assertions the primitive prime may have multiplicity greater than one. The exceptional parameters may include
a prescribed pair such as $(2,1)$.

\subsection{What the hypotheses control}\label{sec:scope}
Table~\ref{tab:scope} compares the inputs and the variables in which
exceptions are allowed. For a fixed pair the unconditional sieve and the height argument have
different conclusions about the same small primes. The former bounds
their total weight counting each once. Their repeated powers could
still account for most of $\log B_n$. The distinction is quantified in
Section~\ref{sec:depth12}. For every fixed $\theta_0>1/2$ with
$\theta_0\le1$, and every $\eps>0$, for almost all $n$ a single
primitive $p$ satisfies
\[
 p\,v_p(B_n)^\theta>
 n^2(\log n)^{(2\theta-1)(1-\kappa)-\eps}
 \qquad(\theta_0\le\theta\le1).
\]
This conclusion for the product of size and multiplicity uses
the depth estimates of Jaswal \cite[Theorems~1.4 and~6.3]{Jaswal}. For $p$ alone the
conditional sieve conclusions are those of \namedref{Theorem}{th:abc}.

\begin{table}[htbp]
\centering\footnotesize
\caption{What each input controls. The prime in a statement about $P_n^*$ has order $n$. A bound on $P(B_n)$ allows any prime factor.}\label{tab:scope}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.205\linewidth}
 >{\raggedright\arraybackslash}p{.325\linewidth}
 >{\raggedright\arraybackslash}p{.395\linewidth}@{}}
\toprule
Input & Range & Conclusion\\\midrule
Unconditional & Fixed pair, almost all $n$ & Distinct small-prime mass at $X_1$ is $o(\ph(n))$.\\
Unconditional & Almost all pairs, simultaneously to $H(\log H)^{0.04}$ & Primitive prime at the scale $\ph(n)^2h$, with unrestricted multiplicity.\\
Unconditional & $H,n\to\infty$ independently in a square box & Full primitive mass above $H^2\ph(n)g(H)$ for almost all pairs, $1\le g(H)=o(\log H)$.\\
Unconditional, using \cite{Jaswal} & Fixed real pair, almost all $n$ & Joint size and multiplicity bound in \namedref{Corollary}{ord12:real}.\\
\eqref{A} & Fixed pair, almost all $n$ & $P_n^*>X_1(n)$ and asymptotically full simple mass above this cutoff.\\
Residual-index estimate \eqref{eq:bad-union} & Fixed real pair, almost all $n$ & Distinct small-prime mass at $X_2$ is $o(\ph(n))$. GRH in \namedref{Proposition}{prop:grh} suffices.\\
\eqref{A} and the residual index estimate \eqref{eq:bad-union} & Fixed real pair, almost all $n$ & A simple primitive prime exceeds $X_2(n)$, with asymptotically full simple mass above it. The zero-free rectangles in \eqref{eq:rectangle} suffice for the residual-index count.\\
\eqref{V} & All pairs, all large $n$ & Uniform simple mass. An absolute $C$ exists for every $n>2$. A numerical upper bound for $C_{1/16}$ makes $C$ computable.\\
Averaged height inequality \eqref{eq:average-eff} with explicit constants & All pairs, every $n>2$ & Effective absolute $C$ in \eqref{eq:stewart}, with arbitrary multiplicity.\\
Effective exclusion of sets of separated heights in \namedref{Definition}{def:sep} & All pairs, every $n>2$ & Effective absolute $C$ by \namedref{Proposition}{prop:weak14}.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof strategy and organization}\label{sec:strategy}
The three arguments start from the same local facts. The size
estimate in \namedref{Lemma}{lem:size} gives
$\log B_n=\ph(n)h+O(\tau(n)h)$, and \namedref{Lemma}{lem:order}
identifies the primitive primes with the prime divisors of $B_n$
coprime to $n$. By \namedref{Lemma}{lem:initial14} the remaining
primes contribute at most $\log n$ for $n>6$.
In \eqref{eq:r17-mass-identity} the two terms to control below a
cutoff $X$ are the first copies, $\calM_n(X)$, and the repetitions,
$\mathcal E_n(X)$. Figure~\ref{fig:map} shows where the arguments
use different information about these terms.

\begin{figure}[!htbp]
\centering
\begingroup
\setlength{\unitlength}{1mm}%
\setlength{\fboxsep}{1.1mm}%
\setlength{\fboxrule}{0.45pt}%
\newcommand{\resultnode}[5]{%
  \put(#1,#2){\makebox(0,0){\fcolorbox{black!70}{#3}{%
    \parbox[c][11mm][c]{#4mm}{\centering\footnotesize #5\par}}}}}
\begin{picture}(151,69)
\resultnode{18}{61}{white}{32}{Varying-field heights\\ Hypothesis \eqref{V}}
\resultnode{56.3}{61}{white}{32}{Rational $abc$\\ Hypothesis \eqref{A}}
\resultnode{94.7}{61}{white}{32}{Upper bound sieve\\ and divisor moments}
\resultnode{133}{61}{white}{32}{Counting in boxes\\ Section~\ref{unc:sec}}
\linethickness{0.5pt}
\put(18,54.1){\vector(0,-1){9}}
\put(56.3,54.1){\vector(0,-1){9}}
\put(94.7,54.1){\vector(0,-1){9}}
\put(133,54.1){\vector(0,-1){9}}
\resultnode{18}{38}{white}{32}{Uniform simple mass\\ \namedref{Proposition}{prop:mass}}
\resultnode{56.3}{38}{white}{32}{Density-one\\simple mass\\ \namedref{Proposition}{prop:abc}}
\resultnode{94.7}{38}{white}{32}{Distinct small primes\\ \namedref{Theorem}{th:small}(i)}
\resultnode{133}{38}{white}{32}{Prime-power counts\\ and simultaneous\\ interval bounds}
\put(18,31.1){\vector(0,-1){14}}
\put(133,31.1){\vector(0,-1){14}}
\put(56.3,31.1){\line(0,-1){6.6}}
\put(94.7,31.1){\line(0,-1){6.6}}
\put(56.3,24.5){\line(1,0){38.4}}
\put(75.5,24.5){\vector(0,-1){7.4}}
\resultnode{18}{10}{black!7}{32}{\textbf{\namedref{Theorem}{th:main}}\\ All pairs, all large $n$\\ Simple prime}
\resultnode{75.5}{10}{black!7}{62}{\textbf{\namedref{Theorem}{th:abc}}\\ Fixed pair, almost all $n$\\ Simple prime above $X_1(n)$}
\resultnode{133}{10}{black!7}{32}{\textbf{\namedref{Theorem}{th:boxes-intro}(i)--(iii)}\\ Almost all pairs\\ One index or a range}
\end{picture}
\endgroup
\caption{Dependencies of the main prime-factor bounds. In the middle the
two incoming branches are used together. The left branch also uses
the count of admissible primes in Section~\ref{sec:large}. The stronger cutoff $X_2(n)$
also requires the residual-index estimate described in
Section~\ref{sec:split}. The box argument counts primes with their full
multiplicities.}\label{fig:map}
\end{figure}

\step{Uniformity in the pair and the index}
For \namedref{Theorem}{th:main} we need the mass of primes occurring
exactly once. By \namedref{Lemma}{lem:defect} it suffices to show
$\calD(B_n)=o(\ph(n)h)$ uniformly. Let $r$ be the product of the
prime divisors of $n$ at most $(\log n)/16$, and put $k=n/r$.
The two features of this choice in \namedref{Lemma}{lem:r} are
$r\le n^{1/4}$ and $k\ph(r)/\ph(n)\to1$. The first controls the
total cost of the fields in \eqref{V}. The second places the main
term on the scale of the single factor $B_n$.

The twists are the points $\xi(\alpha/\beta)^k$ with $\ord(\xi)=r$.
\namedref{Lemma}{lem:field} gives their common height $kh$ and
bounds the field discriminant. Away from the primes dividing $rQ$,
at most one twist meets $1$ at a given prime ideal. The sum of the
normalized truncated counts thus sees at most one copy of each
prime in $B_n$, together with a contribution bounded by the
normalized logarithmic norm of $\Phi_r(\alpha^k,\beta^k)/B_n$.
\namedref{Proposition}{prop:transfer} removes that quotient. In
\namedref{Proposition}{prop:mass} one first takes $n$ to infinity
at fixed $\eta$, then takes $\eta$ to zero. This order of limits
yields the uniform asymptotic for $S_n^*$. The variant in
\namedref{Proposition}{prop:weakheight} quantifies how a greater
dependence on the field degree affects the loss in this step.

\step{The coefficient in the prime bound}
For a modulus $m$ comparable with $n$ and a set $\mathcal U$ of
admissible reduced classes modulo $m$, write
$\lambda=\ph(n)\#\mathcal U/\ph(m)$.
At $X=\theta\ph(n)^2h$ with fixed $\theta>0$, the upper bound
in \namedref{Lemma}{lem:progress} for the mass of the first copies
is $((16/5)\lambda\theta+o(1))\ph(n)h$. The uniform choice of the
two classes $1,-1$ modulo $n$ has $\lambda=2$.
A rational ratio gives one class. For a fixed real pair the character
restriction in \namedref{Lemma}{lem:char} also gives $\lambda=1$.
The refinement at base two in Table~\ref{tab:two} gives
$\lambda=1/2$ when $n\not\equiv4\pmod8$.
Section~\ref{proof:uniform-main} compares this count with $S_n^*$.
The endpoint $5/(16\lambda)$ accounts for all three coefficients
in \namedref{Theorem}{th:main}.

\step{A computable constant at every index}
The proof of \namedref{Corollary}{cor:constant} in
Section~\ref{sec:effective} uses just $\eta=1/16$ and the explicit
Brun--Titchmarsh bound \eqref{eq:bt}. An upper bound for $C_{1/16}$
gives a computable starting index $N$ in \eqref{eq:N}.
More generally, the averaged inequality \eqref{eq:average-eff}
with explicit data gives a lower bound for the radical through
\namedref{Lemma}{lem:one-slope}. The conversion to a prime of
unrestricted multiplicity is \namedref{Proposition}{prop:effective-radical}.
In each case a bound $P(B_n)>b_\infty\ph(n)^2$ from $N\ge2^{40}$
onward, with $b_\infty>0$, gives $C=\min\{b_\infty,1/N\}$ by
\namedref{Corollary}{cor:initial14}.
Table~\ref{tab:constants-new} lists the numerical data required.
Appendices~\ref{app:height17} and~\ref{app:lists} treat the alternative
route through separated heights. Under the polynomial and single-field
hypotheses of Section~\ref{app:quant}, \namedref{Lemma}{lem:direct14}
and \namedref{Proposition}{prop:sets14} exclude the separated sets in
\namedref{Definition}{def:sep}. The root construction of
\namedref{Theorem}{th:root-transfer} turns this exclusion into a
threshold for the twists. Corollaries~\ref{cor:tower} and
\ref{cor:smaller15} give the numerical consequence.
Figure~\ref{fig:effective-dependencies} compares the three routes.

\step{Almost all indices of a fixed pair}
There are two independent estimates to combine.
The difference of squares in \namedref{Lemma}{lem:rational} uses
\eqref{A} over $\QQ$ and gives a defect of order $o(nh)$.
The mean bound for $n/\ph(n)$ in \eqref{eq:rho} converts this to
simple mass on a set of density one in
\namedref{Proposition}{prop:abc}. For the other estimate, write
$p-\sigma=nt$ with $\sigma\in\{-1,1\}$ and $t$ a positive integer.
The sieve of \namedref{Lemma}{lem:sel} gives the weighted prime
count in \namedref{Lemma}{lem:weighted} and the lower-tail estimate
in \namedref{Lemma}{lem:omega-tail}. The moment of
\namedref{Lemma}{lem:moment} controls the complementary range of
$t$. Each prime has just one order. This permits summation over
the indices in \namedref{Proposition}{prop:sieve-tail} and gives
\namedref{Theorem}{th:small}\textup{(i)} through
\namedref{Corollary}{cor:sieve-moving}.

For $X_2$, the residual-index estimate \eqref{eq:bad-union}
allows the sieve to restrict its weights to small prime divisors
of $t$. The estimates in \namedref{Proposition}{prop:split-tail}
and \namedref{Corollary}{cor:split-moving} yield the larger cutoff.
For rational bases \eqref{E} suffices. For a real pair the field
description of \namedref{Lemma}{lem:orderfields} leads to two
sufficient inputs, the GRH assumption in
\namedref{Proposition}{prop:grh} or the zero-free rectangles in
\namedref{Corollary}{cor:quadratic-split}. Both control the
\emph{distinct} primes. At each cutoff the additional simple mass
from \eqref{A} supplies the prime in \namedref{Theorem}{th:abc}.
The two proofs conclude on pages~\pageref{proof:sieve-one}
and~\pageref{proof:sieve-two} in Sections~\ref{sec:uncond}
and~\ref{sec:split}, respectively.
Appendix~\ref{app:split17} also adapts the cutoff to $\omega(n)$.
A different use of the sieve, together with the valuation estimates
of Jaswal \cite[Theorems~1.4 and~6.3]{Jaswal}, yields the joint
bound for size and multiplicity. Here \namedref{Lemma}{ord12:sieve}
bounds the primes up to a variable cutoff,
\namedref{Theorem}{ord12:trade} treats rational bases and
\namedref{Corollary}{ord12:real} gives the simultaneous version
for real pairs.

\step{Almost all pairs in a box}
For \namedref{Theorem}{th:boxes-intro} we count the pairs for
which $p^j\mid B_n$ at each level $j\ge1$. Lemmas~\ref{box15:dividing}
and~\ref{box15:spacing} handle the primes dividing the index and
the spacing of fractions at the remaining primes. At higher levels
\namedref{Lemma}{box15:prod} bounds the number of distinct products.
Lemmas~\ref{box15:dim} and~\ref{box15:r1} convert that bound into
counts according to the rank of the group generated by the ratios.
\namedref{Lemma}{box15:exc} bounds the exceptional primes.
These estimates meet in
\namedref{Lemma}{box15:tail}. Summing at a prescribed index gives
\namedref{Theorem}{unc:boxes} and \namedref{Corollary}{unc:large},
hence part~\textup{(i)}. The exceptional pairs here can depend on $n$.

For the simultaneous assertions we sum the excess over the whole
interval before discarding any pairs.
\namedref{Corollary}{unc:simul} controls all copies after the first
in the shorter interval. To extend that interval, the shifted-divisor
estimate, the restriction to regular parameters and the estimate for
the first retained layer in Lemmas~\ref{box15:ford},
\ref{box15:regular} and~\ref{box15:first} enter
\namedref{Theorem}{box12:main}. The extended argument retains one
copy in the integer family and up to three in the Lehmer family.
The same prime count as in Section~\ref{sec:large} then gives
$5/16$ and $(5/32)/3=5/96$, respectively. Figure~\ref{fig:box-dependencies}
and Section~\ref{proof:boxes-main} give the dependencies and the
specialization to square boxes.

\step{The remaining pointwise problem}
\namedref{Proposition}{prop:local-criterion} compares first copies
and repetitions at a prescribed index. In
\namedref{Proposition}{prop:threshold15} the explicit version asks
for a bound on $\mathcal E_n(\ph(n)^2/96)$ from a computable
index onward. This is a sufficient target, still open for a general
prescribed pair. Appendix~\ref{sec:examples} gives pointwise tests
and a theorem with a fixed numerical ceiling.
Appendix~\ref{sec:bridge12} extends the mass comparison to prime
ideals in bounded degree and explains the transfer to the rational
primes below them.

\section{Cyclotomic values and orders}\label{sec:local}
\subsection{Size at the archimedean places}
Fix a real Lehmer pair, ordered as in Section~\ref{sec:intro}. Write
\[
 D_0=S-4Q=(\alpha-\beta)^2,\qquad L_0=\QQ(\alpha,\beta),
 \qquad \gamma=\alpha/\beta.
\]
Since $S$ and $D_0$ are positive integers,
$M-|\beta|=\min\{\sqrt S,\sqrt{D_0}\}\ge1$. It follows that
\begin{equation}\label{eq:gap}
 M-|\beta|\ge1,\qquad M(M-1)\ge |Q|\ge1,\qquad
 h\ge\log((1+\sqrt5)/2)>1/3 .
\end{equation}
Indeed $|Q|=M|\beta|$, so $M^2-M-1\ge0$. The positive root of the
corresponding quadratic exceeds $3/2$, and
$\int_1^{3/2}dt/t>1/3$.

\begin{lemma}\label{lem:size}
The entries $\alpha,\beta$ are algebraic integers and generate coprime
ideals in $\OO_{L_0}$. Each embedding of $L_0$ into $\mathbb C$ permutes
the entries up to a common sign. For integers $m,j\ge1$ the absolute value
of $\Phi_m(\alpha^j,\beta^j)$ is the same at every embedding, and
\begin{equation}\label{eq:size}
 \left|\log|\Phi_m(\alpha^j,\beta^j)|-j\ph(m)h\right|
 \le 2\tau(m)h .
\end{equation}
For $n>2$, $B_n$ is a rational integer greater than one.
\end{lemma}
\begin{proof}
Since $\alpha^2+\beta^2=S-2Q$ and $\alpha^2\beta^2=Q^2$, both entries
satisfy $X^4-(S-2Q)X^2+Q^2=0$. A prime ideal containing both would
contain the coprime integers $Q$ and $S$, hence $1$. This also proves
coprimality in the ring of integers of any finite extension of $L_0$.

Put $u=\alpha+\beta$, $v=\alpha-\beta$. Then $u^2=S$, $v^2=D_0$ and
$(\alpha,\beta)=((u+v)/2,(u-v)/2)$. Thus
$L_0=\QQ(\sqrt S,\sqrt{D_0})$ has degree at most four. Each embedding
sends $u,v$ to choices of their signs, giving the asserted action on
the pair. The homogeneous polynomial $\Phi_m$ has integer coefficients,
as follows by induction on $m$ from the monic factorization
$X^m-1=\prod_{t\mid m}\Phi_t(X,1)$ and homogenization. A common sign
change preserves the absolute value by homogeneity. Interchanging the
arguments multiplies the value by $\prod_{\ord(\xi)=m}(-\xi)$ because
inversion permutes the primitive roots. This multiplier has modulus one.

For $n>2$ the primitive roots occur in nonreal conjugate pairs. Each
pair gives a symmetric factor $X^2-2\Re(\xi)XY+Y^2$, so all embeddings
fix $B_n$ itself. Hence $B_n$ is a rational algebraic integer.
Each such factor at $(\alpha,\beta)$ equals $|\alpha-\xi\beta|^2>1$.
Indeed equality in $|\alpha-\xi\beta|\ge M-|\beta|$ would require
$\alpha$ and $\xi\beta$ to lie on the same real ray. This proves $B_n>1$.

For the size estimate, $|\gamma|>1$ ensures that none of the factors
vanishes. Apply M\"obius inversion to the logarithm of the absolute
value of $X^m-Y^m=\prod_{t\mid m}\Phi_t(X,Y)$ at
$(X,Y)=(\alpha^j,\beta^j)$. More explicitly,
\begin{align*}
 \log|\Phi_m(\alpha^j,\beta^j)|
 &=\sum_{t\mid m}\mu(m/t)\log|\alpha^{jt}-\beta^{jt}|\\
 &=jh\sum_{t\mid m}\mu(m/t)t+
 \sum_{t\mid m}\mu(m/t)\log|1-\gamma^{-jt}|.
\end{align*}
The first sum without the factor $jh$ is
$m\sum_{d\mid m}\mu(d)/d=m\prod_{p\mid m}(1-1/p)=\ph(m)$.
Each modulus in the sum lies between $1-|\beta|/M\ge1/M$ and $2$.
Each logarithm therefore has absolute value at most
$\max(h,\log2)\le2h$, since $M^2\ge M+1>2$. There are at most
$\tau(m)$ terms.
\end{proof}

\subsection{Orders and primitive divisors}
\begin{lemma}\label{lem:order}
For $p\nmid Q$, $o_p$ is independent of the prime above $p$ and divides
either $p-1$ or $p+1$. If $\gamma$ is rational, $o_p\mid p-1$.
For $n>2$,
\[
 \{p\nmid Q:o_p=n\}=\{p:p\mid B_n,\ p\nmid n\}.
\]
In particular every prime of order $n$ satisfies $p\ge n-1$.
\end{lemma}
\begin{proof}
First let $p\nmid Q$. Both entries are units at every prime above $p$.
Since $\gamma+\gamma^{-1}=(S-2Q)/Q$, all reductions of $\gamma$,
viewed in an algebraic closure $\overline{\FF}_p$ of
$\FF_p=\ZZ/p\ZZ$, are
roots of the reduction of
\begin{equation}\label{eq:quadratic}
             X^2-\frac{S-2Q}{Q}X+1 .
\end{equation}
Its roots are nonzero and inverse to each other. They have the same
order even if they coincide, in which case the order divides two.
The Frobenius map $z\mapsto z^p$ permutes these roots. Thus any root
$z$ satisfies $z^{p-1}=1$ or $z^{p+1}=1$. For rational $\gamma$
the reduction is in $\FF_p^\times$, so the first relation holds.
In particular $p\nmid o_p$ in all cases.

If $p\mid Q$, exactly one entry vanishes at each prime above $p$ by
\namedref{Lemma}{lem:size}. Hence $\alpha^n-\beta^n$ is a unit
there, as is its integral factor $B_n$. This excludes $p\mid Q$.

Suppose now $p\nmid nQ$. The polynomial $X^n-1$ is separable modulo
$p$, since its derivative $nX^{n-1}$ is nonzero at every root.
Consequently the factors $\Phi_d(X,1)$ for $d\mid n$ have disjoint
root sets. A root of $\Phi_n(X,1)$ of order $d<n$ would occur also
in $X^d-1$, a product of factors indexed by proper divisors of $n$.
Conversely a root of order $n$ belongs to none of those factors, so
must belong to $\Phi_n(X,1)$. At any prime $\pp$ of $L_0$ above $p$,
\[
 p\mid B_n
 \quad\Longleftrightarrow\quad
 \beta^{\ph(n)}\Phi_n(\gamma,1)\in\pp
 \quad\Longleftrightarrow\quad o_p=n ,
\]
using $\pp\cap\ZZ=(p)$ and the fact that $\beta$ is a local unit.
Since $o_p=n$ forces $p\nmid n$ and $n\le p+1$, the proof is complete.
\end{proof}

\begin{lemma}[Loss from repeated and nonprimitive factors]\label{lem:defect}
For positive integers $b\mid b'$ one has $\calD(b)\le\calD(b')$.
For $n>2$ one has
\begin{equation}\label{eq:defect}
 0\le\log B_n-S_n^*\le 2\calD(B_n)+\log n .
\end{equation}
\end{lemma}
\begin{proof}
The definition in Section~\ref{sec:intro} gives
$\calD(b)=\sum_{p\mid b}(v_p(b)-1)\log p$, proving monotonicity.
The loss on the left of \eqref{eq:defect} is the sum of $v_p(B_n)\log p$
over prime divisors omitted from $\calP_n$. For exponent $e\ge2$
we have $e\log p\le2(e-1)\log p$. Every omitted prime of exponent one
divides $n$ by \namedref{Lemma}{lem:order}. Together these primes cost
at most $\log\rad(n)\le\log n$.
\end{proof}

\subsection{Elementary estimates and the initial indices}\label{sec:initial}
For integers $m\ge1$ and real $t\ge1$ we use
\begin{equation}\label{eq:basic}
 \tau(m)\le2\sqrt m,\qquad \rho(m)\le 2(1+\log m),\qquad
 \vartheta(t):=\sum_{p\le t}\log p\le 4t\quad(t\ge1).
\end{equation}
The first follows by pairing each divisor below $\sqrt m$ with its
complementary divisor, counting $\sqrt m$ once if integral.
For the second, taking the product over the exact prime powers
$p^e\parallel m$ with $e\ge1$, we have
\[
 \frac{\rho(m)}{\sum_{d\mid m}1/d}
 =\prod_{p^e\parallel m}(1-p^{-e-1})^{-1}
 \le\prod_p(1-p^{-2})^{-1}=\sum_{j\ge1}j^{-2}<2 .
\]
The denominator on the left is bounded by $\sum_{d\le m}1/d\le1+\log m$.
For the third, a prime in $(j,2j]$ occurs in $(2j)!$ and is absent from
$(j!)^2$. The product of all these primes divides $\binom{2j}{j}\le4^j$.
With $J=\lceil\log_2 t\rceil$ we sum at $j=2^i$, $0\le i<J$, to obtain
$\vartheta(t)\le(2^J-1)\log4\le 2t\log4\le4t$.

Stewart \cite[p.~432, Lemmas~6 and~7]{St77} gives the
restriction on nonprimitive factors for $n>4$, $n\ne6,12$, and
the existence of a primitive divisor for real pairs when $n>12$.
For the explicit constants we give a self-contained large-index
argument. The local calculation below also treats $n=12$, where
more than one prime dividing the index may occur. Write $\QQ_p$
for the field of $p$-adic numbers and $\ZZ_p$ for its valuation ring.

\begin{lemma}[An elementary uniform range]\label{lem:initial14}
If $n>6$, every prime $p\mid n$ dividing $B_n$ has $v_p(B_n)=1$.
Thus $J_n^{\mathrm{imp}}\le\log\rad(n)\le\log n$. For every real Lehmer pair and
every $n\ge2^{20}$ there is a prime of order $n$ dividing $B_n$.
In particular $P(B_n)\ge n-1$.
\end{lemma}
\begin{proof}
First we show that if $p\mid n$ and $p\mid B_n$ with $n>6$, then
$v_p(B_n)=1$. We know $p\nmid Q$ by \namedref{Lemma}{lem:order}. Write $n=p^a m$, $p\nmid m$,
$a\ge1$, and work in the field $\QQ(\gamma)$ of degree at most two,
with $\gamma=\alpha/\beta$. Fix a valuation $v$ above $p$, normalized
by $v(p)=1$. It extends to $L_0$, where $\beta$ is a unit. Thus
$v_p(B_n)=v(\Phi_n(\gamma,1))$ by homogeneity and
$v(\beta)=0$. This $v$ restricts to $v_p$ on $\QQ$ and, on
$\QQ(\gamma)$, equals the integer-valued valuation of the prime
ideal divided by its ramification index. The cyclotomic identity below follows by grouping the
roots of $\Phi_m(X^{p^a},1)$ according to their orders $mp^j$,
$0\le j\le a$, and removing the groups with $j<a$. Reduction of
\[
 \Phi_{p^a m}(X,1)=
 \frac{\Phi_m(X^{p^a},1)}{\Phi_m(X^{p^{a-1}},1)}
\]
modulo $p$ gives $\Phi_m(X,1)^{p^a-p^{a-1}}$ by cancellation
in the polynomial ring. Since $v_p(B_n)>0$, the reduction of $\gamma$ is a
root of $\Phi_m(X,1)$. Its order is exactly $m$ by separability of
$X^m-1$ and the argument of \namedref{Lemma}{lem:order}, which also
applies to this polynomial when $m=1$ or $2$. Factoring
$(X^{p^a m}-1)/(X^{p^{a-1}m}-1)$ gives the factors
$\Phi_{p^a d}(X,1)$ for $d\mid m$. The same reduction shows every
one with $d<m$ is a unit at $\gamma$. Consequently, with
$u=\gamma^{m p^{a-1}}$,
\[
             v_p(B_n)=v(u^p-1)-v(u-1).
\]

For $v(w-1)=t>0$ the binomial expansion is
\[
 w^p-1=p(w-1)+\sum_{i=2}^{p-1}\binom pi(w-1)^i+(w-1)^p .
\]
The outer terms have valuations $1+t$ and $pt$. The intermediate
terms have valuation at least $1+2t$, since $p\mid\binom pi$
for $1\le i<p$. Hence $v(w^p-1)\ge\min(1+t,pt)$, with equality
when $1+t\ne pt$. In particular an initial positive valuation
increases at each iteration, and once it exceeds $1/(p-1)$ it
increases by exactly one. We claim $v(u-1)>1/(p-1)$. Initially
$v(\gamma^m-1)\ge1/2$: if $e$ is the local ramification index of
$\QQ(\gamma)$ above $p$, its value group for this normalization is
$e^{-1}\ZZ$, and $e\le[\QQ(\gamma):\QQ]\le2$ by
\cite[Theorem~3.34]{MilneANT}. If $m>2$, an element of order $m$
is distinct from its inverse. Thus \eqref{eq:quadratic} has two
distinct residue roots, both in the field of $p^2$ elements.
Take the unramified quadratic extension of $\QQ_p$ and apply Hensel's
lemma to both roots \cite[Theorem~7.33 and Proposition~7.50]{MilneANT}.
The completion of $\QQ(\gamma)$ at $v$ embeds in this extension,
so $e=1$ and $v(\gamma^m-1)\ge1$. For $p\ge5$ even $1/2$ suffices. For $p=3$ with $m>2$ the bound $1$ suffices.
If $p=3$ and $m\le2$, then $n>6$ forces $a\ge2$, so at least one
cubing occurs before $u$ is reached. It raises the valuation to at
least $\min(1+1/2,3/2)=3/2$. For $p=2$ the order $m$ is $1$ or $3$. If $m=3$ then $a\ge2$,
and one squaring takes $t\ge1$ to a valuation at least
$\min(1+t,2t)\ge2$. If $m=1$ then $a\ge3$. Two squarings give
successive lower bounds $\min(3/2,1)=1$ and $\min(2,2)=2$. Applying the binomial formula once more at $u$ now gives
$v(u^p-1)=1+v(u-1)$. This proves the assertion about $v_p(B_n)$.

Consequently $J_n^{\mathrm{imp}}$ counts at most one copy of each prime dividing
$n$ and the stated bound for $J_n^{\mathrm{imp}}$ follows. If every prime factor of
$B_n$ divided $n$, this would imply $B_n\mid\rad(n)$.
For $t>e^2$, the derivative of $\sqrt t/\log t$ has the sign of
$\log t-2$. At $t=2^{20}$ we have $2^{10}>32\cdot20\log2$.
Thus $\sqrt n\ge32\log n$ for all $n\ge2^{20}$. Using \eqref{eq:size}, \eqref{eq:gap}
and \eqref{eq:basic},
\[
 \log B_n\ge\bigl(\ph(n)-2\tau(n)\bigr)h
 \ge\left(\frac{n}{4\log n}-4\sqrt n\right)h
 \ge4\sqrt n\,h>\log n .
\]
The remaining prime has order $n$ by \namedref{Lemma}{lem:order}.
\end{proof}

\begin{corollary}[Improving the constant below the cutoff]\label{cor:initial14}
If $b_\infty>0$ and $P(B_n)>b_\infty\ph(n)^2$ for $n\ge N\ge2^{40}$, then
$C=\min\{b_\infty,N^{-1}\}$ works for every $n>2$. The same implication
holds within a restricted set of indices.
\end{corollary}
\begin{proof}
For $2^{20}\le n<N$ use $P(B_n)\ge n-1\ge\ph(n)>\ph(n)^2/N$.
For $2<n<2^{20}$ use $\ph(n)^2<2^{40}\le N$ and
$P(B_n)\ge2>\ph(n)^2/N$. On $n\ge N$ the assumed strict
inequality applies. Each step works at one index at a time, so it
also applies after restriction to the prescribed set.
\end{proof}

\section{A uniform radical estimate from three-point heights}\label{sec:heights}
\subsection{Two conditional sources of the height inequality}\label{sec:input}
The transfer to $B_n$ uses only \eqref{V}. We give two ways to deduce
it from the external statements in \cite{OAI}. In both, the varying
base field is $F$, the extension is $F/F$, the relative degree bound
is one and the exponent of the field term is one. With these choices
the relative ramification sum vanishes, since each relative ramification
index is one. The base field term is
\[
 f\left(1+\frac{\log|\Delta_F|}{f}\right)
 =f(1+\log\rd(F)).
\]
In particular the additive constant multiplying this term must be
chosen before $F$.

\step{The three-coordinate specialization}
For a triple $a=(a_1,a_2,a_3)$ of nonzero elements of $F$, put
\begin{align*}
 H_F(a)&=\frac1f\left(\sum_{\sigma:F\hookrightarrow\mathbb C}
        \log\max_i|\sigma a_i|-
        \sum_{\pp}\min_i v_\pp(a_i)\log\Nm\pp\right),\\
 R_F(a)&=\frac1f\sum_{\pp:\,\exists i,j,\ v_\pp(a_i)\ne v_\pp(a_j)}
                \log\Nm\pp .
\end{align*}
These agree with \texttt{tupleHeight} and \texttt{radical} in
\cite[Theorem~B]{OAI}. Indeed the multiplicative height of
\cite{HeightLib} takes the product of the local maxima with weights
one and two at real and complex places, respectively. This amounts to
counting each embedding separately. At $\pp$ the maximum of
$(\Nm\pp)^{-v_\pp(a_i)}$ has logarithm
$-\min_i v_\pp(a_i)\log\Nm\pp$. The division by $f$ occurs once.

Assume the three-coordinate input of \cite[Theorem~B]{OAI} and set the length parameter of
\texttt{sharp\_higher\_abc} equal to two, so there are three
coordinates. The exceptional polynomial is then $1$, and the field
generated by the ratios over $F$ is $F$. With the choices above, for
each $\eps>0$ there is a constant $K_\eps$ such that for all $F$
and all such triples with $a_1+a_2+a_3=0$,
\begin{equation}\label{eq:tripleinput}
 H_F(a)\le(1+\eps)R_F(a)+K_\eps f(1+\log\rd(F)).
\end{equation}
Take $a=(x,-1,1-x)$ with $x\in F\setminus\{0,1\}$. At a prime $\pp$,
write $s=v_\pp(x)$ and $t=v_\pp(1-x)$. The ultrametric inequality,
with equality for terms of distinct valuations, gives
\[
 t=s\quad(s<0),\qquad t=0\quad(s>0),\qquad t\ge0\quad(s=0).
\]
Thus $\min(s,0,t)=\min(s,0)$ and at least two valuations
are unequal precisely when $s\ne0$ or $t>0$.
Consequently $R_F(a)=N_F^{(1)}(x)$ and the finite contributions to
$H_F(a)$ and $h_F(x)$ coincide. At infinity the maximum for the triple
includes both $|\sigma x|$ and $1$, so $H_F(a)\ge h_F(x)$.
For $0<\eta<1$ set $\eps=\eta/(1-\eta)$ and multiply
\eqref{eq:tripleinput} by $1-\eta$. This proves \eqref{V} with
$C_\eta=\max\{1,(1-\eta)K_\eps\}$.

\step{The geometric specialization}
Alternatively assume \cite[Theorem~A]{OAI}. Take the smooth proper
curve $X=\mathbb P^1_\QQ$, the reduced divisor $D=[0]+[1]+[\infty]$
and the line bundle $L=\OO(1)$. Write $t=U/V$ in homogeneous coordinates $[U:V]$. The local
equations $t,t-1,1/t$ at the three points are uniformizers, so the
reduced divisor has normal crossings. The bundle $L$ is big since
the $j+1$ monomials $U^iV^{j-i}$, $0\le i\le j$, are independent
sections of $\OO(j)$. The differential $dt$ has divisor $-2[\infty]$,
as $dt=-(1/t)^{-2}d(1/t)$ near infinity. Also
$\operatorname{div}(t(t-1))=[0]+[1]-2[\infty]$. Hence the sum of
a canonical divisor and $D$ is linearly equivalent to $[\infty]$,
so its line bundle is isomorphic to $L$.

Both heights in the geometric input of \cite[Theorem~A]{OAI} may be represented by the same absolute
projective height. To see the normalization, use the model
$\mathbb P^1_\ZZ$ with the extension $\OO(1)$. For homogeneous
coordinates $[U:V]$ the norm of a linear section $s$ at infinity is
$|s(U,V)|/\max(|U|,|V|)$. At $[x:1]$ the negative logarithm of the
norm of $V$ gives $\log\max(1,|x|)$. At a finite prime the section $V$
is a local frame at the reduction if $v_\pp(x)\ge0$. Otherwise use
$[1:1/x]$, so $V$ has order $-v_\pp(x)$ relative to the frame $U$.
Changing the chosen nonzero vector in the fibre by a factor
$c\in F^\times$ adds
\[
 \frac1f\left(\sum_\pp v_\pp(c)\log\Nm\pp
          -\sum_{\sigma:F\hookrightarrow\mathbb C}\log|\sigma c|\right)=0
\]
by the product formula, since each sum equals $\log|\Nm_{F/\QQ}c|$.
Thus the calculation with $V$ gives $h_F(x)$ in any fibre coordinates.
The same calculation with
$U$ gives height zero at the point $[1:0]$. This height is independent of the
coordinate field. In an extension $E/F$ each embedding of $F$ extends
in $[E:F]$ ways, while the finite terms scale by $[E:F]$ because
\[
 \sum_{\mathfrak q\mid\pp}
 e(\mathfrak q/\pp) f(\mathfrak q/\pp)=[E:F],
\]
where $e(\mathfrak q/\pp)$ and $f(\mathfrak q/\pp)$ are the relative
ramification index and residue degree
\cite[Theorem~3.34]{MilneANT}. Indeed $v_{\mathfrak q}(x)=
e(\mathfrak q/\pp)v_\pp(x)$ and $\log\Nm\mathfrak q=
f(\mathfrak q/\pp)\log\Nm\pp$. Division by the absolute degree
cancels this factor.

Use the same model for counting, with no finite primes excluded.
The closure of the three points is the union of the sections cut
out by $U$, $U-V$ and $V$, respectively. These remain disjoint in
each fibre. At a given prime the coordinates $[x:1]$ if $v_\pp(x)\ge0$
and $[1:1/x]$ otherwise are integral with at least one unit, and give
the unique extension over the local valuation ring. The reductions
meet the three sections over $0,1,\infty$
exactly when $v_\pp(x)>0$, $v_\pp(1-x)>0$ or $v_\pp(x)<0$,
respectively. Each contributing prime counts once. The relative
point field over $F$ for this $F$-point is $F$, so the degree condition
holds. For a fixed $\eta$ the asserted inequality becomes
\[
 h_F(x)\le N_F^{(1)}(x)+\eta h_F(x)
                +C_\eta f(1+\log\rd(F))
\]
off a single proper closed subset of the line. That subset has
finitely many geometric points, independently of $F$. Their absolute
heights are bounded by a common number $H_{\rm exc}$, independent of
the containing field by the scaling just proved. Since
$f(1+\log\rd(F))\ge1$ and $N_F^{(1)}(x)\ge0$, replacing $C_\eta$ by
$\max\{1,C_\eta,(1-\eta)H_{\rm exc}\}$ gives \eqref{V} everywhere in
its stated domain. This step uses only finiteness of the exceptional
set and thus supplies an existence statement.

\step{Scope of the external checks}
The solution modules for Theorems A and B in \cite{OAI} both invoke
\texttt{relativeJacobianBound}, so these implications share an input.
Sutherland's report \cite{SuthABC} records successful kernel and
statement-comparison checks for \texttt{SharpHigherABC}. The challenge
file specifies the target and the solution module supplies the proof.
For the external higher-$abc$ theorem each of these two files is unchanged between revisions
\texttt{2c4c41bc28c6} and \texttt{0a7d702ba75d}. The reported checks
concern the formal target. The identifications of heights above and
the cyclotomic deductions below are separate mathematical arguments.
The quantifier in \eqref{eq:tripleinput} gives existence of $K_\eps$.
Section~\ref{sec:effective} specifies the additional information that
makes a constant in \eqref{eq:stewart} computable.

\subsection{Choosing a divisor of the index}
For $n>2$ put $\ell=\log n$ and choose
\begin{equation}\label{eq:rk}
 y=\ell/16,\qquad r=\prod_{\substack{p\mid n\\p\le y}}p,\qquad k=n/r .
\end{equation}
The empty product gives $r=1$, whose unique primitive root of unity is $1$.
\begin{lemma}\label{lem:r}
For $y\ge2$ as in \eqref{eq:rk}, $r\le n^{1/4}$, $k\ge n^{3/4}$ and
\begin{equation}\label{eq:ratio}
  1\le\frac{k\ph(r)}{\ph(n)}
   =\prod_{\substack{p\mid n\\p>y}}(1-1/p)^{-1}
   \le \exp(32/\log y).
\end{equation}
\end{lemma}
\begin{proof}
We have $\log r\le\vartheta(y)\le4y=\ell/4$, giving the bounds on $r,k$.
Since $k=n/r$, the middle ratio is $(\ph(r)/r)/(\ph(n)/n)$.
Euler's products cancel exactly at the primes dividing $r$, even when
some of these primes also divide $k$. The remaining distinct primes
have product at most $n$ and each exceeds $y$, so there are at most
$\ell/\log y$ of them. Their contributions to the logarithm are bounded by
$-\log(1-1/p)\le 1/(p-1)\le 2/p$. Summation gives
$2\ell/(y\log y)=32/\log y$.
\end{proof}

\subsection{Field degree, discriminant and height}
The next estimates allow any integers $r,k\ge1$, with $n=rk$ when
an index is needed. Choose a primitive $r$th root of unity $\zeta_r$
and put
\[
 F=L_0(\zeta_r),\qquad f=[F:\QQ],\qquad
 x_\xi=\xi\gamma^k\quad(\ord(\xi)=r).
\]
Every $x_\xi$ belongs to $F\setminus\{0,1\}$ because
$|\gamma|>1$ in the chosen embedding.

\begin{lemma}\label{lem:field}
One has $f\le4\ph(r)$ and $\rd(F)\le16rM^2$. A rational prime
$p\nmid 2rSD_0$ is unramified in $F$.
For every $\xi$ of order $r$,
\[
                   h_F(\xi\gamma^k)=kh.
\]
\end{lemma}
\begin{proof}
For a finite extension $E/K$, $\Nm_{E/K}$ denotes the field
norm on elements and the relative ideal norm on ideals. Start with
$K=\QQ(\zeta_r)$ of degree $\ph(r)$
\cite[Theorem~6.4]{MilneANT}.
Write $X^r-1=\Phi_r(X,1)G(X)$ over $\ZZ$ and differentiate at $\zeta_r$.
The identity
$r\zeta_r^{r-1}=(\partial_X\Phi_r)(\zeta_r,1)G(\zeta_r)$
shows that the absolute norm of the derivative divides $r^{\ph(r)}$.
Indeed both factors on the right are algebraic integers and the root
of unity has norm of modulus one. By the Vandermonde formula
\cite[Proposition~2.34]{MilneANT} the absolute discriminant of the power basis equals
$|\Nm_{K/\QQ}((\partial_X\Phi_r)(\zeta_r,1))|$. Changing to an
integral basis shows that this equals
$|\Delta_K|[\OO_K:\ZZ[\zeta_r]]^2$. Hence $|\Delta_K|$ divides
$r^{\ph(r)}$ and $\rd(K)\le r$, also when $r=1$.

Adjoin $\sqrt S$ and $\sqrt{D_0}$ successively.
For a nontrivial step $J'=J(\sqrt t)$, the trace matrix of $1,\sqrt t$
is diagonal with entries $2,2t$. The relative field discriminant divides
the discriminant ideal $(4t)$ of this order, as follows by a change to
an integral basis locally at each prime. In fact the determinant
of the trace matrix changes by the square of the determinant of the
basis change \cite[Lemma~2.23]{MilneANT}. The discriminant formula
in a tower \cite[Proposition~12.27]{SuthDisc} now gives
\[
 |\Delta_{J'}|=|\Delta_J|^2\Nm_{J/\QQ}(\mathfrak d_{J'/J})
 \le|\Delta_J|^2(4t)^{[J:\QQ]},
\]
where $\mathfrak d_{J'/J}$ denotes the relative discriminant ideal.
Taking the $2[J:\QQ]$-th root yields a factor at most $(4t)^{1/2}$.
Trivial adjunctions cost a factor one. Each of $S,D_0$ is at most $4M^2$,
so $f\le4\ph(r)$ and
$\rd(F)\le r(4S)^{1/2}(4D_0)^{1/2}\le16rM^2$.

The same ideal divisibilities show that every prime dividing
$\Delta_F$ divides $2rSD_0$. The ramification criterion
\cite[Theorem~3.35]{MilneANT} proves the assertion.

Compute the height in coordinates $[\xi\alpha^k:\beta^k]$. Scaling the
two coordinates by $c\in F^\times$ changes the unnormalized sum by
$\sum_\sigma\log|\sigma c|-\sum_\pp v_\pp(c)\log\Nm\pp=0$.
The coordinates are integral, and their minimum valuation is zero at
every prime by \namedref{Lemma}{lem:size}, since $\xi$ is a unit.
The maximum modulus at each of the $f$ embeddings equals $M^k$ by the
same lemma. Division by $f$ gives $kh$.
\end{proof}

\subsection{Summing the twists before passing to rational primes}
At a prime away from $rQ$, the reductions of the twists are pairwise
distinct. Thus at most one twist can meet $1$ at a given prime ideal.
We first exploit this fact without a height hypothesis, then insert
the height bound into the resulting sum.

\begin{proposition}[Transfer to the prescribed factor]\label{prop:transfer}
Let $n>2$, $r\mid n$, $k=n/r$ and $0<\eta<1$. Set
\begin{equation}\label{eq:err}
 E_\eta(r,h)=\ph(r)\big[2h+\log r+
                4 C_\eta\ph(r)(1+\log(16r)+2h)\big].
\end{equation}
If \eqref{V} holds for the points $x_\xi$ in $F$ with this $\eta$, then
\begin{equation}\label{eq:transfer}
 \calD(B_n)\le \eta k\ph(r)h+2\tau(r)h+E_\eta(r,h).
\end{equation}
\end{proposition}
\begin{proof}
\step{A factorization over the integers}
Put $A=\Phi_r(\alpha^k,\beta^k)$. For every primitive $n$th root
$\zeta$, the order of $\zeta^k$ is $n/\gcd(n,k)=r$. Thus every root of
$\Phi_n(X,1)$ is a root of $\Phi_r(X^k,1)$. Division by the monic
polynomial $\Phi_n(X,1)$ gives an integral quotient and a remainder
of degree less than $\ph(n)$ vanishing at $\ph(n)$ distinct roots.
The remainder is zero. Homogenizing the quotient to degree
$k\ph(r)-\ph(n)$ and evaluating at $(\alpha,\beta)$ gives
\[
                       A=B_n U,\qquad U\in\OO_F\setminus\{0\}.
\]
Nonvanishing follows from $|\alpha|>|\beta|$. The argument allows
common prime factors of $k$ and $r$. By \namedref{Lemma}{lem:size}
and rationality of $B_n$, $|\sigma U|=|A|/B_n$ at every embedding.
Multiplying over all embeddings gives
\begin{equation}\label{eq:norm}
 \frac1f\log|\Nm_{F/\QQ} U|=\log|A|-\log B_n .
\end{equation}

\step{Contacts at zero and infinity}
Write $e_\pp,f_\pp$ for the ramification index and residue degree at
$\pp\mid p$ in $F/\QQ$. Factoring $(p)$ and taking norms gives
\begin{equation}\label{eq:pabove}
 \sum_{\pp\mid p}\log\Nm\pp=\sum_{\pp\mid p} f_\pp\log p
 \le\sum_{\pp\mid p} e_\pp f_\pp\log p=f\log p.
\end{equation}
Since roots of unity are units,
$v_\pp(x_\xi)=k(v_\pp(\alpha)-v_\pp(\beta))$. By coprimality this
is nonzero exactly above the primes dividing $Q$. In each
$N_F^{(1)}(x_\xi)$ these contacts contribute at most
$\log\rad(|Q|)\le\log|Q|\le2h$ by \eqref{eq:pabove}. They cannot meet
$1$, since $v_\pp(1-x_\xi)>0$ forces $v_\pp(x_\xi)=0$.

\step{Contacts at one}
For $p\mid r$ we apply \eqref{eq:pabove} separately to each twist,
at a total cost of at most $\ph(r)\log\rad(r)\le\ph(r)\log r$.
Suppose $p\nmid rQ$ and fix $\pp\mid p$. A contact at $1$ is equivalent to
\[
                      \xi\equiv(\beta/\alpha)^k\pmod{\pp}.
\]
The polynomial $X^r-1$ splits over $F$ and its reduction is coprime to
$rX^{r-1}$. Thus all $r$ integral roots have distinct reductions, and
at most one $\xi$ contributes at this $\pp$. For that $\xi$ the factor
$\alpha^k-\xi^{-1}\beta^k$ of $A$ vanishes modulo $\pp$.

If $p\mid B_n$, the sum of $\log\Nm\pp$ over the contributing
ideals above $p$, divided by $f$, is at most $\log p$ by
\eqref{eq:pabove}. This bound holds across
\emph{all} twists. This remains true if some of these ideals also
divide $(U)$. If $p\nmid B_n$, each contributing $\pp$ divides $(U)$,
since $B_n$ is a unit there. The sum of $\log\Nm\pp$ over all ideals
in this second case is bounded by
\[
 \sum_{\pp}v_\pp(U)\log\Nm\pp=\log|\Nm_{F/\QQ}U|.
\]
Here integrality of $U$ makes every term nonnegative. Adding the
contributions and using \eqref{eq:norm} gives
\begin{equation}\label{eq:contact}
 \sum_{\ord(\xi)=r}N_F^{(1)}(x_\xi)
 \le\ph(r)(2h+\log r)+\log\rad(B_n)+\log|A|-\log B_n .
\end{equation}
Using the norm allows $r=1,2$, when $A$ need not be rational.

\step{Eliminating the quotient}
Insert $\log|A|\le k\ph(r)h+2\tau(r)h$ from \eqref{eq:size} into
\eqref{eq:contact} and rearrange. The unconditional estimate is
\[
 \calD(B_n)\le k\ph(r)h-\sum_{\ord(\xi)=r}N_F^{(1)}(x_\xi)
             +2\tau(r)h+\ph(r)(2h+\log r).
\]
Now sum \eqref{V} over the $\ph(r)$ twists. By \namedref{Lemma}{lem:field},
\[
 (1-\eta)k\ph(r)h
 \le\sum_{\ord(\xi)=r}N_F^{(1)}(x_\xi)
 +4C_\eta\ph(r)^2(1+\log(16r)+2h).
\]
Substitution gives \eqref{eq:transfer}.
\end{proof}

\begin{proposition}\label{prop:mass}
Under \eqref{V}, $\calD(B_n)=o(\ph(n)h)$ and
$S_n^*=(1+o(1))\ph(n)h$ uniformly over the pairs.
\end{proposition}
\begin{proof}
Choose \eqref{eq:rk}. By \eqref{eq:gap} we have $1/h<3$, and
\eqref{eq:basic} gives $\ph(n)\ge n/(4\ell)$ for $\ell\ge1$.
Using $\ph(r)\le r$ in \eqref{eq:err},
\begin{align*}
 2\tau(r)+E_\eta(r,h)/h
 &\le4\sqrt r+r(2+3\log r)+4C_\eta r^2(5+3\log(16r))\\
 &\ll_\eta r^2(1+\log r).
\end{align*}
The constant is independent of $h$. Divide \eqref{eq:transfer} by
$\ph(n)h$ and use \namedref{Lemma}{lem:r} to find
\[
 0\le\sup_{\alpha,\beta}\frac{\calD(B_n)}{\ph(n)h}
 \le \eta\exp(32/\log y)+O_\eta\big(n^{-1/2}(\log n)^2\big).
\]
At fixed $\eta$ the upper limit in $n$ is at most $\eta$. We may now
send $\eta$ to zero, regardless of how rapidly $C_\eta$ grows. Finally
\eqref{eq:size} and \eqref{eq:defect} imply
\begin{equation}\label{eq:simpleerror}
 \left|\frac{S_n^*}{\ph(n)h}-1\right|
 \le \frac{2\tau(n)}{\ph(n)}+\frac{2\calD(B_n)}{\ph(n)h}
       +\frac{\log n}{\ph(n)h}.
\end{equation}
The first and third terms are $O(n^{-1/2}\log n)$ and
$O((\log n)^2/n)$ respectively, uniformly by the same elementary bounds.
\end{proof}

\subsection{How much dependence on the field is permissible?}
The preceding proof only uses estimates on the displayed twists.
Reducing the cutoff for the primes in $r$ trades a larger main loss for
a smaller field. The following version quantifies this trade.

\begin{proposition}[A sufficient bound on the twists]\label{prop:weakheight}
Fix real numbers $0<\eta<1$, $a\ge1$ and $K>0$. Suppose that for
every integer $n>2$, every real Lehmer pair, every squarefree $r\mid n$
and every $\xi$ of order $r$, the corresponding twist satisfies
\begin{equation}\label{eq:weakheight}
 (1-\eta)h_F(x_\xi)\le N_F^{(1)}(x_\xi)
 +\exp\!\big(K(1+\log f)^a\big)(1+\log\rd(F)).
\end{equation}
Then
\begin{equation}\label{eq:weakloss}
 \limsup_{n\to\infty}\ \sup_{\alpha,\beta}
 \frac{\calD(B_n)}{\ph(n)h}\le a\eta .
\end{equation}
In particular, a family of estimates \eqref{eq:weakheight} with
$\inf a\eta=0$ suffices for the full uniform simple-mass asymptotic.
\end{proposition}
\begin{proof}
Fix $0<b<1/a$ and use $y=\ell^b$ in the product in \eqref{eq:rk}.
Thus $\log r\le4\ell^b$ by \eqref{eq:basic}. Sum
\eqref{eq:weakheight} and use the unconditional estimate just
after \eqref{eq:contact}. With $f\le4r$ and $\rd(F)\le16rM^2$,
we find that $\big(\calD(B_n)-\eta k\ph(r)h\big)/h$ is at most
\[
 4\sqrt r+r(2+3\log r)
 +r\exp\!\big(K(1+\log(4r))^a\big)(5+3\log(16r)).
\]
This is $\exp(O_{K,a,b}(\ell^{ab}))=n^{o(1)}$ since $ab<1$, and hence
is $o(\ph(n))$.

For the main term we need a sharper bound on the omitted Euler factors.
For $t\ge2$, prime factorization of $\lfloor t\rfloor!$ gives
\[
 \log(\lfloor t\rfloor!)=
 \sum_{p\le t}\left\lfloor t/p\right\rfloor\log p
 +\sum_{\substack{p^j\le t\\j\ge2}}\left\lfloor t/p^j\right\rfloor\log p.
\]
The second sum is at most $t\sum_p(\log p)/(p(p-1))=O(t)$.
Removing the floors in the first sum costs at most $\vartheta(t)=O(t)$.
Integral comparison gives $\log(\lfloor t\rfloor!)=t\log t+O(t)$.
Therefore $U(t):=\sum_{p\le t}(\log p)/p=\log t+O(1)$.
Partial summation now yields
\begin{align*}
 \sum_{y<p\le\ell}\frac1p
 &=\frac{U(\ell)}{\log\ell}-\frac{U(y)}{\log y}
    +\int_y^\ell\frac{U(t)}{t(\log t)^2}\,dt\\
 &=\log\!\left(\frac{\log\ell}{\log y}\right)+O(1/\log y)
 =\log(1/b)+o(1).
\end{align*}
Replacing $1/p$ by $-\log(1-1/p)$ adds $O(\sum_{m>y}m^{-2})=o(1)$.
The primes $p\mid n$ above $\ell$ contribute at most $2/\log\ell$ to
the logarithm, since there are at most $\ell/\log\ell$ of them.
The product identity in \eqref{eq:ratio} holds for any cutoff $y$
by cancellation of the Euler factors. Thus
$k\ph(r)/\ph(n)\le1/b+o(1)$. Taking the upper limit at fixed $b$
bounds the left side of \eqref{eq:weakloss} by $\eta/b$. Letting
$b$ increase to $1/a$ proves the bound. The final assertion follows
from \eqref{eq:simpleerror}.
\end{proof}

\begin{remark}\label{rem:weakconsequence}
If $a\eta<1$, the radical alone satisfies
$\log\rad(B_n)\ge(1-a\eta-o(1))\ph(n)h$ by \eqref{eq:size}.
Removing primes dividing $n$ costs at most $\log n$. Every remaining
prime has order $n$ by \namedref{Lemma}{lem:order}, so the two-class
count in Section~\ref{sec:large} applies to these primes as well.
If $a\eta<1/2$, \eqref{eq:simpleerror} also gives
$S_n^*\ge(1-2a\eta-o(1))\ph(n)h$. These are sufficient conditions.
The lower bounds here depend on \eqref{eq:weakheight}.
\end{remark}

\section{From logarithmic mass to a large prime}\label{sec:large}
\subsection{Counting the admissible residue classes}
For an integer $m\ge1$ and a reduced residue class $u$ modulo $m$,
write $\pi(T;m,u)$ for the number of primes $p\le T$ in the class.
Apply the Brun--Titchmarsh inequality of Montgomery and Vaughan
\cite[Theorem~2, (1.10)]{MV} to the interval $(1,1+T]$, which contains
every prime up to $T$. For $T>m$ this gives
\begin{equation}\label{eq:bt}
 \pi(T;m,u)\le\frac{2T}{\ph(m)\log(T/m)} .
\end{equation}
For the asymptotic constants we use Iwaniec's refinement
\cite[Theorem~6, (3.3)]{Iw}. For fixed $\eps>0$ and $x$ sufficiently
large in terms of $\eps$, uniformly in the indicated range,
\[
 \pi(x;m,u)\le
 \frac{(8+\eps)x}{\ph(m)\log(x^6m^{-7})}
 \quad (x^{2/5}<m\le x^{2/3},\ \gcd(u,m)=1).
\]
The next lemma adapts the lifting in \cite[Lemma~2.2]{Xie} to a
union of classes. It applies both when $n$ tends to infinity and when
$n$ stays small while $h$ grows.

\begin{lemma}[Counting small primes]\label{lem:progress}
Fix $\theta>0$ and $C_0\ge1$. For $n>2$ and $h$ as in \eqref{eq:gap}
set $T=\theta\ph(n)^2h$. Let $n\le m\le C_0n$ and let
$\mathcal U\subseteq(\ZZ/m\ZZ)^\times$. Suppose every prime of a set
$\mathcal P$ belongs to a class in $\mathcal U$. Put
\[
 \lambda=\frac{\ph(n)}{\ph(m)}\,\#\mathcal U.
\]
As $T\to\infty$, uniformly for bounded $\lambda$,
\begin{equation}\label{eq:progress}
 \sum_{\substack{p\in\mathcal P\\p\le T}}\log p
 \le \left(\frac{16}{5}\lambda\theta+o(1)\right)\ph(n)h .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:gap} and \eqref{eq:basic},
$T\ge\theta n^2/(48\log^2 n)$. In particular $n\le T$ for all
sufficiently large $T$, uniformly in $n$. Indeed the lower bound
exceeds $n$ for large $n$, and bounded $n$ pose no restriction.
It follows that
\[
 m\le C_0\sqrt{48/\theta}\,\sqrt T\log T .
\]
Choose the least integer $j\ge0$ with $m'=2^jm\ge\sqrt T$.
If $j>0$ then $m'<2\sqrt T$. In either case
\[
 \tfrac12\le\frac{\log m'}{\log T}
       \le\tfrac12+O_{\theta,C_0}\!\left(\frac{\log\log T}{\log T}\right).
\]
Thus $T^{2/5}<m'\le T^{2/3}$ eventually.

For any multiple $m'$ of $m$, reduction on unit groups is surjective.
One lifts the residue separately at each prime power dividing $m$,
chooses $1$ at each new prime power, and applies the Chinese remainder
theorem. The fibres are cosets of the kernel. Thus the classes in
$\mathcal U$ lift to exactly
$\#\mathcal U\,\ph(m')/\ph(m)=\lambda\ph(m')/\ph(n)$ reduced classes.
For $m'=2^jm$ the only prime that could be lost by restricting to
these reduced classes is $2$. Apply Iwaniec's inequality in each
class and bound each logarithm by $\log T$. This gives
\[
 \sum_{\substack{p\in\mathcal P\\p\le T}}\log p
 \le \log2+\frac{\lambda T}{\ph(n)}
      \frac{8+\eps}{6-7\log m'/\log T}.
\]
After division by $\ph(n)h=\sqrt{Th/\theta}$, the first term is at most
$(\log 2)\sqrt{3\theta/T}$. The second is
\[
 \frac{\lambda T}{\ph(n)^2h}
 \frac{8+\eps}{6-7\log m'/\log T}
 =\lambda\theta\,
 \frac{8+\eps}{5/2+O_{\theta,C_0}(\log\log T/\log T)} .
\]
The denominator tends uniformly to $5/2$. For any fixed bound on $\lambda$
we may first let $T$ tend to infinity, then let $\eps$ decrease to zero.
This proves \eqref{eq:progress}.
\end{proof}

In particular, suppose a set of distinct primitive primes as in the
lemma has total logarithmic mass at least $(b-o(1))\ph(n)h$ with $b>0$.
For fixed $\lambda>0$ and $0<\theta<5b/(16\lambda)$ the mass above
$T$ is then positive for all sufficiently large $T$. This subtraction
requires a lower bound counting each prime once. It also works for
any subset, such as the primes of valuation one, for which such a
lower bound is available.

By \namedref{Lemma}{lem:order} we may always take the two classes
$1,-1$ modulo $n$, giving $\lambda=2$. For rational $\gamma$ only
the class $1$ is needed, giving $\lambda=1$. The next argument gives
$\lambda=1$ for each fixed real pair.

\begin{lemma}\label{lem:char}
Write $SD_0=dv^2$ with $d,v$ positive integers and $d$ squarefree.
For $n>3$ all primes of order $n$ lie in a union of
$\ph(m)/\ph(n)$ reduced classes modulo $m=\lcm(n,8d)$. For a fixed
pair one has $n\le m\le8dn\ll_{\alpha,\beta}n$.
\end{lemma}
\begin{proof}
Every prime $p$ of order $n>3$ is odd by \namedref{Lemma}{lem:order}.
It does not divide $Q$. The discriminant of \eqref{eq:quadratic} is
\[
  (S-2Q)^2/Q^2-4=SD_0/Q^2 .
\]
If $p\mid SD_0$ the two roots coincide, forcing order at most two.
Thus $p\nmid 2QSD_0$. Write $(\frac{\cdot}{p})$ for the Legendre
symbol. If $(\frac d p)=1$ then Frobenius fixes the two roots, and if
$(\frac d p)=-1$ it interchanges them. In the latter case it sends each
root to its inverse. Therefore
\[
                         p\equiv\left(\frac d p\right)\pmod n .
\]

By quadratic reciprocity and the supplementary law for $2$
\cite[pp.~143--144]{MilneANT}, $(\frac d p)$ equals the value at $p$ of
an even quadratic character $\chi$ on $(\ZZ/8d\ZZ)^\times$, possibly
the trivial character. Explicitly, for any unit $t$ put
\[
 \chi(t)=(-1)^{v_2(d)(t^2-1)/8}
 \prod_{\substack{q\mid d\\q\ \mathrm{odd}}}
 \left(\frac{t}{q}\right)(-1)^{((q-1)/2)((t-1)/2)} .
\]
For each odd $q$ replacing $t$ by $-t$ multiplies both factors in the
product at $q$ by $(-1)^{(q-1)/2}$, so $\chi(-t)=\chi(t)$.

View $\chi$ on the units modulo $m$ by reduction. The two fibres over
$1,-1$ modulo $n$ are disjoint and each has $\ph(m)/\ph(n)$ members by
the surjectivity proved above. Negation pairs them and preserves
$\chi$. Exactly one member of each pair satisfies
$t\equiv\chi(t)\pmod n$, as the two residues $1,-1$ are distinct.
Every prime of order $n$ is coprime to $m$ and satisfies this
congruence, proving the assertion.
\end{proof}

\subsection{The refinement at base two}
The residue restriction below is the case $(a,b)=(2,1)$ of
\cite[Lemma~3.3]{Xie}. Xie obtains the coefficient $5/8$ for the
largest prime power dividing the cyclotomic value in the corresponding
range of indices \cite[Corollary~3.4]{Xie}. We record the classes
explicitly to apply the count to primes of valuation one.

Take $(\alpha,\beta)=(2,1)$ and let $p$ satisfy $\ord_p(2)=n>2$.
The prime $p$ is odd, and $j=(p-1)/n$ is a positive integer.
Euler's criterion and the supplementary law for $2$
\cite[pp.~143--144]{MilneANT} give
\begin{equation}\label{eq:two}
                   (-1)^j=\left(\frac{2}{p}\right)=(-1)^{(p^2-1)/8}.
\end{equation}
To recall the criterion, the nonzero squares form a set of
$(p-1)/2$ elements, all roots of $X^{(p-1)/2}-1$. These exhaust its
roots, and the remaining units have $(p-1)/2$ power equal to $-1$
by Fermat's theorem. For even $j$ the exponent $(p-1)/2$ is a multiple of $n$.
For odd $j$ the index $n$ is even and $2^{n/2}$ is the unique element
of order two in $\FF_p^\times$. Thus
$2^{(p-1)/2}=(2^{n/2})^j\equiv-1\pmod p$.

\begin{table}[htbp]
\centering\small
\caption{Classes satisfying \eqref{eq:two} in addition to $p\equiv1\pmod n$. The last column is the number of classes divided by $\ph(m)$.}\label{tab:two}
\begin{tabular}{@{}clccc@{}}\toprule
$v_2(n)$&Extra restriction& $m$ & Classes & Weight\\\midrule
$0$ & $p\equiv1,7\pmod8$ & $8n$ & $2$ & $1/(2\ph(n))$\\
$1$ & $p\equiv1,3\pmod8$ & $4n$ & $2$ & $1/(2\ph(n))$\\
$2$ & none & $n$ & $1$ & $1/\ph(n)$\\
$\ge3$ & $j$ even & $2n$ & $1$ & $1/(2\ph(n))$\\\bottomrule
\end{tabular}
\end{table}

When $n$ is odd, $j$ must be even, so the symbol is $+1$.
When $v_2(n)=1$, the parity of $j$ is that of $(p-1)/2$. Testing
$p\equiv1,3,5,7\pmod8$ retains exactly $1,3$. If $v_2(n)=2$, then
$p$ is $1$ or $5\bmod8$ according as $j$ is even or odd. Both satisfy
\eqref{eq:two}. If $8\mid n$, then $p\equiv1\bmod8$ forces even $j$,
equivalently $p\equiv1\bmod 2n$. In the first two cases the modulus
is $\lcm(n,8)$, of totient $4\ph(n)$. Each allowed odd residue agrees
with $1$ modulo $\gcd(n,8)$, hence gives one class modulo the least
common multiple. In the last case $\ph(2n)=2\ph(n)$. This proves the
entries of \namedref{Table}{tab:two}.

For later use, if $p\in\calP_n$ then $v_p(2^n-1)=1$.
Indeed $p\nmid n$, so the separability argument of
\namedref{Lemma}{lem:order} excludes all factors $\Phi_d(2,1)$ with
$d\mid n$, $d<n$. Moreover,
\[
 \frac{2^{p-1}-1}{2^n-1}=\sum_{i=0}^{j-1}2^{ni}\equiv j\not\equiv0
 \pmod p
\]
because $1\le j<p$. Hence $p^2\nmid 2^{p-1}-1$.

\subsection{The uniform lower bound}\label{proof:uniform-main}
\begin{proof}[Proof of \namedref{Theorem}{th:main}]
Assume \eqref{V}. By \namedref{Proposition}{prop:mass} we have
$S_n^*/(\ph(n)h)=1+o(1)$ uniformly. For a fixed $\theta>0$ put
$T=\theta\ph(n)^2h$, which tends to infinity uniformly with $n$ by
\eqref{eq:basic} and \eqref{eq:gap}. Subtracting \eqref{eq:progress}
from the total gives
\[
 \frac{1}{\ph(n)h}\sum_{\substack{p\in\calP_n\\ p>T}}\log p
 \ge 1-\tfrac{16}{5}\lambda\theta-o(1).
\]
For any $\theta<5/(16\lambda)$ the right side is eventually positive,
so $P_n^*>T$. We may take $\lambda=2$ for all pairs, $\lambda=1$
uniformly for rational ratios, and $\lambda=1$ for each fixed pair by
\namedref{Lemma}{lem:char}. In this last application the modulus bound
may depend on $d$, hence on the pair. For base two and
$n\not\equiv4\pmod8$, \namedref{Table}{tab:two} gives $\lambda=1/2$.
For clarity, in any one of these families let $c_\lambda=5/(16\lambda)$
and fix $0<\delta<c_\lambda$. With $\theta=c_\lambda-\delta$
the right side of the displayed lower bound tends to
$16\lambda\delta/5>0$ uniformly in the indicated range. Thus for
all sufficiently large admissible $n$,
$P_n^*/(\ph(n)^2h)>c_\lambda-\delta$ throughout that range.
Taking a lower limit and then letting $\delta$ decrease to zero
gives $5/32$, $5/16$ and $5/8$ with the stated uniformity.
\end{proof}

\subsection{What is needed for an effective constant?}\label{sec:effective}

Stewart's inequality \cite[p.~430, (11)]{St77} concerns the largest
prime factor with arbitrary multiplicity. This permits a lower bound
for the radical alone. We give the constants because effectiveness
depends on both the size of the lower bound and the index where it starts.

\begin{proposition}[Effective radical criterion]\label{prop:effective-radical}
Suppose $b>0$ and an integer $N_0\ge3$ satisfy
\begin{equation}\label{eq:eff-rad}
                \log\rad(B_n)\ge b\ph(n)\qquad(n\ge N_0).
\end{equation}
Take an integer $N\ge\max(N_0,2^{40})$ such that
$\sqrt{N}\ge384b^{-1}(\log N)^2$. For every $n\ge N$ there is a
prime $p\mid B_n$ with $o_p=n$ and $p>b\ph(n)^2/24$. Consequently
\eqref{eq:stewart} holds with $C=\min\{b/24,N^{-1}\}$. The same $C$
works for every pair satisfying \eqref{eq:eff-rad} with the same $b,N_0$.
\end{proposition}
\begin{proof}
The logarithmic derivative of $\sqrt{t}/(\log t)^2$ is
$(\log t-4)/(2t\log t)$, positive for $t\ge256$.
For $n\ge N$ put $\ell=\log n$ and $T=b\ph(n)^2/24$.
Then $b\sqrt n\ge384\ell^2$. From \eqref{eq:basic} we have
$\ph(n)\ge n/(4\ell)$, whence
\[
  T\ge \frac{bn^2}{384\ell^2}\ge n^{3/2},
  \qquad b\ph(n)\ge 96\sqrt n\,\ell>4\ell .
\]
The primes dividing $n$ cost at most $\log\rad(n)\le\ell$ in
\eqref{eq:eff-rad}. All remaining prime divisors have order $n$
by \namedref{Lemma}{lem:order}. Their logarithms sum to more than
$3b\ph(n)/4$. The part up to $T$ lies in the two classes $\pm1\bmod n$.
Since $\log T/\log(T/n)=1+\ell/\log(T/n)\le3$, \eqref{eq:bt} bounds it by
\[
       \frac{4T\log T}{\ph(n)\log(T/n)}
           \le\frac{12T}{\ph(n)}=\frac{b}{2}\ph(n).
\]
Subtracting gives the prime claimed. The all-index assertion follows
from \namedref{Corollary}{cor:initial14} with $b_\infty=b/24$.
The search for $N$ is effective
given $N_0$ and a positive rational lower bound for $b$. For instance,
take $N=2^j\ge\max(N_0,2^{40})$ with $j$ even and $2^{j/2}\ge384b^{-1}j^2$,
using the lower bound in place of $b$.
\end{proof}

\step{A single averaged height inequality}
Fix $0<\delta<1$ and $K\ge1$. Choose $r,k$ as in \eqref{eq:rk}
and take $F,f,x_\xi$ as in \namedref{Lemma}{lem:field}. The averaged
hypothesis, with $\delta,K$ independent of the pair and the index, is
\begin{equation}\label{eq:average-eff}
 \delta kh \le
 \frac{1}{\ph(r)}\sum_{\ord(\xi)=r} N_F^{(1)}(x_\xi)
             + K f(1+\log\rd(F)).
\end{equation}
The instance $\eta=1-\delta$ of \eqref{V} on these twists with
$C_\eta\le K$ implies \eqref{eq:average-eff}, since $h_F(x_\xi)=kh$.
We can also use the average directly. Write $E_K^{\rm av}(r,h)$ for
the right side of \eqref{eq:err} with $C_\eta$ replaced by $K$.
Multiplying \eqref{eq:average-eff} by $\ph(r)$ and using
\eqref{eq:contact}, \eqref{eq:size} and \namedref{Lemma}{lem:field}
gives
\[
 \calD(B_n)\le(1-\delta)k\ph(r)h+2\tau(r)h+E_K^{\rm av}(r,h).
\]
This implication holds separately at each $n$.

\begin{lemma}[Any fixed positive coefficient suffices]\label{lem:one-slope}
Assume \eqref{eq:average-eff} holds for every $n\ge N_0$, where
$N_0\ge3$ is an integer. Choose an integer $N\ge\max(N_0,256)$ so that
\begin{equation}\label{eq:N-weak}
 \log\bigl((\log N)/16\bigr)\ge256/\delta,\qquad
 \sqrt N\ge 10^5(K/\delta)(\log N)^2 .
\end{equation}
For $n\ge N$ we have
\[
 \log\rad(B_n)\ge \tfrac{\delta}{2}\ph(n)h,\qquad
 P(B_n)>\tfrac{\delta}{144}\ph(n)^2.
\]
Hence $C=\min\{\delta/144,N^{-1}\}$ works in \eqref{eq:stewart}.
\end{lemma}
\begin{proof}
First suppose only that $\ell=\log n\ge32$. Write
$E=E_K^{\rm av}(r,h)$. Since $1/h<3$,
$r\le n^{1/4}$ and $\ph(r)\le r$,
\begin{align*}
 \frac Eh
 &\le r(2+3\log r)+4Kr^2(5+3\log16+3\log r)\\
 &\le r\ell+8Kr^2\ell\le10K\sqrt n\,\ell .
\end{align*}
Here $2+3\ell/4\le\ell$ and
$5+3\log16+3\ell/4\le 2\ell$. Using $2\tau(r),2\tau(n)\le4\sqrt n$
and $\ph(n)\ge n/(4\ell)$ gives
\begin{align}
 \frac{2\tau(r)+E/h}{\ph(n)}
 &\le \frac{4\ell}{n}\bigl(4\sqrt n+10K\sqrt n\,\ell\bigr)
 \le\frac{56K\ell^2}{\sqrt n},\label{eq:eff-error-r}\\
 \frac{2\tau(n)+\ell/h}{\ph(n)}
 &\le \frac{4\ell}{n}\bigl(4\sqrt n+3\ell\bigr)
 \le\frac{28\ell^2}{\sqrt n}.\label{eq:eff-error-n}
\end{align}
For $n\ge N$ the monotonicity established in the preceding proposition
gives \eqref{eq:N-weak} with $n$ in place of $N$. In particular
$\ell\ge32$, and \eqref{eq:ratio} with $y=\ell/16$ gives
\[
 R:=\frac{k\ph(r)}{\ph(n)}
 \le \exp(\delta/8)\le 1+\delta/4.
\]
The last step uses $e^u\le(1-u)^{-1}\le1+2u$ for $0\le u\le1/2$.
Subtract the upper bound for $\calD(B_n)$ obtained from
\eqref{eq:average-eff} from the lower bound for $\log B_n$ in
\eqref{eq:size}. The sum of the errors in \eqref{eq:eff-error-r} and
\eqref{eq:eff-error-n} is at most $84K\ell^2/\sqrt n$, so
\begin{align*}
 \frac{\log\rad(B_n)}{\ph(n)h}
 &\ge 1-(1-\delta)R-\frac{84K\ell^2}{\sqrt n}\\
 &\ge \delta-(1-\delta)\delta/4-84\delta/10^5
 >\delta/2 .
\end{align*}
Thus \eqref{eq:eff-rad} holds from $N$ onward with $b=\delta/6$,
by \eqref{eq:gap}. The first inequality in \eqref{eq:N-weak} gives
$N>2^{40}$. Since $384\cdot6<10^5K$, the same $N$ works in
\namedref{Proposition}{prop:effective-radical}. For explicit rational
inputs one may search over even $j$ with $N=2^j\ge\max(N_0,256)$,
$j\ge32\cdot3^{\lceil256/\delta\rceil}$ and
$2^{j/2}\ge10^5(K/\delta)j^2$. Indeed $1/2<\log2<1$ and $e<3$.
\end{proof}

\begin{proof}[Proof of \namedref{Corollary}{cor:constant}]
We give the stronger conclusion about a simple primitive prime that
comes from the single instance $\eta=1/16$. Write $C_*\ge1$ for any
admissible constant in that instance. Choose an integer $N\ge256$ with
\begin{equation}\label{eq:N}
   \log\bigl((\log N)/16\bigr)\ge50,\qquad
   \sqrt N\ge10^5 C_* (\log N)^2.
\end{equation}
As above, it suffices to take $N=2^j$ with $j$ even,
$j\ge32\cdot3^{50}$ and $2^{j/2}\ge10^5 C_*j^2$.
For $n\ge N$ choose $\ell,r,k$ as in \eqref{eq:rk} and put
$R=k\ph(r)/\ph(n)$.
We have $R\le\exp(32/50)<2$ by \eqref{eq:ratio},
since $\log 2>2/3$ by strict convexity of $1/t$ on $[1,2]$
and the midpoint bound for its integral. Both errors in
\eqref{eq:eff-error-r} and \eqref{eq:eff-error-n}, taken with $K=C_*$,
are less than $1/16$. Using \eqref{eq:transfer} with $\eta=1/16$ gives
\[
 \frac{\calD(B_n)}{\ph(n)h}\le\frac R{16}+\frac1{16}\le\frac3{16}.
\]
By \eqref{eq:size} and \eqref{eq:defect},
\[
 \frac{S_n^*}{\ph(n)h}
 \ge1-\frac{2\tau(n)+\ell/h}{\ph(n)}
      -2\frac{\calD(B_n)}{\ph(n)h}
 \ge1-\frac1{16}-\frac6{16}>\frac12 .
\]
Set $T=\ph(n)^2h/32$. Then $T\ge n^2/(1536\ell^2)\ge n^{3/2}$
by \eqref{eq:N}. In particular $\log(T/n)\ge\ell/2$. Combining the two
classes in \eqref{eq:bt} with \namedref{Lemma}{lem:order} gives
\[
 \sum_{\substack{p\in\calP_n\\p\le T}}\log p
 \le\frac{4T}{\ph(n)}
       \left(1+\frac{\ell}{\log(T/n)}\right)
 \le\frac{12T}{\ph(n)}=\frac38\ph(n)h .
\]
Subtracting from $S_n^*>\ph(n)h/2$ leaves simple primitive mass
greater than $\ph(n)h/8$ above $T$. Thus some such prime exceeds
$T>\ph(n)^2/96$. The first condition in \eqref{eq:N} ensures
$N>2^{40}$; hence \namedref{Corollary}{cor:initial14} with $b_\infty=1/96$
gives $C=1/N$ for every $n>2$. Existence of $C_*$ proves existence of
$C$, and a numerical upper bound for $C_*$ makes the construction
effective.
\end{proof}

\section{Rational \texorpdfstring{$abc$}{abc} at a prescribed pair}\label{sec:rational}
Rational integer triples yield a lower bound for the simple part on a
common set of indices of density one. For complete uniformity in the
index we used the varying-field argument of Section~\ref{sec:heights}.
Appendix~\ref{app:height17} treats the quantitative versions.

\subsection{A triple of rational integers}
For coprime integers $a>b\ge1$, the triple $b^n+(a^n-b^n)=a^n$ in \eqref{A} gives
\[
 \calD(B_n)\le\calD(a^n-b^n)
 \le \eta n\log a+2\log a+O_\eta(1)
\]
because $\rad(ab)\le a^2$. More explicitly, $\log(a^n-b^n)\le n\log a$
and $\log\rad(a^n-b^n)\ge(1-\eta)n\log a-\log\rad(ab)-O_\eta(1)$.
The factor $B_n$ divides $a^n-b^n$, so the monotonicity in
\namedref{Lemma}{lem:defect} applies. Here the loss involves $n$ in place of $\ph(n)$. A difference of squares gives a corresponding estimate for the full real family.

\begin{lemma}\label{lem:rational}
Under \eqref{A}, uniformly over real Lehmer pairs, $\calD(B_n)=o(nh)$.
\end{lemma}
\begin{proof}
Define $A_\pm=(\alpha^n\pm\beta^n)^2$ and
$W=\prod_{d\mid n,\ d>2}B_d$. We claim that
\[
 A_-=R W^2,\qquad A_+=T V^2,\qquad
 (R,T)=
 \begin{cases}
 (D_0,S)&n\text{ odd},\\
 (SD_0,1)&n\text{ even},
 \end{cases}
\]
for some positive integer $V$. To see the first identity,
factor out $\Phi_1(\alpha,\beta)=\alpha-\beta$ and, for even $n$,
$\Phi_2(\alpha,\beta)=\alpha+\beta$. This gives
\[
 \alpha^n-\beta^n=
 \begin{cases}
   (\alpha-\beta) W & (n\ \text{odd}),\\
   (\alpha-\beta)(\alpha+\beta) W & (n\ \text{even}).
 \end{cases}
\]
Squaring gives the two possibilities for $R$. For the second identity,
divide the factorization for $2n$ by that for $n$ to get
\[
 \alpha^n+\beta^n=\prod_{\substack{d\mid 2n\\ d\nmid n}}\Phi_d(\alpha,\beta).
\]
There is no factor of order $1$ and there is a factor of order $2$ precisely for odd $n$. The remaining product is $V$. In particular $RT=SD_0\le16M^4$, $B_n\mid W$, and
\[
                         W,V\le 2M^n
\]
because $R,T\ge1$.

The equation $A_+-A_-=4Q^n$ has three nonzero integer terms. No prime dividing $Q$ divides $A_-$, by the local unit argument in \namedref{Lemma}{lem:order}. Hence the common divisor $g=\gcd(A_+,A_-)=\gcd(A_-,4|Q|^n)$ divides $4$. After division by $g$ place the larger of $A_+,A_-$ on the right and the absolute difference on the left together with the smaller term. This works for either sign of $Q^n$, since $A_+-A_-=4Q^n$.
More explicitly, the triple in \eqref{A} is
\[
 u=\frac{\min(A_+,A_-)}g,\qquad
 v=\frac{4|Q|^n}g,\qquad w=\frac{\max(A_+,A_-)}g .
\]
Here $u+v=w$, and $\gcd(u,w)=1$ by the choice of $g$. Subtracting
one term from the other shows that all three are pairwise coprime.
Since $(A_++A_-)/2=\alpha^{2n}+\beta^{2n}\ge M^{2n}$, we have
$w\ge M^{2n}/4$.

The radical of the product of the three primitive terms divides $\rad(2QRTWV)$. Indeed division by $g$ introduces no new primes, taking a square
does not change the support of an integer, and the difference before
division is supported on $2Q$. The inequalities
$\log\rad(V)\le\log V$ and $\log(2|Q|RT)\le6h+\log32$
use only $|Q|\le M^2$ and $RT\le16M^4$. Thus \eqref{A} implies
\begin{align*}
 (1-\eta)(2nh-\log4)
 &\le \log\rad(W)+\log V+\log(2|Q|RT)+O_\eta(1)\\
 &\le \log\rad(W)+nh+6h+O_\eta(1).
\end{align*}
Subtract this lower bound on $\log\rad(W)$ from $\log W\le nh+\log2$. By monotonicity,
\[
              \calD(B_n)\le\calD(W)\le2\eta nh+6h+O_\eta(1).
\]
Divide by $nh$, use $h>1/3$, let $n$ tend to infinity and then let $\eta$ tend to zero.
\end{proof}

\subsection{Passing to density one}
We will use
\begin{equation}\label{eq:rho}
 \sum_{m\le x}\rho(m)\ll x,\qquad
 \sum_{D<m\le 2D}\frac{\rho(m)}m\ll1,\qquad
 \sum_{m\ge Z}\frac{\rho(m)}{m^2}\ll 1/Z\quad (Z\ge2).
\end{equation}
Indeed $\rho(m)=\prod_{p\mid m}(1+1/(p-1))=\sum_{d\mid m}\mu^2(d)/\ph(d)$.
For $x\ge1$, summing the divisor expression and reversing the order
of summation gives
\[
 \sum_{m\le x}\rho(m)
 =\sum_{d\le x}\frac{\mu^2(d)}{\ph(d)}\left\lfloor\frac xd\right\rfloor
 \le x\prod_q\left(1+\frac1{q(q-1)}\right).
\]
The product converges since $\sum_{j\ge2}1/(j(j-1))=1$.
For the second bound use $1/m<1/D$ on the block and the first bound
at $x=2D$. For the third, apply the first bound on successive blocks
to obtain
\[
 \sum_{m\ge Z}\frac{\rho(m)}{m^2}
 \le\sum_{i\ge0}\frac1{(2^iZ)^2}
     \sum_{m<2^{i+1}Z}\rho(m)
 \ll \frac1Z\sum_{i\ge0}2^{-i}.
\]

\begin{proposition}\label{prop:abc}
Under \eqref{A} the simple-mass assertion in \namedref{Theorem}{th:abc} holds.
\end{proposition}
\begin{proof}
For $D\ge2$ put
\[
 \delta_D=D^{-1}+\sup_{\substack{D<n\le2D\\(\alpha,\beta)\ {\rm real\ Lehmer}}}
                     \frac{\calD(B_n)}{nh},\qquad
 \mathcal X_D^{\rho}=\{D<n\le2D:\rho(n)>\delta_D^{-1/2}\}.
\]
The supremum is finite by \eqref{eq:size} and
$\calD(B_n)\le\log B_n$. By \namedref{Lemma}{lem:rational},
$\delta_D\to0$. The exceptional set depends only on $D$, and
\[
 \#\mathcal X_D^{\rho}\le \sqrt{\delta_D}\sum_{D<n\le2D}\rho(n)
         \ll D\sqrt{\delta_D}=o(D)
\]
by \eqref{eq:rho}. For every index in the block outside this set
and every pair,
\[
 \frac{\calD(B_n)}{\ph(n)h}
 \le\delta_D\rho(n)\le\sqrt{\delta_D}.
\]
For any sequence $n\to\infty$ with $\rho(n)\le R_0$ for a fixed
$R_0$, the ratio is at most $R_0\delta_D$, even on $\mathcal X_D^{\rho}$.
In both cases \eqref{eq:simpleerror} bounds the absolute difference
between $S_n^*/(\ph(n)h)$ and one by twice this ratio plus
$O(n^{-1/2}\log n+(\log n)^2/n)$, uniformly in the pair.

For clarity, take $D=2^j$ throughout the density argument. If each block has $o(D)$ exceptions, their union has density zero. Indeed, for any $\delta>0$ all sufficiently late blocks have at most $\delta D$ exceptions, and summing to the end of the block containing $x$ gives at most $2\delta x+O_\delta(1)$. Let $\delta$ tend to zero. This argument applies to all subsequent block estimates.
\end{proof}

\section{Two elementary estimates and an upper bound sieve}\label{sec:sieve}
Our estimates for small primes use two consequences of a single sieve.
For a positive integer $m$ and a sign $\sigma\in\{1,-1\}$ we count
positive integers $t$ for which $mt+\sigma$ is
prime, with a weight favouring $t$ with few prime factors. We also
bound the number of indices $n$ with few prime factors.
The latter bound will quantify our exceptional sets. Throughout these
estimates products and sums with index $p$ or $q$ run over primes.
We write $\pi(x)$ for their number up to $x$, $\mathbf 1_E$ for the
indicator of a condition or set $E$, $\Pr$ for probability, and
$\mathbb E$ for expectation.
All logarithms without a base are natural.

\subsection{The two prime sums}
We use the following forms of the estimates of Mertens \cite{Mertens1874}.
\begin{equation}\label{eq:mertens}
 \sum_{q\le x}\frac1q=\log\log x+O(1),\qquad
 \sum_{q\le x}\frac{\log q}q=\log x+O(1)\qquad(x\ge3).
\end{equation}
Here is a short derivation. Put $n=\lfloor x\rfloor$. An integer with $q$-adic valuation $e$ contributes once to the count of multiples of
$q^j$ for each $1\le j\le e$. Adding these counts up to $n$ gives
\[
 \log(n!)=\sum_{q^j\le n}\left\lfloor\frac{n}{q^j}\right\rfloor\log q
 =n\sum_{q^j\le n}\frac{\log q}{q^j}
   +O\left(\sum_{1\le j\le\log_2 n}\vartheta(n^{1/j})\right),
\]
where $j\ge1$ throughout. The error is $O(n+\sqrt n\log n)=O(n)$ by \eqref{eq:basic}. Terms with $j\ge2$ in the divided sum are bounded by $\sum_{m\ge2}(\log m)/(m(m-1))<\infty$. Comparing $\sum_{m\le n}\log m$ with the integral of $\log t$ gives $\log(n!)=n\log n+O(n)$. In fact monotonicity bounds the difference between $\log(n!)$ and
$\int_1^n\log t\,dt$ by $\log n$. After division by $n$ we obtain the
second estimate, since $\log n=\log x+O(1)$ and the two prime sums at
$n$ and $x$ are equal. Put $A(t)=\sum_{q\le t}(\log q)/q$. Partial summation gives the first from
\[
 \sum_{q\le x}\frac1q=\frac{A(x)}{\log x}
      +\int_2^x\frac{A(t)}{t\log^2 t}\,dt
 =\log\log x+O(1).
\]

Indeed the main integral is $\log\log x-\log\log 2$, and the error is
bounded by a constant times $\int_2^\infty dt/(t\log^2t)$.

\subsection{An elementary form of Selberg's upper bound}
We give the square-weight argument of Selberg
\cite[pp.~287--289]{SelbergICM} in the form needed here. The choices
of the two truncation exponents below allow uniform estimates even
when the forbidden residue classes are chosen at random.
\begin{lemma}\label{lem:sel}
Let $V$ be sufficiently large. For each odd prime $q\le V^{1/100}$,
choose $s_q\in\{0,1,2\}$ and forbid $s_q$ distinct residue classes
modulo $q$.
The number of positive integers $t\le V$ avoiding every forbidden class is
\[
 \ll V\prod_{3\le q\le V^{1/100}}(1-s_q/q)+V^{3/5}
\]
with an absolute implied constant.
\end{lemma}
\begin{proof}
\step{Counting simultaneous conditions}
Let $P_{\rm s}$ be the product of the sieving primes with $s_q>0$.
Extend $s(q)=s_q$, $g(q)=s_q/q$ and $b(q)=g(q)/(1-g(q))$
multiplicatively to divisors of $P_{\rm s}$, with value one at $1$.
Write $\mathcal B_d$ for the set of integers in a forbidden class
at every prime dividing $d$, and take $\mathcal B_1=\ZZ$.
Each choice of one forbidden class for each $q\mid d$ gives a distinct
class modulo $d$ by the Chinese remainder theorem. Thus
\[
 \#\{1\le t\le V:t\in\mathcal B_d\}
   =s(d)\frac Vd+O(s(d))=Vg(d)+O(s(d)).
\]

\step{Construction of the weights}
Put $R=V^{1/10}$ and
\[
 G=\sum_{\substack{\ell\mid P_{\rm s}\\\ell\le R}}b(\ell),\qquad
 y_\ell=\frac{\mu(\ell)b(\ell)}G\,\mathbf 1_{\ell\le R},\qquad
 \lambda_d g(d)=\sum_{d\mid\ell\mid P_{\rm s}}\mu(\ell/d)y_\ell .
\]
The last two quantities are defined for divisors of $P_{\rm s}$.
All these divisors are squarefree and $G\ge1$. It follows that
$\lambda_1=\sum_{\ell\mid P_{\rm s}}\mu(\ell)y_\ell=1$
and that $\lambda_d=0$ if $d>R$.
Writing $\ell=dk$ gives $(k,d)=1$ and hence
\[
 \sum_{\substack{d\mid\ell\mid P_{\rm s}\\\ell\le R}} b(\ell)
 =b(d)\sum_{\substack{k\mid P_{\rm s}/d\\k\le R/d}}b(k)
 \le b(d)G.
\]
Consequently
\[
 |\lambda_d|\le\frac{b(d)}{g(d)}
   =\prod_{q\mid d}(1-g(q))^{-1}
   \le3^{\omega(d)}\le d,
\]
where $q\ge3$ and $g(q)\le2/q$. Inverting the definition yields
\[
 \sum_{\ell\mid d\mid P_{\rm s}}\lambda_dg(d)
 =\sum_{\ell\mid j\mid P_{\rm s}}y_j
     \sum_{\ell\mid d\mid j}\mu(j/d)
 =y_\ell
\]
for each $\ell\mid P_{\rm s}$, since the inner sum vanishes unless $j=\ell$.

\step{The quadratic form}
For a surviving integer $t$, only the term $d=1$ contributes to
$\sum_{d\mid P_{\rm s}}\lambda_d\mathbf 1_{\mathcal B_d}(t)$.
The square of the sum majorizes the indicator of survival for every $t$.
As $\mathcal B_d\cap\mathcal B_e=\mathcal B_{\lcm(d,e)}$, summing the
squares gives an upper bound
\begin{align*}
 &V\mathcal Q+O\left(
  \sum_{\substack{d,e\mid P_{\rm s}\\d,e\le R}}
  |\lambda_d\lambda_e|s(\lcm(d,e))\right),\\
 &\hspace{15mm}
 \mathcal Q=\sum_{d,e\mid P_{\rm s}}\lambda_d\lambda_e g(\lcm(d,e)).
\end{align*}
The error is $O(R^6)$ because $s(\lcm(d,e))\le\lcm(d,e)\le de$ and
$\sum_{d,e\le R}(de)^2=(\sum_{d\le R}d^2)^2\ll R^6$.
Use $1+1/b(q)=1/g(q)$ at common prime divisors to obtain
\[
 g(\lcm(d,e))=g(d)g(e)\prod_{q\mid\gcd(d,e)}\frac1{g(q)}
 =g(d)g(e)\sum_{\ell\mid\gcd(d,e)}\frac1{b(\ell)}.
\]
All sums are finite, so we may sum over $\ell$ first. This gives
\[
 \mathcal Q
 =\sum_{\ell\mid P_{\rm s}}\frac1{b(\ell)}
   \left(\sum_{\ell\mid d\mid P_{\rm s}}\lambda_dg(d)\right)^2
 =\sum_{\ell\mid P_{\rm s}}\frac{y_\ell^2}{b(\ell)}
 =\frac{G}{G^2}=\frac1G.
\]

\step{Effect of truncation}
Give each divisor $\ell$ of $P_{\rm s}$ probability $b(\ell)/B$, where
\[
 B=\sum_{\ell\mid P_{\rm s}}b(\ell)
  =\prod_{q\mid P_{\rm s}}(1+b(q))
  =\prod_{q\mid P_{\rm s}}(1-g(q))^{-1}.
\]
For $q\mid P_{\rm s}$ the probability of divisibility by $q$ is
\[
 \Pr(q\mid\ell)=
 \frac{b(q)}B\prod_{\substack{p\mid P_{\rm s}\\p\ne q}}(1+b(p))
 =\frac{b(q)}{1+b(q)}=g(q).
\] Since $\ell$ is squarefree,
\[
 \mathbb E\log\ell=\sum_{q\mid P_{\rm s}}g(q)\log q
 \le2\sum_{q\le V^{1/100}}\frac{\log q}{q}
 =\frac{2}{100}\log V+O(1)
\]
by \eqref{eq:mertens}. Markov's inequality gives
$\Pr(\ell>R)\le\mathbb E\log\ell/\log R\le1/5+O(1/\log V)<1/2$
for large $V$. Hence $G/B=\Pr(\ell\le R)\ge1/2$.
Substituting $1/G\le2/B$ and $R^6=V^{3/5}$ proves the lemma,
including the case $P_{\rm s}=1$.
\end{proof}

\subsection{Weighted linear forms}
The definition in \eqref{eq:c} gives $0<c<1$, since the increasing
function $x\mapsto(1+x)\log(1+x)-x\log x$ takes the value
$2\log 2>1$ at $x=1$.
\begin{lemma}[Weighted linear forms]\label{lem:weighted}
Let $m>V^{1/100}+1$ be an integer and $\sigma\in\{1,-1\}$. Uniformly for large $V$,
\begin{align}
 \sum_{\substack{t\le V\\mt+\sigma\ \mathrm{prime}}} c^{\omega(t)}
 &\ll \rho(m)V(\log V)^{c-2},\label{eq:weighted}\\
 \#\{t\le V: mt+\sigma\ \mathrm{prime},\ q\mid t\Rightarrow q>V^{1/100}\}
 &\ll \rho(m)V(\log V)^{-2}.\label{eq:rough}
\end{align}
Here $t\ge1$, and the condition on the prime divisors of $1$ is vacuous.
\end{lemma}
\begin{proof}
Fix $w=c$ or $w=0$ and put $Y=V^{1/100}$. For every odd prime
$q\le Y$ with $q\nmid m$, forbid the class $-\sigma m^{-1}\bmod q$.
For $q\mid m$ the value $mt+\sigma$ is always nonzero modulo $q$.
Since $mt+\sigma\ge m-1>Y$, every prime value passes these tests.

Independently for each odd prime $q\le Y$, including primes dividing $m$,
also forbid $0\bmod q$ with probability $1-w$. This class is distinct
from $-\sigma m^{-1}\bmod q$ when the latter is defined.
For $w=c$ a prime value with $j$ odd primes $q\le Y$ dividing $t$
survives with probability $c^j$. This is at least $c^{\omega(t)}$,
since omitting $2$ and the larger primes can only decrease $j$.
For $w=0$ every $t$ counted in \eqref{eq:rough} survives.
The desired sum or count is therefore at most the expected number
of survivors.

Write $B_q^{\rm sieve}$ for the indicator that the zero class is forbidden at $q$.
The number of forbidden classes is $s_q=\mathbf 1_{q\nmid m}+B_q^{\rm sieve}$.
Apply \namedref{Lemma}{lem:sel} for each outcome. Its constant is
independent of the choices, so the expected count satisfies
\[
 \mathbb E\,\#\{\text{survivors}\}\ll V\prod_{3\le q\le Y}
       \left(1-\frac{\mathbf 1_{q\nmid m}+1-w}{q}\right)+V^{3/5}.
\]
Indeed the expectation of the product is the product of the expectations
by independence, and $\mathbb E B_q^{\rm sieve}=1-w$. The two factors are
$1-(2-w)/q$ when $q\nmid m$ and $1-(1-w)/q$ when $q\mid m$. Their ratio is given by
\[
 \frac{1-(1-w)/q}{1-(2-w)/q}
 =\left(1-\frac1q\right)^{-1}
   \left(1+\frac{1-w}{q(q-2+w)}\right).
\]
Over the odd primes dividing $m$ up to $Y$, the product of the first
factors is at most $\rho(m)$, and the second factors have product
bounded above by $\prod_{q\ge3}(1+3/q^2)<\infty$.
For the common product, $\log(1-u)\le-u$ and \eqref{eq:mertens} yield
\[
 \prod_{3\le q\le Y}\left(1-\frac{2-w}{q}\right)
 \le\exp\left(-(2-w)\sum_{3\le q\le Y}\frac1q\right)
 \ll(\log Y)^{w-2}\ll(\log V)^{w-2}.
\]
Finally $V^{3/5}\ll V/(\log V)^2$ and $\rho(m)\ge1$, so the sieve error
is absorbed for either choice of $w$.
\end{proof}

\subsection{A lower tail for the number of prime factors}
For $Y\ge2$ write $\omega_Y(n)=\sum_{q\le Y,\ q\mid n}1$.
In this section and the next two, a block means the integers
$D<n\le 2D$ with $D$ large. We take $D$ integral unless otherwise
specified. Write $L=\log D$, $H=\log L$ and $Z=L^{10}$ locally
in these block estimates.

\begin{lemma}\label{lem:omega-tail}
For either $(W,J)=(\omega,H)$ or $(W,J)=(\omega_Z,\log H)$
and $0<s\le J/2$ one has
\[
 \#\{D<n\le2D:W(n)<J-s\}\ll D\exp(-s^2/(2J))
\]
uniformly in $s$.
\end{lemma}
\begin{proof}
Set $V=2D$ and take $Y=V^{1/100}$ for $W=\omega$ and $Y=Z$ for
$W=\omega_Z$. The latter choice satisfies $Y\le V^{1/100}$ once $D$
is sufficiently large. In both cases
$\sum_{3\le q\le Y}1/q=J+O(1)$ by \eqref{eq:mertens}, since
$\log\log(V^{1/100})=H+O(1)$ and $\log\log Z=\log H+\log 10$.

Given $\tfrac12\le v<1$, forbid $0\bmod q$ independently with
probability $1-v$ at each odd prime $q\le Y$, and impose no further
conditions. Each $n$ survives with probability at least $v^{W(n)}$.
Taking expectations in \namedref{Lemma}{lem:sel} gives
\[
 \sum_{D<n\le2D}v^{W(n)}
 \ll V\prod_{3\le q\le Y}\left(1-\frac{1-v}q\right)+V^{3/5}
 \ll D\exp(-(1-v)J).
\]
Here $\exp(-(1-v)J)\ge L^{-1/2}$, so the final bound absorbs the
error uniformly. Each index in the exceptional set contributes at
least $v^{J-s}$ to the left side. Write $u=s/J$ and take $v=1-u$.
The count is therefore
\[
 \ll D\exp\big(-J[u+(1-u)\log(1-u)]\big).
\]
Indeed the logarithm of the factor multiplying $D$ is
$-(1-v)J-(J-s)\log v=-J[u+(1-u)\log(1-u)]$.
The expression in brackets vanishes at zero and has derivative
$-\log(1-u)\ge u$. Integration gives the lower bound $u^2/2$.
\end{proof}

Taking $s=\min(\delta,1/2)J$ for each choice of $J$, we obtain for
every fixed $0<\delta<1$,
\begin{equation}\label{eq:typical}
 \omega(n)\ge(1-\delta)H,\qquad \omega_Z(n)\ge(1-\delta)\log H
\end{equation}
outside $o(D)$ indices in the block.

\subsection{Passing from a block sum to individual estimates}
For later use suppose $\mathcal T\subset(D,2D]\cap\ZZ$ omits $o(D)$
indices and $b_n\ge0$ satisfy
\[
 \sum_{n\in\mathcal T}b_n\ll D^2R^{-\eps/2},
 \qquad R=R(D)\to\infty
\]
for fixed $\eps>0$. At most $O(DR^{-\eps/4})$ indices in
$\mathcal T$ have $b_n>DR^{-\eps/4}$, by division by this threshold.
By \eqref{eq:rho}, at most $O(DR^{-\eps/8})$ have
$\rho(n)>R^{\eps/8}$. On the remaining set,
$b_n/\ph(n)=b_n\rho(n)/n\le R^{-\eps/8}$.
Thus $b_n=o(\ph(n))$ outside $o(D)$ indices.
For $D=2^j$, summation over the blocks gives a set of natural density
one, by the elementary argument at the end of
\namedref{Proposition}{prop:abc}.

\section{The unconditional estimate for small primes}\label{sec:uncond}
When $p$ has order $n$ we can write $p-\sigma=nt$ for a sign $\sigma$.
If $t$ has few distinct prime divisors we can apply
\namedref{Lemma}{lem:weighted}. In the complementary range we count
the primes directly. The following function records a prime divisor
of both $n$ and $t$ twice, regardless of its higher multiplicity.

\subsection{A moment for shifted primes}
For integers $m\ge1$ and real $Y\ge2$ put
\[
 F(m)=\sum_q\min(2,v_q(m)),\qquad F_Y(m)=\sum_{q\le Y}\min(2,v_q(m)).
\]
For integers $i,j\ge0$ the inequality
$\min(2,i+j)\ge\mathbf 1_{i>0}+\mathbf 1_{j>0}$ holds both when
$i,j>0$ and when at least one vanishes. Hence
\[
 F(uv)\ge\omega(u)+\omega(v),\qquad
 F_Y(uv)\ge\omega_Y(u)+\omega_Y(v)
\]
for all positive integers $u,v$. We will also use
$F(uv)\le F(u)+F(v)$, by $\min(2,i+j)\le\min(2,i)+\min(2,j)$.
Equation~\eqref{eq:c} gives
\begin{equation}\label{eq:balance}
                z-z\log z=c-c\log c=\kappa .
\end{equation}
We need $c<3/5$. At $3/5$ the exponential of five times the left side of the defining equation is $(8/5)^8/(3/5)^3>(11/4)^5>e^5$, so monotonicity proves this bound. For the last comparison one may use
$e\le 1+1+1/2+1/6+(1/24)/(1-1/5)<11/4$. We also have
$\log z<1/2$ since $z^2<(8/5)^2<1+1+1/2+1/6<e$.

The decimal bounds for the exponent can be verified by rational arithmetic. For $u>0$ set $t=(u-1)/(u+1)$. Integrating the geometric series for $2/(1-t^2)$ gives
\[
 \left|\log u-2\sum_{j=0}^{J-1}\frac{t^{2j+1}}{2j+1}\right|
 \le \frac{2|t|^{2J+1}}{(2J+1)(1-t^2)} .
\]
At $J=16$, substitution of $u=x,1+x$ with $x=0.542211419737$ and $0.542211419738$ bounds the left side of the defining equation in \eqref{eq:c} strictly below and above $1$, respectively. More precisely, subtracting $1$ gives values in
$(-7.79,-7.78)\cdot10^{-13}$ and $(2.66,2.67)\cdot10^{-13}$.
These intervals follow by substituting the lower bound for the
positively weighted logarithm and the upper bound for the negatively
weighted one, then interchanging the choices. Since $x(1-\log x)$ increases on $(0,1)$, the same bounds give $0.87409863952<\kappa<0.87409863953$. In particular $1-\kappa>0.12590$.

\begin{lemma}\label{lem:moment}
For $\sigma\in\{1,-1\}$ and $U\ge3$,
\[
                 \sum_{p\le U} z^{F(p-\sigma)}
                    \ll U(\log U)^{z-2}.
\]
\end{lemma}
\begin{proof}
Define a multiplicative function $a_d$ by $a_1=1$,
$a_q=z-1$, $a_{q^2}=z(z-1)$ and $a_{q^j}=0$ for $j\ge3$.
Summing the coefficients at a prime power gives $z$ at exponent one and $z^2$ from exponent two onwards. Hence $z^{F(m)}=\sum_{d\mid m}a_d$.

\step{Keeping divisors up to the square root}
For $m>1$, give $d\mid m$ probability $a_d/z^{F(m)}$.
By multiplicativity the probability for $v_q(d)=j$ at $q^e\parallel m$
is $a_{q^j}/z^{\min(2,e)}$ for $0\le j\le e$, since the sums over the
other prime powers cancel. Therefore
\[
 \mathbb E v_q(d)=
 \begin{cases}
 (z-1)/z & e=1,\\
 (z-1)(1+2z)/z^2 & e\ge2.
 \end{cases}
\]
To compare the mean with $e$ in the second case it suffices to divide
by $2$. The two ratios are bounded by
\[
 \max\left\{1-\frac1z,\ 1-\frac1{2z}-\frac1{2z^2}\right\}
 \le\max\{3/8,63/128\}=63/128,
\]
using monotonicity and $z<8/5$.
Multiply by $e\log q$ and sum to get
$\mathbb E\log d\le(63/128)\log m$.
Markov's inequality gives $\Pr(d>\sqrt m)\le63/64$, whence
\[
 z^{F(m)}\le64\sum_{\substack{d\mid m\\d\le\sqrt m}}a_d.
\]
This inequality holds also at $m=1$, by direct evaluation.

\step{Counting a single progression for each divisor}
Put $m=p-\sigma$, reverse the two finite sums and enlarge each inner
range by dropping $d\le\sqrt{p-\sigma}$ after using $d\le\sqrt{U+1}$.
Nonnegativity of $a_d$ gives
\[
 \sum_{p\le U}z^{F(p-\sigma)}
 \le64\sum_{d\le\sqrt{U+1}}a_d
             \#\{p\le U:p\equiv\sigma\bmod d\}.
\]
For $2\le d\le\sqrt{U+1}$ the class $\sigma$ is reduced,
and $\log(U/d)\ge\log U-\tfrac12\log(U+1)\ge\tfrac13\log U$
for large $U$. Thus \eqref{eq:bt} bounds the cardinality by
$6U/(\ph(d)\log U)$. At $d=1$ the estimate with an absolute constant
follows from $\pi(U)\le\sqrt U+2\vartheta(U)/\log U$ and \eqref{eq:basic}.
It remains to bound
\[
 \sum_{d\le\sqrt{U+1}}\frac{a_d}{\ph(d)}
 \le\prod_{q\le\sqrt{U+1}}
 \left(1+\frac{z-1}{q-1}+\frac{z(z-1)}{q(q-1)}\right).
\]
The product includes every term of the sum, and all extra terms are
nonnegative. Its logarithm is
$(z-1)\sum_{q\le\sqrt{U+1}}1/q+O(\sum_q q^{-2})
 =(z-1)\log\log U+O(1)$
by \eqref{eq:mertens}. Exponentiating and combining with the factor
$U/\log U$ proves the lemma for large $U$. Enlarging the constant
covers the remaining bounded interval.
\end{proof}

\subsection{A quantitative bound for the exceptional indices}
For $s\ge0$ and $n\ge3$ set
\[
 Y_1(n,s)=n^2(\log n)^{1-\kappa}e^{-s}.
\]
We first bound the exceptional set with a common value of $s$ on
each dyadic block. This will also allow the loss in the exponent of
$\log n$ to tend to zero.

\begin{proposition}\label{prop:sieve-tail}
For each fixed real Lehmer pair, large $D$, $H=\log\log D$ and
$0<s\le H/2$,
\[
 \#\{D<n\le2D:\calM_n(Y_1(n,s))>\ph(n)e^{-s/8}\}
   \ll D\exp(-s^2/(4H)).
\]
The implied constant is absolute. The exceptional indices can depend
on the pair.
\end{proposition}
\begin{proof}
Put $L=\log D$ and
\[
 U=8D^2L^{1-\kappa}e^{-s},\qquad V=(U+1)/D.
\]
For $D<n\le2D$ we have $n^2\le4D^2$ and
$(\log n)^{1-\kappa}\le 2L^{1-\kappa}$, so $Y_1(n,s)\le U$.
Since $0<s\le H/2$, we have $\log U=2L+O(H)$,
$\log V=L+O(H)$ and $D>V^{1/100}+1$ uniformly for large $D$.
Keep the set $\mathcal T$ of indices in this block with
$\omega(n)\ge H-s$. By \namedref{Lemma}{lem:omega-tail} we omit
$O(D\exp(-s^2/(2H)))$ indices.

Count pairs $(n,p)$ with $n\in\mathcal T$, $p\le U$, $p\nmid Q$
and $o_p=n$. By \namedref{Lemma}{lem:order}, $p=nt+\sigma$ with
$\sigma\in\{1,-1\}$. The sign is unique since otherwise $n\mid2$.
The integer $t=(p-\sigma)/n$ satisfies $1\le t\le V$.
Fix one sign.

\step{Few prime divisors of the cofactor}
If $\omega(t)\le cH$, then $1\le c^{-cH}c^{\omega(t)}$
because $0<c<1$. Dropping the order condition and extending $n$ over
the full block gives the upper bound
\begin{align*}
 c^{-cH}\sum_{D<n\le2D}
    \sum_{\substack{1\le t\le V\\nt+\sigma\ \mathrm{prime}}}
                   c^{\omega(t)}
 &\ll c^{-cH}V(\log V)^{c-2}\sum_{D<n\le2D}\rho(n)\\
 &\ll U L^{c-2-c\log c}
  = U L^{\kappa-2}
\end{align*}
by \eqref{eq:weighted}, \eqref{eq:rho}, $VD=U+1$ and
$c^{-cH}=L^{-c\log c}$.

\step{Many prime divisors of the cofactor}
If $\omega(t)>cH$, then
\[
 F(p-\sigma)=F(nt)\ge\omega(n)+\omega(t)>zH-s.
\]
The inequality uses $z=1+c$ and the lower bound on $\omega(n)$
on $\mathcal T$. Here we keep $o_p=n$ until projecting $(n,p)$ onto $p$.
For the fixed pair, $p$ determines the unique order $n$, and hence
$t$ as well. Thus the map is injective, even when $p-\sigma$ has
many factorizations. Because $z>1$, the number of these pairs is at most
\begin{align*}
 z^{-zH+s}\sum_{p\le U}z^{F(p-\sigma)}
 &\ll U L^{z-2-z\log z}\exp(s\log z)\\
 &= U L^{\kappa-2}\exp(s\log z)
\end{align*}
by \namedref{Lemma}{lem:moment} and \eqref{eq:balance}.

\step{Logarithmic mass and exceptional sets}
Sum over both signs and multiply by the maximum weight $\log U\ll L$.
As $\log z<1/2$, this gives
\begin{align*}
 \sum_{n\in\mathcal T}\calM_n(Y_1(n,s))
 &\ll U L^{\kappa-1}\exp(s\log z)\\
 &\ll D^2\exp(-(1-\log z)s)\le D^2e^{-s/2}.
\end{align*}
The number of indices in $\mathcal T$ with mass exceeding $De^{-s/4}$
is $O(De^{-s/4})$. Another $O(De^{-s/8})$ indices have $\rho(n)>e^{s/8}$
by \eqref{eq:rho}. For every remaining $n$,
\[
 \frac{\calM_n(Y_1(n,s))}{\ph(n)}
 \le\frac{De^{-s/4}e^{s/8}}{n}\le e^{-s/8}.
\]
All three exceptional counts are $O(D\exp(-s^2/(4H)))$ since
$s^2/(4H)\le s/8$. This proves the proposition.
\end{proof}

\begin{corollary}[A varying threshold]\label{cor:sieve-moving}
Let $w(n)$ be any real function tending to infinity and put, for
sufficiently large $n$,
\[
 Y_1^*(n)=Y_1(n,w(n)\sqrt{\log\log n}).
\]
For each fixed real Lehmer pair,
$\calM_n(Y_1^*(n))=o(\ph(n))$ for almost all $n$.
Under \eqref{A}, for that pair and almost all $n$,
\[
 \sum_{\substack{p\in\calP_n\\p>Y_1^*(n)}}\log p
   =(1+o(1))\ph(n)h,\qquad P_n^*>Y_1^*(n).
\]
\end{corollary}
\begin{proof}
On each sufficiently large block take
\[
 s_D=\min\left\{H/2,\sqrt H\min_{D<n\le2D}w(n)\right\}.
\]
We have $s_D/\sqrt H\to\infty$, since each of $\sqrt H/2$ and
$\min_{D<n\le2D}w(n)$ tends to infinity. For every $n$ in this block,
$w(n)\sqrt{\log\log n}\ge s_D$, so $Y_1^*(n)\le Y_1(n,s_D)$.
By \namedref{Proposition}{prop:sieve-tail}, outside $o(D)$ indices
the normalized mass at $Y_1^*(n)$ is at most $e^{-s_D/8}=o(1)$.
Summing the exceptional counts over dyadic blocks proves the first
assertion.

Assume \eqref{A} and intersect the resulting set of density one
with that of \namedref{Proposition}{prop:abc}. On this intersection
\[
 S_n^*-\calM_n(Y_1^*(n))
 \le\sum_{\substack{p\in\calP_n\\p>Y_1^*(n)}}\log p\le S_n^*.
\]
Both bounds are $(1+o(1))\ph(n)h$ since $h>1/3$.
The sum is eventually positive, proving the claim on $P_n^*$.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{th:small}\textup{(i)}]\phantomsection\label{proof:sieve-one}
For any fixed $\eps>0$, apply the unconditional assertion of
\namedref{Corollary}{cor:sieve-moving} with $w(n)=\eps\sqrt{\log\log n}$.
The required threshold follows from the identity
\[
 Y_1^*(n)=n^2(\log n)^{1-\kappa}\exp(-\eps\log\log n)=X_1(n).
 \qedhere
\]
\end{proof}

\section{A larger threshold from residual indices}\label{sec:split}

There are two ways to reduce the hypotheses needed for the second
threshold. We can restrict the splitting information to \emph{prime}
levels. At these levels we only require a bound for the union of
certain sets of primes. We also give a sufficient condition involving
zeros of zeta functions in finite rectangles. The argument includes
both signs in $p=nt\pm1$.

\subsection{The residual index and the required range}
Fix a real Lehmer pair. Put $\gamma=\alpha/\beta$, $K=\QQ(\gamma)$
and $D_0=S-4Q$. Omit the primes dividing $2QSD_0$.
Equation~\eqref{eq:quadratic} shows that $K$ is either $\QQ$ or a real
quadratic field. In the quadratic case its nonidentity automorphism
maps $\gamma$ to $\gamma^{-1}$. For a remaining prime $p$ let
$\sigma_p=1$ if $K=\QQ$ or $p$ splits in $K$, and let $\sigma_p=-1$
if $p$ is inert. The discriminant of \eqref{eq:quadratic} is
$SD_0/Q^2$, so these alternatives exhaust the remaining primes.
Frobenius gives $\gamma^p\equiv\gamma^{\sigma_p}$ at each prime above
$p$. In particular
\[
                 I_p=\frac{p-\sigma_p}{o_p}
\]
is an integer. Each omitted prime for which the order exists has one
fixed order, hence their omission does not change any sufficiently
large block of orders. For $(\alpha,\beta)=(a,b)$ with coprime integers $a>b\ge1$ this
definition of $I_p$ agrees with that in \eqref{E}.

Throughout a block $D<n\le 2D$, set
\[
 L=\log D,\qquad H=\log L,\qquad J=\log H,\qquad Z=L^{10}.
\]
Suppose there is a fixed $0<\nu<1/2$ such that for all large $D$ and
$D^2\le U\le 8D^2 L$ we have
\begin{equation*}\tag{$\mathrm{RI}$}\label{eq:bad-union}
 \#\{p\le U:p\nmid 2QSD_0,\ 
       q\mid I_p\text{ for some prime }Z<q\le D^\nu\}
        \ll \frac{U}{L^2}.
\end{equation*}
The implied constant may depend on the pair and on $\nu$. For such coprime
integer bases \eqref{E} implies \eqref{eq:bad-union} with any fixed
$0<\nu<1/2$. Indeed $q\le D^\nu\le U$, so the union bound at prime
levels in \eqref{E} gives
\[
 \ll_{a,b} \frac{U}{\log U}\sum_{q>Z}\frac1{q(q-1)}
              +D^\nu\sqrt U\log^2 U
 \ll_{a,b} \frac{U}{L Z}+D^\nu\sqrt U L^2.
\]
For $M_Z=\lfloor Z\rfloor$ the first sum is at most
\[
 \sum_{j>M_Z}\left(\frac1{j-1}-\frac1j\right)=\frac1{M_Z}.
\]
Since $Z=L^{10}$, the resulting main term is $O(U/L^{11})$. The second term divided by $U/L^2$ is
$O(D^{\nu-1} L^4)=o(1)$.

\subsection{Two weighted sums and the smooth part}
For a positive integer $j$ and a real cutoff $y\ge2$ let
$j_y=\prod_{q\le y}q^{v_q(j)}$ be its largest divisor supported on
primes up to $y$, with $1_y=1$. Say $f$ is $y$-smooth if $f_y=f$. We use
\begin{equation}\label{eq:smallf}
 \sum_{f_Z=f}\frac{\rho(f)c^{\omega(f)}}f
 =\prod_{q\le Z}\left(1+\frac{cq}{(q-1)^2}\right)
 \ll(\log Z)^c .
\end{equation}
In fact $\rho(q^j)=q/(q-1)$ for $j\ge1$,
$\sum_{j\ge1}q^{-j}=1/(q-1)$, and the logarithm of the product is
$c\sum_{q\le Z}q^{-1}+O(1)$ by convergence of $\sum_q q^{-2}$.
Now use \eqref{eq:mertens}. The sum allows arbitrarily high prime
powers, which will be useful when no information at composite levels
is available.

Set $\lambda=1/\log Z$ and take $Z$ large enough that $\lambda\le1/4$.
For $0\le v\le\lambda$ we have
\begin{align}
 \sum_{f_Z=f}\frac{1}{f^{1-v}}&\ll\log Z,\label{eq:smooth-harm}\\
 \sum_{m\le V}\rho(m)z^{F_Z(m)}m_Z^v
        &\ll V(\log Z)^{z-1}\qquad (V\ge1).\label{eq:weightm}
\end{align}
All sums over smooth integers are limits of finite sums with
nonnegative terms. Each product has only finitely many primes and
its geometric series converge since $1-v\ge3/4$.
For the first estimate take the Euler product with local factors
$(1-q^{-1+v})^{-1}$ at $q\le Z$. Its logarithm is
$\sum_{q\le Z}q^{v-1}+O(1)$, because $q^{2v-2}\le q^{-3/2}$. Uniformly
in this range of $v$,
\begin{equation}\label{eq:tilt}
 0\le \sum_{q\le Z}\frac{q^v-1}{q}
 \le \frac{\exp(1)}{\log Z}\sum_{q\le Z}\frac{\log q}{q}\ll1 .
\end{equation}
Here $v\log q\le1$, so the mean value theorem applies. Mertens'
estimate proves \eqref{eq:smooth-harm}.

For \eqref{eq:weightm} put $w_v(m)=\rho(m)z^{F_Z(m)}m_Z^v$ and
$g_v(d)=\sum_{t\mid d}\mu(d/t)w_v(t)$. The latter function is
multiplicative as a convolution of multiplicative functions. Its values
$g_v(q^j)=w_v(q^j)-w_v(q^{j-1})$ are nonnegative for $j\ge1$ because
all three factors of $w_v(q^j)$ are nondecreasing in $j$.
By inversion,
\[
 \sum_{m\le V}w_v(m)
 =\sum_{d\le V}g_v(d)\lfloor V/d\rfloor
 \le V\prod_q\left(1+\sum_{j\ge1}\frac{g_v(q^j)}{q^j}\right).
\]
For $q>Z$ the factor is $1+1/(q(q-1))$. For $q\le Z$ the term with
$j=1$ is $(zq^v q/(q-1)-1)/q$ and the total for $j\ge2$ is
$O(\sum_{j\ge2}q^{-j(1-v)})=O(q^{-3/2})$. The factor therefore equals
$1+(z-1)/q+z(q^v-1)/q+O(q^{-3/2})$.
The factors above $Z$ have bounded product. The logarithm of the
remaining product is at most $(z-1)\log\log Z+O(1)$ by
\eqref{eq:tilt} and \eqref{eq:mertens}. This proves \eqref{eq:weightm}.

Suppose $m=nf$ with $n\le2D$ and $f_Z=f$. Then
$m_Z\ge f\ge m/(2D)$. This condition saves a logarithm in the next
summation. On $2^jD<m\le 2^{j+1}D$ with $j\ge0$, the indicator of
$m_Z\ge m/(2D)$ is bounded by $2^{(1-j)\lambda}m_Z^\lambda$.
Applying \eqref{eq:weightm} with $v=\lambda$ and summing these bounds
gives
\begin{equation}\label{eq:weighted-smooth}
 \sum_{\substack{m>D\\m_Z\ge m/(2D)}}\frac{\rho(m)z^{F_Z(m)}}m
 \ll(\log Z)^{z-1}\sum_{j\ge0}2^{-j\lambda}
 \ll(\log Z)^z .
\end{equation}
More explicitly, the contribution from the $j$th interval is at most
\[
 \frac{2^{(1-j)\lambda}}{2^jD}
 \sum_{m\le 2^{j+1}D}\rho(m)z^{F_Z(m)}m_Z^\lambda
 \ll 2^{-j\lambda}(\log Z)^{z-1}.
\]
The geometric sum equals $1/(1-2^{-\lambda})\ll1/\lambda=\log Z$,
by the mean value theorem for $2^{-x}$ on $[0,\lambda]$.
This allows us to sum directly over $m$ even if $f$ is much larger
than $Z$.

\subsection{The second threshold with a varying loss}
For $s>0$ and sufficiently large $n$ put
\[
       Y_2(n,s)=\frac{n^2\log n}{(\log\log n)^\kappa}\exp(-s).
\]

\begin{proposition}\label{prop:split-tail}
Assume \eqref{eq:bad-union} for the fixed pair. Uniformly for
$0<s\le J/2$, we have
\[
 \#\{D<n\le2D:\calM_n(Y_2(n,s))>\ph(n)\exp(-s/8)\}
       \ll D\exp\bigl(-s^2/(4J)\bigr).
\]
\end{proposition}
\begin{proof}
Set $U=8D^2 L H^{-\kappa}\exp(-s)$ and $Y=D^\nu$. For large $D$,
$\log(2D)\le2L$ and $\log\log n\ge H$, so $Y_2(n,s)\le U$ throughout
the block. Also $U\ge 8D^2 L H^{-\kappa-1/2}\ge D^2$ and $U\le8D^2L$.
Let $\mathcal T$ consist of the indices with
$\omega_Z(n)\ge J-s$. By \namedref{Lemma}{lem:omega-tail} the number
omitted is $\ll D\exp(-s^2/(2J))$.

\step{Exceptional primes}
Take $D$ larger than all the orders at primes dividing $2QSD_0$
for which an order exists. Each remaining prime determines a single
order. Hence the contribution from the primes in \eqref{eq:bad-union}
to the sum of logarithms over the entire block is
$\ll (U/L^2)\log U\ll U/L$. The lower bound on $D$ in this
argument can depend on the pair.
For the remaining primes of the block write $I_p=fr$ with $f=(I_p)_Z$.
Every prime divisor of $r$ exceeds $Z$ by definition of $f$.
A divisor in $(Z,Y]$ would place $p$ among the primes just discarded.
Thus every prime divisor of $r$ exceeds $Y$, also allowing $r=1$. If $f>D^{1/4}$, then $f\mid p-\sigma_p$. For each specified
$f$ and sign there are at most $(U+1)/f$ possible positive integers
$(p-\sigma_p)/f$. Thus the number of primes we discard for this
additional reason is
\[
 \ll U\sum_{\substack{f_Z=f\\f>D^{1/4}}}\frac1f
 \le U D^{-\lambda/4}\sum_{f_Z=f}\frac1{f^{1-\lambda}}
 \ll U\log Z\exp\left(-\frac L{4\log Z}\right)\ll \frac U{L^2}.
\]
The last comparison holds since $\log Z=10H$ and $L/H^2\to\infty$.
The discarded logarithmic mass stays $O(U/L)$.

\step{Sieving the remaining factor}
Write $m=nf$ for $n=o_p\in\mathcal T$. Then $D<m\le2D^{5/4}$ and
$p=mr+\sigma_p$. Set $V=(U+1)/m$. Uniformly in this range,
$D^{3/4}/2\le V\le 9DL$, so $\log V\asymp L$.
Take $\nu_0=\min(1/100,\nu/2)$. For large $D$ we have
$V^{\nu_0}\le (9DL)^{\nu/2}\le D^\nu=Y$ and $m>V^{1/100}+1$. For each fixed sign
$\sigma\in\{1,-1\}$ the sieve in \eqref{eq:rough} yields
\begin{equation}\label{eq:rm}
 \#\{1\le r\le V:mr+\sigma\text{ prime},\
                    q\mid r\Rightarrow q>Y\}
       \ll_\nu \frac{\rho(m)U}{mL^2}.
\end{equation}
Indeed we may set the number of forbidden classes to zero above
$V^{\nu_0}$ in \namedref{Lemma}{lem:sel}. The remaining product in
the proof of \eqref{eq:rough} is
$\ll\rho(m)(\log V^{\nu_0})^{-2}$, and the same remainder
$V^{3/5}$ is absorbed. This explains why any fixed positive $\nu$
in \eqref{eq:bad-union} suffices.

\step{Few prime divisors of $f$}
If $\omega(f)\le cJ$, then $1\le c^{-cJ}c^{\omega(f)}$ since $0<c<1$.
We may overcount here by summing over all $n,f$ in the permitted
ranges. Since $\rho(nf)\le\rho(n)\rho(f)$, \eqref{eq:rm} bounds
the count, for either sign, by
\begin{align*}
 &\ll \frac{U}{L^2}c^{-cJ}
       \sum_{D<n\le2D}\frac{\rho(n)}n
       \sum_{f_Z=f}\frac{\rho(f)c^{\omega(f)}}f\\
 &\ll \frac{U}{L^2} H^{-c\log c}(\log Z)^c
 \ll \frac{U}{L^2} H^\kappa.
\end{align*}
Here the sieve estimate is applied before extending the sum over $f$
beyond $D^{1/4}$, using positivity. We used \eqref{eq:rho},
\eqref{eq:smallf}, $J=\log H$ and
$\kappa=c-c\log c$.

\step{Many prime divisors of $f$}
If $\omega(f)>cJ$, the truncation at exponent two counts each prime
shared by $n$ and $f$ twice. Consequently
\[
        F_Z(m)\ge\omega_Z(n)+\omega(f)>zJ-s.
\]
For fixed sign, the original pairs $(n,p)$ map injectively to $(m,r)$ since the latter give $p=mr+\sigma$ and $p$ gives $n=o_p$. We thus sum over
$m$ only once, irrespective of its possible factorizations as $nf$.
For each $D<m\le2D^{5/4}$ satisfying the displayed inequality,
the factor $z^{F_Z(m)-zJ+s}$ is at least one. We apply
\eqref{eq:rm} in this range and then extend the weighted sum to
all $m>D$ with $m_Z\ge m/(2D)$. By \eqref{eq:weighted-smooth}
the result is at most
\begin{align*}
 &\ll \frac{U}{L^2} z^s H^{-z\log z}
       \sum_{\substack{m>D\\m_Z\ge m/(2D)}}
          \frac{\rho(m)z^{F_Z(m)}}m\\
 &\ll \frac{U}{L^2} z^s H^{z-z\log z}
 = \frac{U}{L^2} z^s H^\kappa
\end{align*}
by \eqref{eq:balance}.

\step{Exceptional orders}
Allowing both signs, multiplying the last two counts by $\log U\ll L$
and restoring the discarded mass gives
\[
 \sum_{n\in\mathcal T}\calM_n(Y_2(n,s))
 \ll \frac UL \bigl(1+z^s H^\kappa\bigr)
 \ll D^2\exp\bigl(-(1-\log z)s\bigr)
 \ll D^2\exp(-s/2).
\]
Here $z<8/5<\sqrt{\exp(1)}$. At most $O(D\exp(-s/4))$ retained
orders have mass exceeding $D\exp(-s/4)$. By \eqref{eq:rho}, at most
$O(D\exp(-s/8))$ have $\rho(n)>\exp(s/8)$. Outside both sets the
ratio to $\ph(n)=n/\rho(n)$ is at most $\exp(-s/8)$.
Finally $s/8\ge s^2/(4J)$ for $s\le J/2$, so both exceptional counts
and the initial omission satisfy the claimed bound.
\end{proof}

\begin{corollary}\label{cor:split-moving}
Assume \eqref{eq:bad-union} and let $w(n)\to+\infty$. Put
\[
     T_2(n)=Y_2\bigl(n,w(n)\sqrt{\log\log\log n}\bigr).
\]
Then $\calM_n(T_2(n))=o(\ph(n))$ for almost all $n$.
Under \eqref{A} as well, for almost all $n$ one has
\[
 \sum_{\substack{p\in\calP_n\\ p>T_2(n)}}\log p
       =(1+o(1))\ph(n)h,\qquad P_n^*>T_2(n).
\]
\end{corollary}
\begin{proof}
Take $s=\min(J/2,\sqrt J\,\min_{D<n\le2D}w(n))$. Both $s$ and
$s/\sqrt J$ tend to infinity. Since $\log\log\log n\ge J$ and
$w(n)>0$ eventually, $T_2(n)\le Y_2(n,s)$ on the whole block.
The preceding proposition gives the first claim outside $o(D)$
indices. The dyadic summation used in \namedref{Proposition}{prop:abc}
passes to density one and requires no monotonicity of $w$.
Under \eqref{A}, intersect with the density-one set in that proposition.
The sum in the conclusion lies between $S_n^*-\calM_n(T_2(n))$ and
$S_n^*$. As $h>1/3$ the lower bound is positive for large indices in the
intersection. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:small}\textup{(ii)} and~\ref{th:abc}]\phantomsection\label{proof:sieve-two}
For coprime positive integer bases, summing \eqref{E} over the
prime levels of Section~\ref{sec:split} gives \eqref{eq:bad-union}.
Take $w(n)=\eps\sqrt{\log\log\log n}$ in
\namedref{Corollary}{cor:split-moving}. Then $w(n)\to\infty$ and
$T_2(n)=X_2(n)$, which gives the asserted bound for the distinct
prime mass at $X_2$. For either cutoff $X$ the simple primitive
primes satisfy
\[
 S_n^*-\calM_n(X)\ \le\!
 \sum_{\substack{p\in\calP_n\\p>X}}\log p\ \le S_n^* .
\]
Indeed the omitted simple primes each occur once in $\calM_n(X)$.
Under \eqref{A}, intersect the density-one set of
\namedref{Proposition}{prop:abc} with the density-one set on which
$\calM_n(X)=o(\ph(n))$. For $X=X_1(n)$ the latter set comes from
part~\textup{(i)}. For $X=X_2(n)$ it follows from the bound just
proved. Their intersection has density one because the union of their
two exceptional sets has density zero. On this intersection
$S_n^*=(1+o(1))\ph(n)h$ and $h>1/3$, so the sum displayed above is
$(1+o(1))\ph(n)h$. In particular it is positive for all sufficiently
large indices of the intersection, and $P_n^*>X$ there.
\end{proof}

For any fixed real Lehmer pair, \namedref{Proposition}{prop:grh}
gives a bound at each prime level $q$. Applying the union bound in
Section~\ref{sec:split} gives \eqref{eq:bad-union} under GRH for the
Dedekind zeta functions specified in that proposition. The finite zero-free rectangles in
\namedref{Corollary}{cor:quadratic-split} also suffice. Either input
gives $\calM_n(X_2(n))=o(\ph(n))$ for almost all $n$. Adding
rational $abc$ in the form \eqref{A} gives asymptotically full
simple primitive mass above $X_2(n)$ and hence $P_n^*>X_2(n)$.

The variation with $\omega(n)$ gives a further unconditional
conclusion. For every fixed real pair and fixed $t\in\mathbb R$,
put $U_t(n)=n^2(\log n)^{1-\kappa}(\log\log n)^t$.
On a set of indices of natural density $1/2$ one has
$\calM_n(U_t(n))=o(\ph(n))$. Under \eqref{A} the simple primitive
primes above $U_t(n)$ carry asymptotically full mass on a set of
the same density. This is the central case of
\namedref{Corollary}{cor:adapt}, obtained by adapting the cutoff
in \namedref{Theorem}{th:adapt} to the prime factors of the index.

\section{An unconditional estimate with the index prescribed}\label{unc:sec}

Here the index is arbitrary and the average is over the pair. In
\eqref{eq:r17-mass-identity} this permits estimates on the first
copies and the higher powers of small primes. The weight
is the \emph{full} valuation, so that a single prime power can in principle
account for the entire value. We use the idea of counting products of
lifted roots from Xie \cite[Lemmas 2.8, 2.9, 4.4 and 4.5]{Xie}. Two issues arise.
The real ratios may belong to different quadratic fields. Also, the
bound for the sum of the layers at a single prime in
\cite[Lemma~4.5, (23)]{Xie} contains a term of size
$\sqrt{n\ph(n)}\log(4AB)$ for a rectangle of side lengths $A,B$.
We bound the degrees of the products that need comparison. A count
in the space of exponent vectors then replaces the factor
$\sqrt{n\ph(n)}$ by $\ph(n)$, apart from a set of primes whose
aggregate cost is bounded in \eqref{unc:exception}.

\subsection{Boxes and statements}
Throughout this section $n>2$ is an integer. The parameters $H,K$
are real and satisfy $H\ge2$, $1\le K\le H$. We use the local notation
\[
 V_0=HK,\qquad T_H=\log(2H),\qquad q=\ph(n).
\]
The letters $H,K$ denote side lengths throughout this section.
In particular, $q$ now denotes a totient and the primes are written
$p$ or $\ell$. We will denote the prime
cutoff in \eqref{eq:progress} by $x$ when we apply that estimate.
We consider two sets of integer parameters given by
\begin{align*}
 \mathsf R(H,K)&=\{(a,b): 1\le b<a\le H,\ b\le K,\ (a,b)=1\},\\
 \mathsf L(H,K)&=\{(S,Q): 1\le S\le H,\ 1\le |Q|\le K,\
                            S>4Q,\ (S,Q)=1\}.
\end{align*}
In $\mathsf R$ use $(\alpha,\beta)=(a,b)$. In $\mathsf L$ take
$\alpha=(\sqrt S+\sqrt{S-4Q})/2$ and $\beta=(\sqrt S-\sqrt{S-4Q})/2$.
In both cases $\alpha>|\beta|>0$, and in the rational case the
associated Lehmer parameters are $S=(a+b)^2$ and $Q=ab$.
For either box $\mathsf B$ write $u$ for a parameter,
$D_{\max}(u)$ for the maximum of the absolute values of its coordinates,
and $B_n(u)=\Phi_n(\alpha,\beta)$. As before, set
$\gamma=\alpha/\beta$, $M=|\alpha|$ and $h=\log M$, leaving their
dependence on $u$ implicit. Write $\mathcal P_{n,\mathsf B}$ for the
set of primes congruent to $1$ modulo $n$ in the rational case and
to either $1$ or $-1$ modulo $n$ in the Lehmer case. For $X\ge2$ put
\[
 W_n(u,X)=\sum_{p\le X}v_p(B_n(u))\log p,\qquad
 \Pi_n(X)=
 \begin{cases}
 \pi(X;n,1)&(\mathsf R),\\
 \pi(X;n,1)+\pi(X;n,-1)&(\mathsf L).
 \end{cases}
\]
The classes are disjoint since $n>2$, so $\Pi_n(X)$ counts the primes
of $\mathcal P_{n,\mathsf B}$ up to $X$. By \namedref{Lemma}{lem:order},
every prime $p\nmid n$ dividing a value in this box belongs to this set.
Write $\gamma(u)$ or $o_p(u)$ when comparing parameters. Whenever
$o_p(u)$ appears, the order is taken at a prime $p\nmid Q$ for that
parameter. The ratio $\gamma$ determines the parameter within its box.
For $\mathsf L$ this follows from $S/Q=\gamma+2+\gamma^{-1}$
because the reduced fraction $S/Q$ with positive numerator determines
the signed denominator $Q$ uniquely. In particular $|\gamma|>1$ in the chosen real embedding.
Write $h_{\rm abs}$ for the absolute logarithmic height, computed in any
number field containing the argument using the normalization of
Section~\ref{sec:heights}. We will use, for nonzero algebraic $x,y$
and integers $k$,
\begin{align*}
 h_{\rm abs}(x^k)&=|k|h_{\rm abs}(x),\\
 h_{\rm abs}(xy)&\le h_{\rm abs}(x)+h_{\rm abs}(y),\\
 h_{\rm abs}(x-y)&\le h_{\rm abs}(x)+h_{\rm abs}(y)+\log2
       \qquad(x\ne y).
\end{align*}
Indeed the product formula gives the equality for inversion, while
taking positive powers multiplies each summand by the exponent. The
two inequalities follow locally by bounding $\max(1,|xy|_w)$ and
$\max(1,|x-y|_w)$ by $\max(1,|x|_w)\max(1,|y|_w)$ at a place $w$,
with a further factor $2$ for the difference at the infinite places.
Here the absolute values extend the usual ones on $\QQ$. A root of
unity has height zero, so multiplying by one preserves height by the
product inequality applied in both directions. Taking $r=n$ and
$k=1$ in \namedref{Lemma}{lem:field} gives $h_{\rm abs}(\gamma)=h$. In $\mathsf R$, $h=\log D_{\max}(u)$.
In $\mathsf L$, $S=(\alpha+\beta)^2\le4M^2$ and $|Q|\le M^2$.
Conversely $S-4Q\le5D_{\max}(u)$, so
$M\le(1+\sqrt5)\sqrt{D_{\max}(u)}/2\le2\sqrt{D_{\max}(u)}$.
In particular $h\le T_H$ in both boxes. We shall also use
$\log B_n(u)\le q(h+\log2)$, since every linear factor has modulus at
most $2M$.

Each box has cardinality $\asymp HK$. For a direct lower bound take
$H/2<a\le H$, $b\le K/2$ for $K\ge2$, and $b=1$ otherwise.
In the Lehmer box use $S=a$, $Q=-b$. Counting coprime $a$ for
each $b$ gives $(H/2)\ph(b)/b+O(\tau(b))$ by inclusion-exclusion.
The sum of $\ph(b)/b$ up to $Z\ge1$ is $\gg Z$ by Cauchy--Schwarz
and \eqref{eq:rho}, while $\sum_{b\le Z}\tau(b)\ll Z\log(2Z)$
by counting multiples. Taking $Z=\max(1,\lfloor K/2\rfloor)$, the main term is
$\gg HZ$ and the error is $O(Z\log(2Z))=o(HZ)$ uniformly as
$H\to\infty$. For bounded $H$ the parameter $(2,1)$ or $(2,-1)$
suffices for the lower bound. The upper bound is $\#\mathsf B\le2V_0$.

\begin{theorem}[Full valuations in a box]\label{unc:boxes}
Uniformly for $n>2$, $X\ge2$, $H\ge2$ and $1\le K\le H$,
\begin{align}
 \sum_{u\in\mathsf B}W_n(u,X)
 &\ll V_0\big(T_H+(\log n)^2\big)+qT_H\Pi_n(X), \label{unc:mean}\\
 \#\{u\in\mathsf B:D_{\max}(u)>H/2,\ P(B_n(u))\le X\}
 &\ll V_0/q+\Pi_n(X). \label{unc:count}
\end{align}
All implied constants are absolute.
\end{theorem}

For coprime pairs in rational rectangles $(A,2A]\times(B,2B]$ with $1/2\le B\le A$ and $A$ sufficiently large,
take $H=2A$, $K=2B$ and order the coordinates by size. Coprimality
excludes equality since the first coordinate exceeds $A>1$.
The larger coordinate exceeds $H/2$ and the smaller is at most $K$.
This map has fibres of size at most two and preserves the value by
symmetry. Thus \eqref{unc:count} gives $O(AB/q+\pi(X;n,1))$ throughout
the range of \cite[Theorem~4.1, (11)]{Xie}. There the term
involving $\pi$ has coefficient $\sqrt{n/q}$, and a separate assertion
allows omission of the $AB/q$ term in a specified range.
The estimate \eqref{unc:mean} also measures the contribution below
$X$ when the value has prime factors on both sides of $X$.

\begin{corollary}\label{unc:large}
As $H,n\to\infty$ independently, let $1\le g(H)=o(\log H)$ and set
$X=HK\ph(n)g(H)$. For either box, uniformly in $K$, outside $o(HK)$
parameters,
\[
   \sum_{\substack{p>X\\o_p=n}}v_p(B_n(u))\log p
       =(1+o(1))\log B_n(u),\qquad P(B_n(u))>X .
\]
In particular, with $K=H\ge\sqrt n$ the ratio
$P(B_n(u))/\ph(n)^2$ tends to infinity in probability. Here probability is uniform on the finite box. With
$H=K=n$ the threshold is $n^2\ph(n)g(n)$.
\end{corollary}

\subsection{Layers at a prime}
\begin{lemma}[Primes dividing the index]\label{box15:dividing}
For $n>12$ and every $u\in\mathsf B$, a prime $p\mid n$ dividing
$B_n(u)$ occurs to exponent one. In particular,
\begin{equation}\label{unc:nonprim}
                \sum_{p\mid n}v_p(B_n(u))\log p\le \log n .
\end{equation}
\end{lemma}
\begin{proof}
The proof of \namedref{Lemma}{lem:initial14} gives the assertion for
$n>6$. In the present range we record a direct argument using only
the degree bound and the binomial theorem, as we need the local
calculation again for rank one.
Fix $u$ and abbreviate $B_n(u)$ to $B_n$. If $p\mid n$ and $p\mid B_n$,
write $n=p^a m$, $p\nmid m$. At a place over $p$, both entries
are units by \namedref{Lemma}{lem:order}. The identity
\[
 \Phi_{p^a m}(Z,1)=\Phi_m(Z^{p^a},1)/\Phi_m(Z^{p^{a-1}},1)
\]
follows by sorting the roots by order. In characteristic $p$ the
polynomial on the left becomes $\Phi_m(Z,1)^{p^a-p^{a-1}}$ by
cancelling in the product identity. Hence $o_p=m$ by separability
and $m\le p+1$ by \namedref{Lemma}{lem:order}. Normalize the valuation
$v$ at this place by $v(p)=1$. On $\QQ(\gamma)$, of degree at most
two, every positive valuation is at least $1/2$.
Then $v(\gamma^m-1)\ge1/2$. For $v(y)>0$ the binomial theorem gives
\[
 v((1+y)^p-1)\ge\min\{1+v(y),pv(y)\},
\]
with equality $1+v(y)$ when $v(y)>1/(p-1)$, since then $py$ is
the unique term of least valuation. This strict threshold is reached
at $\gamma^{m p^{a-1}}-1$ for $p\ge5$, for $p=3$ with $a\ge2$,
and for $p=2$ with $a\ge3$. For $p=3$ and $a=1$ we have
$n=3m\le12$, while $p=2$ and $a\le2$ give $n\le4m\le12$.
In each $\Phi_m(\gamma^{p^i},1)$ the valuation is that of
$\gamma^{mp^i}-1$, because the reduction of $\gamma^{p^i}$ has
order $m$. The quotient therefore gives $v_p(B_n)=1$ since $\beta$ is a
local unit. Summing $\log p$ over a subset of the primes dividing $n$
proves \eqref{unc:nonprim}.
\end{proof}

For a prime $p$ and an integer $j\ge1$, put
\[
  \mathcal A_j=\mathcal A_j(n,p)=\{u\in\mathsf B:p^j\mid B_n(u)\},
  \qquad N_j=\#\mathcal A_j .
\]
We call $\mathcal A_j$ the $j$th layer. Each of $\mathcal A_j$
and $N_j$ depends on $n,p,\mathsf B$. These sets are nested in
decreasing order. Counting a parameter once
at every level at which it occurs gives
\[
 \sum_{u\in\mathsf B}(v_p(B_n(u))-t+1)_+
       =\sum_{j\ge t}N_j\qquad(t\in\ZZ_{\ge1}).
\]
All sums over levels are finite because all the values are nonzero.

\begin{lemma}[Spacing of fractions]\label{box15:spacing}
For $p\nmid n$ and every $j\ge1$,
\begin{equation}\label{unc:spacing}
                    N_j\ll q(1+V_0/p^j).
\end{equation}
\end{lemma}
\begin{proof}
In the rational box the possible quotients $a/b$ belong to at most
$q$ classes modulo $p^j$, by simple lifting of the roots of $\Phi_n$.
For the Lehmer box use the monic polynomial
\[
  F_n(Z)=\prod_{\{\xi,\xi^{-1}\},\ \ord(\xi)=n}
                         (Z-\xi-\xi^{-1})\in\ZZ[Z].
\]
Its coefficients are rational algebraic integers by Galois invariance.
Pairing inverse roots gives $B_n=Q^{q/2}F_n(S/Q-2)$. Modulo $p$ the
traces are distinct for distinct inverse pairs because the two elements of
each pair are the roots of $Z^2-tZ+1$ for their trace $t$, and the
$n$th roots remain distinct. Thus each trace root in $\FF_p$ has at most
one lift at each level. Indeed, for any of these polynomials $f$,
a root $z$ modulo $p^j$ with $p\nmid f'(z)$ lifts via
$f(z+tp^j)\equiv f(z)+tp^j f'(z)\pmod{p^{j+1}}$, which determines
$t$ uniquely modulo $p$.
For a parameter counted here, $p\nmid Q$ by \namedref{Lemma}{lem:order}.
If $p\mid S$, the quadratic equation for the reduction of $\gamma$
becomes $(Z+1)^2=0$. Its only root has order at most two, whereas
$p\nmid n$ and $p\mid B_n$ force order $n>2$. Hence $p\nmid S$
as well, and all the residue classes of $S/Q$ under consideration
are units.

To apply spacing in both boxes write a fraction as $c/d=a/b$ or
$S/Q$, respectively. For two distinct fractions $c/d,c'/d'$ in the
same class, $cd'-c'd$ is a nonzero multiple of $p^j$. Thus
\[
 \left|\frac c d-\frac{c'}{d'}\right|
       \ge \frac{p^j}{|dd'|},\qquad
 \left|\frac d c-\frac{d'}{c'}\right|
       \ge \frac{p^j}{|cc'|}.
\]
The second estimate is a real inequality using the same determinant,
so neither reciprocal need be defined modulo $p^j$. Those of absolute value at most
$H/K$ are separated by $p^j/K^2$ in an interval of length $2H/K$.
For the others take reciprocals and use spacing $p^j/H^2$ in an
interval of length $2K/H$. In both parts the count per class is
at most $1+2V_0/p^j$. Summing over at most $q$ classes proves
\eqref{unc:spacing}.
\end{proof}

At $j=2$ a union bound over $p\in\mathcal P_{n,\mathsf B}$ gives
\begin{equation}\label{unc:squares}
 \#\{u:\exists\,p\le X,\ p\nmid n,\ p^2\mid B_n(u)\}
      \ll V_0/n+q\Pi_n(X).
\end{equation}
Indeed the constant term contributes $O(q\Pi_n(X))$ and the other
term contributes $O(qV_0/n^2)$ since
$\sum_{k\ge1}(kn\pm1)^{-2}\ll n^{-2}$. Use $q\le n$.
For $X=n^2$ and $H=K\ge n$ the proportion is $O(1/\log n)$ by
\eqref{eq:bt}. The following estimates control higher powers at much
larger cutoffs.

\subsection{Products with bounded support}
For this subsection and the next, fix $n>12$ and
$p\in\mathcal P_{n,\mathsf B}$, so $p\nmid n$ and $p\ge n-1$.
Use a single extension $v$ of the $p$-adic valuation to
$\overline{\QQ}$, normalized by $v(p)=1$.
We use the word residue for reduction at this place. A product may
include repetitions, and the empty product equals $1$.

\begin{lemma}[Counting products]\label{box15:prod}
Let $s,j\ge1$ be integers. Consider products of at most $s$ ratios
from $\mathcal A_j$ using at most three distinct ratios per product.
If $j\log p>192sT_H$, at most $n$ different products occur.
\end{lemma}
\begin{proof}
Every $\gamma$ from $\mathcal A_j$ satisfies $v(\gamma^n-1)\ge j$
by the factorization of $\alpha^n-\beta^n$ and the unit property.
For a product of such ratios the same bound follows by multiplying
the congruences modulo the ideal $\{a:v(a)\ge j\}$ of the valuation
ring. The product $1$ satisfies it as well. If distinct products
$x,y$ have the same residue, we have
\[
 x^n-y^n=(x-y)\sum_{i=0}^{n-1}x^{n-1-i}y^i,\qquad
 \sum_{i=0}^{n-1}x^{n-1-i}y^i\equiv ny^{n-1}\ne0
 \quad\text{in the residue field}.
\]
The sum is a unit because $p\nmid n$ and $y$ is a unit. Hence
$v(x-y)=v(x^n-y^n)\ge j$.
For distinct products $x,y$ of the indicated type with the same
residue this yields
\begin{equation}\label{unc:height}
 j\log p\le v(x-y)\log p\le64\,h_{\rm abs}(x-y)\le64(2sT_H+\log 2).
\end{equation}
In fact the field generated by the at most six ratios has degree at
most $2^6$. More precisely, if this field is $F$ and the chosen
place has ramification index $e_v$ and residue degree $f_v$, then
\[
 [F:\QQ]h_{\rm abs}((x-y)^{-1})
 \ge e_v f_v\max\{v(x-y),0\}\log p .
\]
This follows from the finite term at that place in the height formula,
since its integer-normalized valuation is $e_v v$ and its norm is
$p^{f_v}$. The height is invariant under inversion.
The inequality $v(x-y)\log p\le64h_{\rm abs}(x-y)$ and the upper
bound on this height apply to every pair of distinct products. Only
the initial lower bound $j\le v(x-y)$ requires equal residues. Indeed $h_{\rm abs}(x),h_{\rm abs}(y)\le sT_H$ by
subadditivity on products, and the local triangle inequalities introduce
a factor two at the infinite places only. Since $\log 2\le sT_H$, the
right side is at most $192sT_H$.
Consequently, if $j\log p>192sT_H$, there are at most $n$ different
such products, including the empty product, since their residues are
$n$th roots of unity.
\end{proof}

Let $G_j$ be the multiplicative group generated by the ratios in
$\mathcal A_j$ and let $d_j$ be the rank of its quotient by torsion.
This quotient is free abelian since $G_j$ is finitely generated.
Identify it with $\ZZ^{d_j}$
and let $A_j$ be the set of exponent vectors together with the origin.
Its size $m_j$ is at least $1+N_j/2$ because only a sign can be lost, as
all numbers are real and $|\gamma|>1$. The set spans $\mathbb R^{d_j}$.

\begin{lemma}[Dimension and planar counts]\label{box15:dim}
If $j\log p>384T_H$, then
\begin{equation}\label{unc:dimension}
 n\ge |A_j+A_j|\ge (d_j+1)m_j-\frac{d_j(d_j+1)}2
                      \ge (d_j+1)m_j/2 .
\end{equation}
If also $d_j\ge2$, then
\begin{equation}\label{unc:plane}
                  N_j\ll n\left(\frac{T_H}{j\log p}\right)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Distinct sums specify distinct products modulo torsion.
Apply \namedref{Lemma}{box15:prod} with $s=2$ for the first inequality
of \eqref{unc:dimension}. The last follows from $m_j\ge d_j+1$.
The middle bound is Freiman's dimension lemma in the form
\cite[Theorem~1.1]{uncMR}. For the triangulation used here and in
the planar argument below, see \cite[Lemma~2.2]{uncMR}. To see the count, triangulate the convex
hull with all the points as vertices, subdividing faces containing
further points as needed. In positive dimension start with one
top-dimensional simplex and traverse the others through common facets.
The adjacency graph is connected, as is seen by joining interior
points by a polygonal path avoiding faces of codimension at least two.
Each new vertex contributes at least $d_j$ new edges to the count.
There are at least $\binom{d_j+1}{2}+d_j(m_j-d_j-1)$ edges.
Their midpoints are distinct and disjoint from the vertices.
Doubling vertices and midpoints proves the inequality. For dimension
zero it is immediate.

For \eqref{unc:plane} assume $d_j\ge2$. We use the planar count of
Matolcsi and Ruzsa \cite[Theorem~1.5]{uncMR} as in
\cite[Lemma~2.8]{Xie}, retaining the support of each sum explicitly.
Project linearly onto a plane, preserving distinct points and one
noncollinear triple. Such a map exists since the forbidden coincidences
and the vanishing of the indicated area give finitely many proper
polynomial conditions. Triangulate the projected points as above.
For $s=\lfloor j\log p/(384T_H)\rfloor$ the dilated triangulation gives
at least
\[
 m_j+(2m_j-3)(s-1)+(m_j-2)(s-1)(s-2)/2
       =(m_j-2)s(s+1)/2+s+1
\]
distinct sums. Indeed there are at least $2m_j-3$ edges and $m_j-2$
triangles, since a planar triangulation with $b$ boundary vertices
has $3m_j-3-b$ edges and $2m_j-2-b$ triangles by Euler's formula,
and $b\le m_j$. Positive integral barycentric
weights summing to $s$ give the stated counts on disjoint open edges
and open triangles. Every sum uses at most three vertices.
Choose a representative ratio for each nonzero vertex and use $1$
at the origin. Distinct projected sums give distinct products, and
$192sT_H\le j\log p/2$ allows us to apply \namedref{Lemma}{box15:prod}.
Their count is therefore at most $n$. Now
$m_j-2\ge m_j/3$ and $s\ge j\log p/(768T_H)$ give \eqref{unc:plane}.
Tracking the three vertices here keeps the field-degree bound independent
of $s$.
\end{proof}

\subsection{The layers of rank one}
\begin{lemma}[Rank one]\label{box15:r1}
For every $n>12$ and $p\in\mathcal P_{n,\mathsf B}$,
\begin{equation}\label{unc:rankone}
            \sum_{j:\ d_j=1} N_j\log p\ll qT_H .
\end{equation}
\end{lemma}
\begin{proof}
The assertion is trivial if there are no such layers. Otherwise let
$j_0$ be the first index with $d_{j_0}=1$. By nesting,
\[
 \sum_{j:\,d_j=1}N_j \le \sum_{u\in\mathcal A_{j_0}}v_p(B_n(u)).
\]
The ratios in $\mathcal A_{j_0}$ belong to a common field of degree
at most two.
Indeed two ratios have nonzero powers equal up to sign by rank one.
An irrational ratio has inverse conjugate and no nonzero rational
power, since a rational power would equal its inverse. Distinct
quadratic fields intersect in $\QQ$. This proves the field assertion.

Choose $\lambda$ in the generated group representing a generator
modulo torsion, replacing it by its inverse to have $|\lambda|>1$.
Each ratio is $\pm\lambda^a$ with $a$ a positive integer,
$a h_0\le T_H$, where $h_0=h_{\rm abs}(\lambda)$. At most two
parameters have a given $a$, since $\gamma$ determines the parameter in each box.
To see that $h_0\gg1$ absolutely, observe that for a
nonintegral element a denominator ideal gives at least $(\log 2)/2$,
and an integral element with norm of modulus at least two has the
same bound by its archimedean product. For a real quadratic unit
of modulus $t>1$, the integral trace gives $t+t^{-1}\ge3$
or $t-t^{-1}\ge1$ according to the norm. Thus
$h_0=\frac12\log t\ge\frac12\log((1+\sqrt5)/2)$ in this last case.
A rational unit cannot have modulus greater than one. In particular
the bound on $a$ is uniform in the common field.

The element $\lambda$ is a local unit as a product of integral powers
of local units. Write $r$ for the order of its residue and $m=n/(n,2)$.
Since $\gamma$ has residue order $n$, the residue order of
$\lambda^{2a}=\gamma^2$ is $m$,
so $r=mg$ with $g=(r,2a)$. In particular $g\mid 2a$, and for
$b=2a/g$ one has $b\le 2T_H/(gh_0)$. Since $p\ge n-1>3$ and
$v(\lambda^r-1)\ge1/2>1/(p-1)$, the
binomial argument used in \eqref{unc:nonprim} yields
\[
 v_p(B_n(u))\le v(\gamma^{2n}-1)
  =v(\lambda^r-1)+v_p(b).
\]
Indeed $2an/r=b(n/m)$ and $n/m\in\{1,2\}$ is a unit at $p$.
If $u_0=\lambda^r$ and $p\nmid c$, $c\ge1$, the quotient
$(u_0^c-1)/(u_0-1)$ reduces to $c$. Write $b=p^i b'$ with
$p\nmid b'$. First raise $u_0$ to the power $b'n/m$, preserving
the valuation of its difference from one. Each of the next $i$
successive $p$th powers raises that valuation by one, since the
initial valuation exceeds $1/(p-1)$ and the inequality persists. Because the residue order is $r$, only $\Phi_r$ contributes
to $v(\lambda^r-1)$, by separability and $p\nmid r$.
At a finite place $w$, the integer coefficients and leading coefficient
one give $|\Phi_r(\lambda,1)|_w\le
\max\{1,|\lambda|_w\}^{\ph(r)}$. At each infinite place the
corresponding bound is $(2\max\{1,|\lambda|_w\})^{\ph(r)}$. The product formula in degree at most two now gives
\[
 v(\lambda^r-1)\log p\le2h_{\rm abs}(\Phi_r(\lambda,1))
             \le 2\ph(r)(h_0+\log 2)\ll gq h_0 .
\]
The last step uses $\ph(mg)\le g\ph(m)\le gq$. Summing over the
possible $b$ gives $O(qT_H)$ from this term. The integer $g=r/m$ is fixed throughout this rank-one family,
so each $b$ determines $a$ and occurs at most twice. For the other term use
$R=2T_H/(gh_0)$ and
$\sum_{b\le R}v_p(b)=\sum_{i\ge1}\lfloor R/p^i\rfloor\le R/(p-1)$.
Thus its contribution is $O(R\log p/(p-1))=O(T_H)$.
This proves \eqref{unc:rankone}, including ratios with opposite signs.
\end{proof}

\subsection{Small quotients and a global exceptional set of primes}
Now vary $p$, always using one common place for the ratios at a
given prime. For fixed $n,H,K,\mathsf B$ put
\[
 \mathcal X_n=\{p\in\mathcal P_{n,\mathsf B}:
   \text{some }j\ge1\text{ satisfies }j\log p>384T_H,\ N_j>q^2/n\}.
\]
\begin{lemma}[Exceptional primes]\label{box15:exc}
Uniformly for all sufficiently large $n$,
\begin{equation}\label{unc:exception}
      \#\mathcal X_n\ll H^{1/4}nT_H,\qquad
      nT_H\#\mathcal X_n\ll V_0 T_H .
\end{equation}
Moreover $\mathcal X_n$ is empty if $H\le n^4$.
\end{lemma}
\begin{proof}
Take $p\in\mathcal X_n$ and a level witnessing membership. By
\eqref{unc:dimension} and $m_j\ge1+N_j/2$, we have
$d_j\le4\rho(n)^2$. Choose one representative of each nonzero exponent
vector. There are more than $n/(2\rho(n)^2)$ representatives.
Take the compositum $F$ of the fields generated by the representatives.
For a place $w$ of $F$ over a place $w_0$ of $\QQ$, use the weight
$\lambda_w=[F_w:\QQ_{w_0}]/[F:\QQ]$, where subscripts denote completions.
Map each representative $x$ to $(\lambda_w\log|x|_w)_w$. Only finitely many coordinates
are needed, since the set is finite. In the $\ell^1$ norm a vector
has length twice the absolute height, by the product formula.
Differences have length twice the height of the quotient.
These vectors span a real space of dimension at most $d_j$, since
the map is additive on products and kills torsion. In particular
the possibly large degree of $F$ does not enter the dimension bound.

Put $\lambda_n=(\log n)^{-2}$. If every two representatives have
quotient height greater than $\lambda_n T_H$, the open balls of radius
$\lambda_n T_H$ around their vectors are disjoint in this span, and
are contained in a ball of radius $(2+\lambda_n)T_H$.
Comparison of volumes would give
\[
        n/(2\rho(n)^2)<(1+2/\lambda_n)^{4\rho(n)^2}.
\]
This is impossible for all sufficiently large $n$. Indeed
$\rho(n)\ll\log\log n$ because the factors $(1-1/p)^{-1}$ for $p\le\log n$
have product $O(\log\log n)$ by \eqref{eq:mertens}, and the logarithm
of the remaining product over $p\mid n$ is at most
$2\omega(n)/\log n=O(1)$. The logarithm of the right side is therefore
$O((\log\log n)^3)=o(\log n)$.

Two of the representatives must therefore have quotient height at
most $\lambda_n T_H$. Distinct exponent vectors exclude quotients
$\pm1$, and dividing their two $n$th powers gives the local congruence.
Thus each prime with a failing layer admits a quotient $z$ of degree
at most four, different from $\pm1$, with
\begin{equation}\label{unc:short}
             h_{\rm abs}(z)\le\lambda_n T_H,\qquad v(z^n-1)>0 .
\end{equation}
It is real, so $z^n-1\ne0$. If $H\le n^4$, then
$\lambda_n T_H\le \log(2n^4)/(\log n)^2\to0$,
and $\mathcal X_n$ is empty for large $n$. To justify this and make
the count for larger $H$ explicit, the number of algebraic numbers of
degree at most four and height at most $U$ is $O(\exp(20U))$.
Indeed, for a primitive integral minimal polynomial of degree $d\le4$
with positive leading coefficient $a$, the quantity
$a\prod_i\max(1,|z_i|)$ over the conjugates is
$\exp(dh_{\rm abs}(z))$. This follows by evaluating the coefficient
maximum norm at each finite place using the factorization into linear
factors. The norm of a product is the product of the norms, as seen by reducing
unit-normalized polynomials in the residue field. Primitivity makes the
coefficient norm one there, giving the finite contribution $\log a$
after summing over the conjugates. Expanding the archimedean factors
bounds each coefficient by $16\exp(4U)$. Counting at most five
coefficients and four roots proves the estimate. A nonzero real number
of height zero has all its powers of height zero, and this finiteness
forces it to be $\pm1$. In particular the finite set of nonzero real
numbers of degree at most four and height at most one, excluding
$\pm1$, has heights bounded away from zero. This proves the claim
when $H\le n^4$.

For $H>n^4$ we have $20\lambda_n T_H\le(\log H)/4$ once $n$ is
large. Hence there are $O(H^{1/4})$ possible $z$.
For each one the primes in \eqref{unc:short} have sum of logarithms
at most $4h_{\rm abs}(z^n-1)\le4(nh_{\rm abs}(z)+\log2)\ll nT_H$.
Indeed for each such rational prime some prime of $\QQ(z)$ occurs
in the numerator ideal of $z^n-1$, contributing at least $\log p$
to its logarithmic norm. The norm is at most
$\exp([\QQ(z):\QQ]h_{\rm abs}((z^n-1)^{-1}))$.
Dividing the sum of logarithms by $\log 2$ and summing over $z$ gives
the first estimate in \eqref{unc:exception}. For the second use
$n^2<H^{1/2}$ and $T_H\ll H^{1/4}$, so that
$H^{1/4}n^2T_H^2\ll HT_H\le V_0 T_H$.
The argument only charges the loss to primes supporting a short
quotient, once per prime regardless of how many layers failed.
\end{proof}

\subsection{Summing the estimates}
\begin{lemma}[Tail at one prime]\label{box15:tail}
For all sufficiently large $n$, every $p\in\mathcal P_{n,\mathsf B}$
and every integer $t\ge1$, uniformly in $H,K$ and $t$,
\begin{equation}\label{unc:local}
 \sum_{j\ge t}N_j\log p
  \ll q V_0 p^{-t}\log p+qT_H+{\bf1}_{p\in\mathcal X_n} nT_H .
\end{equation}
\end{lemma}
\begin{proof}
The layers with $j\log p\le384T_H$ give the first two terms
by \eqref{unc:spacing} and the geometric series
$\sum_{j\ge t}p^{-j}=p^{-t}/(1-1/p)\le2p^{-t}$. Rank one costs
$O(qT_H)$ by \eqref{unc:rankone}. For rank at least two in the remaining
range combine \eqref{unc:plane} with the cap $q^2/n$ when
$p\notin\mathcal X_n$, or the bound $O(n)$ from \eqref{unc:plane}
otherwise. More precisely, take $B=q^2/n$ off $\mathcal X_n$ and $B=n$
on $\mathcal X_n$. Write $f_B(y)=\min\{B,nT_H^2/y^2\}$ for $y>0$
and $f_B(0)=B$. All remaining layers satisfy $N_j\ll f_B(j\log p)$.
Since $f_B$ is nonincreasing, extending the sum over these indices
to all positive integers gives
\[
 \sum_{\substack{j\ge t,\ j\log p>384T_H\\d_j\ge2}}N_j\log p
 \ll \sum_{j\ge1} f_B(j\log p)\log p
 \le \sum_{j\ge1}\int_{(j-1)\log p}^{j\log p}f_B(y)\,dy .
\]
This estimate does not require the ranks to be constant across the
layers.
For $B>0$, splitting at $y=T_H\sqrt{n/B}$ gives
\[
 \int_0^\infty \min\{B,nT_H^2/y^2\}\,dy=2T_H\sqrt{nB}.
\]
The choices $B=q^2/n$ and $B=n$ give exactly the two costs in
\eqref{unc:local}.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{unc:boxes}]
It suffices to take $n$ larger than the absolute constants above.
For $3\le n$ below any fixed absolute threshold, we have $q=O(1)$.
Then $\#\mathsf B\le2V_0\ll V_0/q$ and
$\sum_u W_n(u,X)\le2V_0q(T_H+\log2)\ll V_0T_H$.
For the remaining $n$, put $Y=q^2 T_H/1000$.
For $n$ large, $Y\ge n^{3/2}$ by \eqref{eq:basic}.
Abbreviate $\mathcal P_{n,\mathsf B}$ to $\mathcal P$.
For $y\ge Y$, \eqref{eq:bt} yields
\[
        \vartheta_{\mathcal P}(y):=
         \sum_{\substack{p\le y\\p\in\mathcal P}}\log p
             \le 12y/q
\]
since $\log y/\log(y/n)\le3$.
For every parameter put
\[
 R_n(u,X)=\sum_{\substack{p\le X\\p\nmid n}}(v_p(B_n(u))-1)_+\log p
   +\sum_{\substack{Y<p\le X\\p\nmid n,\ p\mid B_n(u)}}\log p .
\]
Then
\begin{equation}\label{unc:resid}
           \sum_{u\in\mathsf B}R_n(u,X)\ll V_0 T_H+ qT_H\Pi_n(X).
\end{equation}
Indeed, exchanging the two finite sums for the excess in the
definition of $R_n$ yields
\[
 \sum_{\substack{p\in\mathcal P\\p\le X}}\log p\sum_{j\ge2}N_j(n,p)
 \ll qV_0\frac{\log n}{n^2}+qT_H\Pi_n(X)+nT_H\#\mathcal X_n
\]
by \eqref{unc:local} at $t=2$, where $N_j(n,p)=\#\mathcal A_j(n,p)$.
Here $kn-1\ge kn/2$ and $kn+1\le 2kn$ give
\[
 \sum_{p\in\mathcal P}\frac{\log p}{p^2}
 \le \frac8{n^2}\sum_{k\ge1}\frac{\log(2n)+\log k}{k^2}
 \ll\frac{\log n}{n^2}.
\]
For the second sum in $R_n$ use $N_1\le\sum_{j\ge1}N_j$ and
\eqref{unc:local} at $t=1$. This counts some factors twice in the
upper bound, which is permissible by nonnegativity.
When $p>2V_0$ one has $V_0(\log p)/p\ll T_H$ by monotonicity.
For $Y<p\le2V_0$ partial summation of $\vartheta_{\mathcal P}$
gives $\sum (\log p)/p\ll(1+\log(2V_0/Y))/q\ll T_H/q$
if the interval is nonempty. Indeed for $Z>Y$ the partial sum over
$Y<p\le Z$ in $\mathcal P$ is at most
$\vartheta_{\mathcal P}(Z)/Z+
\int_Y^Z\vartheta_{\mathcal P}(y)y^{-2}\,dy$.
In particular, the two geometric contributions are bounded by
\[
 qV_0\frac{\log n}{n^2}
  +qV_0\sum_{\substack{Y<p\le X\\p\in\mathcal P}}\frac{\log p}p
 \ll V_0T_H+qT_H\Pi_n(X).
\] The remaining
terms sum to $O(qT_H\Pi_n(X)+V_0T_H)$ by \eqref{unc:exception}, proving
\eqref{unc:resid}.

If $D_{\max}(u)>H/2$, then $h\ge T_H/10$. Indeed for $T_H\ge4$ the bounds
in either box imply $h\ge\frac12\log(H/2)-\log2=T_H/2-2\log2\ge T_H/10$.
For $T_H\le4$ use $h\ge\log((1+\sqrt5)/2)>2/5$ from \eqref{eq:gap}.
Since $\tau(n)/q\ll(1+\log n)/\sqrt n$ by \eqref{eq:basic},
\eqref{eq:size} gives $\log B_n(u)\ge(q-2\tau(n))h\ge qT_H/12$
for sufficiently large $n$. If also $P(B_n(u))\le X$, the part omitted
from $R_n$ is at most $\log n+12Y/q$ by \eqref{unc:nonprim} and
the first-layer estimate, since the missing contribution from each
prime $p\le Y$ with $p\nmid n$ is at most one copy of $\log p$.
Consequently $R_n(u,X)\ge qT_H/20$
for large $n$, giving \eqref{unc:count}.

For the full mass use \eqref{unc:local} with $t=1$ at all primes
of $\mathcal P$ up to $X$. The exceptional term sums to $O(V_0T_H)$
by \eqref{unc:exception} and the $qT_H$ term to $O(qT_H\Pi_n(X))$.
It remains to bound $qV_0\sum_{p\in\mathcal P,\,p\le X}(\log p)/p$.
The terms with $p>2V_0$ are handled as before. Below $2V_0$,
the reciprocal sum for $p\ge n^2$ is $O(T_H/q)$ by partial
summation starting at $n^2$. Indeed \eqref{eq:bt} gives
$\vartheta_{\mathcal P}(y)\le 8y/q$ directly for $y\ge n^2$
because $\log(y/n)\ge(\log y)/2$. This also covers $n^2<Y$.
Below $n^2$ use
\[
 \sum_{\substack{p\le n^2\\p\in\mathcal P}}\frac{\log p}p
       \ll\frac{\log n}{n}\sum_{1\le k\le n+1}\frac1k
       \ll\frac{(\log n)^2}{n}.
\]
Adding \eqref{unc:nonprim} for each parameter proves \eqref{unc:mean}.
\end{proof}

\begin{corollary}[A range without the volume term]\label{unc:novol}
If $V_0\le q^2T_H$, the right side of \eqref{unc:count} can be
replaced by $O(\Pi_n(X))$ uniformly for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Since $H\le V_0\le n^2\log(2H)$, monotonicity of $H/\log(2H)$
for $H\ge2$ gives $H\le n^4$ for large $n$. Thus $\mathcal X_n$ is
empty. Use $Y=q^2T_H/1000$ as before. For $p\in\mathcal P_{n,\mathsf B}$ with
$p\le Y$ retain only layers $j\ge3$. Since $p\ge n-1$ and
$V_0\le n^2T_H$, monotonicity gives
\[
    V_0(\log p)/p^3\ll T_H(\log n)/n\ll T_H .
\]
Keeping both of the first two layers here in the discarded mass is
important. At $p$ near $n$, the corresponding estimate with $p^2$
in the denominator would lose a logarithm. For $p>Y$ retain every
layer. The geometric term in \eqref{unc:local} at these primes
is $qV_0(\log p)/p$, so it suffices to bound $V_0(\log p)/p$
by a constant multiple of $T_H$. When $H<\sqrt n$, $V_0<n$ and $Y\ge n^{3/2}$ yield
$V_0(\log p)/p\ll1$. Otherwise $V_0\le1000Y$ and
$\log Y\le 2\log n+\log T_H\ll T_H$, so $V_0(\log p)/p\ll T_H$ again.
By \eqref{unc:local} the total retained weight summed over the box
up to $X$ is $O(qT_H\Pi_n(X))$. For an individual parameter counted
in \eqref{unc:count}, the discarded mass is at most
$\log n+24Y/q$ including the primes dividing $n$. The retained mass
is at least $qT_H/12-\log n-24qT_H/1000\ge qT_H/20$ for large $n$.
Division proves the claim.
\end{proof}

For $H=2A$, $K=2B$ and $A$ sufficiently large,
$q\ge4\sqrt{AB/\log A}$ implies $HK\le q^2T_H$. Thus the same
improvement of the coefficient of $\Pi_n$ applies throughout
the range of \cite[Theorem~4.1, (12)]{Xie}.

\begin{proof}[Proof of \namedref{Corollary}{unc:large}]
For all but $O(\sqrt H K)$ parameters one has $D_{\max}(u)>\sqrt H$,
giving $h\gg T_H$ and $\log B_n(u)\gg qT_H$ for large $H,n$.

If $q/n\ge H^{-1/2}$, then $X/n\ge\sqrt H$, so
$\Pi_n(X)\ll V_0g(H)/\log H$ by \eqref{eq:bt}.
Otherwise counting the integers $kn\pm1$ gives
$\Pi_n(X)\ll 1+V_0 g(H)/\sqrt H$.
Both estimates are $o(V_0)$. Divide \eqref{unc:mean} by $V_0 qT_H$.
The result tends to zero, since $(\log n)^2/q\to0$.
Write $\eta$ for the resulting normalized sum. If $\eta>0$, at most
$\sqrt\eta V_0$ parameters can have $W_n(u,X)>\sqrt\eta qT_H$ by
Markov's inequality. For $\eta=0$ every weight vanishes.
Thus outside $o(V_0)$ parameters the mass up to $X$ is $o(\log B_n(u))$.
By \eqref{unc:nonprim} and \namedref{Lemma}{lem:order}, the mass
above $X$ coming from primes of order different from $n$ is at most
$\log n=o(qT_H)$. The remaining mass is positive for large $H,n$.
Finally $H^2 q g(H)/q^2\ge g(H)$ for $H\ge\sqrt n$,
so one may take $g(H)=\sqrt{\log H}$ for the assertion in probability.
\end{proof}
The exceptions in \namedref{Corollary}{unc:large} may vary with $n$.
At a smaller cutoff we can choose one exceptional set for a whole
interval of indices.

\subsection{A simultaneous Stewart bound}
\begin{corollary}\label{unc:simul}
Let $H\to\infty$, $1\le K\le H$ and $3\le L=o(\sqrt{HK})$.
Outside $o(HK)$ parameters of either box, the following two assertions
hold simultaneously for every integer $3\le n\le L$.
First, with $q=\ph(n)$ and $Z_n=q^2T_H$, one has
\begin{equation}\label{unc:excess}
 E_n^{\mathrm{box}}(u):=\sum_{p\le Z_n}\big(v_p(B_n(u))-1\big)_+\log p
                  =o(\log B_n(u)).
\end{equation}
Second, there is a prime $p\mid B_n(u)$ of order $o_p=n$ with
\begin{equation}\label{unc:sim-bound}
 p\ge (c_{\mathsf B}-o(1))\ph(n)^2 h,\qquad
          c_{\mathsf R}=\tfrac5{16},\quad c_{\mathsf L}=\tfrac5{32} .
\end{equation}
The errors are uniform in this interval of indices.
\end{corollary}
For a parameter $u$ this box excess is related to the primitive
excess of \eqref{eq:r17-mass-identity} by the exact identity
\[
 E_n^{\mathrm{box}}(u)
 =\mathcal E_n(Z_n)
  +\sum_{\substack{p\mid n\\p\le Z_n}}(v_p(B_n(u))-1)_+\log p .
\]
Here $\mathcal E_n$ is evaluated at the Lehmer pair represented by $u$.

\begin{proof}
Take an absolute $n_0>12$ large enough for \eqref{unc:local}
and the argument leading to \eqref{unc:exception}. For $n\ge n_0$
the primes dividing $n$ make no contribution to $E_n^{\mathrm{box}}(u)$ by the proof of
\eqref{unc:nonprim}. Apply \eqref{unc:local} with $t=2$ and sum over
$p\le Z_n$ as in \eqref{unc:resid}, keeping the geometric sum and
exceptional set separate. After division by $qT_H$ this gives
\[
 \sum_{u\in\mathsf B}\frac{E_n^{\mathrm{box}}(u)}{qT_H}
  \ll \frac{V_0\log n}{n^2T_H}
      +\Pi_n(Z_n)+\frac{n}{q}\#\mathcal X_n .
\]
The first terms sum to $O(V_0/T_H)$. The third terms vanish for
$n\ge H^{1/4}$, and otherwise sum by \eqref{unc:exception}
and \eqref{eq:basic} to at most
\[
  O\left(H^{1/4}T_H\sum_{n<H^{1/4}} n\log(2n)\right)
     =O(H^{3/4}T_H^2)=o(V_0).
\]
For the middle terms use \eqref{eq:bt} and $q^2\ge n^{3/2}$ for
$n\ge n_0$, enlarging $n_0$ if needed. Thus
$\Pi_n(Z_n)\ll nT_H/\log n$. The sum for $n\le H^{1/4}$ is
$O(H^{1/2}T_H)$, and for $H^{1/4}<n\le L$ it is $O(L^2)$.
Both are $o(V_0)$. In particular
\begin{equation}\label{unc:total}
       \sum_{u\in\mathsf B}\sum_{n_0\le n\le L}
                 \frac{E_n^{\mathrm{box}}(u)}{\ph(n)T_H}=o(V_0).
\end{equation}

For each fixed $n>2$ we prove the stronger estimate
\begin{equation}\label{unc:fixed-index}
              \sum_{u\in\mathsf B}W_n(u,Z_n)=o_n(V_0T_H).
\end{equation}
For $p\nmid n$ use \eqref{unc:spacing}.
At each of the finitely many $p\mid n$ the polynomial $f=\Phi_n(Z,1)$
or $F_n(Z)$ is separable over $\QQ$. Its number of roots modulo $p^j$
is $O_n(1)$ uniformly in $j$. Indeed there are integral polynomials
$A,B$ with $Af+Bf'=c$ for a nonzero integer $c$. Put $e=v_p(c)$.
For $j>2e+1$, a root $x$ has $v_p(f'(x))\le e$. Two roots $x,y$
in the same class modulo $p^{e+1}$ then agree modulo $p^{j-e}$,
since the divided difference is congruent to $f'(x)$ modulo $p^{e+1}$.
Each of the $p^{e+1}$ initial classes therefore contains at
most $p^e$ roots modulo $p^j$. This gives at most $p^{2e+1}$
roots at every level, the bound being trivial for $j\le2e+1$. The denominators
$b$ or $Q$ are units at primes dividing the value. The cross-difference
spacing argument only uses divisibility of the determinant, so it
still works if the numerator is divisible by $p$.
Thus $N_j\ll_n 1+V_0/p^j$ for all primes. There are at most
$O_n(T_H/\log p)$ nonempty levels by $\log B_n\le q(h+\log 2)$.
Consequently the left side of \eqref{unc:fixed-index} is
\[
       \ll_n V_0\sum_{p\le Z_n}\frac{\log p}{p}+T_H Z_n
           \ll_n V_0\log(2T_H)+T_H^2=o(V_0T_H)
\]
by \eqref{eq:mertens}.

Choose an integer $J=J(H)\to\infty$, $J\le T_H$, sufficiently
slowly that
\[
       \sum_{u\in\mathsf B}\sum_{3\le n\le J}
                   \frac{W_n(u,Z_n)}{\ph(n)T_H}=o(V_0).
\]
This is possible uniformly in $K$ by \eqref{unc:fixed-index}.
For each fixed upper limit $j$ choose a threshold $H_j$ beyond which
the left side with $J=j$ is at most $V_0/j$, requiring also $H_j\ge e^j$
and $H_{j+1}>H_j$. Take $J$ maximal with $H_J\le H$.
Add this sum to \eqref{unc:total}, and let $\eta_H$ be their sum
divided by $V_0$. At most $\sqrt{\eta_H}V_0$ parameters have an
individual sum exceeding $\sqrt{\eta_H}$, with the zero case immediate.
Since the summands are nonnegative, outside $o(V_0)$ parameters both
$W_n(u,Z_n)/(qT_H)$ for $3\le n\le J$ and $E_n^{\mathrm{box}}(u)/(qT_H)$ for
$n_0\le n\le L$ are uniformly $o(1)$. We may also assume
$D_{\max}(u)>\sqrt H$, so $h\gg T_H$.

For $n>2$ and every primitive $n$th root $\xi$,
$|1-\xi\beta/\alpha|\ge|\operatorname{Im}\xi|\ge 1/n$,
since $|1-t\xi|^2=(t-\Re\xi)^2+(\operatorname{Im}\xi)^2$ for real $t$.
The angle from the real axis is at least $\pi/n$ and
$\sin(\pi/n)\ge2/n$. Hence
$\log B_n\ge q(h-\log n)\gg qT_H$ for $3\le n\le J$, since
$\log J\le\log T_H=o(T_H)$.
In this range the bound on $W_n$ forces a prime above $Z_n$,
necessarily of order $n$ since $Z_n\ge T_H\ge n$. This prime
also satisfies \eqref{unc:sim-bound} since $T_H\ge h$. Furthermore
$E_n^{\mathrm{box}}(u)\le W_n(u,Z_n)$ for these indices.
For $n>J$, the relative error in \eqref{eq:size} is at most
$2\tau(n)/q\le8(1+\log n)/\sqrt n$ by \eqref{eq:basic}. The
supremum of this expression over $n>J$ tends to zero. Consequently
$\log B_n=(1+o(1))qh$ uniformly. This proves \eqref{unc:excess}
over the whole interval.

Finally fix $0<\epsilon<c_{\mathsf B}$ and put
$x=(c_{\mathsf B}-\epsilon)q^2 h\le Z_n$. If $n>J$ and no prime
of order $n$ exceeds $x$, then by \eqref{unc:nonprim}
\[
       (1+o(1))qh\le\log n+E_n^{\mathrm{box}}(u)+
             \sum_{\substack{p\le x\\p\in\mathcal P}}\log p ,
\]
where $\mathcal P=\mathcal P_{n,\mathsf B}$.
The progression estimate \eqref{eq:progress} counts all primes in
these classes, so it applies to the last sum without a simplicity
assumption. Use $\theta=c_{\mathsf B}-\epsilon$, $m=n$ and
$\lambda=1$ in $\mathsf R$, $\lambda=2$ in $\mathsf L$.
Here $x\to\infty$ uniformly because $h\gg T_H$. The resulting upper bound is
$(c_{\mathsf B}^{-1}+o(1))x/q$. Since
$\log n+E_n^{\mathrm{box}}(u)=o(qh)$, division by $qh$ would give
$1\le1-\epsilon/c_{\mathsf B}+o(1)$, impossible for large $H$. The exceptional set was chosen independently of
$\epsilon$, giving \eqref{unc:sim-bound}.
\end{proof}

The coefficients in \eqref{unc:sim-bound} match the uniform lower
bounds of \namedref{Theorem}{th:main} in the respective families.
The quantifiers and multiplicities differ. This corollary averages
over growing boxes, and the prime it supplies could occur to high
power above $Z_n$. Its conclusions concern unrestricted multiplicity
and permit an exceptional set of parameters that can contain any
prescribed fixed pair for every $H$.

\subsection{A simultaneous range beyond the square root of the box volume}
We obtain a longer interval by counting a prime only once across
several different orders when the valuation is large. Define
\[
 b_*=\frac1{\log2},\qquad
 \delta_*=1-b_*+b_*\log b_*
   =1-\frac{1+\log\log2}{\log2}=0.08607\ldots .
\]
The number $\delta_*$ is positive since $1-x+x\log x$ is increasing
for $x>1$ and vanishes at one. The logarithm series in
Section~\ref{sec:uncond} at $J=16$ gives $0.69314718<\log2<0.69314719$.
Applying the same bounds at these endpoints for the second logarithm
gives $0.08607<\delta_*<0.08608$.

\begin{theorem}[A longer simultaneous interval]\label{box12:main}
Let $H\to\infty$, $1\le K\le H$, $V_0=HK$, $T_H=\log(2H)$ and
\[
        3\le L=o\!\left(\sqrt{V_0}\,T_H^{\delta_*/2}(\log T_H)^{3/4}\right).
\]
Put $a_{\mathsf R}=1$ and $a_{\mathsf L}=3$.
Outside $o(V_0)$ parameters of either box, simultaneously for every
$3\le n\le L$, writing $q=\ph(n)$, one has
\begin{equation}\label{box12:excess}
 \sum_{p\le q^2T_H}(v_p(B_n(u))-a_{\mathsf B})_+\log p
                         =o(\log B_n(u)).
\end{equation}
There is a prime divisor of $B_n(u)$ of order $n$ with
\begin{equation}\label{box12:lower}
        p\ge\bigl(c_{\mathsf B}/a_{\mathsf B}-o(1)\bigr)q^2h ,
\end{equation}
where $c_{\mathsf B}$ is as in \eqref{unc:sim-bound}.
Thus the coefficients for this longer interval are $5/16$ and $5/96$,
respectively. In particular one can take $L=\sqrt{HK}(\log H)^{0.04}$
since $\delta_*/2>0.04$. For every $L_{\rm short}=o(\sqrt{HK})$ the coefficient $5/32$ for
$\mathsf L$ remains available up to $\min(L,L_{\rm short})$, by taking the
union of the two exceptional sets.
\end{theorem}

\subsubsection{Distinct primes across a block of orders}
\begin{lemma}[Primes with a shifted divisor]\label{box15:ford}
For $D$ sufficiently large and $D^2\le U\le D^2(\log D)^2$, let
$\mathcal S(D,U)$ consist of primes $p\le U$ for which
$p-\sigma=nt$ for some integers $D<n\le2D$, $t\ge1$ and some
$\sigma\in\{1,-1\}$. Counting each prime once, we have
\begin{equation}\label{box12:shift}
                  \#\mathcal S(D,U)\ll \frac{U}{(\log D)^{1+\delta_*}(\log\log D)^{3/2}}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal H(x,y,z)$ be the number of positive integers
up to $x$ having a divisor in $(y,z]$, and $\mathcal H(x,y,z;P_\lambda)$
the count restricted to integers of the form $p+\lambda$ with $p$ prime.
These counting functions are local notation unrelated to the heights.
For either sign apply Ford \cite[Theorem~6, p.~378]{boxFord} with
$x=U+1$, $y=D$, $z=2D$ and $\lambda=-\sigma$. The hypotheses
$y\le\sqrt x$, $z\le x$ and $z\ge y+(\log y)^{2/3}$ hold for
large $D$. Thus
\[
 \mathcal H(x,D,2D;P_{-\sigma})\ll \mathcal H(x,D,2D)/\log x
 \ll \frac{x}{(\log D)^{1+\delta_*}(\log\log D)^{3/2}},
\]
where the second bound is Ford's divisor estimate
\cite[Corollary~2, p.~372]{boxFord} at $z=2y$. Its logarithms are
taken at $\min(y,x/y)+3=D+3$ because $x\ge D^2$. Thus they are
asymptotic to $\log D$ and $\log\log D$, respectively, and
$\log x\asymp\log D$ in the stated range.
Since $p-\sigma\le U+1$, adding the two signs proves \eqref{box12:shift}.
\end{proof}

\begin{remark}[An elementary version]
The simultaneous estimate needs Ford's theorem only for the factor
$(\log T_H)^{3/4}$ in the range for $L$. We include the deduction of
the weaker bound $O(U(\log D)^{-1-\delta_*})$ from our sieve, explaining
the exponent. Fix the sign, write $b=b_*$, $w=b/2$ and $R=\log D$.
Recall $F(m)=\sum_{\ell\mid m}\min\{2,v_\ell(m)\}$ from
Section~\ref{sec:uncond}, with $\ell$ running over primes.
On the part where
$F(p-\sigma)\ge b\log R$, \namedref{Lemma}{lem:moment} with $b$ in
place of $z$ gives
\[
 b^{-b\log R}\sum_{p\le U} b^{F(p-\sigma)}
 \ll U R^{b-2-b\log b}=UR^{-1-\delta_*}.
\]
Indeed that proof uses only $1<z<8/5$, and $1<b<3/2$ by
$2/3<\log 2<1$. On the complementary part
$\omega(n)+\omega(t)\le F(nt)<b\log R$, because a prime in
both factors contributes two to $F$. For each admissible representation
$w^{\omega(n)+\omega(t)-b\log R}\ge1$ since $w<1$. Every prime in
this part has at least one representation, so its count
is bounded above by
\[
 w^{-b\log R}
 \sum_{D<n\le2D}w^{\omega(n)}
   \sum_{\substack{t\le (U+1)/D\\nt+\sigma\ \mathrm{prime}}}
                              w^{\omega(t)}.
\]
The proof of \eqref{eq:weighted} applies to any fixed $0<w<1$.
Indeed, prohibiting the zero class with probability $1-w$ gives the
upper bound by the same expectation. The local factors at odd
primes $\ell$ are $1-(2-w)/\ell$ if $\ell\nmid n$ and
$1-(1-w)/\ell$ otherwise. The product over $\ell\mid n$ of the ratios
of the latter factors to the former is $O(\rho(n))$, since each ratio
is $(1-1/\ell)^{-1}(1+O(1/\ell^2))$.
Here $n>((U+1)/D)^{1/100}+1$ and $\log((U+1)/D)\asymp R$, so
the inner sum is $\ll \rho(n)(U/D)R^{w-2}$. We also have
\[
     \sum_{D<n\le2D}\rho(n)w^{\omega(n)}\ll D R^{w-1}.
\]
To prove this last bound, expand $\rho(n)=\sum_{d\mid n}\mu^2(d)/\ph(d)$
and write $n=dm$. Then $w^{\omega(dm)}\le w^{\omega(m)}$.
For $d\le\sqrt D$ use
$\sum_{m\le x} w^{\omega(m)}\ll x(\log x)^{w-1}$ for $x\ge3$,
obtained by forbidding zero at odd primes up to $x^{1/100}$
independently with probability $1-w$ in \namedref{Lemma}{lem:sel},
as in the proof of \namedref{Lemma}{lem:omega-tail}.
Sum using $\sum_d 1/(d\ph(d))<\infty$ from \eqref{eq:rho}.
For $d>\sqrt D$ the trivial bound on $m$ gives a contribution
$\ll D\sum_{d>\sqrt D}\rho(d)/d^2\ll\sqrt D$.
The complementary part is consequently
$\ll U R^{2w-3-b\log w}=U R^{-1-\delta_*}$, as
$2w=b$ and $b\log2=1$. Adding the two signs proves the weaker estimate.
Using this estimate in place of \eqref{box12:shift} below proves the
same conclusions for $L=o(\sqrt{V_0}\,T_H^{\delta_*/2})$, with
$(\log T_H)^{3/2}$ removed throughout the choice of $A$ and the final
estimate for the deepest layers.
\end{remark}

\subsubsection{A single set of regular parameters}
Choose a real number $A=A(H,K,L)\to\infty$ so slowly that $A\le\log T_H$ and
\begin{equation}\label{box12:slow}
              A^2 L^2=o(V_0 T_H^{\delta_*}(\log T_H)^{3/2}).
\end{equation}
For example take the minimum of $\log T_H$ and
$(V_0T_H^{\delta_*}(\log T_H)^{3/2}/L^2)^{1/4}$. For a positive integer
$a$ put $r(a)=\max\{j\in\ZZ_{\ge1}:j^2\mid a\}$.

Call a parameter \emph{regular} if it satisfies the following conditions.
In the rational box both coordinates have every prime exponent at
most $A$. In the Lehmer box $|Q|$ has this property and, with
$D_0=S-4Q$, we require
\[
 S,D_0\ge H/T_H,\quad
 r(S),r(D_0)\le T_H,\quad
 \tau(S),\tau(D_0)\le T_H^3.
\]

\begin{lemma}[Regular parameters]\label{box15:regular}
In either box, all but $o(V_0)$ parameters are regular. In the
Lehmer box, each regular ratio generates a real quadratic field,
and each such field accounts for $O(T_H^{12})$ regular parameters.
In either box, any subset of regular parameters whose ratios generate
a group of rank at most two modulo torsion has size $O(A^2)$.
\end{lemma}
\begin{proof}
The restriction on prime exponents excludes at most
$O(V_0\sum_{m\ge2}m^{-\lfloor A\rfloor-1})=o(V_0)$ parameters by
counting multiples in each coordinate separately. The convergence
follows, for example, by domination by $\sum_{m\ge2}m^{-2}$
once $A\ge1$ and termwise convergence to zero.
For fixed $Q$ each of $S,D_0$ runs injectively through integers up
to $5H$. The number of these integers with $r(a)>T_H$ is at most
$\sum_{j>T_H}5H/j^2\ll H/T_H$. Also
$\sum_{a\le5H}\tau(a)\ll HT_H$ by counting multiples.
Thus $O(H/T_H^2)$ integers have divisor count greater than $T_H^3$,
and $O(H/T_H)$ fail the lower size restriction. Multiplying by at most
$2K$ choices of $Q$ proves that the additional exclusions total $o(V_0)$.
Write $SD_0=ds^2$ with $d$ squarefree. Since $(S,D_0)\mid4$,
the squarefree parts of $S,D_0$ have common divisor at most four.
Writing $S=r(S)^2a_1$ and $D_0=r(D_0)^2a_2$ gives
$s=r(S)r(D_0)(a_1,a_2)\le4T_H^2$. It follows that
$d\ge H^2/(16T_H^6)>1$ for large $H$.
The polynomial in \eqref{eq:quadratic} has discriminant
$SD_0/Q^2=d(s/Q)^2$. Since $d>1$ is squarefree, the polynomial is
irreducible over $\QQ$ and $\QQ(\gamma)=\QQ(\sqrt d)$.
For each given $d$ there are $O(T_H^{12})$
retained parameters in this field. In fact $\tau(d)\le
\tau(S)\tau(D_0)\le T_H^6$, and for each $s\le4T_H^2$ there are at
most $\tau(d)\tau(s^2)\le 16T_H^{10}$ possible factorizations
$SD_0=ds^2$, using $\tau(s^2)\le s^2\le16T_H^4$. Each determines
$Q=(S-D_0)/4$. Distinct squarefree $d>1$ give distinct fields,
since two equal quadratic fields have the same rational square class
of radicands.

It remains to bound the size of a subset of rank at most two.
For rationals use the vectors of ordinary finite valuations. The
vector uniquely specifies a positive rational, and all its coordinates
are integers of modulus at most $A$. On the span of these vectors,
of dimension at most two, one may select at most two coordinates
giving an injective projection, by choosing independent columns of
a matrix of basis vectors. Hence there are at most
$(2\lfloor A\rfloor+1)^2$ possible vectors. This proves the claim
for rationals.

For the Lehmer box, ratios from different quadratic fields belong
to distinct character spaces in the multiplicative group of the
compositum tensored with $\QQ$. More explicitly, let $F'$ be the
compositum of the fields of the subset, $G=\operatorname{Gal}(F'/\QQ)$,
and work additively in $(F')^\times\otimes_{\ZZ}\QQ$.
A ratio from the field with character $\chi$ maps to a vector on which
$g\in G$ acts by $\chi(g)$, with $\chi(g)=1$ when $g$ fixes the
field pointwise and $\chi(g)=-1$ otherwise. Indeed conjugation in the corresponding
quadratic field inverts the ratio, and the characters of the
multiquadratic Galois group belonging to distinct fields are distinct.
The projections $|G|^{-1}\sum_{g\in G}\chi(g)g$ for this group $G$
and its quadratic characters $\chi$ separate these spaces by character
orthogonality. Applying such a projection to any linear relation
selects exactly the terms from the corresponding field. Each ratio
has infinite order, so its image in the tensor product is nonzero. Thus rank at most
two allows at most two fields. In each such field take vectors
of the integral valuations $\operatorname{ord}_{\mathfrak l}$ at
its finite primes $\mathfrak l$ over rational primes $\ell$.
If $\operatorname{ord}_{\mathfrak l}(\gamma)\ne0$, the valuations
of $\gamma$ and $\gamma^{-1}$ differ, so
\[
 |\operatorname{ord}_{\mathfrak l}(\gamma)|
   =-\operatorname{ord}_{\mathfrak l}(S/Q-2)
   \le\operatorname{ord}_{\mathfrak l}(Q)\le2v_\ell(Q)\le2A .
\]
The penultimate inequality uses the ramification index at most two. The projection argument gives $O(A^2)$
vectors per field. Ratios with the same vector differ by a unit.
For a real quadratic unit $z\ne\pm1$ of norm one the discriminant
of its integral polynomial is
$(z-z^{-1})^2=dv^2$ for some nonzero integer $v$.
Indeed $z-z^{-1}$ is a rational multiple of $\sqrt d$ whose
square is an integer. Squarefreeness forces that multiple to be
integral. Since $z$ and $z^{-1}$ have the same sign,
$\max(|z|,|z|^{-1})\ge|z-z^{-1}|\ge\sqrt d$. Thus
$|\log |z||\ge(\log d)/2$ in either embedding.
All ratios here have norm one, and their logarithms of absolute
values in the chosen embedding lie in $(0,2T_H]$ by the height bound.
Since $\log d\gg T_H$, each valuation vector has boundedly many
representatives, allowing also the two possible signs.
\end{proof}

\subsubsection{The first retained layer at a large prime}
Consider a block $D<n\le 2D$ with
\begin{equation}\label{box12:range}
        \sqrt{V_0}/(2T_H)\le D\le L .
\end{equation}
In particular $\log D\asymp T_H$ uniformly, since $H\le V_0\le H^2$
and eventually $L\le\sqrt{V_0}\,T_H$. From now on restrict
$\mathcal A_j,N_j,d_j$ to regular parameters. From this point $G_j$ is generated by the ratios of the restricted
set, and rank means the rank of this group modulo torsion. The proofs of
\eqref{unc:dimension} and \eqref{unc:plane} apply to any subset.
An upper bound for a sum of nonnegative weights over the whole box
also holds on this restriction.

\begin{lemma}[First retained layer]\label{box15:first}
Uniformly under \eqref{box12:range} for $D<n\le2D$ and
$p\in\mathcal P_{n,\mathsf B}$ with $p>100V_0$,
\begin{equation}\label{box12:first}
                  N_{a_{\mathsf B}+1}\ll D\log T_H/T_H.
\end{equation}
\end{lemma}
\begin{proof}
For $\mathsf R$ the products of two ratios from $\mathcal A_2$,
allowing the factor $1$, are distinct modulo $p$ whenever they
are distinct as rational numbers. Indeed agreement modulo $p$
forces agreement modulo $p^2$ by the unit cofactor argument before
\eqref{unc:height}. The cross difference for such products
has modulus at most $H^2K^2<p^2$. Therefore the dimension estimate
\eqref{unc:dimension} applies to $\mathcal A_2$ already at this
layer. If $N_2\le\sqrt D$ the claim follows. Otherwise the
finite valuation projection argument in dimension $d_2$ gives
$\sqrt D<N_2\le(2A+1)^{d_2}$. Hence
$d_2\ge\log D/(2\log(2A+1))\gg T_H/\log T_H$ since $A\le\log T_H$.
Now \eqref{unc:dimension} gives
$N_2\le 4n/(d_2+1)\ll D\log T_H/T_H$.

For $\mathsf L$ select one parameter from $\mathcal A_4$ for
each distinct quadratic field represented. At the fixed place
over $p$ the reductions are in the group of $n$th roots of unity.
Fix a generator and represent the reductions by exponents in
$\{1,\ldots,n\}$. These exponents are distinct. Indeed equal
reductions give equal traces modulo $p$ and then equal fractions
$S/Q$ since their cross difference is at most $2V_0<p$.
The exponents here are ordinary integers. It suffices to exclude
three-term progressions among them as integers, since each such
progression also gives the corresponding relation modulo $n$.

Suppose three distinct exponents formed an arithmetic progression
with the first named exponent as midpoint. Denote their ratios
by $x,y,z$ in that order and put
$X=x+x^{-1}$, $Y=y+y^{-1}$, $Z=z+z^{-1}$.
From $x^2\equiv yz$ modulo the chosen prime we get
$v(x^2-yz)\ge4$ as both $n$th powers agree with $1$ to depth four.
Writing $\operatorname{tr}(w)=w+w^{-1}$ for a unit, we have
$\operatorname{tr}(w_1)-\operatorname{tr}(w_2)=
(w_1-w_2)(1-(w_1w_2)^{-1})$, so the congruence survives passage
to traces. In particular $\operatorname{tr}(x^2)=X^2-2$ is congruent
to $\operatorname{tr}(yz)$ to depth at least four.
Writing $u_1=\operatorname{tr}(yz)$ and $u_2=\operatorname{tr}(y/z)$
gives
\[
 u_1+u_2=(y+y^{-1})(z+z^{-1})=YZ,\qquad
 u_1u_2=y^2+y^{-2}+z^2+z^{-2}=Y^2+Z^2-4 .
\]
Thus $(X^2-2-u_1)(X^2-2-u_2)$ has valuation at least four, since
the first factor has valuation at least four and the second is
integral at the chosen prime. Expanding the product shows that
\[
        (X^2-2)^2-YZ(X^2-2)+Y^2+Z^2-4
          = X^4-(4+YZ)X^2+(Y+Z)^2
\]
vanishes modulo $p^4$ as a rational number. Write the traces as
$(S_i-2Q_i)/Q_i$ for $1\le i\le3$, with $X$ first. The numerator
after multiplication by $Q_1^4Q_2^2Q_3^2$ has modulus at most
\[
 81H^4K^4+36H^2K^6+81H^4K^4+36H^2K^6<300H^4K^4 .
\]
The four bounds correspond to $X^4$, $4X^2$, $YZX^2$ and
$(Y+Z)^2$ respectively, using $|S_i-2Q_i|\le3H$ and
$|Q_i|\le K\le H$.
All denominators are units at $p$ and $p^4>300H^4K^4$.
Thus the identity is exact over $\QQ$.
It forces $x^2$ to be $yz$, $y/z$ or the inverse of one of them,
since two elements with the same trace are equal or inverse.
This would give a relation with coefficients $2,\pm1,\pm1$ among
three vectors in distinct character spaces, impossible by the
projection argument in \namedref{Lemma}{box15:regular}.

The selected exponents thus form a set without a nonconstant
three-term arithmetic progression. By the Kelley--Meka bound
\cite[Theorem~1.2]{boxKM} (see also \cite{boxBS}), their number is
$\ll n\exp(-c_1(\log n)^{1/12})$ for an absolute $c_1>0$.
Indeed, if the set has positive density $2^{-b}$ in
$\{1,\ldots,n\}$, the theorem gives at least
$2^{-O((1+b)^{12})}n^2$ ordered progressions, whereas the trivial
ones number at most $n$. Hence $1+b\gg(\log n)^{1/12}$.
Multiplying by the $O(T_H^{12})$ possible parameters in each
field gives $N_4\ll D/T_H^2$ for large $H$ since $\log n\asymp T_H$
and $T_H^{14}\exp(-c_1(\log n)^{1/12})\to0$.
\end{proof}

\subsubsection{Counting the deepest layers across different orders}
\begin{proof}[Proof of \namedref{Theorem}{box12:main}]
For $n\le\min(L,\sqrt{V_0}/T_H)$ use \namedref{Corollary}{unc:simul}.
Its excess dominates \eqref{box12:excess} and its lower bound is at
least as strong as \eqref{box12:lower}. If $L>\sqrt{V_0}/T_H$, take
successive blocks $(D,2D]$ starting at $D=\sqrt{V_0}/T_H$ and doubling
$D$ until the upper endpoint reaches $L$. Truncate the last block
at $L$. There are $O(\log T_H)$ such blocks in \eqref{box12:range}
because $L\le\sqrt{V_0}\,T_H$ eventually. For each block the quantity
to estimate is
\[
 \sum_{D<n\le\min(2D,L)}
  \frac1{\ph(n)T_H}
  \sum_{\substack{p\in\mathcal P_{n,\mathsf B}\\p\le\ph(n)^2T_H}}
       \log p\sum_{j\ge a_{\mathsf B}+1}N_j(n,p).
\]
The layer identity shows this is the sum over regular parameters
of the normalized excess in \eqref{box12:excess}, with the primes
dividing $n$ omitted. By \eqref{unc:nonprim} the primes dividing $n$
contribute nothing to this excess. In the indicated blocks
$n\ge H^{1/4}$ for large $H$, so $\mathcal X_n$ in
\eqref{unc:local} is empty.

\step{Primes up to $100V_0$}
Apply \eqref{unc:local} with $t=2$, even if $a_{\mathsf B}=3$.
After division by $qT_H$, for each $n$ the resulting contribution is
\[
           \ll\frac{V_0\log n}{n^2T_H}+\Pi_n(100V_0).
\]
The first terms sum to $O(V_0/T_H)$ over all the blocks since
$\sum_{n\ge2}(\log n)/n^2$ converges. For the second terms,
$n\le2\sqrt{V_0}\,T_H$ gives
$\log(100V_0/n)\ge\tfrac12\log V_0-\log T_H+\log 50\gg T_H$.
Thus \eqref{eq:bt} and \eqref{eq:rho} yield
\[
 \sum_{D<n\le2D}\Pi_n(100V_0)
 \ll\frac{V_0}{T_H}\sum_{D<n\le2D}\frac{\rho(n)}n
 \le \frac{V_0}{DT_H}\sum_{n\le2D}\rho(n)\ll\frac{V_0}{T_H}.
\]
Summing over $O(\log T_H)$ blocks costs $o(V_0)$ in total.

\step{Moderate layers at the other primes}
For a remaining pair $(n,p)$ with $p\in\mathcal P_{n,\mathsf B}$
and $100V_0<p\le q^2T_H$ take
$j\ge a_{\mathsf B}+1$ with $j\log p\le D^{3/4}T_H$.
Set $B=D\log T_H/T_H$. By \eqref{box12:first} the layers up to
$384T_H$ in $j\log p$ cost $O(BT_H)$ in $\sum_j N_j\log p$.
Layers of rank at most two cost $O(A^2D^{3/4}T_H)$ by the regular
parameter bound. At the remaining layers use \eqref{unc:plane}
and \eqref{box12:first}, giving the combined bound
\[
 \ll BT_H+A^2D^{3/4}T_H+
          \int_0^\infty\min\{B,DT_H^2/y^2\}\,dy
 \ll DT_H\sqrt{\log T_H/T_H}.
\]
Here the integrand is decreasing and the mesh is $\log p$, as
in \eqref{unc:local}. The integral is $2T_H\sqrt{DB}$. In comparing
the other terms with this one we used $B\le D$ and
$A^2D^{-1/4}\le(\log T_H)^2D^{-1/4}=o(\sqrt{\log T_H/T_H})$.
Since $\rho(n)\ll\log\log n\ll\log T_H$
as proved before \eqref{unc:short}, division by $qT_H$ gives
$O((\log T_H)^{3/2}/\sqrt T_H)$ per pair. By \eqref{eq:bt},
$\Pi_n(q^2T_H)\ll qT_H/\log n\ll D$. Thus there are $O(D^2)$ pairs
in one block. Summing the geometric sequence of their bounds gives
$O(L^2(\log T_H)^{3/2}/\sqrt T_H)=o(V_0)$, since after division
by $V_0$ the expression is $O(T_H^{\delta_*-1/2}(\log T_H)^3)=o(1)$.

\step{Very deep layers}
Fix $p>100V_0$, a single extension $v$ of $v_p$ to $\overline{\QQ}$
and one sign $\sigma\in\{1,-1\}$. In the entire block collect
all regular parameters whose order $n$ divides $p-\sigma$, with
$p\le q^2T_H$ and $v_p(B_n(u))\log p>D^{3/4}T_H$.
Their ratios generate a group of rank at most two modulo torsion.
Indeed, at the chosen place, each ratio $\gamma$ satisfies
\[
         v(\gamma^{p-\sigma}-1)\log p>D^{3/4}T_H
\]
because its $n$th power does and $n\mid p-\sigma$.
In fact $\gamma^{p-\sigma}-1$ is the product of $\gamma^n-1$
with the integral geometric sum of length $(p-\sigma)/n$ at this
place. Multiplying any number of local units satisfying this
strict bound preserves it by the ultrametric inequality. This step
uses a common exponent $p-\sigma$ for every order under consideration.
If there were three independent
ratios, form all their products with nonnegative exponents of total
at most $s=\lfloor D^{3/4}/384\rfloor$. These are distinct.
Two equal reductions would force the difference of the products
to have valuation times $\log p$ greater than $D^{3/4}T_H$ by the
unit cofactor argument with exponent $p-\sigma$. This contradicts
the upper bound in \eqref{unc:height}, since
$64(2sT_H+\log 2)\le192sT_H\le D^{3/4}T_H/2$ once $s\ge1$.
The products would therefore give $\binom{s+3}3\gg D^{9/4}$
distinct $(p-\sigma)$th roots of unity in the residue field.
There are at most $p+1\le4D^2T_H+1$ such roots, which is impossible
for large $D$ because $T_H\ll\log D=o(D^{1/4})$.
Here $p\le4D^2T_H$ follows as soon as the collection is nonempty.

\namedref{Lemma}{box15:regular} gives $O(A^2)$ parameters for this
prime and sign across the entire block. For a parameter $u$ and prime $p$ the order $o_p(u)$ is unique,
so this pair occurs for at most one $n$ in the block. At that $n$
sum all its deep levels before counting the pair. With
$e=v_p(B_n(u))$ their contribution is at most
\[
 \frac{\log p}{qT_H}
 \#\{j:a_{\mathsf B}<j\le e,\ j\log p>D^{3/4}T_H\}
 \le\frac{e\log p}{qT_H}
 \le\frac{\log B_n(u)}{qT_H}\le\frac{h+\log 2}{T_H}\ll1 .
\]
In particular no extra factor equal to the number of admissible
orders or to the number of deep levels is incurred.
We can now use \eqref{box12:shift} with $U=4D^2 T_H$, which lies
in its stated range since $1\le4T_H\le(\log D)^2$ for large $D$.
Every prime supporting a parameter in this count lies in
$\mathcal S(D,4D^2T_H)$. Accounting for at most two signs, the very
deep layers thus cost
$O(A^2D^2/(T_H^{\delta_*}(\log T_H)^{3/2}))$ per block. Their sum is
$O(A^2L^2/(T_H^{\delta_*}(\log T_H)^{3/2}))=o(V_0)$ by \eqref{box12:slow}.

\step{Passage to individual parameters}
The sum of the nonnegative normalized excesses over the remaining
interval is $o(V_0)$ after summing over parameters. Markov's
inequality shows that outside $o(V_0)$ parameters the
sum over the interval is $o(1)$. More explicitly, if the bound is
$\epsilon_H V_0$ with $\epsilon_H\to0$, use threshold
$\sqrt{\epsilon_H}$ when $\epsilon_H>0$. If it vanishes, every
term is zero. This controls every individual term at once.
Discard also the $O(\sqrt H K)$ parameters with $D_{\max}(u)\le\sqrt H$.
Then $h\gg T_H$ and \eqref{eq:size} gives
$\log B_n(u)=(1+o(1))qh$ uniformly for these growing $n$,
proving \eqref{box12:excess}.

If all primitive primes were at most $x=\theta q^2h$ with
a fixed $0<\theta<c_{\mathsf B}/a_{\mathsf B}$, then $x\le q^2T_H$ and
\eqref{unc:nonprim}, \eqref{box12:excess} and \eqref{eq:progress}
would imply
\[
 (1+o(1))qh\le\log n+o(qh)
      + a_{\mathsf B}(c_{\mathsf B}^{-1}+o(1))x/q .
\]
Here \eqref{eq:progress} applies with $m=n$, the cutoff $x$ and
the same classes as in the proof of \namedref{Corollary}{unc:simul}.
Their numbers are $\lambda=1$ and $\lambda=2$, respectively, so
$(16/5)\lambda=c_{\mathsf B}^{-1}$ in both cases.
More explicitly, if $e=v_p(B_n(u))$, then
$e=\min(e,a_{\mathsf B})+(e-a_{\mathsf B})_+$. The second
term is counted in \eqref{box12:excess} since $p\le x\le q^2T_H$.
Each primitive prime contributes at most $a_{\mathsf B}\log p$
in addition to its excess. Division by $qh$ gives
$1\le a_{\mathsf B}\theta/c_{\mathsf B}+o(1)$, contradicting
the choice of $\theta$. The exceptional set was
independent of $\theta$, which gives the uniform lower limit in
\eqref{box12:lower} and completes the proof.
\end{proof}

\subsection{Specialization to square boxes}\label{proof:boxes-main}
\begin{proof}[Proof of \namedref{Theorem}{th:boxes-intro}]
Both parameter sets in the statement are the square cases $K=H$ of
the boxes defined at the beginning of this section. In particular
$V_0=H^2$ and each box has cardinality comparable to $H^2$.
For assertion \textup{(i)}, apply \namedref{Corollary}{unc:large}.
Its cutoff $HK\ph(n)g(H)$ becomes $H^2\ph(n)g(H)$ and its
exceptional count becomes $o(H^2)$ as $H,n\to\infty$ independently.
The weighted sum above this cutoff is positive outside this exceptional
set for large $H,n$, since its ratio to $\log B_n(u)>0$ tends to one.
Thus there is a prime above the stated cutoff.

For \textup{(ii)}, the condition $L=o(\sqrt{HK})$ in
\namedref{Corollary}{unc:simul} becomes $L=o(H)$. Its common
exceptional set covers every $3\le n\le L$ and has size $o(H^2)$.
Taking the two coefficients in \eqref{unc:sim-bound} gives $5/16$
and $5/32$, in that order.

For \textup{(iii)}, write $T_H=\log(2H)$. Since
$0.04<\delta_*/2$ and $T_H/\log H\to1$,
\[
 \frac{H(\log H)^{0.04}}{H T_H^{\delta_*/2}(\log T_H)^{3/4}}\longrightarrow0 .
\]
Thus \namedref{Theorem}{box12:main} applies for every permitted choice
of $L$. Its coefficients $c_{\mathsf R}/a_{\mathsf R}$ and
$c_{\mathsf L}/a_{\mathsf L}$ are $5/16$ and $(5/32)/3=5/96$.
Its exceptional count is again $o(H^2)$ simultaneously over the
interval. In particular the exceptional set for the maximal
permitted $L$ also works for every shorter interval in \textup{(iii)}.
The stronger coefficient for the Lehmer family in \textup{(ii)}
uses a separate estimate for the excess beyond the first copy.
In \textup{(iii)} the estimate for that family starts after three
copies, explaining the factor $1/3$ in its coefficient.
\end{proof}

Figure~\ref{fig:box-dependencies} records how the one-index estimate
and the two simultaneous estimates enter the square-box specialization.

\begin{figure}[!htbp]
\centering
\begingroup
\setlength{\unitlength}{1mm}%
\setlength{\fboxsep}{1.1mm}%
\setlength{\fboxrule}{0.45pt}%
\newcommand{\boxroute}[6]{%
  \put(#1,#2){\makebox(0,0){\fcolorbox{black!70}{#3}{%
    \parbox[c][#5mm][c]{#4mm}{\centering\footnotesize #6\par}}}}}
\begin{picture}(151,72)
\boxroute{49.75}{63}{white}{94}{12}{Tail of the valuation layers at one prime\\
\namedref{Lemma}{box15:tail}, from spacing, ranks of products\\ and the estimate for exceptional primes}
\boxroute{127}{63}{white}{44}{12}{Shifted divisors, regular pairs\\ and the first retained layer\\
Lemmas~\ref{box15:ford}, \ref{box15:regular} and~\ref{box15:first}}
\linethickness{0.5pt}
\put(24,55.6){\vector(0,-1){9}}
\put(75.5,55.6){\vector(0,-1){9}}
\put(127,55.6){\vector(0,-1){9}}
\boxroute{24}{39}{white}{44}{12}{Sum full valuations at one $n$\\
\namedref{Theorem}{unc:boxes} and\\ \namedref{Corollary}{unc:large}}
\boxroute{75.5}{39}{white}{42}{12}{Sum the excess over $n\le L$\\ \namedref{Corollary}{unc:simul}}
\boxroute{127}{39}{white}{44}{12}{Count primes supporting\\deep layers across orders\\ \namedref{Theorem}{box12:main}}
\put(98.0,39){\vector(1,0){5.2}}
\put(24,31.6){\vector(0,-1){10}}
\put(75.5,31.6){\vector(0,-1){10}}
\put(127,31.6){\vector(0,-1){10}}
\boxroute{24}{12}{black!7}{44}{16}{\textbf{\namedref{Theorem}{th:boxes-intro}(i)}\\
Almost all mass above\\$H^2\ph(n)g(H)$\\Exceptions may vary with $n$}
\boxroute{75.5}{12}{black!7}{44}{16}{\textbf{\namedref{Theorem}{th:boxes-intro}(ii)}\\
$3\le n\le L=o(H)$\\Coefficients $5/16,\;5/32$\\Common exceptional set}
\boxroute{127}{12}{black!7}{44}{16}{\textbf{\namedref{Theorem}{th:boxes-intro}(iii)}\\
$3\le n\le H(\log H)^{0.04}$\\Coefficients $5/16,\;5/96$\\Common exceptional set}
\end{picture}
\endgroup
\caption{Specialization to square boxes $K=H$. In (i), $H$ and $n$ tend
to infinity independently. In (ii) and (iii), one exceptional set of
$o(H^2)$ pairs suffices for the entire indicated interval in each assertion.
The coefficients multiply $\ph(n)^2h$, in the order $\mathsf R$, $\mathsf L$.
The horizontal arrow supplies the initial segment of the longer interval.}
\label{fig:box-dependencies}
\end{figure}

\section{Prime size and multiplicity for a fixed pair}\label{sec:depth12}

Fix coprime integers $a>b\ge1$. Until the last subsection put
$\gamma=a/b$, $B_n=\Phi_n(a,b)$ and $h=\log a$. For $p\nmid ab$
extend $v_p$ to nonzero rationals by
$v_p(u/v)=v_p(u)-v_p(v)$ for $u,v\in\ZZ\setminus\{0\}$.
Write $o_p=\ord_p(\gamma)$ and define the depth
\[
 d_p=v_p(\gamma^{p-1}-1).
\]
Sums involving $o_p$ or $d_p$ run only over these primes. If
$o_p=n>2$, then $d_p=v_p(B_n)$. Indeed, the cyclotomic factors of
$a^n-b^n$ belonging to proper divisors of $n$ are units at $p$.
Also $k=(p-1)/n$ is a positive integer prime to $p$, and
$(\gamma^{nk}-1)/(\gamma^n-1)$ reduces to $k$ modulo $p$.
For $n>12$, \namedref{Lemma}{lem:order}, \eqref{eq:size} and
\eqref{unc:nonprim} now give
\begin{equation}\label{ord12:total}
 \sum_{o_p=n}d_p\log p
 =h\ph(n)+O(h\tau(n)+\log n)=(1+o(1))h\ph(n).
\end{equation}
Indeed, subtracting the contribution from primes dividing $n$
from $\log B_n$ gives the sum on the left. The relative error is
bounded uniformly by a constant times
\[
 \frac{\tau(n)}{\ph(n)}+\frac{\log n}{h\ph(n)}
 \ll \frac{\log n}{\sqrt n}+\frac{(\log n)^2}{hn}=o(1)
\]
by \eqref{eq:basic} and $h\ge\log 2$.
In \eqref{eq:r17-mass-identity} the excess could come from a small
prime of large multiplicity. We first allow a power of $d_p$ in the
size condition. We then
isolate the part of the full multiplicity sum that remains
uncontrolled at a quadratic threshold for $p$ alone.

Throughout this section $D$ is a large positive integer,
$L=\log D$, $H=\log L$, and $\eta_0=1-\kappa>0$, with $c,z,\kappa$
as in \eqref{eq:c}. For $0<s\le H/2$ put
\[
 \mathcal T=\{D<n\le2D:\omega(n)\ge H-s\}.
\]

\begin{lemma}\label{ord12:sieve}
Uniformly for $D^{3/2}\le y\le D^{5/2}$ and $0<s\le H/2$,
\begin{equation}\label{ord12:sy}
 \sum_{n\in\mathcal T}\calM_n(y)\ll yL^{-\eta_0}z^s .
\end{equation}
There are $O(D\exp(-s^2/(2H)))$ indices in the block outside
$\mathcal T$. More generally, let $\mathcal Q_n$ be sets of primes
$p\equiv\pm1\bmod n$ such that each prime belongs to at most $J$
sets in the block, where $J\ge1$ denotes only this incidence bound. With $\calM_n(y)$ replaced by
$\sum_{p\in\mathcal Q_n,\ p\le y}\log p$, the same bound holds
with an extra factor $J$ in the right side of \eqref{ord12:sy}.
\end{lemma}
\begin{proof}
The exceptional count follows from \namedref{Lemma}{lem:omega-tail}.
We prove the more general estimate. The order condition gives
$J=1$ by uniqueness of the order and \namedref{Lemma}{lem:order}.
For each sign $\sigma\in\{1,-1\}$ write $p=nt+\sigma$, where
$1\le t\le V=(y+1)/D$. Then $\log V\asymp L$ and
$D>V^{1/100}+1$ uniformly in $y$. For $\omega(t)\le cH$,
discarding the membership condition on $p$ bounds the number
of pairs $(n,p)$ by
\begin{align*}
 c^{-cH}\sum_{D<n\le2D}
 \sum_{\substack{t\le V\\nt+\sigma\ \mathrm{prime}}}c^{\omega(t)}
 &\ll c^{-cH}V(\log V)^{c-2}\sum_{D<n\le2D}\rho(n)
 \ll yL^{\kappa-2}
\end{align*}
by \eqref{eq:weighted}, \eqref{eq:rho} and $c-c\log c=\kappa$.
Otherwise the function $F$ of Section~\ref{sec:uncond} satisfies
$F(p-\sigma)\ge\omega(n)+\omega(t)>zH-s$.
Each $p$ occurs at most $J$ times, so
\namedref{Lemma}{lem:moment} and \eqref{eq:balance} bound this
second count by
\[
 Jz^{-zH+s}\sum_{p\le y}z^{F(p-\sigma)}
 \ll JyL^{z-2-z\log z}z^s=JyL^{\kappa-2}z^s.
\]
Summing over the signs and multiplying by $\log y\ll L$ proves
the assertion.
\end{proof}

\begin{theorem}[A trade-off between size and depth]\label{ord12:trade}
Fix $1/2<\theta\le1$. For $\sqrt H\le s\le H/2$ put
\[
 W_\theta(n,s)=n^2(\log n)^{(2\theta-1)\eta_0}e^{-s}.
\]
For all but $O_{a,b,\theta}(D\exp(-s^2/(4H)))$ indices in
$D<n\le2D$,
\begin{equation}\label{ord12:tradeeq}
 \sum_{\substack{o_p=n\\p d_p^\theta\le W_\theta(n,s)}}d_p\log p
 \le \ph(n)e^{-s/8}.
\end{equation}
In particular, for every fixed $\eps>0$ and almost all $n$, some
prime of order $n$ satisfies
\[
 p\,v_p(B_n)^\theta>n^2(\log n)^{(2\theta-1)\eta_0-\eps}.
\]
\end{theorem}
\begin{proof}
\step{The depth estimate}
For integers $Y\ge2$ and $T\ge1$, the single-base case of
\cite[Theorem~1.4, (1.2)]{Jaswal} gives
\[
 \sum_{\substack{Y<p\le2Y\\d_p\ge T}}\log p
 \ll Y\min\left\{1,\sqrt{\frac{1+\log(2+T/h)}{T/h}}\right\}.
\]
Indeed, take a single base $\gamma=a/b$. It has infinite order
since $\gamma>1$, and its multiplicative height is $\max(a,b)=a$
by coprimality. Thus the sum of logarithmic heights in the cited
theorem equals $h$. The admissible primes are exactly $p\nmid ab$.
For $y\ge2$ set $j_{\max}=\lceil\log_2 y\rceil$ and sum the estimate
over $Y=2^j$ for $1\le j<j_{\max}$. These intervals cover all odd
primes up to $y$ and $\sum_{1\le j<j_{\max}}2^j=2^{j_{\max}}-2\le 2y$. Since $h$ is fixed and positive,
$1+\log(2+T/h)\ll_h 1+\log T$ for $T\ge1$.
If $2\nmid ab$, the prime $2$ contributes only for $T\le d_2$.
Increasing the pair-dependent constant absorbs that finite range.
Thus for integers $T\ge1$,
\begin{equation}\label{ord12:jas}
 \sum_{\substack{p\le y\\d_p\ge T}}\log p
 \ll_{a,b} y\sqrt{(1+\log T)/T}.
\end{equation}

\step{Combining two bounds on each depth range}
Put $U=8D^2L^{(2\theta-1)\eta_0}e^{-s}$, which dominates
$W_\theta(n,s)$ throughout the block. Sum the left side of
\eqref{ord12:tradeeq} over $\mathcal T$, grouping primes by
$T\le d_p<2T$ for $T=1,2,4,\ldots$. In such a group
$p\le y_T=U/T^\theta$. For $T\le R=L^{2\eta_0}$ we have
$\log y_T=2L+O(H)$, so $D^{3/2}\le y_T\le D^{5/2}$ for all large $D$.
By \eqref{ord12:sy} the contribution of this group is at most
\[
 2T\sum_{n\in\mathcal T}\calM_n(y_T)
 \ll U T^{1-\theta} L^{-\eta_0}z^s .
\]
For $T>R$ each prime occurs for at most one order. Dropping the
order condition and using \eqref{ord12:jas} gives the bound
$O_{a,b}(U T^{1/2-\theta}\sqrt{1+\log T})$,
also valid if $y_T<2$ since the sum is then empty.

There are $O(1+H)$ ranges with $T\le R$, in each of which
$T^{1-\theta}\le R^{1-\theta}$. Let $T_0$ be the smallest power of two exceeding $R$.
Writing $T=2^jT_0$ and using $R<T_0\le 2R$ gives
\begin{align*}
 \sum_{\substack{T>R\\T\ {\rm dyadic}}}
 T^{1/2-\theta}\sqrt{1+\log T}
 &\ll R^{1/2-\theta}\sqrt{1+\log R}
       \sum_{j\ge0}2^{-j(\theta-1/2)}\sqrt{1+j}\\
 &\ll_\theta R^{1/2-\theta}\sqrt{1+\log R}.
\end{align*}
The last series converges because $\theta>1/2$.
The choice of $R$ gives
$R^{1-\theta}L^{-\eta_0}=R^{1/2-\theta}=L^{-(2\theta-1)\eta_0}$.
The total over $\mathcal T$ is therefore
\begin{align*}
 &\ll_{a,b,\theta} U\left((1+H)R^{1-\theta} L^{-\eta_0}z^s
                   +R^{1/2-\theta}\sqrt{1+\log R}\right)\\
 &\ll_{a,b,\theta} D^2(1+H)e^{-(1-\log z)s}
 \ll_{a,b,\theta}D^2e^{-s/2}.
\end{align*}
For the last step, $(1+H)\exp(-(\tfrac12-\log z)s)$ is bounded
by $(1+H)\exp(-(\tfrac12-\log z)\sqrt H)=o(1)$, since
$\log z<1/2$.

\step{Individual indices}
At most $O_{a,b,\theta}(De^{-s/4})$ retained indices have sum
exceeding $De^{-s/4}$. By \eqref{eq:rho} at most $O(De^{-s/8})$
indices have $\rho(n)>e^{s/8}$. Else $\ph(n)\ge De^{-s/8}$,
so $De^{-s/4}\le\ph(n)e^{-s/8}$. Both costs and the complement
of $\mathcal T$ are absorbed by the stated exceptional bound
because $s^2/(4H)\le s/8$. Taking $s=H^{2/3}$ gives $o(D)$
exceptions. By \eqref{ord12:total} the sum in \eqref{ord12:tradeeq}
cannot then contain all primitive primes at a retained index.
Since $e^{-s}\ge(\log n)^{-\eps}$ eventually, the last assertion
follows by summing over dyadic blocks.
\end{proof}

At base two and $\theta=3/4$ the exponent of $\log n$ is
$\eta_0/2-\eps$. A large value of $v_p(B_n)$ could account for
part of the gain. This leaves open a quadratic bound for $p$ alone.

\subsection{An exact remaining average for full small-prime mass}
Fix $A>0$ and put
\[
 s=H^{2/3},\qquad T_D=L^{\eta_0}e^{-s},\qquad
 Y_D=4AD^2,\qquad Z_D=D^{3/2}e^{-s}.
\]
We distinguish the sum $M_n(A)$ with multiplicities from the
distinct-prime sum $\calM_n(An^2)$. Define
\begin{align}
 M_n(A)&=\sum_{\substack{o_p=n\\p\le An^2}} d_p\log p,\notag\\
 \mathcal U_D(A)&=\frac{1}{D^2}
 \sum_{\substack{D<o_p\le2D,\ Z_D<p\le A o_p^2\\
                  d_p>T_D,\ p d_p^{3/4}>W_{3/4}(o_p,s)}}
                  d_p\log p .\label{ord12:res}
\end{align}
Each prime occurs at most once in the block because its order
determines the index. The test with exponent $3/4$ could use any
fixed $\theta$ of \namedref{Theorem}{ord12:trade}, with constants
then allowed to depend on $\theta$.

\begin{proposition}\label{ord12:average}
For large $D$,
\begin{equation}\label{ord12:identity}
 0\le D^{-2}\sum_{D<n\le2D} M_n(A)-\mathcal U_D(A)
       \ll_{a,b,A}\exp(-H^{1/3}/4).
\end{equation}
Consequently $\mathcal U_D(A)=o(1)$ is equivalent to
$M_n(A)/\ph(n)\to0$ in density, meaning that for every $u>0$ the set
of indices with $M_n(A)\ge u\ph(n)$ has natural density zero. Moreover
\begin{equation}\label{ord12:exception}
 \#\{D<n\le2D:P(B_n)\le An^2\}
 \ll_{a,b,A} D\left(\sqrt{\mathcal U_D(A)}+e^{-H^{1/3}/8}\right).
\end{equation}
\end{proposition}
\begin{proof}
Changing the order of summation and using the unique value of
$o_p$ gives
\[
 \sum_{D<n\le2D}M_n(A)
    =\sum_{\substack{D<o_p\le2D\\p\le A o_p^2}}d_p\log p .
\]
To obtain $D^2\mathcal U_D(A)$, delete all terms for which $p\le Z_D$,
$d_p\le T_D$ or $p d_p^{3/4}\le W_{3/4}(o_p,s)$. Since the weights
are nonnegative, the difference is at most the sum of the three
discarded masses, regardless of overlaps.
By \eqref{ord12:total}, each index contributes $O_{a,b}(D)$ before
normalization. Discarding the exceptional sets of
\namedref{Lemma}{ord12:sieve} and \namedref{Theorem}{ord12:trade}
at $\theta=3/4$ thus costs $O_{a,b}(D^2e^{-H^{1/3}/4})$.
On the remaining indices, terms with $d_p\le T_D$ cost at most
\[
 T_D\sum_{n\in\mathcal T}\calM_n(Y_D)
 \ll_A D^2e^{-(1-\log z)s}
\]
by \eqref{ord12:sy}, since $D^{3/2}\le Y_D\le D^{5/2}$ eventually.
Terms with $p d_p^{3/4}\le W_{3/4}(n,s)$ cost $O(D^2e^{-s/8})$
by \eqref{ord12:tradeeq}.

Finally, $o_p=n$ implies $p\ge n+1>D$ and
$p^{d_p}\mid a^n-b^n<a^n$, whence $d_p\le K_D=2Dh/L$.
Sum \eqref{ord12:jas} at $y=Z_D$ with weights $2T$ over
$T=2^j\le K_D$, $j\ge0$. By uniqueness of the order the total
contribution of $p\le Z_D$ is
\[
 \ll_{a,b} Z_D\sum_{\substack{T=2^j\le K_D\\j\ge0}}
        \sqrt{T(1+\log T)}
 \ll_{a,b} Z_D\sqrt{K_D(1+\log K_D)}
 \ll_{a,b} D^2 e^{-s}.
\]
For the middle inequality, replace $\sqrt{1+\log T}$ by
$\sqrt{1+\log K_D}$ and sum the powers $2^{j/2}$ backwards from
the largest $2^j\le K_D$. For the last one,
$K_D(1+\log K_D)\ll_{a,b}D$. As $s=H^{2/3}$, both $e^{-s/8}$
and $e^{-(1-\log z)s}$ are $O(e^{-H^{1/3}/4})$.
Adding the bounds and dividing by $D^2$ proves \eqref{ord12:identity}.

For $\lambda>0$, let $\mathcal E$ consist of indices in the block
with $M_n(A)\ge\lambda\ph(n)$. Cauchy--Schwarz and \eqref{eq:rho}
give
\[
 (\#\mathcal E)^2
 \le\Big(\sum_{D<n\le2D}\rho(n)\Big)
       \Big(\sum_{n\in\mathcal E}\frac{\ph(n)}{n}\Big)
 \ll D\sum_{n\in\mathcal E}\frac{M_n(A)}{\lambda D}
 \le \frac{1}{\lambda}\sum_{D<n\le2D}M_n(A).
\]
Thus $\mathcal U_D(A)=o(1)$ gives $o(D)$ exceptions for each fixed
$\lambda$, hence convergence in density by dyadic summation.
Conversely, convergence in density gives $\#\mathcal E=o(D)$ for
every fixed $\lambda$. By \eqref{ord12:total} the block sum is then
at most
\[
 \lambda\sum_{D<n\le2D}\ph(n)+O_{a,b}(D\,\#\mathcal E)
 \le2\lambda D^2+o_{a,b,A,\lambda}(D^2).
\]
Thus $\limsup_{D\to\infty}\mathcal U_D(A)\le2\lambda$ for every
$\lambda>0$, proving the converse. Finally, if $P(B_n)\le An^2$, all primitive primes occur
in $M_n(A)$, so \eqref{ord12:total} puts $n$ in $\mathcal E$ for
$\lambda=h/2$ once $D$ is large. The Cauchy--Schwarz bound and
\eqref{ord12:identity} give \eqref{ord12:exception}.
\end{proof}

The equivalence concerns the mass assertion. Even one prime above
$An^2$ can coexist with substantial mass below it. A positive upper
density of indices with $P(B_n)\le An^2$ would force
$\mathcal U_D(A)$ to be bounded away from zero on infinitely many
dyadic blocks. The converse for these indices does not follow.

\begin{corollary}[A sufficient first-moment tail condition]\label{ord12:ui}
Suppose for the fixed base that
\[
 \lim_{T\to\infty}\limsup_{Y\to\infty}
 \frac1Y\sum_{\substack{p\le Y\\d_p>T}}d_p\log p=0 .
\]
Then $P(B_n)/n^2\to\infty$ in density, meaning that for every
fixed $A>0$ the set with $P(B_n)\le An^2$ has density zero.
\end{corollary}
\begin{proof}
Since $\log T_D=\eta_0H-H^{2/3}\to\infty$, for each fixed $T$
and all large $D$ we have
\[
 \mathcal U_D(A)\le
 \frac{4A}{Y_D}\sum_{\substack{p\le Y_D\\d_p>T}}d_p\log p.
\]
Taking the upper limit in $D$ and then letting $T\to\infty$ gives
$\mathcal U_D(A)=o(1)$. Apply \eqref{ord12:exception} and sum over
dyadic blocks.
\end{proof}
The hypothesis allows unbounded depths. The exponent $1/2$ in
\eqref{ord12:jas} is insufficient to establish the first-moment
tail condition by summation. A stronger moment estimate would give
a logarithmic gain directly.

\begin{corollary}\label{ord12:holder}
Suppose for some fixed $\delta>0$ and $0\le\xi<\eta_0\delta$ that
\[
  \sum_{p\le Y}d_p^{1+\delta}\log p
   \ll_{a,b,\delta,\xi}Y(\log Y)^\xi \qquad(Y\ge2).
\]
Then for every $\eps>0$ and almost all $n$,
\[
 P(B_n)>n^2(\log n)^{(\eta_0\delta-\xi)/(1+\delta)-\eps}.
\]
No simplicity assertion is made.
\end{corollary}
\begin{proof}
Write $\nu=(\eta_0\delta-\xi)/(1+\delta)$,
$s=H^{2/3}$ and $U=8D^2L^{\nu-\eps}$. This dominates the claimed
threshold on the block for large $D$, and $\log U=2L+O_{\eps}(H)$.
By H\"older's inequality with weights $\log p$, uniqueness of
the order and \eqref{ord12:sy},
\begin{align*}
 \sum_{n\in\mathcal T}\sum_{\substack{o_p=n\\p\le U}}d_p\log p
 &\le\left(\sum_{p\le U}d_p^{1+\delta}\log p\right)^{1/(1+\delta)}
     \left(\sum_{n\in\mathcal T}\calM_n(U)\right)^{\delta/(1+\delta)}\\
 &\ll_{a,b,\delta,\xi}U L^{-\nu}z^{s\delta/(1+\delta)}
 =o(D^2).
\end{align*}
Here $D^{3/2}\le U\le D^{5/2}$ eventually, and the exponent of $L$
after multiplication is $(\xi-\delta\eta_0)/(1+\delta)=-\nu$.
Dividing by $D^2$ leaves a factor bounded by a constant times
$\exp(-\eps H+s\delta\log z/(1+\delta))$, which tends to zero
since $s=o(H)$.
The omitted indices have total cost $o(D^2)$ by
\namedref{Lemma}{ord12:sieve} and \eqref{ord12:total}.
If every prime factor is at most the claimed threshold, the
primitive mass up to $U$ is at least $(h/2)\ph(n)$ for large $n$.
The Cauchy--Schwarz argument of \namedref{Proposition}{ord12:average}
with this cutoff gives $o(D)$ such indices, as required.
\end{proof}

\subsection{Real pairs, varying height and a common prime for several exponents}
\begin{corollary}\label{ord12:real}
Fix $1/2<\theta_0\le1$. For a real Lehmer pair put
$\Delta_p=\max(1,v_p(B_{o_p})/h)$ at each $p\nmid Q$ with $o_p>3$.
For $\sqrt H\le s\le H/2$, outside
$O_{\theta_0}(D\exp(-s^2/(4H)))$ indices in $D<n\le2D$,
\[
 \sum_{\substack{o_p=n\\p\Delta_p^\theta\le W_\theta(n,s)
        \ \text{for some }\theta\in[\theta_0,1]}}
                 v_p(B_n)\log p \le 2h\ph(n)e^{-s/8}.
\]
The constant and starting block are independent of the pair.
The exceptional indices may depend on the pair.
In particular, for any fixed pair and $\eps>0$, for almost every
$n$ one can choose a \emph{single} prime of order $n$ satisfying
\[
             p\,v_p(B_n)^\theta>
             n^2(\log n)^{(2\theta-1)(1-\kappa)-\eps}
 \qquad(\theta_0\le\theta\le1).
\]
\end{corollary}
\begin{proof}
Write $\gamma=\alpha/\beta$ and $K=\QQ(\gamma)$.
For $p\nmid Q$ both entries are local units at all places above $p$.
If $o_p>3$, then $p>2$ by \namedref{Lemma}{lem:order}.
If $\gamma$ is quadratic, its conjugate is $\gamma^{-1}$ by
\eqref{eq:quadratic}, so its norm is one. At a ramified prime,
conjugation would act trivially on the residue field, giving
$\bar\gamma=\bar\gamma^{-1}$, impossible at these orders.
Thus $p$ is unramified in $K$. Put $\sigma_p=1$ for a rational
ratio or a split prime and $\sigma_p=-1$ for an inert prime.
Residue Frobenius fixes $\bar\gamma$ in the first case and inverts
it in the second, so $o_p\mid p-\sigma_p$. For every $\pp\mid p$
in $K$,
\[
 v_p(B_{o_p})=v_\pp(\gamma^{o_p}-1)
             =v_\pp(\gamma^{p-\sigma_p}-1).
\]
Indeed, all proper cyclotomic factors of $\gamma^{o_p}-1$ are
units and $\Phi_{o_p}(\gamma,1)=B_{o_p}/\beta^{\ph(o_p)}$.
One may check the first equality in $L_0=\QQ(\alpha,\beta)$
and cancel the common ramification index over $K$, since
$v_\pp(p)=1$. The cofactor in the second equality reduces to
$(p-\sigma_p)/o_p$, a unit. The projective coordinates
$(\alpha,\beta)$ are coprime at every finite place of $L_0$, and
every conjugate pair has maximum modulus $M$. By the product
formula and invariance of the height under field extension,
$h_K(\gamma)=h_{L_0}(\gamma)=\log M=h$.

These checks give exactly the admissibility and depth in
\cite[Lemma~6.2 and Theorem~6.3]{Jaswal} for the quadratic case.
For rational $\gamma$ use \cite[Theorem~1.4]{Jaswal} at
$|\gamma|>1$, since $p-1$ is even. Uniformly for $y\ge2$, $t\ge1$,
\[
 \sum_{\substack{p\le y,\ p\nmid Q,\ o_p>3\\\Delta_p\ge t}}\log p
             \ll y\sqrt{(1+\log t)/t}.
\]
At $t=1$ use \eqref{eq:basic}. For $t>1$ the integer threshold
$\lceil th\rceil$ has ratio to $h$ in $[t,t+3]$ by \eqref{eq:gap}.
Sum the dyadic bounds as in \eqref{ord12:jas}, now with no term
for $p=2$.

Fix one of the two endpoints $\theta\in\{\theta_0,1\}$. Set
$U=8D^2L^{(2\theta-1)\eta_0}e^{-s}$ and $R=L^{2\eta_0}$, and
keep the indices in $\mathcal T$. On a dyadic interval
$T\le\Delta_p<2T$, imposing $p\Delta_p^\theta\le W_\theta(n,s)$
gives $p\le y_T=U/T^\theta$ and
$v_p(B_{o_p})/h\le\Delta_p<2T$. For $T\le R$,
$D^{3/2}\le y_T\le D^{5/2}$ for large $D$, uniformly in the pair.
By \namedref{Lemma}{ord12:sieve}, the normalized weight on this
interval, summed over the retained indices, is
$\ll U T^{1-\theta} L^{-\eta_0}z^s$. For $T>R$, uniqueness of
the order and the uniform depth estimate just proved give
$\ll U T^{1/2-\theta}\sqrt{1+\log T}$, with zero contribution
when $y_T<2$. Summing at the same $R$ as in
\eqref{ord12:tradeeq} gives $O_{\theta_0}(D^2 e^{-s/2})$.
The dependence is uniform at both endpoints since
$\sum_{j\ge0}2^{j(1/2-\theta_0)}\sqrt{1+j}<\infty$.
At most $O_{\theta_0}(D e^{-s/4})$ retained indices have normalized
weight exceeding $D e^{-s/4}$, and at most $O(D e^{-s/8})$ have
$\rho(n)>e^{s/8}$ by \eqref{eq:rho}. At the other retained indices
$D e^{-s/4}\le\ph(n)e^{-s/8}$. Adding the complement of
$\mathcal T$ gives the stated exceptional bound for this endpoint.
Restore the factor $h$ to obtain its asserted bound for the mass.
Take the union of the two exceptional sets. For fixed $p,n,s$ the function
\[
       \theta\longmapsto\log(p\Delta_p^\theta/W_\theta(n,s))
\]
is affine. Its value is
\[
 \log(p/n^2)+\eta_0\log\log n+s
       +\theta(\log\Delta_p-2\eta_0\log\log n).
\]
Its minimum on $[\theta_0,1]$ is attained at an endpoint, including
the case $\theta_0=1$. Thus the set of primes failing the strict
inequality for some exponent equals the union of the two endpoint
failure sets. Adding the endpoint bounds proves
the first assertion.

Finally the total primitive weight is $(1+o(1))h\ph(n)$ uniformly
by \eqref{eq:size}, \eqref{eq:basic}, \eqref{eq:gap} and
\eqref{unc:nonprim}. Take $s=H^{2/3}$. For every remaining large
index there is a primitive prime outside the union just bounded.
Since $v_p(B_n)\ge\min(1,h)\Delta_p\ge\Delta_p/3$ and $\theta\le1$,
replacing $\Delta_p^\theta$ by $v_p(B_n)^\theta$ loses at most a
factor of three. The factor $(\log n)^\eps e^{-s}$ eventually
exceeds three. Dyadic summation proves the conclusion.
\end{proof}

For a fixed real pair, \namedref{Proposition}{ord12:average} still
holds with $d_p=v_p(B_{o_p})$ for $p\nmid Q$, $o_p>3$. Indeed,
the bound for $\Delta_p$ gives \eqref{ord12:jas} with a
pair-dependent constant by using $t=T/h$ when $T>h$ and
\eqref{eq:basic} otherwise. The sieve allows both signs, so the
proof of \eqref{ord12:tradeeq} applies directly to $d_p$.
For $D<o_p=n\le2D$, the bounds $p\ge n-1\ge D$ and
$d_p\log p\le\log B_n\le(n+2\tau(n))h$ give $d_p\le4Dh/L$
for large $D$. With $K_D=4Dh/L$ the small-prime contribution is
again $\ll_{\alpha,\beta} Z_D\sqrt{K_D(1+\log K_D)}
\ll_{\alpha,\beta} D^2e^{-s}$. This proves \eqref{ord12:identity}
for the fixed real pair. The subsequent Cauchy--Schwarz argument
uses only \eqref{eq:rho} and the total primitive mass estimate,
both valid here. For any fixed
$1/2<\theta_0\le3/4$, the test in \eqref{ord12:res} can even
be replaced by $p d_p^\theta>W_\theta(o_p,s)$ at both
$\theta=\theta_0$ and $\theta=1$. These two tests imply the
original one by affinity, and the additional discarded sums
satisfy \eqref{ord12:tradeeq} outside the respective exceptional sets.

\section{Conclusions and a localized remaining problem}\label{sec:end}
For an individual real pair, the argument under \eqref{V} first
controls the excess valuation of \emph{all} prime factors. This gives
a simple primitive prime. For the original question a more local
estimate suffices. The following criterion separates the remaining
problem from estimates about large primes.

\begin{proposition}[A truncated excess criterion]\label{prop:local-criterion}
Let $\lambda=2$ for arbitrary real pairs, or $\lambda=1$ for rational
ratios or a single fixed real pair. Fix $0\le\delta<1$ and
$0<\theta<5(1-\delta)/(16\lambda)$. Put $x=\theta\ph(n)^2h$.
If, along a sequence with $n\to\infty$ in the specified family,
\[
 \sum_{\substack{p\le x\\p\nmid n}}(v_p(B_n)-1)_+\log p
            \le (\delta+o(1))\ph(n)h ,
\]
then eventually there is a primitive prime greater than $x$.
\end{proposition}
\begin{proof}
Otherwise on a subsequence all primitive factors are at most $x$,
so $G_n(x)=0$ in \eqref{eq:r17-mass-identity}. For the first
copies take the classes $1,-1$ modulo $n$ in the general case and
only $1$ for rational ratios, by \namedref{Lemma}{lem:order}.
For a single fixed real pair, \namedref{Lemma}{lem:char} supplies
$\ph(m)/\ph(n)$ classes modulo $m=O_{\alpha,\beta}(n)$, giving
$\lambda=1$. In every case $x\to\infty$ by \eqref{eq:basic} and
\eqref{eq:gap}. Thus \namedref{Lemma}{lem:progress} at this value of $\theta$
gives $\calM_n(x)\le ((16/5)\lambda \theta+o(1))\ph(n)h$. The remaining primitive powers
contribute at most $(\delta+o(1))\ph(n)h$ by hypothesis. The
nonprimitive factors cost at most $\log n$ by
\namedref{Lemma}{lem:initial14}. This is $o(\ph(n)h)$ since
$h>1/3$ and $\ph(n)\ge n/[2(1+\log n)]$. The relative error
in \eqref{eq:size} is at most $2\tau(n)/\ph(n)=o(1)$ by
\eqref{eq:basic}. Substituting the three contributions into
\eqref{eq:r17-mass-identity} and dividing by $\ph(n)h$ gives
the following inequality along the subsequence,
\[
  1-o(1)\le\frac{\log B_n}{\ph(n)h}
  =\frac{J_n^{\mathrm{imp}}+\calM_n(x)+\mathcal E_n(x)}{\ph(n)h}
  \le \frac{16}{5}\lambda \theta+\delta+o(1).
\]
Taking the limit yields $1\le (16/5)\lambda \theta+\delta<1$.
\end{proof}

For example, at base two it suffices to bound the excess below
$\ph(n)^2\log 2/8$ by half the total main term for every sufficiently
large $n$. Indeed $(\lambda,\theta,\delta)=(1,1/8,1/2)$ gives
$(16/5)\lambda \theta+\delta=9/10$. To obtain an effective all-index
constant one must also specify an effective starting point. Using \eqref{eq:bt} with a smaller
$\theta$ removes the asymptotic prime-counting input from this step.

The next statement gives one numerical version valid for all real
pairs. Its lower bound on repetitions is unconditional.

\begin{proposition}[A necessary condition for a small largest prime]
\label{prop:threshold15}
Put $X_n=\ph(n)^2/96$ and recall the excess in \eqref{eq:r17-mass-identity}, equivalently
\[
 \mathcal E_n(X)=
 \sum_{\substack{p\le X\\p\nmid n}}(v_p(B_n)-1)_+\log p.
\]
For any real Lehmer pair and any $n\ge 2^{64}$, if every primitive
prime divisor of $B_n$ is at most $X_n$, then
\begin{equation}\label{eq:obstruction15}
             \mathcal E_n(X_n)>\frac9{16}\ph(n)h.
\end{equation}
In particular this is necessary if $P(B_n)\le X_n$.
For a prescribed pair, a computable $N\ge2^{64}$ such that
$\mathcal E_n(X_n)\le(9/16)\ph(n)h$ at every $n\ge N$ gives
$C=1/N$ in \eqref{eq:stewart} for that pair. A common $N$ gives
an absolute $C$.
\end{proposition}
\begin{proof}
Write $\ell=\log n$. The function $\sqrt n/(\log n)^2$ is increasing
for $\ell>4$, and $2^{32}>10^5\cdot64^2$. Thus
$\sqrt n>10^5\ell^2$. From \eqref{eq:basic} we get
$\ph(n)\ge n/(4\ell)$, whence
$X_n\ge n^2/(1536\ell^2)>n^{3/2}$. The contribution of the first
powers of primitive primes, under the stated restriction, is at most
\[
 \sum_{\substack{p\le X_n\\ p\equiv\pm1\bmod n}}\log p
 \le\frac{4X_n\log X_n}{\ph(n)\log(X_n/n)}
 \le\frac{12X_n}{\ph(n)}=\frac{\ph(n)}8
 <\frac38\ph(n)h .
\]
Here we used \namedref{Lemma}{lem:order}, \eqref{eq:bt},
$\log X_n/\log(X_n/n)=1+\ell/\log(X_n/n)<3$ and
$h\ge\log((1+\sqrt5)/2)>1/3$ from \eqref{eq:gap}.
By the valuation calculation in \namedref{Lemma}{lem:initial14}
the nonprimitive factors contribute at most $\log n$. The error
in \eqref{eq:size}, together with this last contribution, is at most
\[
 \frac{2\tau(n)h+\ell}{\ph(n)h}
 \le\frac{4\ell}{n}(4\sqrt n+3\ell)
 \le\frac{28\ell^2}{\sqrt n}
 <\frac{28}{10^5}<\frac1{16}
\]
as a fraction of $\ph(n)h$, by \eqref{eq:basic} and $h>1/3$.
This is the elementary part of \eqref{eq:eff-error-n}. Every prime divisor coprime to $n$ is
primitive. Subtracting these two bounds from $\ph(n)h$ leaves
more than $(1-1/16-3/8)\ph(n)h$ in the excess, as claimed.
If the opposite bound holds on the stated tail, a primitive prime
exceeds $X_n$ there. Apply \namedref{Corollary}{cor:initial14}
with $b_\infty=1/96$ and $N^{-1}<1/96$.
\end{proof}

\step{What remains open in the argument}
The uniform upper bound on $\mathcal E_n(X_n)$ in
\namedref{Proposition}{prop:threshold15} is a sufficient target.
A single prime above $X_n$ could coexist with substantial excess
below it, so the converse is not asserted.
In \eqref{eq:r17-mass-identity} the fixed-pair sieve bounds
$\calM_n(X)$, which counts each small prime once. The residual mean
in \namedref{Proposition}{ord12:average} isolates the contribution of
large multiplicities in the density-one problem. Even vanishing of
that mean allows exceptional indices for the prescribed pair. Section~\ref{sec:depth12} permits a power of the
multiplicity in a size condition for almost every index.
The box average \eqref{unc:excess} allows exceptional pairs.
None gives the required pointwise upper bound for all pairs and
all large indices.

The height conclusions have different quantitative requirements.
Equation \eqref{eq:weakloss} shows how the loss depends on the degree
cost. Equation \eqref{eq:average-eff} gives an effective Stewart bound
from a single positive coefficient with explicit data. The numerical
bound in \namedref{Corollary}{cor:weak-effective} assumes the displayed
announced inequality. For the rational integer threshold alone,
\namedref{Proposition}{prop:rational-explicit} still restricts
$n/\ph(n)$. None of the unconditional conclusions in
\namedref{Table}{tab:scope} depends on either height assertion.

The root construction offers a separate sufficient target. Prove the
set exclusion of \namedref{Definition}{def:sep} at $E=2400$ with
\emph{any} computable parameters, and \namedref{Proposition}{prop:weak14}
answers the effective question. To obtain the particular constants
below by the single-field construction one can instead establish the
certificate and the single-field obstruction stated in
Appendix~\ref{app:lists} at their specified parameters.
The integer threshold \eqref{eq:integer-height} is needed only for
the additional claim on earlier twists in \namedref{Proposition}{prop:K-all}.
No assertion of a general unconditional effective $C$ is made here.

\appendix
\section{Effective height inputs and the Stewart constant}\label{app:height17}
The general conversion from a radical estimate to a largest prime is
in Section~\ref{sec:effective}. Here we quantify which bounds for
heights, exceptional sets or averaged twists supply its inputs. In
this appendix $E$ is an integer parameter of the height estimates.
The splitting estimate \eqref{E} is a separate condition.

\subsection{Two explicit conditional specializations}\label{sec:explicit-input}
In \cite[Theorem~B]{OAI} the additive constant for varying fields
is quantified existentially. The separate
integer result \texttt{EffectiveABC} concerns triples in $\ZZ$.
The two numerical premises below come from the announcement of
Alp\"oge and a collaborator \cite{AlpArchive}. We use the formulations
of \cite[Sections II and V, items 5--6]{AlpNotes} and
\cite[Theorem 8.1 and Remark 8.2]{ElkiesExplicit}. The cited archive
contains statements with proof placeholders. Each implication here
is conditional on the displayed input, independently of \cite{OAI}.

The height in these formulations is $h_F$.
The radical counts primes where $x$ or $x-1$ fails to be a unit,
each weighted by $(\log\Nm\pp)/f$. If $v_\pp(x)=0$, the valuation of
$x-1$ is nonnegative, so the only extra primes satisfy
$v_\pp(1-x)>0$. Thus this radical is $N_F^{(1)}(x)$.
For any integer $m\ge1$ and any $f\ge1$,
\begin{equation}\label{eq:absorb-degree}
             (1+\log f)^m\le m^m f .
\end{equation}
Indeed $e^{(\log f)/m}\ge1+(\log f)/m$ and hence
$m f^{1/m}\ge m+\log f\ge1+\log f$.

\step{A constant for the simple-prime conclusion}
Put $B_{\rm ht}=2^{2^{1048576}}$ and $m_{\rm ht}=2^{131072}$. At $t=14$ the third
announced inequality of \texttt{AbcInequalityFields.lean} in
\cite[Section V, item 5]{AlpNotes} reads
\begin{equation}\label{eq:alp14}
 h_F(x)\le\tfrac{16}{15}N_F^{(1)}(x)+
 B_{\rm ht}\bigl(\log\rd(F)+(1+\log f)^{m_{\rm ht}}\bigr).
\end{equation}
Indeed $2^{16}(14+2)=1048576$ and $2^{13}(14+2)=131072$.
Assume \eqref{eq:alp14} for all $F$ and $x\in F\setminus\{0,1\}$.
Multiplication by $15/16$ makes the coefficient of the radical one.
By \eqref{eq:absorb-degree} and $\log\rd(F)\ge0$ the remaining term is at most
\[
 B_{\rm ht}(\log\rd(F)+m_{\rm ht}^{m_{\rm ht}} f)
 \le B_{\rm ht}m_{\rm ht}^{m_{\rm ht}} f(1+\log\rd(F)).
\]
This yields the instance $\eta=1/16$ of \eqref{V} with
$C_*=B_{\rm ht}m_{\rm ht}^{m_{\rm ht}}$. Thus \eqref{eq:N} supplies an effective
threshold for the simple-prime conclusion under \eqref{eq:alp14}.

\begin{corollary}[Explicit bound from coefficient three]\label{cor:weak-effective}
Suppose that for every real Lehmer pair and every $n>2$, each
$x=x_\xi$ formed with \eqref{eq:rk} satisfies
\begin{equation}\label{eq:alp0}
 h_F(x)\le3\bigl(N_F^{(1)}(x)+\log\rd(F)\bigr)
    +2^{2^{10368}}(1+\log f)^{2^{60}} .
\end{equation}
Then for every real Lehmer pair and every $n>2$,
\[
                P(B_n)>2^{-2^{10370}}\ph(n)^2 .
\]
\end{corollary}
\begin{proof}
The premise \eqref{eq:alp0} is the restriction of the announced
\texttt{SlopeTwoExplicit} at $t=0$ to our family
\cite[Theorem 8.1(A3)]{ElkiesExplicit}.
The power in the constant is $4096^{864}=2^{12\cdot864}=2^{10368}$.
Divide \eqref{eq:alp0} by three and apply \eqref{eq:absorb-degree}
with $m=2^{60}$. For each twist the additive terms after division
are bounded by
\[
 \log\rd(F)+\tfrac13\,2^{2^{10368}}m^m f
 \le 2^{2^{10368}}m^m f(1+\log\rd(F)).
\]
By \namedref{Lemma}{lem:field} the left side of the divided
inequality is $kh/3$. Averaging over all $\ph(r)$ twists now gives
\eqref{eq:average-eff} with
\[
       \delta=\tfrac13,\qquad
       K=2^{2^{10368}}(2^{60})^{2^{60}}
        =2^{\,2^{10368}+60\cdot2^{60}} .
\]
Put $j=2^{10370}$ and $N=2^j$. Since $3<4$,
$j\ge32\cdot3^{768}$. Moreover,
\[
 \log_2(3\cdot10^5 K j^2)
 <19+2^{10368}+60\cdot2^{60}+20740
 <2^{10369}=j/2 .
\]
As $\log N=j\log2$, we have $\log N/16>j/32\ge3^{768}$
and $\sqrt N=2^{j/2}>3\cdot10^5Kj^2$.
These are sufficient for both tests in \eqref{eq:N-weak}.
The constant furnished by
\namedref{Lemma}{lem:one-slope} is
$\min\{1/432,N^{-1}\}=N^{-1}=2^{-2^{10370}}$.
\end{proof}

\subsection{An effective range from the integer height threshold}\label{sec:integer-range}
For $0<\eta<1/2$ put
\[
 w_\eta=2^{\lceil64000/\eta\rceil},\qquad
 d_\eta=2^{w_\eta^{50}},\qquad H_\eta=2^{d_\eta^3}.
\]
We use the following separate input for positive integers. In the
\href{\gitbase/ComparatorChallenges/EffectiveABC.lean}{integer threshold}
of \cite{OAI}, the successive parameters
\texttt{wittLength}, \texttt{digitCount} and \texttt{heightThreshold}
are $w_\eta,d_\eta,H_\eta$, respectively. The assertion
\href{\gitbase/OAI/NumberTheory/ABC/Effective/Main.lean}{\texttt{log\_radical\_bound}}
is the implication below for coprime positive integers $a+b=c$.
\begin{equation*}\tag{$A_{\rm eff}$}\label{eq:integer-height}
 \log c\ge H_\eta
 \quad\Longrightarrow\quad
 (1-\eta)\log c<\log\rad(abc).
\end{equation*}

\begin{proposition}[Growing range for the totient ratio]\label{prop:rational-explicit}
Assume \eqref{eq:integer-height}. For an integer $J\ge1$ set
$N_J=4H_{1/(32J)}$. Simultaneously for every real Lehmer pair,
\begin{equation}\label{eq:growing-rho}
 n\ge N_J,\quad \rho(n)\le J
 \quad\Longrightarrow\quad
 P_n^*>\ph(n)^2h/32>\ph(n)^2/96 .
\end{equation}
For $x\ge1$ the number of indices $3\le n\le x$ where the conclusion
fails for at least one pair is at most $N_J+ex/J$. For $J\ge160$
it is also at most
\begin{equation}\label{eq:explicit-exceptions}
              N_J+x\exp\!\bigl(14-(\log2)e^{J/20}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Take $\eta=1/(32J)$. Use the primitive triple in
\namedref{Lemma}{lem:rational}, keeping its notation $R,T,W,V$.
The largest entry satisfies $\log c\ge2nh-\log4>n/4$ for $n\ge4$,
by \eqref{eq:gap}. Hence $n\ge N_J$ guarantees the threshold.
Since $|Q|\le M^2$, $RT\le16M^4$ and $V,W\le2M^n$, we obtain
\begin{align*}
 (1-\eta)(2nh-\log4)
 &< \log\rad(W)+\log V+\log(2|Q|RT)\\
 &\le \log\rad(W)+nh+6h+6\log2,\\
 \calD(B_n)&\le \log W-\log\rad(W)
 \le 2\eta nh+6h+9\log2\le (2\eta n+33)h .
\end{align*}
Here $W$ is a multiple of $B_n$, and the logarithmic radical
of the divided triple is at most
$\log\rad(W)+\log\rad(V)+\log(2|Q|RT)$. In subtracting the resulting
lower bound for $\log\rad(W)$ we used $\log W\le nh+\log2$.
The terms in $\log 2$ add up to at most $(1+6+2)\log2$, and
$6h+9\log2<33h$ follows from $h>1/3$ and $\log 2<1$.
Already for $n\ge2^{64}$, writing $\ell=\log n$, one has
$\ph(n)\ge n/(4\ell)>528$ and $\sqrt n/\ell^2>10^5$ by monotonicity
and evaluation at $2^{64}$. Indeed $2^{32}>10^5\cdot64^2$.
All $N_J$ exceed this cutoff. Thus
$\calD(B_n)/(\ph(n)h)\le2\eta J+33/\ph(n)<1/8$.
Equations \eqref{eq:size}, \eqref{eq:defect} and
\eqref{eq:eff-error-n} now give
$S_n^*/(\ph(n)h)>1-1/16-2/8>1/2$.
For $Y=\ph(n)^2h/32$ we have
$Y\ge n^2/(1536\ell^2)\ge n^{3/2}$, so $\log Y/\log(Y/n)\le3$.
Equation \eqref{eq:bt} bounds the mass in the two admissible classes
up to $Y$ by $12Y/\ph(n)=3\ph(n)h/8$. Since $3/8<1/2$, some simple
primitive prime lies above $Y$, proving \eqref{eq:growing-rho}.

It remains to count $n$ with $\rho(n)>J$. The Euler product in the
proof of \eqref{eq:rho} is at most
$\exp(\sum_{m\ge2}1/(m(m-1)))=e$, proving the first bound.
For the second take $y=e^{J/20}\ge e^8$. We first show that
$\prod_{p\le y}(1-1/p)^{-1}\le10\log y=J/2$.
Put $s=1+1/\log y$. Comparing logarithms of Euler factors gives
\[
 \log\prod_{p\le y}(1-1/p)^{-1}
 \le\log\zeta(s)+\frac1{\log y}\sum_{p\le y}\frac{\log p}{p-1}.
\]
Indeed the derivative of $-\log(1-p^{-s})$ has absolute value
at most $(\log p)/(p-1)$ for $s\ge1$. For $q=\lfloor y\rfloor$,
$\log(q!)\ge q\sum_{p\le y}(\log p)/p-\vartheta(q)$ by counting
the multiples of $p$. Thus the sum with denominator $p$ is at most
$\log y+4$ by \eqref{eq:basic}. Changing $p$ to $p-1$ in the
denominator costs at most $2\sum_{m\ge2}(\log m)/m^2<4$ by integral
comparison from $m=2$. As $\zeta(s)\le1+\log y$, the product is
at most $e^2(1+\log y)<10\log y$.

Consequently $\rho(n)>J$ implies
$U(n):=\prod_{p\mid n,\,p>y}(1-1/p)^{-1}>2$.
For $p>y$, the inequalities $-\log(1-1/p)\le2/p$ and
$e^{2t}-1\le(e^2-1)t$ on $[0,1]$ imply
$a_p:=(1-1/p)^{-y}-1\le7y/p$. Expanding
$U(n)^y=\prod_{p\mid n,\,p>y}(1+a_p)$ and counting multiples of each
squarefree divisor $d$ by $x/d$ yields
\[
 \sum_{n\le x}U(n)^y\le x\prod_{p>y}(1+a_p/p)
 \le x\exp\!\left(7y\sum_{m>y}m^{-2}\right)\le xe^{14}.
\]
Here $\sum_{m>y}m^{-2}\le1/\lfloor y\rfloor\le2/y$.
Division by $2^y$ proves \eqref{eq:explicit-exceptions}.
\end{proof}

For $u\ge N_1$, the largest admissible $J$ with $N_J\le u$ is
\[
 J(u)=\left\lfloor
 \frac{\log_2\log_2\log_2(u/4)-\log_2 3}{102400000}
 \right\rfloor .
\]
Indeed $64000/(1/(32J))=2048000J$ is integral, and
\[
 \log_2\log_2 H_{1/(32J)}
    =3w_{1/(32J)}^{50}=3\cdot2^{102400000J}.
\]
A third base-two logarithm is increasing on this range, so the
condition $4H_{1/(32J)}\le u$ gives precisely the indicated floor.
Taking $J=J(n)$ gives the pointwise range in \eqref{eq:growing-rho}.
Taking $J=J(\sqrt x)$ in \eqref{eq:explicit-exceptions} once this
integer reaches $160$ gives a uniform effective density-one bound with
first term at most $\sqrt x$. The restriction on $\rho(n)$ remains.

\subsection{Removing an exceptional equation without bounding its height}
\label{sec:exception-degree}
There is a shorter route from the linear forms input in \cite{OAI} to
an effective constant, if one additive bound can be supplied. It avoids
the relative Jacobian and the task of estimating the heights of
exceptional points. Here the required datum is an explicit additive coefficient for a fixed system of three bases.

Use the normalization of
\href{\gitbase/OAI/NumberTheory/Vojta/Unbounded/LinearForms/UniformBound.lean}
{\texttt{UniformFormsBound}}.
Index coordinates by $1,2,3$ here and in Appendix~\ref{app:lists}. For $a=(1,x,1-x)$, $x\in F\setminus\{0,1\}$, put
$M_v=\max_i|a_i|_v$, $\lambda_{v,i}=\log M_v-\log|a_i|_v$.
Here the mean $\langle\,\cdot\,\rangle$ sums over all embeddings and all
prime ideals with $|z|_{\pp}=(\Nm\pp)^{-v_\pp(z)}$, then divides by $f$.
Thus $H_F(a)=\langle\log M_v\rangle$. Take the three ordered bases
$(1,x),(1,1-x),(x,1-x)$. At each $v$ let $I_v$ consist of the two coordinate labels remaining
after omitting an index at which $|a_i|_v=M_v$. In case of a tie any
such choice gives the same sum of losses. This specifies the only
selection needed in the following hypothesis.

\begin{proposition}[A certificate using only the exceptional degree]
\label{prop:degree-certificate}
Assume \eqref{eq:integer-height}. Fix an integer $E>1200$.
Suppose a nonzero homogeneous $\Psi\in\QQ[U,V]$ of degree at most $D$ and
a constant $K\ge1$ satisfy, whenever $\Psi(1,x)\ne0$,
\begin{equation}\label{eq:frame-certificate}
 \left\langle\sum_{i\in I_v}\lambda_{v,i}\right\rangle
 \le (2+1200/E)H_F(a)+N_F^{(1)}(x)+Kf(1+\log\rd(F)).
\end{equation}
It suffices that the same $\Psi$ and $K$ work at every one of the
fields and twists of \namedref{Lemma}{lem:field} for this selection.
Let $D_+=\max(1,D)$, $J=4(1+\lceil\log_2(8D_+^2)\rceil)$ and
$\delta=1-1200/E$. Choose $N\ge\max(256,N_J)$ satisfying
\eqref{eq:N-weak}. Then $C=\min(\delta/144,N^{-1})$ works in
\eqref{eq:stewart}. For $E=19200$ one may instead impose
\eqref{eq:N} with $C_*=K$, still taking $N\ge\max(256,N_J)$.
In that case $P_n^*>\ph(n)^2h/32$ for every $n\ge N$.
Neither the coefficients of $\Psi$ nor a bound for their sizes is needed.
\end{proposition}

\begin{proof}
For a pair of coordinates take its entries in the order just
specified and view them as a column. The three matrices taking those
columns to $(1,x)^t$ are
\[
 I_2,\qquad
 \begin{pmatrix}1&0\\1&-1\end{pmatrix},\qquad
 \begin{pmatrix}1&1\\1&0\end{pmatrix}.
\]
All are unimodular. At each place omit a coordinate realizing $M_v$.
Its loss is zero, so the selected sum equals
$3\log M_v-\sum_i\log|a_i|_v$. By the product formula its mean is exactly
$3H_F(a)$. The unequal-order radical is $N_F^{(1)}(x)$ by the valuation
cases in Section~\ref{sec:input} applied to the triple
$(1,-x,x-1)$, whose entries have the same absolute values as those of $a$. Since $H_F(a)\ge h_F(x)$,
subtracting the height term in \eqref{eq:frame-certificate} yields
\[
 \delta h_F(x)\le N_F^{(1)}(x)+Kf(1+\log\rd(F)).
\]

Fix $n\ge N$ and choose $r,k$ by \eqref{eq:rk}.
The equation $\gamma+\gamma^{-1}=(S-2Q)/Q$ gives
$[\QQ(\gamma):\QQ]\le2$. For $x=\xi\gamma^k$ we have
$\xi=x/\gamma^k\in\QQ(x,\gamma)$, whence
\[
 \ph(r)\le[\QQ(x,\gamma):\QQ]\le 2[\QQ(x):\QQ].
\]
Homogeneity ensures that $\Psi(1,T)$ is nonzero and has degree at most $D$.
Thus if $\ph(r)>2D$, every twist avoids its zero set. Averaging gives
\eqref{eq:average-eff} at this $n$. All estimates after the choice of $N$
in \namedref{Lemma}{lem:one-slope} are pointwise in $n$, giving the stated
prime bound. For $E=19200$ the same argument in the proof of
\namedref{Corollary}{cor:constant} gives the simple prime bound.

If $\ph(r)\le2D$, then
\[
 \frac{\ph(r)^2}{r}=\prod_{p^a\parallel r} p^{a-2}(p-1)^2\ge\tfrac12 .
\]
Only $p=2,a=1$ contributes a factor below one. Consequently
$r\le8D_+^2$. Either choice of cutoff gives
$R=k\ph(r)/\ph(n)<2$ by \eqref{eq:ratio}. Now
\[
 \rho(n)=R\rho(r)\le4(1+\log r)\le J
\]
by \eqref{eq:basic}. Apply \eqref{eq:growing-rho}, which also gives
$P(B_n)>\ph(n)^2/96>\delta\ph(n)^2/144$. In the $E=19200$ case the same branch of
\eqref{eq:growing-rho} gives exactly the required bound for $P_n^*$.
Both cutoff tests imply $N>2^{40}$, so
\namedref{Corollary}{cor:initial14} supplies the stated constant on
$3\le n<N$ as well.
\end{proof}

\step{Order of the quantifiers}
In the
\href{\gitbase/OAI/NumberTheory/Vojta/Unbounded/LinearForms/Bounds.lean}
{linear forms theorem} the basis size, number of bases and number of
values here are $2,3,3$. Its factor is $2+100\cdot2^2\cdot3/E$.
At field exponent $1$ the cost is $f(1+\log\rd(F))$.
The theorem supplies a computable degree function evaluated at $(2,3,E)$
and an existential constant for \eqref{eq:frame-certificate}.
In the
\href{\gitbase/OAI/NumberTheory/Vojta/Unbounded/LinearForms/UniformBoundOfObstruction.lean}
{deduction from the finite obstruction}, failure for arbitrarily large
constants is used to select a separated list of failures. This argument
as stated supplies no numerical upper bound for the constant.
The proposition reduces the required additional estimate to a bound for
$K$ at one fixed frame and one $E>1200$, even just for the indicated
selection on the twists. It does not supply that estimate.

\subsection{From one deficient twist to a list of separated heights}
\label{sec:root-amplification}
The points of \eqref{eq:rk} have a special feature. The height of
$\xi\gamma^k$ is $kh$, whereas its contacts with zero and infinity
have total weight at most $2h$. This allows us to take roots of a
\emph{single} point at many different scales while retaining a strict
deficit in the three-point inequality.

For a number field $L$ and $z\in L\setminus\{0,1\}$ write
\[
 \mathcal B(L)=[L:\QQ](1+\log\rd(L)),\quad
 \mathcal R_L(z)=N_L^{(1)}(z),\quad H(z)=H_L(1,z,1-z).
\]
At finite places the maximum for the triple equals the maximum
for $(1,z)$. At infinity the third coordinate increases the maximum
by a factor at most two. Hence
\begin{equation}\label{eq:root-projective}
       h_L(z)\le H(z)\le h_L(z)+\log 2 .
\end{equation}
We isolate the estimate needed by the argument. Its parameters must
be supplied \emph{before} choosing $n$ or the pair.

\begin{definition}[Separated heights]\label{def:sep}
For an integer $E\ge2400$, write $\mathcal L(E;D,A,\Lambda,l)$
for the following assertion with positive integers $D,A,\Lambda,l$,
$\Lambda\ge2$. There is a nonzero homogeneous $\Psi\in\QQ[U,V]$ of degree
at most $D$ such that in any one number field $L$ there is no list
$z_1,\ldots,z_l\in L\setminus\{0,1\}$ with
\begin{align*}
 \Psi(1,z_i)&\ne0,\qquad H(z_i)\ge A\mathcal B(L),\\
 \mathcal R_L(z_i)&<(1-1200/E)H(z_i) \qquad(1\le i\le l),\\
 H(z_{i+1})&\ge\Lambda H(z_i) \qquad(1\le i<l).
\end{align*}

We also use a weaker assertion $\mathcal L_{\rm set}(E;D,A,\Lambda,l)$.
It excludes $l$ finite sets $Z_1,\ldots,Z_l$ in a single
$L\setminus\{0,1\}$, each of size $D+1$, such that every element
satisfies the height lower bound and strict radical deficit above
and
\[
   \min_{z\in Z_{i+1}}H(z)\ge\Lambda\max_{z\in Z_i}H(z)
             \qquad(1\le i<l).
\]
There is no condition involving $\Psi$ in this version.
\end{definition}

The first assertion implies the second. In each set there is an
element outside the zero locus of $\Psi(1,X)$, since this polynomial
has at most $D$ roots. The converse is unnecessary. The direct argument in Section~\ref{app:direct14} uses the second assertion alone.

Appendix~\ref{app:lists} gives a conditional choice of parameters,
isolating two precise quantitative inputs associated with \cite{CheckedLF}. We keep the list
assertion explicit in the following theorem so it can also be used with
other bounds. Knowing only that some $A,\Lambda,l$ exist would lose
effectivity at precisely this point.

\begin{lemma}[Root fields and contacts]\label{lem:root-cost}
Use $F,r,k,x=x_\xi$ as in \eqref{eq:average-eff}. Let $m$ be a power of
two and put
\[
       L=L_0(\zeta_{rm},\alpha^{1/m},\beta^{1/m}).
\]
Any choices of the two roots suffice. Then $F\subseteq L$ and
\begin{equation}\label{eq:root-field}
 [L:\QQ]\le4rm^3,\qquad
 \log\rd(L)\le\log(16rm)+2m\log2+4h.
\end{equation}
For any integer $D\ge0$, if $d\mid m$ and $d>D$, at least $D+1$ of the roots $z^d=x$ in $L$
satisfy
\begin{equation}\label{eq:root-count}
 h_L(z)=kh/d,\qquad
 \mathcal R_L(z)\le 2h+\log2+\frac{\mathcal R_F(x)}{d-D}.
\end{equation}
\end{lemma}
\begin{proof}
The field contains the $m$th roots of $\xi$ and of $\gamma$, and
all $m$th roots of unity. It therefore contains all $d$ roots at
each level $d\mid m$. Apply the discriminant argument of
\namedref{Lemma}{lem:field} at $rm$. Before the two radicals are
adjoined the degree is at most $4rm$ and the root discriminant at most
$16rmM^2$. At either adjunction, let $e\le m$ be the actual relative
degree. The adjoined element is integral. At each embedding of the
base of this step all $e$ conjugates have modulus at most $M^{1/m}$,
by \namedref{Lemma}{lem:size}. The squared Vandermonde product has
modulus at most $(2M^{1/m})^{e(e-1)}$. The relative field discriminant
divides the relative power-basis discriminant, so the root discriminant
increases by a factor at most $(2M^{1/m})^{e-1}\le2^m M$.
This also covers $e=1$. Multiplication gives \eqref{eq:root-field}.

For $y\in L^\times$ each term defining $h_L(y^d)$ is $d$ times the
corresponding term of $h_L(y)$. At a finite place
$\max(0,-v_{\mathfrak P}(y^d))=d\max(0,-v_{\mathfrak P}(y))$,
and the corresponding identity at an embedding is immediate.
For $x\in F^\times$ the archimedean and nonarchimedean sums defining
$h_L(x)$ scale from those in $F$ by $[L:F]$, by extension of
embeddings and $\sum_{\mathfrak P\mid\pp}e(\mathfrak P/\pp)f(\mathfrak P/\pp)=[L:F]$.
The degree in the denominator cancels this factor.
Thus $d h_L(z)=h_L(x)=h_F(x)=kh$.
If a root has a zero or pole at a finite place, the equality
$z^d=\xi(\alpha/\beta)^k$ implies that its residue characteristic
divides $Q$. By \eqref{eq:pabove} the total normalized cost is at most
$\log\rad(|Q|)\le\log |Q|\le2h$.
Primes over $2$ cost at most $\log2$ by \eqref{eq:pabove}.

At any other prime ideal of $L$ where a root reduces to $1$, $x$ is
a unit reducing to $1$. The ratios of the roots are $d$th roots of
unity, which reduce distinctly since $d$ is a power of two. At most
one root therefore contributes. For a prime $\pp$ of $F$ the total
normalized weight above it satisfies
\[
 \frac{\sum_{\mathfrak P\mid\pp}\log\Nm\mathfrak P}{[L:\QQ]}
 =\frac{\sum_{\mathfrak P\mid\pp}f(\mathfrak P/\pp)}
 {[L:F]}\frac{\log\Nm\pp}{[F:\QQ]}
 \le\frac{\log\Nm\pp}{[F:\QQ]}.
\]
Thus these contacts with $1$, summed over all $d$ roots, cost at
most $\mathcal R_F(x)$. Order the individual costs increasingly.
Writing these ordered costs as $a_1\le\cdots\le a_d$ gives
$(d-D)a_{D+1}\le\sum_{i=D+1}^d a_i\le\mathcal R_F(x)$. This proves \eqref{eq:root-count}
for the first $D+1$ roots. At least one avoids any specified nonzero
homogeneous binary polynomial of degree at most $D$.
\end{proof}
\begin{theorem}[An effective threshold on the twists]\label{th:root-transfer}
Fix rational $0<\eta<1$ and take $E=\lceil4800/\eta\rceil$.
Suppose $\mathcal L_{\rm set}(E;D,A,\Lambda,l)$ holds. Let $d_*$ and $t$ be the
least powers of two with $d_*\ge4(D+1)/\eta$ and $t>2\Lambda$.
Set $m=d_*t^{l-1}$. Take the least even $j\ge64$ satisfying
\begin{equation}\label{eq:j-root}
 2^{j/2}\ge\max\left\{\frac{20m}{\eta},
             4Am^4[7+3(4+m+j)+6m]\right\}.
\end{equation}
For every real Lehmer pair and every $n\ge N_{\rm root}(\eta):=2^j$,
all twists in \eqref{eq:rk} satisfy
\begin{equation}\label{eq:root-high}
        N_F^{(1)}(x_\xi)>(1-\eta)kh .
\end{equation}
\end{theorem}
\begin{proof}
The exponential on the left of \eqref{eq:j-root} eventually exceeds
both terms. For $n\ge 2^j$ we have $\log n\ge64\log2>32$, so
\namedref{Lemma}{lem:r} gives $k\ge n^{3/4}\ge2^{j/2}\ge20m/\eta$.
As $r/k\le n^{-1/2}$, \eqref{eq:root-field} and $1/h<3$ imply
\[
 \frac{A\mathcal B(L)}{kh/m}
 \le\frac{4Am^4}{\sqrt n}
          [7+3\log(16rm)+6m]\le1.
\]
To check the constants, note that
\[
 \frac{1+\log\rd(L)}{h}
 \le \frac{1+\log(16rm)+2m\log 2}{h}+4
 \le 7+3\log(16rm)+6m .
\]
Replace $r$ by $n$ in the bracket and put $c_m=7+3\log(16m)+6m$.
The derivative of $(c_m+3\log n)/\sqrt n$ equals
$(6-c_m-3\log n)/(2n^{3/2})<0$. At $n=2^j$ we have
$\log(16mn)\le4+m+j$, so \eqref{eq:j-root} gives the last inequality.

Assume $\mathcal R_F(x)\le(1-\eta)kh$ for one twist. Use the same field
$L$ at all orders $d=d_*t^i$, $0\le i<l$. Choose $D+1$ roots at
each order by \namedref{Lemma}{lem:root-cost}. Let $z$ be any of these.
Since $D/d\le\eta/4$, we obtain
\begin{align*}
 \frac{\mathcal R_L(z)}{h_L(z)}
 &\le \frac{(2+\log2/h)d}{k}+\frac{1-\eta}{1-D/d}\\
 &\le \frac{\eta}{4}+\frac{1-\eta}{1-\eta/4}
 \le 1-\frac{\eta}{2}<1-\frac{1200}{E}.
\end{align*}
For the first term, $2+\log2/h<5$ and $d/k\le m/k\le\eta/20$.
For the second, $1-(1-\eta)/(1-\eta/4)=3\eta/(4-\eta)\ge3\eta/4$.
The strict final comparison follows from $1200/E\le\eta/4$.
By \eqref{eq:root-projective} this is also a strict deficit relative
to $H(z)$. All the projective heights are at least $kh/m\ge
A\mathcal B(L)\ge1$. For successive orders $d,td$ the ratio of the
larger to the smaller projective height is at least
\[
 \frac{kh/d}{kh/(td)+\log2}\ge t/2>\Lambda
\]
because $kh/(td)\ge kh/m\ge1$. This ratio holds for every pair of choices at
adjacent levels. Reversing the order gives the forbidden sets. This contradiction proves \eqref{eq:root-high}.
\end{proof}

\begin{corollary}[The three bases and Stewart's constant]\label{cor:root-c}
Use either assertion of Definition~\ref{def:sep} at $E=76800$ and set $\eta=1/16$.
Choose $j_*$ to be the least even integer at least both the $j$
of \eqref{eq:j-root} and $32\cdot3^{50}$ with
$2^{j_*/2}\ge10^5 j_*^2$. Put $N_*=2^{j_*}$.
On the twists with $n\ge N_*$ the inequality
\eqref{eq:frame-certificate} at the \emph{target} parameter $2400$
holds with $K=1$, even with the entire additive term deleted.
For $n\ge N_*$ we have $P_n^*>\ph(n)^2h/32$, and for every $n>2$
an admissible constant in \eqref{eq:stewart} is
\begin{equation}\label{eq:root-C}
                  C_{\rm root}=2^{-j_*}.
\end{equation}
\end{corollary}
\begin{proof}
The left side of \eqref{eq:frame-certificate} is at most $3H(x)$,
with equality for the maximizing selection already used there. At
parameter $2400$ it suffices that $\mathcal R_F(x)\ge H(x)/2$.
By \eqref{eq:root-high} we have $\mathcal R_F(x)>15kh/16$.
Since $kh\ge1$ and $\log2<7/8$, this exceeds $(kh+\log2)/2$.
The proof of \namedref{Corollary}{cor:constant} requires the height
inequality only at these twists. Its estimates apply with $C_*=1$,
since $N_*$ satisfies \eqref{eq:N}. Thus $P_n^*>\ph(n)^2h/32>
\ph(n)^2/96$ there. Since $N_*>2^{40}$ and $1/N_*<1/96$,
\namedref{Corollary}{cor:initial14} gives $1/N_*=2^{-j_*}$ for
every $n>2$, proving \eqref{eq:root-C}.
\end{proof}

The value $K=1$ here is a statement on an effective tail of a specific
family. The cost of effectivity is in $N_*$, which depends on the list
parameters. In particular this proof does not assign a numerical value
to the general constant $C_{1/16}$ of \eqref{V}.
\subsection{A single additive bound including the earlier twists}
\label{sec:all-twists}
For Stewart's inequality the estimate below $N_*$ in the preceding
proof is already sufficient. For the separate problem of
\eqref{eq:frame-certificate}, the heights of the pairs are unbounded
even at one fixed index. Combining the list estimate with the integer
threshold gives an explicit answer on the full range $\log n\ge32$
used for the divisor choice in \eqref{eq:rk}.

\begin{proposition}\label{prop:K-all}
Assume either exclusion in \namedref{Corollary}{cor:root-c} and
\eqref{eq:integer-height}. Write $N_*=2^{j_*}$, allowing any
enlargement of this cutoff. Choose an integer $J_*$ and put
\[
 J_*\ge 10\max\{8,\log j_*\},\qquad
       \nu=1/(8J_*),\qquad K_{\rm all}=H_\nu+4 .
\]
For a choice using only integer arithmetic one can replace
$\log j_*$ by the binary length of $j_*$.
For every real Lehmer pair, every index $n$ with $\log n\ge32$
and every twist in
\eqref{eq:rk}, \eqref{eq:frame-certificate} holds with $E=2400$,
$K=K_{\rm all}$ and exceptional polynomial $1$.
\end{proposition}
\begin{proof}
Only $n<N_*$ remains. The absolute radical $\mathcal R_F(\xi\gamma^k)$
is the same for all primitive $\xi$ of order $r$. Indeed $F$ is Galois
over $\QQ$. An automorphism taking $\xi$ to another primitive root
$\xi'$ sends $\gamma$ to $\gamma$ or $\gamma^{-1}$. In the latter case
compose with complex conjugation, which fixes $\gamma$, to reach
$(\xi'\gamma^k)^{-1}$. Both conjugation by a field automorphism and
inversion preserve the set of places counted, up to permutation with
unchanged norms. For inversion use that an element of valuation zero
has the same contact with $1$ as its inverse.

Use the divided integer triple of \namedref{Lemma}{lem:rational} and
write $c$ for its largest entry. If $\log c<H_\nu$, then
$2nh\le\log c+\log4$ and
\[
       H(x)/2\le(H_\nu+\log4)/4+(\log2)/2\le K_{\rm all}\mathcal B(F).
\]
Otherwise the calculation in
\namedref{Proposition}{prop:rational-explicit}, applied directly with
$\nu$, gives $\calD(W)\le(2\nu n+33)h$ for
$W=\prod_{b\mid n,\,b>2}B_b$. Only the height condition on $c$ is used
for this estimate.

Write $U=\Phi_r(\alpha^k,\beta^k)$. The identity
\[
 \Phi_r(X^k,Y^k)=\prod_{\substack{b\mid n\\ b/(b,k)=r}}\Phi_b(X,Y)
\]
follows by matching the simple roots at $Y=1$ and homogenizing.
Let $W'$ be the product on the right evaluated at the pair, omitting
$b=1,2$. Then $W'\mid W$. The product of the omitted factors
has absolute value at most $4M^2$, including when one or both are absent. The error bound in \eqref{eq:size} is
$2\tau(r)h$ because $1-|\beta/\alpha|^{kb}\ge1-|\beta/\alpha|$
for every $b\ge1$. Subtracting $\calD(W')\le\calD(W)$ gives
\[
 \log\rad(W')\ge k\ph(r)h-(2\tau(r)+35+2\nu n)h-\log4.
\]
For $p\mid W'$ with $p\nmid 2rQSD_0$, the field $F$ is unramified at
$p$ by the discriminant calculation in \namedref{Lemma}{lem:field}.
At every prime above $p$ exactly one primitive twist meets $1$,
since $U$ vanishes there and the $r$th roots remain distinct.
Summing over all twists thus counts exactly $\log p$ at this prime,
by \eqref{eq:pabove} with all ramification indices one. Removing the
excluded primes costs at most $\log(32r)+6h$. By equality of the counts,
\[
 \mathcal R_F(x)\ge kh-
       \frac{(2\tau(r)+41+2\nu n)h+\log(128r)}{\ph(r)}
 \ge(1-2\nu\rho(r))kh-80h.
\]
Indeed $\tau(r)/\ph(r)=\prod_{p\mid r}2/(p-1)\le2$ for squarefree $r$,
and $\ph(r)\ge\sqrt{r/2}$ gives $\log r/\ph(r)\le2$ since
$\log r/\sqrt r\le2/e$. In particular
\[
 \frac{2\tau(r)+41}{\ph(r)}
     +\frac{\log(128r)}{h\ph(r)}
 \le 4+41+3(5+2)=66<80 .
\]
Here we used $1/h<3$ and $\log128<5$. The remaining term is
$2\nu nh/\ph(r)=2\nu k\rho(r)h$.
Every prime dividing $r$ is at most $(\log n)/16<j_*$.
Put $y'=\max(e^8,j_*)$. By the Euler product estimate proved in
\namedref{Proposition}{prop:rational-explicit},
\[
 \rho(r)\le \prod_{p\le y'}(1-1/p)^{-1}\le10\log y'\le J_*.
\]
Thus $\mathcal R_F(x)\ge3kh/4-80h$. Since $k\ge e^{24}$, this exceeds
$(kh+\log2)/2\ge H(x)/2$. Both cases imply the desired three-basis
bound by the product formula as in \namedref{Corollary}{cor:root-c}.
\end{proof}

\begin{proposition}[A smaller height input for the original question]
\label{prop:weak14}
Assume only the assertion on sets of points in
Definition~\ref{def:sep} at $E=2400$. Compute $d_*,t,m,j$ as
in \namedref{Theorem}{th:root-transfer} with the numerical margin
$\eta=1/16$ and the parameters of this assertion. Take $N\ge2^j$
satisfying \eqref{eq:N-weak} for $\delta=3/8$ and $K=1$.
Then $C=N^{-1}$ works in \eqref{eq:stewart}.
\end{proposition}
\begin{proof}
Only the definitions of $d_*,t,m,j$ are used from
\namedref{Theorem}{th:root-transfer}. Its exclusion hypothesis at
$76800$ is unnecessary here. For $n\ge2^j$ those definitions give
$k\ge320m$, $D/d\le1/64$ on each selected level and
$kh/m\ge A\mathcal B(L)$. If $\mathcal R_F(x)\le3kh/8$,
\namedref{Lemma}{lem:root-cost} then gives $D+1$ roots per level with
\[
 \frac{\mathcal R_L(z)}{H(z)}
 \le\frac1{64}+\frac{3/8}{1-1/64}<\frac12=1-1200/2400.
\]
The first term uses $(2+\log2/h)d/k<5/320$. The second is
$24/63$, so their sum is strictly below $1/2$.
The lower height bound already proved and the factor $t/2>\Lambda$
between successive levels give the sets forbidden at $E=2400$. Averaging gives
\eqref{eq:average-eff} above $2^j$, even without the additive term.
Apply \namedref{Lemma}{lem:one-slope} and
\namedref{Corollary}{cor:initial14} with $b_\infty=1/384$.
\end{proof}

The last proposition concerns arbitrary multiplicity. The argument
at $E=76800$ also supplies a simple primitive prime above its cutoff.

\subsection{Which constants are effective?}\label{sec:constants-map}
Once \(P(B_n)>b_\infty\ph(n)^2\) with \(b_\infty>0\) holds from a known index \(N\),
the elementary argument in \namedref{Corollary}{cor:initial14} gives
\[
                     C=\min\{b_\infty,1/N\}\qquad (N\ge 2^{40}).
\]
This also applies on any stated subset of the indices. In the table
we may enlarge each cutoff to at least \(2^{40}\); all explicit height
thresholds for the simple-prime conclusion already exceed this value.
Every computability assertion uses numerical bounds for the data in its
row. The last two rows assume a quantitative polynomial certificate,
denoted (J), and an obstruction for sets of points in a single number
field, denoted (F$_1$). Their full statements and parameters are in
Section~\ref{app:quant}. Put \(\mathsf T_0=512\) and \(\mathsf T_{i+1}=2^{\mathsf T_i}\).

\begin{table}[!htbp]
\centering\small
\caption{Constants in \(P(B_n)>C\ph(n)^2\). The rows cover all real
Lehmer pairs and every \(n>2\), except for the indicated restriction
in the integer-height row.}\label{tab:constants-new}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}
>{\raggedright\arraybackslash}p{.355\linewidth}
>{\raggedright\arraybackslash}p{.255\linewidth}@{}}
\toprule
Height or radical input & Data and cutoff & Admissible \(C\)\\
\midrule
\eqref{V}, qualitative &
Existential \(C_{1/16}\), \namedref{Corollary}{cor:constant} &
An absolute \(C>0\) exists\\
\eqref{V} at \(\eta=1/16\) &
Known \(C_*\ge C_{1/16}\), \(N\) from \eqref{eq:N} & \(1/N\)\\
Radical \eqref{eq:eff-rad} &
\(b,N_0,N\) in \namedref{Proposition}{prop:effective-radical} &
\(\min\{b/24,1/N\}\)\\
Average \eqref{eq:average-eff} &
\(\delta,K,N_0,N\) in \namedref{Lemma}{lem:one-slope} &
\(\min\{\delta/144,1/N\}\)\\
Integer height \eqref{eq:integer-height} &
Only \(\rho(n)\le J\), \(N_J\) from \eqref{eq:growing-rho} &
\(1/N_J\)\\
\eqref{eq:integer-height} and \eqref{eq:frame-certificate} &
Given \(D,K\) and \(N\) as in \namedref{Proposition}{prop:degree-certificate} &
\(1/N\) at \(E=2400\) or \(19200\)\\
Announced inequalities of Section~\ref{sec:explicit-input}, each assumed separately &
\eqref{eq:alp14} for all points, or \eqref{eq:alp0} for the twists &
\(2^{-2^{1048578}}\) or \(2^{-2^{10370}}\), respectively\\
Separated sets, Definition~\ref{def:sep}, with given parameters &
\(E=2400\) in \namedref{Proposition}{prop:weak14},
or \(E=76800\) in \namedref{Corollary}{cor:root-c} &
\(1/N\) or \(2^{-j_*}\), respectively\\
(J) and (F$_1$) in Section~\ref{app:quant} &
\(E=76800\), cutoff \(N\) constructed in \namedref{Corollary}{cor:closedC} &
\(1/N\)\\
(J) and (F$_1$) in Section~\ref{app:quant} &
Internal \(E=2400\) or \(76800\), Corollaries~\ref{cor:smaller15} and~\ref{cor:tower} &
\(1/\sqrt{\mathsf T_5}\)\\
\bottomrule
\end{tabular}
\end{table}

For the announced input \eqref{eq:alp14}, choose \(j=2^{1048578}\),
\(N=2^j\) and \(C_*=B_{\rm ht}m_{\rm ht}^{m_{\rm ht}}\) from Section~\ref{sec:explicit-input}.
Then \(j\ge32\cdot3^{50}\) and
\[
 \log_2(10^5 C_*j^2)
 <17+2^{1048576}+131072\cdot2^{131072}+2\cdot1048578
 <2^{1048577}=j/2 .
\]
In fact $\log N/16>j/32\ge3^{50}$ and
$\sqrt N=2^{j/2}>10^5C_*j^2>10^5C_*(\log N)^2$.
Thus \eqref{eq:N} holds, and the tail coefficient \(1/96\) exceeds
\(1/N\). Under \eqref{eq:alp0} the proof of
\namedref{Corollary}{cor:weak-effective} gives the tail coefficient
\(1/432\) at \(j=2^{10370}\). Applying the same initial-range bound
gives the second value in the table. These numerical specializations
rely on the announced premises described in Section~\ref{sec:explicit-input}.

The internal parameter in (J) and (F$_1$) can be smaller than the
parameter required for the separated-set assertion.
\namedref{Corollary}{cor:smaller15} derives the exclusion at \(76800\)
from the two inputs at \(2400\). Using the integer threshold as an
additional input gives \(K=\mathsf T_6\) for the earlier twists in
\namedref{Proposition}{prop:K-all}. The all-index constant in the last
row already follows from (J) and (F$_1$).

\subsection{The quantifiers in the effective bound}\label{sec:comparison14}
For every prescribed pair the elementary argument gives
\(P(B_n)\ge n-1\) for \(n\ge2^{20}\).
It provides the common initial-range estimate used in
Table~\ref{tab:constants-new}. Under \eqref{V}, the uniform simple
mass gives a quadratic lower bound at every sufficiently large index;
a specified \(C_{1/16}\) makes its threshold computable.
The set exclusion at \(E=2400\) with known parameters suffices for
the greatest prime factor with unrestricted multiplicity.
At \(E=76800\) the root argument also yields a simple primitive prime
beyond the effective cutoff.

\section{An explicit Stewart constant from two quantitative inputs}\label{app:lists}
This appendix gives the numerical content of one implication in
Section~\ref{sec:root-amplification}. Fix the two assumptions (J) and
(F$_1$) of Section~\ref{app:quant} at the single parameter $E=2400$.
Put $\mathsf T_0=512$ and $\mathsf T_{i+1}=2^{\mathsf T_i}$.
We will derive the absolute choice $C=1/\sqrt{\mathsf T_5}$ for
every $n>2$ and every real Lehmer pair. Only these stated quantitative
inputs enter the implication. Their status is discussed in
Section~\ref{app:finite-obstruction}. The formal checks in
\cite{SuthABC} concern a different, qualitative conclusion about
the varying-field inequality.

The objective is to exclude a separated list of finite sets of points
in one field, with the parameters of \namedref{Definition}{def:sep}
fixed in advance. The choice of roots in
\namedref{Theorem}{th:root-transfer} then gives an effective
threshold for the original cyclotomic twists.

A digit plan expresses the three coordinates, up to a common nonzero
scalar, by integer polynomials evaluated on a short list of algebraic
integers. The probes are matrices of coefficients of translated
polynomials. A deficit in the radical forces small entries, on average
over places, in a suitable block of these matrices. The obstruction
limits the number of separated heights for which a single plan can
produce simultaneously the small entries and the polynomial
identities below.

\subsection{The jet parameters and the number of possible digit plans}
\label{sec:jet-probes}
Fix an integer $E\ge2400$. For $z\in L\setminus\{0,1\}$ take the triple
$a=(1,z,1-z)$ and the three ordered pairs of coordinates in
Section~\ref{sec:exception-degree}. The reference pair is $(1,z)$.
Write $H=H(z)$ for the absolute projective height of $a$ in logarithmic
normalization. The radical of the triple is $\mathcal R_L(z)$. At
each place omit a coordinate of maximal absolute value. Its local
loss is zero, so the mean of the sum of the selected losses is $3H$ by the
product formula. In the notation of
\lfsource{ProbePlan/ProbeSavings}{\texttt{Win}} in \cite{CheckedLF},
the strict inequality required of this triple is therefore
\begin{equation}\label{eq:jet-win}
        \mathcal R_L(z)<(1-1200/E)H.
\end{equation}
Indeed the coefficient subtracted from $3$ is $2+100\cdot2^2\cdot3/E$.
The local convention in \lfsource{LocalLoss}{\texttt{LocalLoss}}
uses absolute values extending those on $\QQ$ and weights them
by the local degrees. Multiplying the logarithms by those weights
recovers the convention in Section~\ref{sec:exception-degree}.

\step{The parameters of the polynomial calculation}
The jet calculation has two variables and three bases. Specialize
\lfsource{JetCount/Degree}{\texttt{JetCount.Degree}, lines 17--37}
and \lfsource{JetCount/WittPolynomial}{\texttt{wittPolynomialBound},
lines 63--82}. The two-dimensional specialization gives the following parameters.
The integer $q_1$ is the number of tests multiplied by the square
of the dilation, and $m_1$ is the number of Witt coordinates above
the initial one.
\begin{align*}
 c_1&=2(2\cdot 3^5)^2+1,\\
 q_1&=3\bigl(2(E+1)^2+1\bigr)\bigl(2(E+1)(10E+2)+1\bigr)^2,\\
 m_1&=3^{20+40E(2q_1+1)c_1}, \qquad
 s=m_1+1,\\
 T_{\rm jet}&=2(10E+2)\bigl(2(E+m_1+1)+m_1^3\bigr), \qquad
 \rho_0=1/T_{\rm jet} .
\end{align*}
With $j(u)=u(u+1)$ and $g(u)=6j(j(u))$, let
$D=g^{\circ m_1}(T_{\rm jet})$. This is the iteration in
\ntsource{ABC/Zero/Statement}{\texttt{Zero.rise}}.
In particular $s\ge10^6$ and $0<\rho_0\le1/(10E)$.

\step{Uniform bounds for the digit choices}
Put
\[
 t_0=E^3+5,\qquad k_0\ge E(E+1)t_0,\qquad
 a_0=1+k_0t_0,\qquad P_0=(k_0+1)^{t_0},
\]
where $k_0$ is an integer. We claim that the choices of digit polynomials
for all triples satisfying
\begin{equation}\label{eq:jet-plan-limit}
 H\ge A_{\rm plan}\mathcal B(L),\qquad
 A_{\rm plan}=165E k_0(2+k_0t_0)
\end{equation}
belong to a common family of at most $P_0$ plans on $a_0$ variables.
We give a direct construction for this specialization of
\lfsource{ProbePlan/SavingsBound}{\texttt{savingsBound}, lines 14--44}.

The multiplicity vectors consist of the three coordinate vectors
multiplied by $E$, all $E^3-1$ nonzero vectors in
$\{0,\ldots,E-1\}^3$, and three additional unit vectors for corrections.
We count the last three separately even if their vectors have appeared
before. These are the patterns of
\lfsource{ProbePlan/LocalLosses}{\texttt{LocalLosses}} and the corrections
of \lfsource{ProbePlan/Factorization}{\texttt{Factorization}}.
Denote the resulting $t_0$ vectors by $(r_{ej})_{j=1}^3$.
A plan chooses lengths $1\le l_e\le k_0$ with
$\sum_e r_{ej}l_e\le k_0$ for each $j$. This gives at most $P_0$
choices. There is one base variable $X_*$ and $k_0$ digit variables per
factor. The polynomials are
\[
 g_e=\sum_{i=0}^{l_e-1} X_{e,i}X_*^i,\qquad
 G_j=\prod_e g_e^{r_{ej}} .
\]
Thus $\deg G_j\le k_0$ and the sum of the absolute coefficients of
$g_e$ is at most $l_e$. Write $\|g_e\|_1$ for this coefficient sum. The cost
$2+\sum_e\|g_e\|_1$ from
\lfsource{ProbePlan/Recovery}{\texttt{Recovery}, lines 42--49} is at most
$C_0=2+k_0t_0$. This also dominates $E(E^3+2)+1$, the threshold
for the factorization with $E^3+2$ original patterns.

\step{Two lattice estimates}
We give a direct proof of the factor and digit estimates needed for
this finite family. For this purpose let $f=[L:\QQ]$,
$\Delta=|\Delta_L|$ and
\[
 F_L=100+\log f+\tfrac12\log\Delta,\qquad
 w_i=(1+i/E)H/k_0\quad(0\le i\le4).
\]
Here $F_L$ is our own upper bound for the cost of the lattice
constructions. Since $\log f\le f$ and $\log\Delta=f\log\rd(L)$,
$1\le F_L\le 102\mathcal B(L)$. Thus \eqref{eq:jet-plan-limit} gives
\[
 C_0F_L\le H/(Ek_0)=w_{i+1}-w_i\quad(0\le i<4).
\]
Use the absolute values $|\cdot|_v$ extending those of $\QQ$, and let
$n_v$ be the local degree. In this calculation write
$\mathbb E_L U=f^{-1}\sum_v n_v U_v$ for a summable family $U=(U_v)_v$ and let $\chi_v$ be $1$ at
infinite places and $0$ elsewhere. In particular $\mathbb E_L\chi=1$.
For $v$ corresponding to a prime ideal $\pp$ put
$\delta_v=\log\Nm\pp/n_v$, so
$\log|x|_v=-v_\pp(x)\delta_v$ for $x\in L^\times$.

Write $r_1,r_2$ for the numbers of real places and complex pairs,
so $f=r_1+2r_2$.
In $\mathbb R^{r_1}\times\mathbb C^{r_2}$ with ordinary Lebesgue
measure the lattice of a nonzero fractional ideal $I$ has covolume
$2^{-r_2}\sqrt\Delta\,\Nm I$. Indeed the absolute embedding
determinant for an integral basis is $\sqrt\Delta$. Replacing each
pair of conjugate rows by real and imaginary parts contributes a
factor $1/2$. Passing to an integral ideal multiplies by its index,
and clearing denominators gives the fractional case.
For real numbers $t_v$ at the infinite places with
\[
 \sum_{v\mid\infty} n_v t_v\ge\log\Nm I+fF_L,
\]
there is $0\ne y\in I$ with $\log|y|_v\le t_v$ at every such place.
The product of intervals and disks of radii $\exp(t_v)$ is symmetric
and convex, of volume
$2^{r_1}\pi^{r_2}\exp(\sum_{v\mid\infty}n_vt_v)$.
This exceeds $2^f$ times the covolume since
$\exp(fF_L)>(2/\pi)^{r_2}\sqrt\Delta$. Apply
Minkowski's lattice point theorem \cite[Theorem~14.12]{SuthLat},
in real dimension $f$. Its volume comparison is unchanged by rescaling
Lebesgue measure, since both the volume and the covolume scale together.

We will also need simultaneous rounding. For $I=\OO_L$ and unit
radii, let $\mu_j$ be the least dilation of this body containing
$j$ real-linearly independent vectors of $\OO_L$. Minkowski's
second theorem \cite[Theorem~1.5.2]{FukGeom} gives
\[
 \prod_{j=1}^f\mu_j
 \le\frac{2^f\,2^{-r_2}\sqrt\Delta}{2^{r_1}\pi^{r_2}}
 =(2/\pi)^{r_2}\sqrt\Delta .
\]
The first minimum is
at least one since a nonzero algebraic integer has absolute norm at
least one. The minima are nondecreasing, so their product bounds
the largest minimum from above. Since $(2/\pi)^{r_2}\le1$, there
are $f$ real-linearly independent lattice vectors with all coordinates of modulus at most $\sqrt\Delta$.
Rounding the real coefficients of any vector in this basis to the
nearest integers gives an element of $\OO_L$ with simultaneous
error at most $f\sqrt\Delta/2\le\exp(F_L-2)$. This argument needs
only a basis of the real vector space.

\step{Splitting the local losses}
Set $\lambda_{vj}=\log\max_i|a_i|_v-\log|a_j|_v$ in the present
normalization. Let $R_v=\delta_v$ at a finite place where the three
orders differ in at least one pair, and $R_v=0$ everywhere else.
By the product formula and the definition of the truncated radical,
$\mathbb E_L\lambda_{\cdot j}=H$ and $\mathbb E_L R=\mathcal R_L(z)$.
We construct nonnegative $D_{ve}$ with
\[
  \sum_e r_{ej}D_{ve}=\lambda_{vj},\qquad
  \sum_e D_{ve}\le R_v+\frac1E\sum_j\lambda_{vj}.
\]
At infinity assign $\lambda_{vj}/E$ to the pattern equal to $E$
times the $j$th coordinate vector and zero elsewhere. At a finite place
$\lambda_{vj}/\delta_v=v_{\pp}(a_j)-\min_i v_{\pp}(a_i)$.
Write this integer as $E q_{vj}+s_{vj}$ with integers $q_{vj}\ge0$
and $0\le s_{vj}<E$. Assign $q_{vj}\delta_v$ to the corresponding
multiple of a coordinate vector. If $(s_{v1},s_{v2},s_{v3})$ is nonzero, assign
$\delta_v$ to this single remainder pattern. Every other assignment
is zero. This costs at most one extra $\delta_v$, only when $R_v$
is positive. The correction factors are unused at this stage.
All these quantities vanish outside finitely many places. Set
$b_e=\mathbb E_L D_{\cdot e}$, so $\sum_e r_{ej}b_e=H$.

\step{Exact factors with the local bounds}
For each of the $E^3+2$ original patterns set
$I_e=\prod_{v\nmid\infty}\pp_v^{D_{ve}/\delta_v}$,
where $\pp_v$ is the corresponding prime ideal. Its exponents
are nonnegative integers. Since
\[
 \sum_{v\mid\infty} n_v(b_e+F_L-D_{ve})
 = fF_L+\log\Nm I_e,
\]
the first lattice estimate gives $0\ne y_e\in I_e$ with
\[
 \log |y_e|_v\le\chi_v(b_e+F_L)-D_{ve}
\]
at every place, the finite inequalities following from divisibility.
Let $x_j=a_j/\prod_e y_e^{r_{ej}}$, with the product over these
original patterns. The errors
$\xi_{ve}=\chi_v(b_e+F_L)-D_{ve}-\log|y_e|_v$ are nonnegative
with mean $F_L$ for each $e$. Substitution gives
\begin{align*}
 \log|x_j|_v
 &=\log\max_i |a_i|_v-\chi_v H
     +\sum_e r_{ej}(\xi_{ve}-\chi_vF_L)\\
 &\le\log\max_i |a_i|_v-\chi_v H+E\sum_e\xi_{ve}.
\end{align*}
The last upper bound is independent of $j$. Taking the maximum
and then the mean gives
\[
 H_x:=\mathbb E_L(\log\max_j|x_j|_v)
 \le H-H+E\sum_e\mathbb E_L\xi_{\cdot e}=E(E^3+2)F_L .
\]
Here the equality $\mathbb E_L\xi_{\cdot e}=F_L$ uses
$\mathbb E_L\chi=1$, $\mathbb E_L D_{\cdot e}=b_e$ and the product
formula for $y_e$.

Put $I=(\sum_j x_j\OO_L)^{-1}$. At each finite place its order
is $-\min_j v_{\pp_v}(x_j)$. Consequently
$\log\Nm I=\sum_{v\nmid\infty}n_v\log\max_j|x_j|_v$.
Taking $t_v=H_x+F_L-\log\max_j|x_j|_v$ at infinity gives
$\sum_{v\mid\infty} n_vt_v=fF_L+\log\Nm I$.
Choose $0\ne c\in I$ by the first lattice estimate. The three
correction factors are $cx_j\in\OO_L$, of logarithmic size at
infinity at most $H_x+F_L\le C_0F_L$. Denoting these also by $y_e$
on the correction indices, we now have
\[
 \prod_e y_e^{r_{ej}}=ca_j,\qquad
 \log|y_e|_v\le\chi_v(b_e+C_0F_L)-D_{ve}.
\]
In this display the full index set is used, with $b_e=D_{ve}=0$
on the correction indices.

\step{Choosing and fixing the digit array}
Let $l_e=1+\lfloor b_e/w_1\rfloor$. Then
\[
 \sum_e r_{ej}l_e\le H/w_1+Et_0
       =\frac{Ek_0}{E+1}+Et_0\le k_0 .
\]
Every vector has a positive coordinate, so $l_e\le k_0$.
Moreover $b_e<l_e w_1$ and $C_0F_L\le w_2-w_1$, so
$b_e+C_0F_L\le l_e w_2$ since $l_e\ge1$.
Take $q=\lceil\exp(w_2)\rceil$. For each $e$ choose
$Q_{e,i}\in\OO_L$ approximating $y_e/q^i$ at all infinite
places with error at most $\exp(F_L-2)$ for $0\le i\le l_e$.
Use $Q_{e,0}=y_e$ and $Q_{e,l_e}=0$. The latter choice works
since $|y_e|_v\le\exp(l_e w_2)\le q^{l_e}$ at infinity.
The other choices follow from simultaneous rounding.
Set $u_{\rm base}=q$ in the slot $X_*$ and
$u_{e,i}=Q_{e,i}-qQ_{e,i+1}$ for $0\le i<l_e$,
using zero for every unused digit. In particular
\[
 g_e(u)=\sum_{i=0}^{l_e-1} q^i(Q_{e,i}-qQ_{e,i+1})
       =Q_{e,0}-q^{l_e}Q_{e,l_e}=y_e.
\]
At an infinite place subtract $y_e/q^i$ from $Q_{e,i}$ and
$y_e/q^{i+1}$ from $Q_{e,i+1}$. These two subtractions cancel
in $u_{e,i}$ and give the digit estimate
\[
 |u_{e,i}|_v\le(1+q)\exp(F_L-2)
   \le\exp(w_2+F_L)\le\exp(w_3).
\]
Here $1+q\le3\exp(w_2)$ and $F_L\le w_3-w_2$. The same final
bound holds for $u_{\rm base}$, and $w_3\le 2H/k_0$. Thus $u\in\OO_L^{a_0}$
satisfies $G_j(u)=ca_j$ and the full local condition
\[
 \log|g_e(u)|_v\le\chi_v l_e w_2-D_{ve}.
\]
Together with the splitting identities, this is
\lfsource{ProbePlan/Matching}{\texttt{Matches}, lines 18--37}.
Compare \lfsource{ProbePlan/Digits}{\texttt{to\_digits}, lines 42--81}
and \lfsource{ProbePlan/Construction}{\texttt{digits}, lines 82--129}.
The ratio of the two reference entries is $z$ since $c\ne0$.
Both the polynomial plan and its
digit array are now fixed before choosing a polynomial scale or a
prime of reduction.

\step{Savings for each probe matrix}
We use the probe matrices of
\lfsource{ProbePlan/Format}{\texttt{ProbePlan.Format}, lines 48--90}.
For an integer scale $T\ge2E$ put $J=\lfloor\rho_0 T\rfloor$. If $b$ is one of the
three pairs, write $r_e(b)=\sum_{j\in b}r_{ej}$ and set
\[
 d_e(b)=\max\left\{0,
 \left\lfloor T\left(\frac{r_e(b)-1}{2}-\frac{r_e(b)}E\right)\right\rfloor-2J\right\},
 \quad G_b'=\prod_e g_e^{d_e(b)}.
\]
For a multi-index $i=(i_1,\dots,i_{a_0})$ of nonnegative integers,
write $X^i=\prod_{x=1}^{a_0}X_x^{i_x}$, of degree $\sum_x i_x$.
Identify the base slot and all digit slots with $1,\ldots,a_0$ in
a fixed order. The rows in block $b$ are indexed by these monomials
of degree at most
$L_b=(k_0+1)T-\sum_e d_e(b)l_e$. This is nonnegative since
$d_e(b)\le Tr_e(b)/2$ and each of the two length budgets is at most
$k_0$. The common column indices are monomials in $a_0$ variables of total degree
at most $J$. For a row $(b',i)$ and a column $j$ the probe for $b$
has entry
\[
 \mathsf P_b(u)_{(b',i),j}
 =\begin{cases}
 [X^j]\bigl((u+X)^i G'_b(u+X)\bigr)& b'=b,\\
 0 & b'\ne b ,
 \end{cases}
\]
where $[X^j]$ means coefficient extraction. This fixes a common
row set for all three matrices and makes their supports disjoint.

Let $m_e(b)=\max\{d_e(b)-J,0\}$. For every nonzero entry $s'$ of
this matrix we claim
\[
 \log|s'|_v\le
 \chi_v T(1+6/E)H-\sum_e m_e(b)D_{ve}.
\]
Indeed each term contributing to a coefficient of degree at most
$J$ uses at most $J$ nonconstant terms from the factors in total.
It therefore uses at least $m_e(b)$ constant terms $g_e(u)$ for
each $e$. At a finite place integrality bounds all other terms by
one in absolute value. The ultrametric inequality proves the claim
there.

At infinity take coefficient sums of absolute values at the given
embedding. The sum for $(u+X)^i$ is at most
$(1+\exp(w_3))^{L_b}\le\exp(L_bw_4)$ since $w_4-w_3\ge C_0$.
For $g_e(u+X)$ the sum is at most
\[
 l_e(1+\exp(w_3))^{l_e}
 \le\exp(l_e w_4-1).
\]
Indeed $\log l_e+l_e\log 2+1\le l_e C_0$ by $C_0\ge3$.
Even after multiplying the absolute value of its constant term
by $\exp(D_{ve})$, the modified sum is at most
\[
 \exp(l_e w_4-1)+\exp(l_e w_2)\le\exp(l_e w_4).
\]
This uses the local bound on $g_e(u)$, $w_4-w_2\ge1$ and $2<\exp(1)$.
In the product of these modified sums each contributing term has
thus been multiplied by at least $\exp(\sum_e m_e(b)D_{ve})$.
The full product, including the monomial, is at most
$\exp((k_0+1)T w_4)$. Finally
$(1+1/k_0)(1+4/E)\le1+6/E$ since $k_0\ge E\ge4$.
This gives the asserted bound and in particular the upper bound
$3TH$ on logarithms at infinity.

As $1+3J\le T/E$ by $T\ge2E$ and $\rho_0\le1/(10E)$,
\[
 m_e(b)\ge T\left((1/2-2/E)r_e(b)-1/2\right).
\]
For $r_e(b)=0$ the right side is negative. For $r_e(b)\ge1$,
the loss from the floor and the two truncations is at most $1+3J$,
which is at most $Tr_e(b)/E$. Multiplying by $D_{ve}$ and summing
now gives
\[
 \frac1T\sum_e m_e(b)D_{ve}\ge
 (1/2-2/E)\sum_{j\in b}\lambda_{vj}
 -\tfrac12\left(R_v+\frac1E\sum_j\lambda_{vj}\right).
\]
At each place choose the pair $b(v)$ omitting a maximal coordinate,
so the selected sum of losses is the full sum. The common bound
$\chi_v T(1+6/E)H-\sum_e m_e(b(v))D_{ve}$ has finite support.
Its mean divided by $T$ is at most
\[
 (1+6/E)H-(1/2-2/E)3H
      +\tfrac12\bigl(\mathcal R_L(z)+3H/E\bigr)
 =\frac{\mathcal R_L(z)-H}{2}+\frac{27H}{2E}.
\]
Thus \eqref{eq:jet-win} gives a mean strictly below $-H/E$ after
division by $T$. In fact we will also use the sufficient condition
\[
                   \mathcal R_L(z)\le (1-29/E)H.
\]
It gives a mean at most $-H/E$ by direct substitution. This relaxation
comes from the displayed calculation. Under the original strict
condition compare
\lfsource{ProbePlan/GlobalSavings}{\texttt{saving}, lines 84--116}.
The upper bounds and the common bound for the selected matrix pass
to any number field extension by pulling back along restriction
of places. The sum of the normalized weights above a given place
equals its weight by the local degree formula. Thus the mean is
preserved, as in
\lfsource{ProbePlan/BaseChange}{\texttt{HasSavings.map}, lines 27--46}.

\step{Dimensions of the probe matrices}

Set $M_0=(k_0+2)T_{\rm jet}$ and $n_0=2+a_0 M_0$. The ratio of row count
to column count is at most $3M_0^{a_0}$. Indeed
$(k_0+1)T+1\le M_0(J+1)$ since $T<T_{\rm jet}(J+1)$, so for every $i\ge1$
we also have $(k_0+1)T+i\le M_0(J+i)$. With the binomial formula
for counting monomials, the contribution of a single block to the
ratio is at most
\[
 \frac{\binom{(k_0+1)T+a_0}{a_0}}{\binom{J+a_0}{a_0}}
 =\prod_{i=1}^{a_0}\frac{(k_0+1)T+i}{J+i}\le M_0^{a_0}.
\]
Consequently the logarithm of the ratio is at most
$\log3+a_0\log M_0\le n_0$. To check polynomial growth independently,
take $T\ge n_0\ge\max\{3,k_0+2\}$. The column count is at most
$(J+1)^{a_0}\le T^{2a_0}$, and the row count is at most
$3((k_0+1)T+1)^{a_0}\le3T^{2a_0}\le T^{2a_0+1}$.
Compare \lfsource{ProbePlan/SizeBounds}{\texttt{dimensions}, lines 24--58}.

\subsection{The two quantitative inputs}\label{app:quant}
The following assumptions specify the polynomials, arrays, estimates
and order of choices used in the proof.

\step{Parameters in order of evaluation}
Fix $E\ge2400$ integral. First compute $s,T_{\rm jet},\rho_0,D,t_0$ by
Section~\ref{sec:jet-probes}. The still free parameter $k_0$ will be
fixed below. Define, in order,
\begin{align*}
 A_{\rm enc}&=\max\left\{100,4,s,\binom{s+3}{4}\right\}^{100},
 & d_0&=\binom{s+4}{5},\\
 S_0&=\max\{10^{10},64d_0,s+3,T_{\rm jet},E\},
 & Z&=3^{S_0^{215}},\\
 \sigma_0&=(50d_0^3S_0^7 Z)^{-1},
 & U&=2/\sigma_0^2+1,\\
 R&=1+7U+Z,
 & V&=10U(U+2),\\
 b_0&=\max\{S_0^{215},2R\},
 & C_{\rm tr}&=2(2b_0 Z+5V).
\end{align*}
Here $V$ is a numerical factor internal to this calculation.
The digit length, dimension, plan count and height threshold are
\begin{align*}
 k_0&=\max\{E(E+1)t_0,4S_0^4(4C_{\rm tr}+S_0^{215}Z)\},\\
 a_0&=1+k_0t_0,\qquad P_0=(k_0+1)^{t_0},\qquad
 A_{\rm plan}=165E k_0(2+k_0t_0).
\end{align*}
Let $M_0=(k_0+2)T_{\rm jet}$, $n_0=2+a_0M_0$, and let $Q_0$ be the least
power of two at least $n_0$. Set
\[
 n_c=Q_0^2,\qquad B=S_0^{200},\qquad A_{\rm obs}=(A_{\rm enc}+a_0)k_0.
\]
The required number of entries and the height separation factor are
\[
 N_{\rm sc}=\lceil\exp(1000n_c B)\rceil,\qquad
 b_{\rm sc}=1+64S_0\lceil\exp(100n_c B)\rceil .
\]
For the application to \namedref{Definition}{def:sep} use integer
majorants, so that no decision involving a real exponential is needed.
For every positive integer $v$ we have $\lceil\exp(v)\rceil\le
3^v$ because $e<3$ and $3^v$ is an integer. Put
\begin{equation}\label{eq:effective-list}
 A=\max\{A_{\rm plan},A_{\rm obs}\},\quad
 \Lambda=1+64S_0\,3^{100n_c B},\qquad l=P_0\,3^{1000 n_c B}.
\end{equation}
In particular $l/P_0\ge N_{\rm sc}$ and $\Lambda\ge b_{\rm sc}$.
These inequalities allow us to retain a sublist with the required
number of entries and separation. All choices precede the choice
of a field or a point.

\step{Reductions, jets and certificates}
For a prime $p$, let $\FF_p=\ZZ/p\ZZ$ and write $W_s(\FF_p)$ for
the ring of length-$s$ $p$-typical Witt vectors. Its elements are
$s$-tuples with slots numbered from $0$. Its operations are the
integer polynomials making the ghost components additive and
multiplicative before reduction modulo $p$, as in
\cite[Theorem~2.6]{RabWitt} for the index set
$\{1,p,\ldots,p^{s-1}\}$. Its first component is the residue map to
$\FF_p$.
For a ring map $\pi:\OO_K\to W_s(\FF_p)$ write $\bar\pi$ for its first
component. Here $K$ is any number field. We use one Witt vector variable
per digit coordinate. The scalar polynomial ring over $\FF_p$ thus has
variables $X_{x,j}$ with $1\le x\le a_0$, $0\le j<s$. Give $X_{x,j}$
weight $p^j$, add the weights with multiplicities in a monomial and
take the maximum over its nonzero terms for the weighted degree.
The zero polynomial satisfies every degree bound.
The jet through weight $w$ at a Witt array $y$ keeps the terms of
weight at most $w$ after substituting $y+X$ using Witt addition.
Equivalently use the integral addition polynomials obtained by adding
the ghost coordinates $\sum_{j=0}^t p^j X_j^{p^{t-j}}$ for
$0\le t<s$ before reducing coefficients modulo $p$.
We use the conventions of \ntsource{ABC/Witt/Defs}{\texttt{Jet}} and
\ntsource{ABC/Certificate}{\texttt{HasCert}}.

Let $v_i\in\OO_K^{a_0}$ be a finite list of arrays. For each $i$
and each of the three pairs $b$ of coordinate indices let $U_{i,b}$
be the reduction under $\bar\pi$ of an integral probe matrix, with
the same row and column sets throughout the list. For $T\ge1$ put
$V_p=Tp^{s-1}$. A \emph{certificate for target $i_0$} is a matrix
$G$ of scalar polynomials indexed by the probe columns and rows, in
that order, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Each entry has weighted degree at most $S_0^2V_p$.
\item For each $i$ the three matrices $GU_{i,b}$ have the same
entrywise jet at $\pi(v_i)$ through weight $S_0^{-3}V_p$.
\item At $i=i_0$ this common jet equals the jet of the identity matrix.
\end{enumerate}
The map $\pi$ and the probes must work for all targets. The polynomial
matrix $G$ can depend on the target.
\step{Input (J). Polynomial certificates at the prescribed degree}
For each prime $p>\max(E,D)$ there exists a nonzero homogeneous
binary form $\Psi_p$ of degree $D$ over $\FF_p$ with the following
property. Take any one plan of Section~\ref{sec:jet-probes}, any
number field $K$, any finite nonempty list $v_i\in\OO_K^{a_0}$ and
any map $\pi$ as above. Require
\[
  G_1(v_i)=G_2(v_i)+G_3(v_i) \quad\text{for every }i.
\]
For every multiple $T$ of $T_{\rm jet}$ exceeding $\max(2E,n_0,a_0)$ take
the matrices of that plan evaluated at $v_i$. For each target $i_0$
with
\[
  \Psi_p\big(\bar\pi(G_1(v_{i_0})),\bar\pi(G_2(v_{i_0}))\big)\ne0
\]
there is a certificate. In particular the exceptional form is chosen
before the plan, the list, the map, $T$ and the target. The subscript on
$G_j$ denotes one of the three fixed digit polynomials, whereas $G$ in
the certificate is a matrix of polynomials.

\step{Input (F$_1$). Finite obstruction in one field}
Let $K$ be any number field and take $N_{\rm sc}$ arrays
$v_i\in\OO_K^{a_0}$ with positive real heights $H_i$ satisfying
\[
 \begin{aligned}
 |\tau(v_{ix})|&\le\exp(2H_i/k_0)
  &&(1\le x\le a_0,\ \tau:K\hookrightarrow\mathbb C),\\
 H_i&\ge A_{\rm obs}\mathcal B(K)
  &&(1\le i\le N_{\rm sc}),\\
 b_{\rm sc}H_i&\le H_j &&(i<j).
 \end{aligned}
\]
Use the coordinate bound and the lower bound at every $i$.
The separation inequality applies to each ordered pair $i<j$.

It is impossible that for arbitrarily large positive multiples $T$ of $T_{\rm jet}$
there exist three matrices per entry over $\OO_K$ with all the
following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The common numbers of rows and columns $r',c'$ lie between
$1$ and $T^{2a_0+1}$ and $\log(r'/c')\le n_c$. At each entry the
three alternatives have disjoint row supports.
\item At entry $i$ every matrix element has absolute value at most
$\exp(3TH_i)$ at every infinite place. For each $i$ there is a
finitely supported real function $f_i$ on the places of $K$ with
$\mathbb E_K f_i\le -TH_i/S_0$. At every place $v$ one of the three
matrices has every element of absolute value at most $\exp(f_i(v))$.
Use the locally normalized absolute values and the weighted mean of
Section~\ref{sec:jet-probes}.
\item For arbitrarily large primes $p$ there exists a common $\pi$
as above such that certificates exist for all targets for these
same matrices.
\end{enumerate}

In this premise the arrays and heights are fixed before $T$ and the
matrices before the prime. A qualitative exclusion with an unspecified
coefficient for the heights would leave $A$ in \eqref{eq:effective-list}
undetermined.

\subsection{Choosing the roots and obtaining the exclusion}\label{app:direct14}
All candidates for the roots in Section~\ref{sec:root-amplification}
belong to the same field. The following lemma makes the choices
simultaneous for infinitely many reduction primes.

\begin{lemma}[Simultaneous selection]\label{lem:direct14}
Let $L$ be a number field, $s\ge1$ and $D\ge0$ integers. At each of
finitely many levels $i$, fix $D+1$ integral pairs
$y_{ij}=(u_{ij},v_{ij})\in\OO_L^2$ with $u_{ij}\ne0$ and distinct
ratios $v_{ij}/u_{ij}$ within that level. Suppose that for every
sufficiently large prime $p$ we are given a nonzero homogeneous binary
polynomial $\Psi_p$ of degree $D$ over $\FF_p$. There are fixed choices
$j_i$ and arbitrarily large primes $p$ admitting a single ring map
$\pi_p:\OO_L\to W_s(\FF_p)$ such that
\[
                  \Psi_p(\bar\pi_p(y_{i j_i}))\ne0
                  \qquad\text{for every }i,
\]
where $\bar\pi_p$ takes the first Witt component, entry by entry.
\end{lemma}
\begin{proof}

First obtain arbitrarily large primes $p$ admitting
$\pi_p:\OO_L\to W_s(\FF_p)$.

Take a finite Galois closure $K$ of $L$ and an integral primitive
element $\theta$ of $K$ with minimal polynomial $f\in\ZZ[X]$.
For example, in the rational vector space $K$ the fixed spaces of
the nonidentity automorphisms are finitely many proper subspaces.
Their union cannot cover $K$ because the product of nonzero linear
forms vanishing on them is a nonzero polynomial over the infinite
field $\QQ$. A point outside their union has $[K:\QQ]$ distinct
conjugates, and clearing denominators gives an integral generator.
Infinitely many primes divide nonzero values of $f$. Indeed, if $M$
were the product of all such primes, choose $a\in\ZZ$ with
$b=f(a)\ne0$. Then $f(a+bMt)/b$ is an integer congruent to $1$
modulo $M$ and has absolute value greater than one for large positive
integers $t$, a contradiction.

Omit primes dividing the discriminant of $f$ or the index
$[\OO_K:\ZZ[\theta]]$. A root modulo any remaining prime in this
infinite set is simple. To lift a root $a_j$ modulo $p^j$ to one
modulo $p^{j+1}$, choose $t$ modulo $p$ by
\[
 t f'(a_j)\equiv -f(a_j)/p^j\pmod p,\qquad a_{j+1}=a_j+p^jt.
\]
The derivative is a unit modulo $p$, and expansion gives
$f(a_{j+1})\equiv f(a_j)+p^jtf'(a_j)\equiv0\pmod{p^{j+1}}$.
In particular we obtain $a_s$ and a ring map $\ZZ[\theta]\to\ZZ/p^s\ZZ$
by evaluation at $a_s$. The index $m=[\OO_K:\ZZ[\theta]]$ is prime
to $p$. As $m\OO_K\subseteq\ZZ[\theta]$, the map extends uniquely
to $\OO_K$ by sending $x$ to the image of $mx$ times the inverse
of $m$ modulo $p^s$. This preserves multiplication since
$(mx)(my)=m(mxy)$. Restrict the resulting map to $\OO_L$.

For completeness, the map from $W_s(\FF_p)$ to $\ZZ/p^s\ZZ$ given
on integer lifts $x_j$ of the slots by
\[
 (x_j\bmod p)_{0\le j<s}\longmapsto
 \sum_{j=0}^{s-1}p^j x_j^{p^{s-1-j}}\pmod{p^s}
\]
is independent of the lifts. Indeed $u\equiv v\pmod{p^a}$ with
$a\ge1$ implies $u^p\equiv v^p\pmod{p^{a+1}}$ by the binomial
expansion. Iterating $s-1-j$ times gives the required congruence
after multiplying by $p^j$. This is the last ghost component on
the chosen lifts, so the integral Witt identities make it a unital
ring homomorphism. It is onto since the target is generated by $1$,
and both rings have $p^s$ elements. Its reduction modulo $p$ is
$x_0$ by Fermat's theorem. Composing with its inverse gives the
required map to $W_s(\FF_p)$, consistently with the infinite-length
identification in \cite[Theorem~2.13]{RabWitt}.

Discard also the prime factors of the nonzero absolute norms of the
$u_{ij}$ and of all determinants $u_{ij}v_{ij'}-u_{ij'}v_{ij}$
with $j\ne j'$ at a fixed level. If the image of such an element
under $\bar\pi_p$ vanished, it would belong to the prime ideal
$\ker\bar\pi_p$ over $p$, forcing $p$ to divide its absolute norm.
Thus each level retains $D+1$ distinct finite ratios modulo $p$. The polynomial $\Psi_p(1,X)$ is
nonzero of degree at most $D$, so at least one choice survives at
each level. Choose one tuple for each such $p$. Only finitely many
tuples occur, and one recurs for infinitely many primes.
\end{proof}

\begin{proposition}[Exclusion in a single field]\label{prop:sets14}
Assume \textup{(J)} and \textup{(F$_1$)} for the parameters of
Section~\ref{app:quant}. Then $\mathcal L_{\rm set}(E;D,A,\Lambda,l)$
holds. In particular \namedref{Theorem}{th:root-transfer} applies
without the rational descent step.
\end{proposition}

\begin{proof}
Suppose that $l$ sets in one field $L$ satisfy all the conditions
of \namedref{Definition}{def:sep}. For every candidate $z$ choose
its digit plan and integral array $u$ by Section~\ref{sec:jet-probes}.
The height lower bound and the radical deficit give
\eqref{eq:jet-plan-limit} and \eqref{eq:jet-win}. All these choices
precede the choice of a prime. The integral reference pairs for
the candidates are $(G_1(u),G_2(u))=(c,cz)$ with $c\ne0$.
Apply \namedref{Lemma}{lem:direct14} with the exceptional forms
of (J). For a fixed tuple of choices the evaluations of these forms
are nonzero at every entry for arbitrarily large primes $p$.

At most $P_0$ different plans occur among the $l$ chosen entries.
By the pigeonhole principle one occurs at least
$l/P_0=3^{1000 n_c B}\ge N_{\rm sc}$ times. The last inequality
holds because $3^u$ is an integer larger than $\exp(u)$ at every
positive integer $u$.
Keep $N_{\rm sc}$ in increasing height order. Their heights are
still separated by at least $\Lambda\ge b_{\rm sc}$, and
$H_i\ge A_{\rm obs}\mathcal B(L)$ by the choice of $A$. The entries
of the arrays satisfy the required archimedean bound by
Section~\ref{sec:jet-probes}. Restricting the tuple preserves the
simultaneous nonvanishing for the same infinitely many primes.

For each multiple $T$ of $T_{\rm jet}$ greater than
$\max(2E,n_0,a_0)$ form the three integral probe matrices of this plan
at each retained array. The dimensions are common and at most
$T^{2a_0+1}$. The logarithm of the ratio of rows to columns is at
most $n_0\le n_c$. The three matrices have disjoint row supports.
The archimedean entries satisfy the bound $\exp(3TH_i)$.
The local block estimates of Section~\ref{sec:jet-probes} give
mean logarithmic upper bound $-TH_i/E\le-TH_i/S_0$ for the selected
matrix elements. These are exactly conditions (i) and (ii) in
(F$_1$) over $K=L$. Before reducing at $p$ we have the integral
relation $G_1(u_i)=G_2(u_i)+G_3(u_i)$ from the triple
$(c_i,c_i z_i,c_i(1-z_i))$. By (J), simultaneous nonvanishing gives
certificates for all the retained targets for the same reduction at
each of our arbitrarily large primes. This gives (iii) for
every sufficiently large multiple $T$, contrary to (F$_1$).
\end{proof}

\subsection{The threshold and its numerical majorant}

\begin{corollary}[A formula without a threshold search]\label{cor:closedC}
Assume \textup{(J)} and \textup{(F$_1$)} at $E=76800$
with the data of Section~\ref{app:quant}. With $m_1,T_{\rm jet}$ from Section~\ref{sec:jet-probes} set
\begin{align*}
 b_1&=8+4T_{\rm jet}\,4^{m_1},\qquad b_2=8+S_0+200n_cB,\\
 u_*&=b_1+(l-1)b_2,\qquad Z_*=A+u_*+32\cdot3^{50}.
\end{align*}
Then a further choice in \eqref{eq:stewart}, for all $n>2$, is
\begin{equation}\label{eq:closedC}
                  C_{\rm closed}=2^{-64Z_*}.
\end{equation}
This expression uses integer arithmetic, powers and the binary
length of $n_0-1$ to choose $Q_0$, before taking the reciprocal. With the additional premise \eqref{eq:integer-height} it also suffices to use $N_*=2^{64Z_*}$
in \namedref{Proposition}{prop:K-all}.
\end{corollary}
\begin{proof}

By \namedref{Proposition}{prop:sets14} the two inputs supply the
set exclusion for the stated parameters.

For $v\ge1$ the function $g$ in the degree iteration satisfies
$g(v)=6v(v+1)(v(v+1)+1)\le36v^4$. Thus $4g(v)\le(4v)^4$,
and induction gives $4D\le(4T_{\rm jet})^{4^{m_1}}$.
Since $4T_{\rm jet}\le2^{4T_{\rm jet}}$, the choice $2^{b_1}$ is at least
$64(D+1)$. In detail,
\[
 2^{b_1}=256(2^{4T_{\rm jet}})^{4^{m_1}}\ge256\cdot4D
 \ge64(D+1).
\]
Likewise $3<4$ and $S_0\le2^{S_0}$ give
\[
 2^{b_2}\ge256S_0\,4^{100n_cB}
 >2+128S_0\,3^{100n_cB}=2\Lambda .
\] Hence the maximal
root order $m$ of \namedref{Theorem}{th:root-transfer} satisfies
$m\le2^{u_*}$.

Put $v=Z_*$ and $j'=64v$. We have $m\le2^v$, $A\le v$ and $v\ge64$.
The first term in \eqref{eq:j-root} is at most $320\cdot2^v$.
The second is at most
\[
 4v\,2^{4v}(19+9\cdot2^v+192v)
 \le 2^{6v+10}\le 2^{32v}.
\]
Also $10^5(j')^2\le2^{29+2v}\le2^{32v}$.
Thus $j'$ is an admissible even exponent in both threshold tests
and $j_*\le j'$. Apply \eqref{eq:root-C}. Enlarging $N_*$ in
\namedref{Proposition}{prop:K-all} preserves its proof when $J_*$
is chosen for the enlarged value and $\nu$ is defined accordingly.
\end{proof}

\begin{corollary}[Numerical bounds using only powers of two]\label{cor:tower}
Define the integers $\mathsf T_0=512$ and
$\mathsf T_{i+1}=2^{\mathsf T_i}$ for $0\le i<10$.
Under \textup{(J)} and \textup{(F$_1$)} at $E=76800$ we may take
\begin{equation}\label{eq:tower-values}
 N_{\rm tw}=2^{\mathsf T_4/2},\qquad
 C_{\rm tw}=\frac{1}{\sqrt{\mathsf T_5}}
\end{equation}
for the simple primitive prime threshold and the all-index Stewart
constant, respectively.
On the twists with $n\ge N_{\rm tw}$ the
additive term in \eqref{eq:frame-certificate} can be omitted at
$E=2400$. If \eqref{eq:integer-height} is also used, then
$K=\mathsf T_6$ works at $E=2400$ on all the twists with
$\log n\ge32$, with exceptional polynomial $1$.
\end{corollary}
\begin{proof}
We first show $128Z_*\le\mathsf T_4$. For $1\le i\le3$ put
$W_i=2^{\sqrt{\mathsf T_i}}$. Since $\sqrt{\mathsf T_i}\ge2^{256}$,
\begin{equation}\label{eq:tower-room}
 W_i^{2^{80}}\le\mathsf T_{i+1}^{1/4},\qquad
 2^{W_i^{2^{80}}}\le W_{i+1}\quad (i<3).
\end{equation}
Indeed $2^{80}\sqrt{\mathsf T_i}\le\mathsf T_i/4$, which is
the first inequality after taking base-two logarithms. For $i<3$
this gives the second since $\mathsf T_{i+1}^{1/4}\le\sqrt{\mathsf T_{i+1}}$.
We give the estimates at each step so that the tower height can be
checked without computing its entries.

\step{Jets}
At $E=76800<2^{17}$ the formulas of Section~\ref{sec:jet-probes}
give $c_1<2^{19}$, $q_1<2^{120}$ and
$\log_2 m_1<2(20+40E(2q_1+1)c_1)<2^{167}$.
Thus $m_1\le W_1$, $s\le W_1^2$ and $T_{\rm jet}\le W_1^6$.
Since $s+4\le W_1^3$, we have
$d_0\le W_1^{15}$, $A_{\rm enc}\le W_1^{1200}$ and
$S_0\le W_1^{16}$. In particular $S_0^{215}\le W_1^{3440}$.
Using $3<4$ and \eqref{eq:tower-room}, we conclude that
$Z,4^{m_1},S_0^{215},B,A_{\rm enc},T_{\rm jet},d_0$ are all at most $W_2$.

\step{Digit arrays}
Put $W=W_2$. The expression $1/\sigma_0=50d_0^3 Z S_0^7$
is at most $W^{12}$. Substitution into the definitions in
Section~\ref{app:quant} gives
\[
 U\le W^{25},\quad R\le W^{26},\quad V\le W^{51},\quad
 b_0\le W^{27},\quad C_{\rm tr}\le W^{53}.
\]
In particular $4S_0^4(4C_{\rm tr}+S_0^{215}Z)\le W^{60}$.
As $t_0<2^{52}$, the other term $E(E+1)t_0$ fits this bound as well.
Taking $k_0$ equal to the maximum of these two terms gives
$k_0\le W^{60}$ and
$a_0,M_0\le W^{62}$. Hence
\[
 A_{\rm plan}\le W^{125},\quad A_{\rm obs}\le W^{123},\quad
 P_0\le W^{61\cdot2^{52}} \le W^{2^{60}}.
\]
For the first bound,
$A_{\rm plan}=165E k_0(1+a_0)\le330 E W^{122}\le W^{125}$.
For the second, $A_{\rm enc}\le W$ and $a_0\le W^{62}$ give
$(A_{\rm enc}+a_0)k_0\le2W^{122}\le W^{123}$.
For the third, $k_0+1\le W^{61}$ and $61\cdot 2^{52}<2^{60}$.
Also $n_0=2+a_0M_0\le W^{126}$, so $n_c<4n_0^2\le W^{253}$.

\step{List length}
By \eqref{eq:effective-list} and \namedref{Corollary}{cor:closedC},
\begin{align*}
 \log_2 l &\le P_0+2000 n_c B
            \le W^{2^{60}}+2000W^{254}\le W^{2^{61}},\\
 b_1&\le W^{10},\qquad b_2\le W^{256}.
\end{align*}
In the first line we used $\log_2 P_0\le P_0$ and $\log_2 3<2$.
For the second, $4^{m_1}\le W$ and $T_{\rm jet}\le W$ give
$b_1\le8+4W^2$, while $b_2\le8+W+200W^{254}$.
Hence $l\le 2^{W^{2^{61}}}\le W_3$ by \eqref{eq:tower-room}, and
the polynomial bounds on $b_1,b_2,A$ also give $b_1,b_2,A\le W_3$.
Substitution into $Z_*$ gives $Z_*\le W_3^4$. Thus
$128Z_*\le W_3^5\le\mathsf T_4$, proving
$2^{64Z_*}\le N_{\rm tw}$ and $C_{\rm tw}\le C_{\rm closed}$.
Indeed $C_{\rm closed}=2^{-64Z_*}$ and
$1/N_{\rm tw}=2^{-\mathsf T_4/2}=1/\sqrt{\mathsf T_5}$.
The former bounds $P(B_n)/\ph(n)^2$ strictly from below at every
index. The latter, being no larger, is also admissible.

\step{Earlier indices}
For the additive estimate use the smaller cutoff
$N'=2^{64Z_*}$, already sufficient by
\namedref{Corollary}{cor:closedC}. Since
\[
 \log(64 Z_*)\le\log64+4\log W_3\le10\sqrt{\mathsf T_3},
\]
we may take $J_*=100\sqrt{\mathsf T_3}$ in
\namedref{Proposition}{prop:K-all}. This is an integer, since
$\mathsf T_2$ is even. Put $\nu=1/(8J_*)$.
In the notation of Section~\ref{sec:integer-range},
\begin{align*}
 w_\nu^{50}
 &=2^{2\,560\,000\,000\sqrt{\mathsf T_3}}
     \le 2^{\mathsf T_3/2}=\sqrt{\mathsf T_4},\\
 d_\nu^3&=2^{3w_\nu^{50}}
     \le 2^{\mathsf T_4/2}=\sqrt{\mathsf T_5}.
\end{align*}
Here $\sqrt{\mathsf T_3}>5\,120\,000\,000$ and
$\sqrt{\mathsf T_4}>6$. Consequently
$H_\nu+4\le 2^{\sqrt{\mathsf T_5}}+4\le\mathsf T_6$.
\end{proof}

\begin{corollary}[A smaller internal parameter]\label{cor:smaller15}
It suffices to assume \textup{(J)} and \textup{(F$_1$)} at $E=2400$
to obtain the exclusion
$\mathcal L_{\rm set}(76800;D,A,\Lambda,l)$ with the parameters
$D,A,\Lambda,l$ computed at $2400$.
Consequently the simple-prime threshold and the all-index constant
of \namedref{Corollary}{cor:tower} hold also under these inputs.
\end{corollary}
\begin{proof}
The loss in the set exclusion at $76800$ is $1200/76800=1/64$.
Since $29/2400<1/64$, every point violating that exclusion passes
the sufficient test $\mathcal R_L(z)\le(1-29/2400)H(z)$ of
Section~\ref{sec:jet-probes}. The construction of the digit arrays
uses only the height lower bound. The calculation of the mean uses
the radical deficit only in its final inequality. Thus it gives
a saving of at least $TH_i/2400$ in the mean, which suffices because
$S_0\ge2400$. The rest of the one-field proof is unchanged.

Now use \namedref{Theorem}{th:root-transfer} with $\eta=1/16$
and the just-proved exclusion at $76800$. The four resulting parameters
$D,A,\Lambda,l$ in Section~\ref{app:quant} are nondecreasing in
the internal $E$. For the degree iteration use also $g(v)\ge v$
for integers $v\ge1$. The potentially decreasing parameter $\sigma_0$
enters only through its reciprocal in the subsequent formulas,
and $\rho_0$ is used only to describe the probes. The least power of two above a given bound is
nondecreasing as well. Therefore the majorants for the threshold
proved at $76800$ still apply. This comparison uses only arithmetic
at the larger parameter. It assumes neither (J) nor (F$_1$) there.
\end{proof}

The last corollary uses the matrix estimate proved in this paper.
The bare assertion $\mathcal L_{\rm set}(2400;D,A,\Lambda,l)$
does not include that estimate. Its direct use in
\namedref{Proposition}{prop:weak14} gives the bound for arbitrary
multiplicities.

Figure~\ref{fig:effective-dependencies} compares the sufficient
hypotheses for computing the constant in Stewart's inequality.

\begin{figure}[!t]
\centering
\begingroup
\setlength{\unitlength}{1mm}%
\setlength{\fboxsep}{1.1mm}%
\setlength{\fboxrule}{0.45pt}%
\newcommand{\resultnode}[5]{%
  \put(#1,#2){\makebox(0,0){\fcolorbox{black!70}{#3}{%
    \parbox[c][12mm][c]{#4mm}{\centering\footnotesize #5\par}}}}}
\begin{picture}(151,84)
\resultnode{24}{76}{white}{44}{Height inequality \eqref{V} at $1/16$\\ Numerical upper bound\\ for $C_{1/16}$}
\resultnode{75.5}{76}{white}{44}{Averaged twists \eqref{eq:average-eff}\\ Numerical $\delta,K,N_0$}
\resultnode{127}{76}{white}{44}{Polynomial input (J) and\\ field obstruction (F$_1$)\\ at $E=2400$}
\linethickness{0.5pt}
\put(24,68.6){\vector(0,-1){10}}
\put(75.5,68.6){\vector(0,-1){10}}
\put(127,68.6){\vector(0,-1){10}}
\resultnode{24}{51}{white}{44}{Simple prime beyond a\\ computable cutoff\\ \namedref{Corollary}{cor:constant}}
\resultnode{75.5}{51}{white}{44}{Effective radical estimate\\ \namedref{Lemma}{lem:one-slope} and\\ \namedref{Proposition}{prop:effective-radical}}
\resultnode{127}{51}{white}{44}{Effective set exclusion\\ and simple-prime threshold\\ \namedref{Corollary}{cor:smaller15}}
\put(24,43.6){\vector(0,-1){12}}
\put(75.5,43.6){\vector(0,-1){12}}
\put(127,43.6){\vector(0,-1){12}}
\resultnode{75.5}{24}{black!4}{120}{Each route gives $b_\infty>0$ and $N\ge2^{40}$ with
$P(B_n)>b_\infty\ph(n)^2$ for $n\ge N$.\\ The elementary initial-range bound in
\namedref{Corollary}{cor:initial14} covers $3\le n<N$.}
\put(75.5,16.6){\vector(0,-1){6}}
\put(75.5,5){\makebox(0,0){\fcolorbox{black!75}{black!8}{%
\parbox[c][8mm][c]{102mm}{\centering\footnotesize
$\displaystyle P(B_n)> C\ph(n)^2\quad(n>2),\qquad C=\min\{b_\infty,1/N\}.$}}}}
\end{picture}
\endgroup
\caption{Three sufficient quantitative inputs for an effective absolute
constant. Each upper column gives a separate implication. The
right-hand route permits $C=1/\sqrt{\mathsf T_5}$ as in
\namedref{Corollary}{cor:tower}.}\label{fig:effective-dependencies}
\end{figure}

\subsection{Status of the two external inputs}\label{app:finite-obstruction}
The height theorem with an existential additive constant does not give
the witnesses in \eqref{eq:effective-list}.
The three intermediate polynomial statements of \cite{CheckedLF}
yield (J) as follows.

\begin{proposition}[Reduction of the polynomial input]\label{prop:jet15}
Input \textup{(J)} follows from the three intermediate results
\texttt{start}, \texttt{IsTarget.project} and \texttt{certificate}
of \cite{CheckedLF}, in the forms linked below.
\end{proposition}
\begin{proof}
Take two coordinates and the three ordered pairs of the triple.
The three unimodular matrices of Section~\ref{sec:exception-degree}
remain invertible over $W_s(\FF_p)$ since their determinants are
units. In the definitions of \lfsource{JetCount/Degree}{lines 17--37}
the coarse factor is $c_1$. The product of the number of tests and the
square of the dilation is $q_1$. Substitution of the slot parameter
$10E$ therefore gives exactly $m_1$ slots above the base. The unit
scale is $T_{\rm jet}$ and $s=m_1+1$.

Fix $p>\max(E,D)$. Apply
\lfsource{JetCount/WittPolynomial}{\texttt{start}, lines 35--61}
to these three matrices. Its assumptions are $E>0$, $p>E$ and
the slot identity just checked. It gives a nonzero polynomial with
the source predicate \texttt{IsTarget} at parameters
$2/T_{\rm jet}$ and $T_{\rm jet}p^{m_1}$. This is exactly the input of
\lfsource{JetCount/ExceptionalPolynomial}{\texttt{IsTarget.project},
lines 51--76}. The scale $T_{\rm jet}$ is positive. The degree required
to be below $p$ is the $(s-1)$-fold iterate starting at $T_{\rm jet}$
of $u\mapsto 2(2+1)j(j(u))$, namely $D$. Hence we obtain a nonzero
homogeneous form $\Psi_p$ of degree $D$ satisfying
\lfsource{JetCount/SharedFactors}{\texttt{Avoids}, lines 45--51}
with radius $1/T_{\rm jet}$. This is the same construction used in
\lfsource{JetCount/WittPolynomial}{\texttt{wittPolynomialBound},
lines 63--82}. In particular the form is independent of the target
and of the multiple of $T_{\rm jet}$.

Take any plan in (J). In
\lfsource{ProbePlan/Format}{lines 19--37} set the coordinate,
basis and triple sizes to $2,3,3$, the factor and variable counts to
$t_0,a_0$, the multiplicities to $r_{ej}$, the lengths to $l_e$
and the degree budget to $k_0$. The required inequalities
$r_{ej}\le E$, $l_e>0$, $\sum_e r_{ej}l_e\le k_0$ and
$\deg g_e\le l_e$ were verified in Section~\ref{sec:jet-probes}.
For $J=\lfloor T/T_{\rm jet}\rfloor$ the truncated natural subtraction in
the source first floors the nonnegative part of the quota and then
subtracts $2J$, stopping at zero. This equals $d_e(b)$ also for
a negative quota. The multiplier degree and the translated
coefficients are therefore those of our matrices.

Apply \lfsource{ProbePlan/PolynomialCertificate}{\texttt{certificate},
lines 136--163} with coefficient ring $\OO_K$ and the reduction
$\pi$ of (J). At entry $i$ the common reference vector is
$(\pi(G_1(v_i)),\pi(G_2(v_i)))^t$. Multiplication of each coordinate
pair by its matrix gives this vector by the relation in (J).
The target avoids $\Psi_p$, and $a_0\le T$, $T_{\rm jet}\mid T$ and
$\rho_0\le1$. The relation with the source predicate \texttt{HasCert} also
fixes the endpoint convention. Its predicate \texttt{Jet} requires
the translated difference to have all monomials of weight strictly
greater than the radius. Equivalently, the two jets agree on every
monomial of weight at most that radius, as required in (J).
Finally $S_0\ge\max\{s+3,T_{\rm jet}\}$ gives
\[
        (s+3)V_p\le S_0^2 V_p,\qquad S_0^{-3}V_p\le\rho_0 V_p .
\]
The resulting \texttt{HasCert} has the required weights and the
reference block may be taken to be the first pair. Equality of
each jet with the first one gives pairwise equality. This proves
the implication with precisely the quantifier order in (J).
\end{proof}

Subject to the three intermediate results just cited, the remaining numerical premise is (F$_1$) with
the stated $k_0$, $A_{\rm obs}$, $N_{\rm sc}$ and $b_{\rm sc}$. The
larger integer $\Lambda$ of \eqref{eq:effective-list} is used when
passing to the sets of separated heights. In the proposed
finite-obstruction derivation in \cite{CheckedLF} this requires both a
uniform expansion of the family of boxes and control of its central
translations for the prescribed integral arrays. The quantifiers in
(F$_1$) allow the starting thresholds for the auxiliary matrix sizes
and primes to depend on the fixed list. The field coefficient
$A_{\rm obs}$ and the separation parameters must work before a list
is given. The argument above does not establish that quantitative
specialization. It supplies an explicit $C$ conditional on (J) and
(F$_1$), and it also identifies the precise single-field premise one
could prove by some other method.

\section{Splitting fields and thresholds adapted to the index}\label{app:split17}
The results below specify when the residual-index estimate used in
Section~\ref{sec:split} is available, and how the prime cutoff varies
with the arithmetic of $n$. Each transfer to a simple prime states
the additional height input.

\subsection{The splitting fields for real Lehmer pairs}
The Frobenius description below is the usual one for indices in a
one-dimensional torus. For the unit case see Kurlberg
\cite[Section~2, Lemma~4 of the preprint]{Kurlberg}. For the
degree, ramification and order conditions in the Lucas setting see
Sanna \cite[Lemmas~3.2, 3.4 and 3.5 of the preprint]{SannaIndex}.
We give the details to cover nonintegral ratios, possible powers, and
the dependence on the level.

Throughout the splitting argument take $\gamma=\alpha/\beta$,
$K=\QQ(\gamma)$ and $D_0=S-4Q$. For $p\nmid 2QSD_0$ we keep the
notation of Section~\ref{sec:split}, namely $\sigma_p=1$ if
$K=\QQ$ or $p$ splits in $K$, and $\sigma_p=-1$ if $p$ is inert.
Thus $I_p=(p-\sigma_p)/o_p$. We use \emph{complete splitting} in
a degree-$d$ field to mean that the rational prime $p$ has $d$ distinct
prime ideals above it, each of norm $p$.
For $m\ge1$ choose a primitive $m$th root of unity $\zeta_m$ and
any $\lambda_m$ with $\lambda_m^m=\gamma$. Put
\[
      E_m=K(\zeta_m),\qquad L_m=E_m(\lambda_m).
\]
Every conjugate of $\gamma$ is $\gamma$ or $\gamma^{-1}$, so every
conjugate of $\lambda_m$ is of the form $\zeta_m^j\lambda_m^{\pm1}$.
The conjugates of $\zeta_m$ are powers of $\zeta_m$, so the extension
$L_m/\QQ$ contains every conjugate of each generator and is Galois. When $K$ is quadratic and there exists an
automorphism $\iota$ of $L_m$ satisfying
\[
       \iota(\gamma)=\gamma^{-1},\qquad
       \iota(\zeta_m)=\zeta_m^{-1},\qquad
       \iota(\lambda_m)=\lambda_m^{-1},
\]
let $J_m$ be its fixed field. In all other cases put $J_m=L_m$.
These prescriptions on generators determine $\iota$ uniquely if it
exists. It has order two and is central. Indeed for any automorphism
$\tau$ writing $\tau(\lambda_m)=\zeta_m^j\lambda_m^u$ with
$u=\pm1$ gives
\[
  \iota\tau(\lambda_m)=\zeta_m^{-j}\lambda_m^{-u}
                       =\tau\iota(\lambda_m),
\]
and the same commutation holds on $\zeta_m$ and $\gamma$.
Thus the subgroup generated by $\iota$ is normal whenever it exists.
In particular $J_m/\QQ$ is Galois and $[L_m:J_m]\le2$.

\begin{lemma}\label{lem:orderfields}
For the fixed pair and every positive integer $m$, write
$d_m=[J_m:\QQ]$. We have
\begin{equation}\label{eq:degree}
 d_m\gg_{\alpha,\beta}m\ph(m),\qquad
 \rd(J_m)\ll_{\alpha,\beta}m^3 .
\end{equation}
For every $p\nmid 2QSD_0$ with $m\mid I_p$, the prime $p$ splits
completely in $J_m$.
\end{lemma}
\begin{proof}
\step{The degree}
Let $e=[L_m:E_m]$. The homomorphism
$\tau\mapsto\tau(\lambda_m)/\lambda_m$ embeds
$\operatorname{Gal}(L_m/E_m)$ into the $m$th roots of unity since these roots belong to $E_m$, and $\lambda_m$ generates the extension.
In fact $L_m$ is the splitting field of the separable polynomial
$X^m-\gamma$ over $E_m$, so its relative Galois group has order $e$.
Thus $e\mid m$ and every image raised to the $e$th power is $1$.
In particular $\lambda_m^e\in E_m$. The extension $E_m/\QQ$ is
abelian, since its group embeds in the product of the abelian groups
for the two fields in the compositum. Hence complex conjugation
commutes with $\operatorname{Gal}(E_m/K)$. Set
\[
        y=\lambda_m^e\overline{\lambda_m^e}
          =|\gamma|^{2e/m}>1.
\]
Every $K$-automorphism of $E_m$ sends $\lambda_m^e$ to a root of
$X^m-\gamma^e$, of the same complex modulus. It thus fixes $y$, so
$y\in K$. This argument also works for a negative ratio.

We have $h_K(y)\ge(\log2)/2$. In fact a negative finite valuation
contributes at least $(\log 2)/[K:\QQ]$ to the height. If $y$ is a
rational integer bigger than one the assertion is immediate. In the
remaining integral quadratic case the other real embedding sends
$y$ to $y^{-1}$, by $y^m=\gamma^{2e}$ and the positivity of every
conjugate of $\lambda_m^e\overline{\lambda_m^e}$ in the abelian
field $E_m$. Thus $y+y^{-1}$ is an integer strictly larger than $2$,
so $y\ge(3+\sqrt5)/2>2$. This again gives the stated height bound.
The height formula gives $h_K(x^j)=j h_K(x)$ for positive $j$
by scaling each local term. Since $y^m=\gamma^{2e}$, we obtain
\[
               e\ge\frac{m\log2}{4h_K(\gamma)}.
\]
Consequently, using $[\QQ(\zeta_m):\QQ]=\ph(m)$
\cite[Theorem~6.4]{MilneANT},
\[
 d_m=\frac{e[E_m:\QQ]}{[L_m:J_m]}
 \ge\frac{e\ph(m)}2
 \ge\frac{\log 2}{8h_K(\gamma)}\,m\ph(m).
\]
Here $h_K(\gamma)>0$ since $|\gamma|>1$. For coprime integers
$a>b\ge1$ with $\gamma=a/b$, the choice of a prime $q\mid a$
also gives $m\mid 2e v_q(a)$ by taking the $q$-adic valuation of
$y^m=(a/b)^{2e}$ in $\QQ$. In that case $K=\QQ$ and $J_m=L_m$, so $d_m=e\ph(m)\ge
m\ph(m)/(2v_q(a))$, including when the base is a proper power.

\step{The root discriminant and ramification}
Since $\gamma=\alpha^2/Q$, the numbers $t_1=\alpha^2=Q\gamma$
and $t_2=Q$ are nonzero algebraic integers in $K$. Their product is
a unit locally above every $p\nmid Q$, by $\alpha\beta=Q$ and
integrality. Consider the overfield
\[
                  E_m(t_1^{1/m},t_2^{1/m})\supseteq L_m .
\]
Indeed the quotient of the two radicals is an $m$th root of $\gamma$,
and any two choices differ by an $m$th root of unity in $E_m$.
The root discriminant of $\QQ(\zeta_m)$ is at most $m$, and the
only possible ramified primes divide $m$, by the derivative argument
of \namedref{Lemma}{lem:field}. Adjoining $\sqrt{SD_0}$ to this
cyclotomic field yields $E_m$ by \eqref{eq:quadratic} and increases
the root discriminant by
at most $(4SD_0)^{1/2}$, by the discriminant of $X^2-SD_0$ in the
nontrivial case.

At either subsequent step write $J'$ for the current field,
$\nu'^m=t$ for $t=t_1$ or $t_2$, and $j=[J'(\nu'):J']$.
As in the relative degree argument, $j\mid m$ and $\nu'^j\in J'$.
The monic polynomial $X^j-\nu'^j$ has the right degree and is
therefore minimal. Its discriminant is
$\pm j^j(\nu'^j)^{j-1}$. The relative field discriminant divides
the ideal generated by this element, by comparison with the order
having power basis $1,\nu',\ldots,\nu'^{j-1}$.
Let $\mathfrak d_{J'(\nu')/J'}$ denote the relative discriminant ideal
and put $R_t=\max(1,\max_{\sigma:K\hookrightarrow\mathbb C}|\sigma(t)|)$.
At every embedding of $J'$ this discriminant has modulus at most
$j^j R_t^{j(j-1)/m}$. The tower formula
\cite[Proposition~12.27]{SuthDisc} gives
\[
 \frac{\rd(J'(\nu'))}{\rd(J')}
 = \Nm_{J'/\QQ}(\mathfrak d_{J'(\nu')/J'})^{1/(j[J':\QQ])}
 \le j R_t^{(j-1)/m}\le m R_t .
\]
The quotient is at least one for every extension, since the norm of
a nonzero integral ideal is at least one. Multiplying the estimates
for the successive extensions therefore gives
\[
 \rd(J_m)
 \le\rd\big(E_m(t_1^{1/m},t_2^{1/m})\big)
 \le m^3(4SD_0)^{1/2}R_{t_1}R_{t_2}.
\]
The three factors following $m^3$ depend only on the original pair. At each prime over
$p\nmid mQ$, both $j$ and $\nu'^j$ are units, since $j\mid m$ and
$(\nu'^j)^m=t^j$. Thus neither radical introduces ramification
there. Including the first two extensions, $L_m$ is unramified
outside the primes dividing $2mQSD_0$.

\step{Frobenius}
Suppose $p\nmid 2QSD_0$ and $m\mid I_p$. Then $p\equiv\sigma_p\bmod m$,
so $p\nmid m$. Choose a prime above $p$ in $L_m$ and let $\tau$ be
its arithmetic Frobenius, characterized by the action $u\mapsto u^p$
on the residue field. Its restriction to $K$ is the identity at a split prime and the
nonidentity automorphism at an inert prime. Thus
$\tau(\gamma)=\gamma^{\sigma_p}$, also when $K=\QQ$. The elements $\lambda_m,\gamma$
are units there. Since $o_p\mid(p-\sigma_p)/m$, in the residue field
we have
\[
       \lambda_m^{p-\sigma_p}=\gamma^{(p-\sigma_p)/m}=1 .
\]
Thus $\tau(\lambda_m)/\lambda_m^{\sigma_p}$ reduces to $1$ and its
$m$th power is $1$ in $L_m$. Reduction is injective on the $m$th
roots of unity because $X^m-1$ is separable modulo $p$. Consequently
$\tau(\lambda_m)=\lambda_m^{\sigma_p}$, and likewise
$\tau(\zeta_m)=\zeta_m^{\sigma_p}$. For the plus sign this is the
identity. For the minus sign it proves the existence of $\iota$ and
gives $\tau=\iota$. This minus sign occurs only for quadratic
$K$, by the definition of $\sigma_p$. Either way Frobenius acts
trivially on $J_m$.
As $J_m/\QQ$ is Galois and $p$ is unramified, the residue degrees
are all equal to the order of that restriction, namely one. This
proves complete splitting.
\end{proof}

\subsection{A sufficient GRH assumption for the splitting estimate}
For a number field $F$, denote its Dedekind zeta function by
$\zeta_F(s)$, defined by $\prod_{\pp}(1-(\Nm\pp)^{-s})^{-1}$ in
$\Re s>1$ and by meromorphic continuation elsewhere. By GRH for $F$
we mean that every zero with $0<\Re s<1$ has real part $1/2$.

\begin{proposition}\label{prop:grh}
Fix coprime integers $a>b\ge1$. Assume GRH for the Dedekind zeta
functions of
\[
                  K_m=\QQ(\zeta_m,(a/b)^{1/m}),\qquad m\ge1.
\]
Then \eqref{E} holds with the smaller error $O_{a,b}(\sqrt U\log U)$.
For any fixed real Lehmer pair, assuming GRH for the fields $J_m$,
we likewise have, uniformly for $U\ge3$ and $1\le m\le U$,
\[
 \#\{p\le U:p\nmid 2QSD_0,\ m\mid I_p\}
 \ll_{\alpha,\beta}\frac{U}{m\ph(m)\log U}+\sqrt U\log U .
\]
\end{proposition}
\begin{proof}
Let $F=J_m$, $d=d_m$, and define
$\psi_F(U)=\sum_{(\Nm\pp)^j\le U,\ j\ge1}\log\Nm\pp$ over prime
ideals $\pp$ of $F$. Under the stated GRH, for $U\ge100$,
Greni\'e and Molteni \cite[Corollary~1.2, equation~(1.5)]{GM} give
\[
 |\psi_F(U)-U|\le\sqrt U\left[
     \left(\frac{\log U}{2\pi}+2\right)\log|\Delta_F|
      +\left(\frac{\log^2 U}{8\pi}+2\right)d\right].
\]
Each prime in \namedref{Lemma}{lem:orderfields} above $\sqrt U$
contributes $d\log p\ge(d/2)\log U$ already at $j=1$, and all other
terms are nonnegative. There are at most $\sqrt U$ smaller primes.
The count is therefore at most
\[
 \sqrt U+\frac{2\psi_F(U)}{d\log U}
 \ll \frac U{d\log U}+\sqrt U\bigl(\log\rd(F)+\log U\bigr).
\]
Here division by $d$ removes the field degree from both error terms,
since $\log|\Delta_F|/d=\log\rd(F)$. By \eqref{eq:degree},
$d\gg_{\alpha,\beta}m\ph(m)$ and
$\log\rd(F)\ll_{\alpha,\beta}1+\log m\ll\log U$, as $m\le U$.
This proves the required bound. Bounded $U$ is covered
by increasing the constant. For the pair $(a,b)$ one has $J_m=K_m$,
and restoring the fixed finite set of primes excluded in addition to
$p\mid ab$ costs $O_{a,b}(1)$, uniformly in $m$.
\end{proof}

\subsection{Only finite rectangles at prime levels are needed}
For comparison, under a full zero-free half-plane hypothesis the
conditional Chebotarev theorem of Frei, Sofos and Widmer
\cite[Theorem~1.1]{FSW} applies to the identity conjugacy class
in the Galois extension $J_m/\QQ$. We derive the one-sided estimate
below directly from the Dedekind zeta function. At each prime level
the derivation needs zero exclusion only up to a specified finite
height. The saving in
the exponent here can be smaller, because \eqref{eq:bad-union}
allows $\nu$ to be arbitrarily small and fixed.

\begin{lemma}\label{lem:rectangle}
Let $F$ be a number field of degree $d$. Suppose that for some
$1/2\le\theta<1$ and $T\ge2$ its Dedekind zeta function has no
nontrivial zero in $\Re s>\theta$, $|\Im s|\le 2T$. Set
$\sigma_0=(1+\theta)/2$. For $U\ge3$ the number of rational primes
$p\le U$ splitting completely in $F$ is
\[
 \ll_\theta \sqrt U+\frac U{d\log U}
  +\frac{U^{\sigma_0}(1+\log\rd(F))}{\log U}
  +\frac U{T^2}\left(1+\frac{\log\rd(F)+\log(3+T)}{\log U}\right).
\]
\end{lemma}
\begin{proof}
Write $A(t)=\log|\Delta_F|+d\log(3+|t|)$. Let $r_1$ be the number
of real embeddings and $r_2$ the number of conjugate pairs of nonreal
embeddings of $F$, so $r_1+2r_2=d$. With $\Gamma$ the Euler gamma
function put
\[
 \Gamma_F(s)=\big(\pi^{-s/2}\Gamma(s/2)\big)^{r_1}
             \big((2\pi)^{-s}\Gamma(s)\big)^{r_2},\qquad
 \xi_F(s)=s(s-1)|\Delta_F|^{s/2}\Gamma_F(s)\zeta_F(s).
\]
We use the functional equation and product identities of
\cite[(2.1)--(2.6)]{GM}, which hold without GRH. A constant factor
in the completion has no effect on the logarithmic derivative.
The function $\xi_F$ is entire of order one, satisfies
$\xi_F(1-s)=\xi_F(s)$ and has the nontrivial zeros $\varrho$ of
$\zeta_F$, counted with multiplicity. In particular its Hadamard
product gives, off the zeros,
\[
 \frac{\xi_F'}{\xi_F}(s)=B_F+
      \sum_\varrho\left(\frac1{s-\varrho}+\frac1\varrho\right),
 \qquad B_F=\frac{\xi_F'}{\xi_F}(0).
\]
The paired summands are absolutely summable since
$\sum_\varrho|\varrho|^{-2}<\infty$. The real parts
$\Re(1/\varrho)$ are also absolutely summable because
$0<\Re\varrho<1$. At $s=1$ the logarithmic derivative equals $-B_F$
by the functional equation. Taking real parts there and using the
symmetry $\varrho\mapsto1-\varrho$ gives
$\Re B_F=-\sum_\varrho\Re(1/\varrho)$. Hence at $s_0=2+it$,
\begin{equation}\label{eq:localzeros}
 \sum_\varrho\frac1{|s_0-\varrho|^2}
 \le\sum_\varrho\Re\frac1{s_0-\varrho}
 =\Re\frac{\xi_F'}{\xi_F}(s_0)\ll A(t),
\end{equation}
where the inequality uses $2-\Re\varrho\ge1$. To see the upper bound
write, away from poles and zeros,
\[
 \frac{\xi_F'}{\xi_F}(s)
 =\frac1s+\frac1{s-1}+\frac12\log|\Delta_F|
       +\frac{\Gamma_F'}{\Gamma_F}(s)+\frac{\zeta_F'}{\zeta_F}(s).
\]
On $3/4\le\Re s\le2$, the gamma term is
$O(d\log(3+|\Im s|))$. Indeed the arguments of $\Gamma$ are $s/2$
and $s$, both in the right half-plane with real part at least $3/8$.
The logarithmic derivative estimate in \cite[(5.11.2)]{splitDLMF}
applies for large imaginary part, and continuity bounds it on the
remaining compact set. For the zeta term at $s_0$ put
$\Lambda(p^k)=\log p$ for $k\ge1$ and $\Lambda(j)=0$
otherwise. For $\pp$ above $p$ write $\Nm\pp=p^{f_\pp}$. The
coefficient at $p^k$ in $-\zeta_F'/\zeta_F$ is
$(\log p)\sum_{\pp\mid p,\ f_\pp\mid k}f_\pp$, at most
$d\Lambda(p^k)$ since the sum of all residue degrees over $p$ is at
most $d$. Therefore
$|(\zeta_F'/\zeta_F)(2+it)|\le d\sum_{j\ge2}\Lambda(j)/j^2\ll d$.

For $\sigma_0\le\Re s\le2$ and $t=\Im s$ with $|t|\le T$,
we have $|s-\varrho|\ge(1-\theta)/2$ for every zero in the specified
height range. The others have $|s-\varrho|\ge T$. Hence
$|s_0-\varrho|\ll_\theta |s-\varrho|$ by the triangle inequality.
Subtracting the logarithmic derivatives of the Hadamard product at
$s$ and $s_0$ and using \eqref{eq:localzeros} yields
\[
 \left|\frac{\xi_F'}{\xi_F}(s)-\frac{\xi_F'}{\xi_F}(s_0)\right|
 \le |s_0-s|\sum_\varrho
     \frac1{|s-\varrho|\,|s_0-\varrho|}
 \ll_\theta A(t).
\]
The full logarithmic derivative at $s_0$ is also $O(A(t))$ from
the displayed definition of $\xi_F$. Undoing the completion gives
$|\zeta_F'/\zeta_F(s)|\ll_\theta A(t)$ on the line $\Re s=\sigma_0$
for $|t|\le T$ and on the two horizontal segments at $t=\pm T$.
These three sides stay a distance at least $(1-\theta)/2$ from
the pole at $1$.

Set $x=2U$, $b'=1+1/\log x$, and
$W(y)=\tfrac12\max(1-y,0)^2$ for $y>0$. Its Mellin transform is
$\int_0^\infty W(y)y^{s-1}\,dy=1/(s(s+1)(s+2))$ for $\Re s>0$,
by expanding $(1-y)^2$ on $[0,1]$.
The weight is continuous even at $y=1$ and its transform on
$\Re s=b'$ is $O((1+|\Im s|)^{-3})$. Thus Mellin inversion
\cite[(2.5.2)]{splitDLMF} holds there. The sum of the absolute
coefficients divided by their indices to the power $b'$ is at most
$d\sum_{\ell\ge2}\Lambda(\ell)\ell^{-b'}<\infty$. We may therefore
sum the inversion integrals term by term, obtaining
\[
 \sum_{\pp}\sum_{j\ge1}\log\Nm\pp\, W((\Nm\pp)^j/x)
 =\frac1{2\pi i}\int_{b'-i\infty}^{b'+i\infty}
       -\frac{\zeta_F'}{\zeta_F}(s)\frac{x^s\,ds}{s(s+1)(s+2)} .
\]
On the initial line the logarithmic derivative is bounded by
$-d\,\zeta'(b')/\zeta(b')\ll d\log x$, where $\zeta=\zeta_{\QQ}$,
by the same coefficient comparison and the simple pole at $1$.
Since $x^{b'}=\exp(1)x$ and $\int_T^\infty t^{-3}\,dt=1/(2T^2)$,
truncation at $\pm T$ costs $O(dx\log x/T^2)$.
Move the truncated portion to $\Re s=\sigma_0$. The only residue
is $x/6$ from the pole at $1$, since $-\zeta_F'/\zeta_F$ has
residue one there and $1\cdot 2\cdot 3=6$. The horizontal integrals cost
$O_\theta(x A(T)/T^3)$ since $x^{b'}=\exp(1)x$.
The new vertical integral is
\[
 \ll_\theta x^{\sigma_0}\int_{-\infty}^{\infty}
                 \frac{A(t)}{(1+|t|)^3}\,dt
 \ll_\theta x^{\sigma_0}(\log|\Delta_F|+d).
\]
For $\sqrt U<p\le U$ splitting completely, the $d$ terms at $j=1$
contribute at least $d\log U/16$, because $W(p/x)\ge1/8$.
Let $\pi_{\rm sp}(U;F)$ count the completely split primes up to $U$.
All weights are nonnegative and at most $\sqrt U$ primes are smaller
than or equal to $\sqrt U$. The preceding estimates therefore give
\begin{align*}
 \frac{d\log U}{16}\big(\pi_{\rm sp}(U;F)-\sqrt U\big)
 &\le \frac{x}{6}
   +O_\theta\left(x^{\sigma_0}(\log|\Delta_F|+d)\right)\\
 &\quad+O_\theta\left(\frac{dx\log x}{T^2}
              +\frac{xA(T)}{T^3}\right).
\end{align*}
Divide by $d\log U/16$, use $\log|\Delta_F|/d=\log\rd(F)$,
$\log(2U)\ll\log U$ and $T^{-3}\le T^{-2}$ to obtain the claim.
\end{proof}

\begin{corollary}\label{cor:quadratic-split}
Fix a real Lehmer pair. Suppose there is a fixed $1/2\le\theta<1$
such that, for every sufficiently large prime $q$,
\begin{equation*}\tag{$\mathrm{ZR}$}\label{eq:rectangle}
  \zeta_{J_q}(s)\ \text{has no nontrivial zero with}\
                   \Re s>\theta,\qquad |\Im s|\le q .
\end{equation*}
Then \eqref{eq:bad-union} holds. For each $w(n)\to+\infty$ and
the corresponding $T_2(n)$ of \namedref{Corollary}{cor:split-moving},
$\calM_n(T_2(n))=o(\ph(n))$ for almost all $n$. Assuming \eqref{A}
as well gives $P_n^*>T_2(n)$ for almost all $n$.
Both assertions include the threshold $X_2(n)$ as a special case.
\end{corollary}
\begin{proof}
Use $\nu=(1-\theta)/2$ in \eqref{eq:bad-union}. For $Z<q\le D^\nu$
and $D$ sufficiently large, apply \namedref{Lemma}{lem:rectangle}
with $F=J_q$ and $T=q/2$. The admissible primes in this count
are those $p\nmid 2QSD_0$. By \namedref{Lemma}{lem:orderfields},
$d_q\gg_{\alpha,\beta}q(q-1)$ and
$\log\rd(J_q)\ll_{\alpha,\beta}\log(2q)\ll_{\alpha,\beta}\log U$.
Thus the number of admissible $p\le U$ for which $q\mid I_p$ is
\[
           \ll_{\alpha,\beta,\theta}
                 U/q^2+U^{(1+\theta)/2}.
\]
Summing over these primes $q$, even with the upper bounds enlarged
to sums over all integers in the range, gives
\[
 \ll_{\alpha,\beta,\theta} U/Z+D^\nu U^{(1+\theta)/2}
 \le U\cdot O_{\alpha,\beta,\theta}\bigl(L^{-10}+D^{-\nu}\bigr).
\]
Indeed $U\ge D^2$ implies $D^\nu U^{-(1-\theta)/2}\le D^{-\nu}$.
This proves \eqref{eq:bad-union}. Apply
\namedref{Corollary}{cor:split-moving}.
\end{proof}

The half-planes stated by Cureton and Thorner
\cite[Theorem~1.1]{CTsplit} and by Hu \cite[Theorem~1.2]{Husplit}
would give \eqref{eq:rectangle} with $\theta=31/32$ and $7/8$,
respectively. In the latter case the trivial Hecke character over
$J_q$ has $L$-function $\zeta_{J_q}$ and the allowed pole is at $1$. The corollary records the zero hypothesis explicitly.
The argument for $X_1$ uses none of these assertions.

The external report \cite{ERHcheck} records successful checks for
\texttt{ExtendedRiemannHypothesis}. Its target quantifies over every
number field and every function holomorphic away from one that agrees
with its Dedekind zeta series in $\Re s>1$. Give the classical
continuation any value at $s=1$ to obtain a function on all of
$\mathbb C$ as in that formulation. Its value at $1$ is immaterial
to either the hypothesis or the conclusion on the open strip. Accepting that target places every zero in the
open critical strip on $\Re s=1/2$ for the fields used here. The
report concerns the formal target. We retain the zero hypothesis
explicitly and do not claim an independent replay of the proof.
In particular this input would give \eqref{eq:rectangle} with
$\theta=1/2$. These implications concern $\calM_n$, which counts a prime once
irrespective of multiplicity. The lower bounds for the mass of simple
primes in \namedref{Corollary}{cor:split-moving} require the additional
input \eqref{A} in this argument.

\begin{remark}[A sufficient remaining estimate for almost all indices]
Fix a real pair. To deduce $P_n^*>X_1(n)$ for almost all $n$ from the
unconditional sieve, it would suffice to prove $S_n^*\ge\delta\ph(n)$
on a set of density one for some fixed $\delta>0$. Indeed on intersecting
with the set of \namedref{Theorem}{th:small}\textup{(i)}, the simple
mass above $X_1(n)$ is at least
$\delta\ph(n)-\calM_n(X_1(n))>0$ for all sufficiently large indices
in the intersection. For $X_2(n)$ this reasoning also needs the
corresponding small-prime estimate, obtained here under
\eqref{eq:bad-union}. Either deduction would still allow exceptional
indices and therefore would not settle \eqref{eq:stewart} for every $n$.
\end{remark}

\subsection{Thresholds adapted to the arithmetic of the index}\label{sec:adapt}
There is a refinement of both thresholds which uses the actual number
of prime factors of the index. It gives a gain at the centre of the
distribution and makes the two sides of that distribution explicit.
Recall that $c,z,\kappa$ are defined in \eqref{eq:c}. In this subsection
$F$ is again the additive function of Section~\ref{sec:uncond}.
For a positive integer $g$ and $y\ge2$ put
\[
 g_y=\prod_{p\le y}p^{v_p(g)},\qquad
 \omega_y(g)=\omega(g_y),\qquad
 F_y(g)=F(g_y)=\sum_{p\le y}\min(2,v_p(g)).
\]
An integer $g$ is $y$-smooth when $g_y=g$. Put
\[
 a_{\rm ad}=\frac{\log z}{\log(z/c)},\qquad
 b_{\rm ad}=\frac{1}{2\log(z/c)},\qquad
 \lambda_{\rm ad}=a_{\rm ad}\log(1/c)=(1-a_{\rm ad})\log z .
\]
Thus $0<a_{\rm ad}<1$ and $\lambda_{\rm ad}>0$. For all sufficiently large $n$, use either of the following two rows
\[
\begin{array}{c|c|c|c}
 i & \mathcal J_i(n) & W_i(n)&\text{assumption on splitting}\\\hline
 1 & \log\log n & \omega(n)&\text{none}\\
 2 & \log\log\log n & \omega_{(\log n)^{10}}(n)&\eqref{eq:bad-union}
\end{array}
\]
and for any positive function $w(n)\to\infty$ define
\[
 T_i^{\rm ad}(n)=
 n^2\log n\,\exp\{-\kappa \mathcal J_i(n)+\lambda_{\rm ad}(W_i(n)-\mathcal J_i(n))\}
                  \frac{\mathcal J_i(n)^{a_{\rm ad}/2}}{w(n)} .
\]
\begin{theorem}\label{th:adapt}
For a fixed real pair and each row with the indicated assumption,
$\calM_n(T_i^{\rm ad}(n))=o(\ph(n))$ for almost all $n$.
Under \eqref{A} as well, on a set of indices of density one,
\[
 \sum_{\substack{p\in\calP_n\\p>T_i^{\rm ad}(n)}}\log p
      =(1+o(1))\ph(n)h,\qquad P_n^*>T_i^{\rm ad}(n).
\]
\end{theorem}
For instance one can take $w(n)=\mathcal J_i(n)^{a_{\rm ad}/4}$. The multiplier of
$n^2\log n\,\exp(-\kappa \mathcal J_i(n))$ is then at least $\mathcal J_i(n)^{a_{\rm ad}/4}$
on the side $W_i(n)\ge \mathcal J_i(n)$, with an additional exponential
gain when the difference grows. The statement allows smaller
cutoffs on the opposite side.

We first prove three estimates. The first supplies a factor of
$(\log\log y)^{-1/2}$ by counting integers with a specified number
of prime factors. The other two transfer this saving to the two
ranges of primes used in the theorem.

\begin{lemma}[A coefficient estimate]\label{lem:ad-coeff}
Use $G=\omega$ or $G=F$ and let $u\in\{c,1,z\}$. For fixed $C>0$,
$y$ sufficiently large in terms of $C$ and $0\le v\le C/\log y$,
uniformly in integers $j\ge0$ one has
\begin{equation}\label{ad:coeff}
 \sum_{\substack{g_y=g\\G(g)=j}}\frac{\rho(g)}{g^{1-v}}
 \ll_C u^{-j}\frac{(\log y)^u}{\sqrt{\log\log y}} .
\end{equation}
With $u^{-j}$ replaced by $u^{-k}$, the same bound holds for
$G(g)\le k$ if $u=c$, and for $G(g)>k$ if $u=z$, for every real $k$.
\end{lemma}
\begin{proof}
Weight each summand by $u^{G(g)}$ and sum over all $y$-smooth $g$.
By multiplicativity the resulting sum is the product over $p\le y$ of
\[
 1+\frac p{p-1}\sum_{\ell\ge1}
             u^{G(p^\ell)}p^{-\ell(1-v)}
       =1+u p^{-1+v}+O_C(p^{-3/2}).
\]
Indeed $G(p)=1$, $G(p^\ell)\le2$ and we can assume $v\le1/4$,
so the terms with $\ell\ge2$ are bounded by a geometric series.
The product is $O_C((\log y)^u)$ by \eqref{eq:mertens} and the
proof of \eqref{eq:tilt}, now using $p^v-1\le Ce^C\log p/\log y$.
After division by this product, the valuations at the different primes
are independent. The two local probabilities of contributions zero
and one to $G$ are respectively $\gg1$ and $\gg1/p$, by retaining
the terms with $\ell=0,1$ and using the uniform upper bound on each
local factor. For a discrete distribution $(P_k)$ the squared modulus
of its characteristic function $\sum_k P_k e^{ikt}$ equals
$1-2\sum_{j<k}P_jP_k(1-\cos((k-j)t))$.
Keeping just $(j,k)=(0,1)$ bounds the modulus for the sum of the
local contributions by $\exp(-c_1(1-\cos t)\log\log y)$ for some
$c_1>0$, using $1-x\le e^{-x}$, independence and \eqref{eq:mertens}.
Since $(2\pi)^{-1}\int_{-\pi}^\pi e^{it\ell}\,dt=\mathbf 1_{\ell=0}$
for integer $\ell$, we have
\[
 \Pr(G(g)=j)
 =\frac1{2\pi}\int_{-\pi}^{\pi}\mathbb E e^{it(G(g)-j)}\,dt
 \ll\int_{\mathbb R} e^{-2c_1t^2\log\log y/\pi^2}\,dt
 \ll(\log\log y)^{-1/2},
\]
using $1-\cos t\ge2t^2/\pi^2$ on $[-\pi,\pi]$. Multiply by the
normalizing product and by $u^{-j}$ to obtain \eqref{ad:coeff}.
For $u=c<1$, sum $c^{-j}$ backwards from $\lfloor k\rfloor$ to
zero if $k\ge0$. For $u=z>1$, sum $z^{-j}$ forwards from the first
nonnegative integer exceeding $k$. Each geometric sum is $O(u^{-k})$,
which proves the two tail estimates.
\end{proof}

\begin{lemma}[Local estimates with the full prime range]\label{lem:ad-full}
For large $V$ put $J(V)=\log\log V$. Uniformly for either sign
$\sigma$ and $0\le k\le3J(V)$, with $m$ any integer exceeding
$V^{1/100}+1$ in the first bound, we have
\begin{align}
 \#\{t\le V:mt+\sigma\text{ prime},\ \omega(t)\le k\}
   &\ll \rho(m)\frac{V}{(\log V)^2}
              \frac{(\log V)^c c^{-k}}{\sqrt{J(V)}},\label{ad:low}\\
 \#\{p\le V:F(p-\sigma)>k\}
   &\ll \frac{V}{(\log V)^2}
              \frac{(\log V)^z z^{-k}}{\sqrt{J(V)}}.\label{ad:high}
\end{align}
Here and below all integer variables in counts are positive.
\end{lemma}
\begin{proof}
Consider $t$ in the first estimate, and $t=p-\sigma$ in the second,
so $t\le 2V$ in either case. We may omit $t\le\sqrt V$ at cost
$O(\sqrt V)$, negligible since $c^{-k}\ge1$ and
$z^{-k}\ge(\log V)^{-3\log z}$. To write both prime conditions
in the same form, use $m=1$ in the second case. In either case $mt+\sigma$ exceeds
$V^{1/200}$ for the retained $t$.

Set $y_i=V^{1/(200\cdot2^i)}$ for $i\ge0$ and let $i_*$ be the
largest integer with $200\cdot 2^{i_*}\le\sqrt{\log V}$.
Order the prime factors of $t$ in nondecreasing order with repetition. Let $d$ be the
longest initial product at most $V^{1/3}$ and let $p'$ denote
the next prime factor. The empty product is allowed, and $p'$ exists
since $t>\sqrt V$. If $p'>y_0$, write $t=gr$ with $g=t_{y_0}$.
Then $g\le d$, and every prime factor of $r$ exceeds $y_0$.
This is the initial case. If instead $y_{i+1}<p'\le y_i$
for $0\le i<i_*$, put $g=d$ and $r=t/g$. Here $g_{y_i}=g$,
$V^{1/4}<g\le V^{1/3}$ by $dp'>V^{1/3}$, and all prime factors of $r$
exceed $y_{i+1}$. In the last case $p'\le y_{i_*}$, the integer
$t$ has a $y_{i_*}$-smooth divisor $d>V^{1/4}$. The count in
this case is
\[
 \ll V\sum_{\substack{d_{y_{i_*}}=d\\d>V^{1/4}}}1/d
 \ll V\log y_{i_*}\exp(-\log V/(4\log y_{i_*}))
\]
by \eqref{eq:smooth-harm} with $Z=y_{i_*}$. Since
$200\cdot2^{i_*}>\sqrt{\log V}/2$, this is
$O(V\log V\exp(-\sqrt{\log V}/8))$, negligible even at the
smallest main bounds in the lemma.

In each remaining case at fixed $g$ let $Y$ denote the lower bound
on the prime factors of $r$. Sieve $r\le 2V/g$ to exclude zero at
odd primes up to $Y$ and the root of $mgr+\sigma$ where defined.
Both tests are necessary since $mt+\sigma>y_0$. The inequalities
$g\le V^{1/3}$ and $Y\le y_0=V^{1/200}$ give $Y\le(2V/g)^{1/100}$. The proof of \eqref{eq:rough} with sieving
primes only through $Y$ gives at most
\[
                  O\left(\frac{\rho(m)\rho(g)V}{g(\log Y)^2}\right)
\]
choices. Its error $(2V/g)^{3/5}$ is absorbed since $g\le V^{1/3}$.
For \eqref{ad:low} use $\omega(g)\le k$. For \eqref{ad:high} use
$F(g)>k-2\log V/\log Y$ because $F(t)\le F(g)+F(r)$ and
$F(r)\le\sum_{\ell\mid r,\ \ell\ \mathrm{prime}}v_\ell(r)
\le\log(2V)/\log Y$. In the initial case take $Y=y_0$.
The saving $(\log Y)^{-2}$ is then a constant times $(\log V)^{-2}$.
Apply the tail bounds of \namedref{Lemma}{lem:ad-coeff} with
$y=y_0,v=0$, using $u=c$ for the low tail and $u=z$ for the high
tail. The latter shift costs only $z^{400}$.
For the other cases put $R_i=200\cdot2^i$ and $v=16/\log y_i$.
Here $Y=y_{i+1}$ and $1/g\le e^{-4R_i}g^{-1+v}$ since $g>V^{1/4}$.
Use \namedref{Lemma}{lem:ad-coeff} with $y=y_i$ and $C=16$.
In the high tail the shift of $k$ costs at most $z^{4R_i}$ since
$\log V/\log Y=2R_i$. As $\log z<1/2$, even with this cost
the remaining factor relative to \eqref{ad:low} or \eqref{ad:high}
is $O(R_i^2 e^{-2R_i})$. Indeed $(\log Y)^{-2}=(2R_i/\log V)^2$,
$(\log y_i)^u\le(\log V)^u$ and $\log\log y_i=J(V)-\log R_i\ge J(V)/2$.
The sum over $i$ converges, proving both estimates.
\end{proof}

\begin{lemma}[Local estimates on the smooth part]\label{lem:ad-smooth}
Return to $L=\log D$, $H=\log L$, $Z=L^{10}$ and put $J=\log H$.
For $0\le k\le 3J$,
\begin{align}
 \sum_{\substack{f_Z=f\\\omega(f)\le k}}\frac{\rho(f)}f
     &\ll c^{-k} H^c/\sqrt J,\label{ad:smoothlow}\\
 \sum_{\substack{m>D,\ m_Z\ge m/(2D)\\ F_Z(m)> k}}\frac{\rho(m)}m
     &\ll z^{-k} H^z/\sqrt J.\label{ad:smoothhigh}
\end{align}
\end{lemma}
\begin{proof}
The first follows from \namedref{Lemma}{lem:ad-coeff} at
$y=Z,v=0,u=c$, since $\log Z=10H$ and $\log\log Z=J+\log 10$.
For the second write
$m=g\ell$, $g=m_Z$. Then $D/g<\ell\le2D$ and $\ell_Z=1$.
We have $\rho(m)=\rho(g)\rho(\ell)$ by coprimality.
For $g>\sqrt D$, summing \eqref{eq:rho} over dyadic intervals gives
$\sum_{\ell\le 2D}\rho(\ell)/\ell\ll L$, and the sum of $\rho(g)/g$ is
$O(\log Z\exp(-L/(2\log Z)))$ by the Euler product in the proof
of \eqref{ad:coeff} with $u=1$, $v=1/\log Z$. Indeed
$g^{-1}\le D^{-v/2}g^{-1+v}$. Multiplication by $O(L)$ still gives
$o(H^{-a})$ for each fixed $a>0$ since $L=e^H$ and $\log Z=10H$.
This is negligible even at $k=3J$, where $z^{-k}=H^{-3\log z}$.
For smaller $g$, $\log\rho(\ell)\le\omega(\ell)/(Z-1)\ll L/Z$
because every prime factor exceeds $Z$ and $\omega(\ell)\le\log_2(2D)$. Each dyadic interval in $(D/g,2D]$
contains $O(V/\log Z)$ such integers for upper endpoint $V$,
by \namedref{Lemma}{lem:sel} excluding the zero class up to $Z$,
since $V\ge\sqrt D$, $Z\le V^{1/100}$ and
$\prod_{3\le q\le Z}(1-1/q)\ll1/\log Z$ by \eqref{eq:mertens}.
Cover $(D/g,2D]$ by at most $1+\log_2(2g)$ intervals $(V/2,V]$.
Multiplying each count by $2/V$, the harmonic sum is
$O((1+\log g)/\log Z)=O(g^{1/\log Z})$ by $1+x\le e^x$.
It remains to sum $\rho(g)/g^{1-1/\log Z}$ over $Z$-smooth $g$
with $F(g)=F_Z(m)>k$. Apply the upper tail in
\namedref{Lemma}{lem:ad-coeff} with $u=z$ to finish.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{th:adapt}]
Fix the row and work on $D<n\le2D$. Put $J=\mathcal J_i(D)$ and write
$W(n)=\omega(n)$ in row one and $W(n)=\omega_Z(n)$ in row two.
In the second row discard the $O(D/L)$ indices where $W_i(n)\ne W(n)$.
Indeed the interval $(L^{10},(\log(2D))^{10}]$ contains $O(L^9)$
integers, each with at most $2D/L^{10}$ multiples under consideration.
In both rows
\[
             \sum_{D<n\le2D}(W(n)-J)^2\ll DJ.
\]
To see this, put $N_D=\lfloor2D\rfloor$, take $n$ uniform on
$1\le n\le N_D$ and let $y=2D$ or $Z$ according to the row.
With $b_{\rm av}=\sum_{p\le y}1/p$ and
$W=\sum_{p\le y}\mathbf 1_{p\mid n}$ the exact counts give
\begin{align*}
 b_{\rm av}-\frac{\pi(y)}{N_D}
 \le\mathbb E W
 &=\sum_{p\le y}\frac{\lfloor N_D/p\rfloor}{N_D}
 \le b_{\rm av},\\
 \mathbb E(W^2)
 &=\mathbb E W+
       2\sum_{p<q\le y}\frac{\lfloor N_D/(pq)\rfloor}{N_D}
 \le b_{\rm av}+b_{\rm av}^2.
\end{align*}
The first inequality uses $\lfloor t\rfloor\ge t-1$. By
\eqref{eq:mertens}, $b_{\rm av}=J+O(1)$ in both rows, and
$\pi(y)\le N_D$. Expanding the square now gives
\[
 \mathbb E\big[(W-J)^2\big]
 \le(b_{\rm av}-J)^2+b_{\rm av}+2J\pi(y)/N_D\ll J.
\]
Multiply by $N_D$ and restrict the nonnegative summands to $(D,2D]$.

Set $R=\min(J^{1/4},\min_{D<n\le2D}w(n))$, so $R\to\infty$.
Discard $|\Delta|>R^{1/4}\sqrt J$, where $\Delta=W(n)-J$.
By the second moment bound this removes $O(D/\sqrt R)$ indices.
Since $\mathcal J_i(n)=J+O(1)$
throughout the block, for each remaining value of $\Delta$ the
desired cutoff is at most
\[
      U_\Delta=C_2D^2 L\,e^{-\kappa J+\lambda_{\rm ad}\Delta}
                                   J^{a_{\rm ad}/2}/R
\]
with an absolute constant $C_2$, using $w(n)\ge R$,
$n^2\le4D^2$ and $\log n\le 2L$. Uniformly over the retained
values $|\Delta|\le J^{9/16}=o(J)$ and $\log R=O(\log J)$.
Thus $\log(U_\Delta/D^2)=H-\kappa J+o(J)$.
In row two $J=\log H$, so these upper bounds lie between $D^2$ and
$8D^2L$ eventually. In that row discard the primes from
the exceptional-prime step of \namedref{Proposition}{prop:split-tail}
once, using $U_{\max}=\max_\Delta U_\Delta$ over the retained
values. Specifically, discard the primes counted by \eqref{eq:bad-union}
and those with $(I_p)_Z>D^{1/4}$. Both counts are $O(U_{\max}/L^2)$
by the exceptional-prime estimates in that proposition, which hold
uniformly for $D^2\le U_{\max}\le8D^2L$. Each prime has just one order,
so their total logarithmic weight is
$O(U_{\max}/L)=o(D^2)$, since $|\Delta|=o(J)$ uniformly.
There is no such discard in row one.

For each retained $\Delta$ put $k=cJ-a_{\rm ad}\Delta+b_{\rm ad}\log J$
and $k'=J+\Delta+k=W(n)+k$.
In row one split the remaining primes $p=nt+\sigma$
at $\omega(t)\le k$, and in row two use $I_p=fr$ as in
\namedref{Proposition}{prop:split-tail} and split at $\omega(f)\le k$.
In either case the low part for any single $n$ has logarithmic weight
\[
 \ll \frac{\rho(n)U_\Delta}{nL}\,
                \frac{e^{cJ}c^{-k}}{\sqrt J}.
\]
Indeed in row one use \eqref{ad:low} at $V=(U_\Delta+1)/n$
with $\log V=L+O(H)$, so $n>V^{1/100}+1$ and $\log\log V=J+O(1)$.
In row two apply \eqref{eq:rm} at $m=nf$ before extending the sum
over $f$ in \eqref{ad:smoothlow}. Use $\rho(nf)\le\rho(n)\rho(f)$
and $H^c=e^{cJ}$.
In both rows allow both signs and bound each logarithm by $O(L)$.

For the high part, sum over all indices with the same $\Delta$.
Every prime determines its order. In row one,
$F(p-\sigma)\ge\omega(n)+\omega(t)>k'$, so \eqref{ad:high}
applies at $V=U_\Delta$ with $\log V=2L+O(H)$ and
$\log\log V=J+O(1)$. In row two $m=nf$ satisfies
$m_Z\ge m/(2D)$ and $F_Z(m)\ge\omega_Z(n)+\omega(f)>k'$.
Count each $(m,r)$ once by the injectivity already used in
\namedref{Proposition}{prop:split-tail} and apply
\eqref{eq:rm} and \eqref{ad:smoothhigh}.
Both arguments give the upper bound
\[
 \ll \frac{U_\Delta}L\,\frac{e^{zJ} z^{-k'}}{\sqrt J}
\]
for this part of the logarithmic weight at the specified $\Delta$.
All the tail estimates are in range since $k=cJ+o(J)$ and
$k'=zJ+o(J)$.

Now the identities $b_{\rm ad}\log(1/c)=(1-a_{\rm ad})/2$, $b_{\rm ad}\log z=a_{\rm ad}/2$
and \eqref{eq:balance} give
\[
 e^{cJ}c^{-k}=e^{\kappa J-\lambda_{\rm ad}\Delta}J^{(1-a_{\rm ad})/2},
 \qquad
 e^{zJ}z^{-k'}=e^{\kappa J-\lambda_{\rm ad}\Delta}J^{-a_{\rm ad}/2}.
\]
Indeed $k'=zJ+(1-a_{\rm ad})\Delta+b_{\rm ad}\log J$.
The two exponents of $\Delta$ are respectively
$a_{\rm ad}\log c$ and $-(1-a_{\rm ad})\log z$, both equal to
$-\lambda_{\rm ad}$. Substitution of $U_\Delta$ in the two bounds
now yields, respectively,
\[
 \frac{\rho(n)D^2}{nR}
   J^{a_{\rm ad}/2+(1-a_{\rm ad})/2-1/2}
 \ll \frac{\rho(n)D}{R},\qquad
 \frac{D^2}{R}J^{a_{\rm ad}/2-a_{\rm ad}/2-1/2}
 =\frac{D^2}{R\sqrt J},
\]
up to fixed multiplicative constants. The first bound sums to
$O(D^2/R)$ by \eqref{eq:rho}. The second holds at each $\Delta$.
As $W(n)$ is integral, the $O(R^{1/4}\sqrt J)$ possible values cost
$O(D^2/R^{3/4})$ in total.
Including discarded primes, the total over retained indices is
$o(D^2)$. If the total is $\delta_D D^2$ with $\delta_D>0$,
discard the indices with weight above $\sqrt{\delta_D}D$ or
$\rho(n)>\delta_D^{-1/4}$. The first exclusion costs at most
$\sqrt{\delta_D}D$ indices by the total weight. The second costs
$O(\delta_D^{1/4}D)$ by \eqref{eq:rho}. The remaining normalized
weight is at most $\sqrt{\delta_D}D\rho(n)/n\le\delta_D^{1/4}$. A zero total needs no further exclusions.
Dyadic summation proves the density-one assertion. Under \eqref{A}
intersect with the set of \namedref{Proposition}{prop:abc} and subtract
the small distinct-prime mass from $S_n^*$ as in
\namedref{Corollary}{cor:sieve-moving}.
\end{proof}

\begin{corollary}[An endpoint estimate on sets of positive density]\label{cor:adapt}
Fix a real Lehmer pair and choose a row, imposing its indicated
splitting assumption for that pair. Let $d,B$ be any fixed real
numbers and set
\[
 U_i(n)=n^2\log n\,
      \exp\{-\kappa \mathcal J_i(n)+d\sqrt{\mathcal J_i(n)}\}\,\mathcal J_i(n)^B .
\]
There is a set of indices of natural density
\[
                 \frac1{\sqrt{2\pi}}\int_{d/\lambda_{\rm ad}}^{\infty}e^{-t^2/2}\,dt
\]
on which $\calM_n(U_i(n))=o(\ph(n))$. Assuming \eqref{A} as well,
we have $P_n^*>U_i(n)$ and asymptotically full simple mass above this
threshold on a set of that density. In particular $d=0$ gives a set
of density one half for every fixed power $B$. The stated density
is that of a set on which the estimates hold, and is a lower bound
for the lower density of the indices satisfying the prime inequality
under \eqref{A}.
\end{corollary}
\begin{proof}
The normal limit for $\omega(n)$ in the first row is the
Erd\H os--Kac theorem \cite{splitEK}. We give the moment argument
for both rows to account also for the moving truncation in the second.
Take $n$ uniformly among the integers in $(D,2D]$. Put
$L=\log D$, $Z=L^{10}$ and $J=\mathcal J_i(D)$.
For a positive integer $k$ truncate the sum of prime indicators
at $Y=D^{1/(4k)}$ in the first row and $Y=Z$ in the second.
In the first row the difference from $W_i(n)$ is at most
$\log(2D)/\log Y\le 4k+1$ for large $D$, by bounding the product
of the omitted prime divisors by $2D$. In the second row it vanishes
except on $O(D/L)$ indices as in the proof of
\namedref{Theorem}{th:adapt}.
Write
\[
 S_Y=\sum_{p\le Y}\left(\mathbf 1_{p\mid n}-\frac1p\right),
 \qquad \sum_{p\le Y}\frac1p=J+O_k(1),
\]
the second relation following from \eqref{eq:mertens}. Let $X_p$ be independent Bernoulli
variables with $\Pr(X_p=1)=1/p$. For $1\le j\le2k$ we have
\[
 \mathbb E S_Y^j=
 \mathbb E\left(\sum_{p\le Y}(X_p-1/p)\right)^j
       +O_k(Y^j/D)
 =\mathbb E\left(\sum_{p\le Y}(X_p-1/p)\right)^j+O_k(D^{-1/2}).
\]
Indeed expansion of each centered monomial reduces to counts of
multiples of a product $b$ of distinct primes. The corresponding
Bernoulli probability is $1/b$, and the block probability is
\[
 \frac{\lfloor 2D/b\rfloor-\lfloor D/b\rfloor}
      {\lfloor2D\rfloor-\lfloor D\rfloor}
 =\frac1b+O(1/D)
\]
uniformly in $b$. Repetitions cause no change since each indicator
equals every one of its positive powers. Each monomial contributes
at most $2^j$ such terms. There are at most $Y^j$ ordered
tuples, and $Y^{2k}\le D^{1/2}$ for large $D$ in either row.

In the independent sum a prime occurring only once has zero
contribution. Every higher moment of a single centered indicator
is $O_k(1/p)$ in absolute value, and its variance is $1/p-1/p^2$.
Thus terms with $r$ distinct primes cost $O_k(J^r)$, with
$r\le\lfloor j/2\rfloor$. For $j=2r$ the pairings contribute
\[
 \frac{(2r)!}{2^r r!}\big(J^r+O_k(J^{r-1})\big),
\]
since the variances sum to $J+O_k(1)$ and their squares have bounded
sum, allowing repeated choices between pairs to be deleted.
For even $j=2r$, terms with fewer than $r$ distinct primes contribute
$O_k(J^{r-1})$. For odd $j$ the whole moment is $O_k(J^{(j-1)/2})$.
Thus the moments of $S_Y/\sqrt J$ through degree $2k$ converge to
the Gaussian moments.
In the first row the bounded omitted term affects the normalized
$k$th moment by $o(1)$, by the binomial theorem and the bound on
the $2k$th moment. More precisely the two normalized variables
$(W_1(n)-J)/\sqrt J$ and $S_Y/\sqrt J$ differ by $O_k(J^{-1/2})$
uniformly. The difference of their $k$th moments is bounded by
\[
 \ll_k J^{-1/2}\left(1+\mathbb E|S_Y/\sqrt J|^{2k}\right)=o(1).
\]
Thus the moments of a single sequence of untruncated variables
converge, although the auxiliary $Y$ varies with $k$. In the second
row $Y=Z$ is independent of $k$. We first apply the method of moments
to $(\omega_Z(n)-J)/\sqrt J$ and then replace $\omega_Z(n)$ by $W_2(n)$,
which changes any distribution function by at most $O(1/L)$.
In both rows the Gaussian law is determined by its moments, since
its moment generating function $\exp(t^2/2)$ is finite near zero.
Hence the moment convergence criterion \cite[Theorems~30.1 and~30.2]{splitBill}
applies. Finally $\mathcal J_i(n)-J=o(1)$ uniformly on the block, so
$(W_i(n)-\mathcal J_i(n))/\sqrt{\mathcal J_i(n)}$ converges in distribution to a
standard normal variable.

Take $w(n)=\mathcal J_i(n)$ in \namedref{Theorem}{th:adapt} for large $n$.
The inequality $T_i^{\rm ad}(n)\ge U_i(n)$ is equivalent to the
normalized variable being at least
\[
 \frac{d}{\lambda_{\rm ad}}+
 \frac{(B+1-a_{\rm ad}/2)\log \mathcal J_i(n)}{\lambda_{\rm ad}\sqrt{\mathcal J_i(n)}} .
\]
The second term tends to zero uniformly on each block. For every
$\eta>0$ the event is eventually between the upper-tail events at
$d/\lambda_{\rm ad}+\eta$ and $d/\lambda_{\rm ad}-\eta$.
Taking limits and then letting $\eta$ decrease to zero gives the
claimed limiting proportion by continuity of the Gaussian law. The same calculation works with real $D$
by floor estimates. Summing backwards on the blocks
$(x/2^{j+1},x/2^j]$, with the tail bounded by a geometric series,
gives natural density. Intersect with the density-one set in the
theorem and use monotonicity of the mass below the threshold.
\end{proof}

\section{Pointwise obstructions and bounds with a finite ceiling}\label{sec:examples}
The logarithm of $B_n$ contains a first copy of each primitive prime, its
extra copies, and contributions from primes dividing $n$. Throughout
this appendix $q$ denotes the totient $\ph(n)$, and $p$ denotes a prime. We use the excess from \eqref{eq:r17-mass-identity} in its equivalent form
\[
 \mathcal E_n(y)=\sum_{\substack{p\le y,\ p\nmid Q\\ o_p=n}}
               (v_p(B_n)-1)\log p .
\]
If every primitive prime lies below or at $y$, then
$\mathcal E_n(y)=\log B_n-\calM_n(y)-\sum_{p\mid n}v_p(B_n)\log p$
by \namedref{Lemma}{lem:order}. The first application bounds the last
two terms at prescribed indices. The second obtains exact conclusions
for a bounded set of rational pairs and a fixed prime ceiling.

\subsection{Explicit obstructions at base two}\label{sec:ww12}
Write $B_n=\Phi_n(2,1)$. For $n>2$, M\"obius inversion gives
\begin{equation}\label{ex17:base}
 B_n=2^q\prod_{d\mid n}(1-2^{-d})^{\mu(n/d)}>2^{q-2}.
\end{equation}
The reciprocal factors are at least one and
$\prod_{d=1}^n(1-2^{-d})\ge (1/2)(1-\sum_{d=2}^n 2^{-d})>1/4$.
If $\ord_p(2)=n$, all proper cyclotomic factors of $2^n-1$ are
units at $p$. Moreover $(p-1)/n=j$ is a unit modulo $p$ and
$(2^{p-1}-1)/(2^n-1)\equiv j\bmod p$. Thus
\[
                v_p(B_n)=v_p(2^{p-1}-1).
\]
A prime with $p^2\mid2^{p-1}-1$ is called Wieferich to base two.
For $n\ge10^5$ the contribution from $p\mid n$ is at most $\log n$
by \namedref{Lemma}{lem:initial14}. Consequently, in the absence of a primitive
prime above $y$,
\begin{equation}\label{eq:obstruction}
    \mathcal E_n(y)>q\log 2-\calM_n(y)-\log(4n).
\end{equation}

\begin{proposition}[Necessary excess at a prescribed index]\label{prop:obstruction}
Let $n\ge10^5$ and choose $d\in\{8,7,5\}$, requiring $v_2(n)\ne2$
if $d=5$. Set $y=q^2/d$. If every primitive prime at base two is at
most $y$, then
\[
 \mathcal E_n(y)>
 \begin{cases}
 q/500 & (d=8),\\
 q/300 & (d=7),\\
 q/110 & (d=5).
 \end{cases}
\]
Each failure of the indicated size bound therefore requires a
Wieferich prime of exact order $n$ below or at that cutoff.
\end{proposition}
\begin{proof}
Write $w=\log n$. We first bound the distinct-prime sum
$\calM_n(q^2/d)/q$ by $11/16$, $24/35$ and $17/25$, respectively.

For clarity, all numerical comparisons of exponentials in this proof
can be performed with rational arithmetic. Set
\[
 A(t)=\sum_{i=0}^{60}t^i/i!,\qquad
 B(t)=A(t)+\frac{t^{61}}{61!(1-t/62)}\qquad (0<t\le21).
\]
In the tail the ratio of consecutive terms is at most $t/62$,
so $A(t)<e^t\le B(t)$. In particular, direct substitution gives
\[
\begin{gathered}
 B(11.5)<10^5<A(11.52),\quad A(12.21)>200\,000,\quad
 A(13)>400\,000,\\
 A(3)>20,\qquad A(39/14)>16,\qquad B(21)<23^7.
\end{gathered}
\]

\step{The cutoff $q^2/8$}

We show that the sum of $\log p$ over $p\le y$, $p\equiv1\bmod n$,
is at most $11q/16$. For $y>n^{11/7}$, the logarithm ratio in
\eqref{eq:bt} satisfies
\[
 \frac{\log y}{\log(y/n)}
    =1+\frac{\log n}{\log(y/n)}<1+\frac74=\frac{11}4.
\]
Multiplying \eqref{eq:bt} by $\log y$ therefore gives the bound
$(2y/q)(11/4)=11q/16$. For $y\le n^{11/7}$, counting the integers
$1+jn$ with $j\ge1$ gives the alternative upper bound
\[
 \frac{y\log y}{n}
 \le q\,\frac{11\log n}{7\sqrt{8}\, n^{3/14}},
\]
using $y=q\sqrt{y/8}$. The last coefficient decreases for
$\log n>14/3$. At $n=10^5$ it is smaller than $11/16$, since
$\log(10^5)<12$, $\sqrt8>14/5$ and $(10^5)^{3/14}>11$.

\step{The cutoff $q^2/7$}

For $y\ge n^{12/7}$ the ratio $\log y/\log(y/n)$ is at most
$12/5$. By \eqref{eq:bt} in the class $1\bmod n$ this gives
$\calM_n(y)/q\le(2/7)(12/5)=24/35$.
Suppose $y<n^{12/7}$. If $w\ge21$, counting $1+jn$ for $j\ge1$ gives
\[
 \frac{\calM_n(y)}q\le\frac{y\log y}{nq}
 <\frac{12w}{7\sqrt7}\exp(-w/7)<24/35,
\]
since $y/q=\sqrt{y/7}$ and $w\exp(-w/7)$ decreases for $w>7$.
At $w=21$ the bound is $36/(\sqrt7\,e^3)<24/35$.

For $11.5<w<21$ and $8\le k\le19$, let $D_k$ be the product of
the first $k$ primes, $u_k=\ph(D_k)/D_k$ and $s=\omega((n,D_k))$.
Sieve the integers $1+jn$ with $1\le j\le(y-1)/n$ by the $k-s$
primes in $D_k$ coprime to $n$. All primes counted by $\calM_n(y)$
survive, since $1+n>67$, the nineteenth prime.
For every squarefree product $r$ of the sieving primes, including
$r=1$, $1+jn\equiv0\pmod r$ selects one residue class of $j$.
Its count differs from $(y-1)/(nr)$ by at most one.
Inclusion-exclusion bounds the number of survivors by
\[
 \frac yn\prod_{p\mid D_k,\ p\nmid n}(1-1/p)+2^{k-s}.
\]
After division by $q$, the main term becomes
\[
 \frac{q}{7n}\prod_{\substack{p\mid D_k\\p\nmid n}}(1-1/p)
   =\frac{u_k}{7}\prod_{\substack{p\mid n\\p\nmid D_k}}(1-1/p)
   \le \frac{u_k}{7}.
\]
Write $H=2^{-s}n/q$, so the error after division by $q$ is at
most $2^k H e^{-w}$. Each $p\mid(n,D_k)$ contributes
$p/(2(p-1))\le1$ to $H$. All remaining prime divisors are at least
$23$, and there are at most six since $23^7>e^{21}$.
Hence $H\le(23/22)^6<3/2$.
If $w\ge19.5$, then $y<n^{12/7}$ gives
$q/n<\sqrt7\exp(-w/7)<\sqrt7/16<1/5$ by $A(39/14)>16$.
With $s\le3$ the product for $q/n$ is smallest when the three
small factors come from $2,3,5$ and we bound each of the remaining
factors below by $22/23$. Thus
\[
 \frac qn\ge \frac12\cdot\frac23\cdot\frac45
 \left(\frac{22}{23}\right)^6>\frac15 .
\]
Consequently $s\ge4$. As $p/(2(p-1))$ decreases with $p$, the
largest product comes from $2,3,5,7$, and any further factors
in this group are at most one. Hence
$H\le (1\cdot\frac34\cdot\frac58\cdot\frac7{12})(23/22)^6
=(35/128)(23/22)^6<1/2$.

Multiplying the count by $\log y<12w/7$, we find that for
$w_0\le w<w_1$ and $H\le h_0$,
\[
 \frac{\calM_n(y)}q\le \frac{12w_1}7
 \left(\frac{u_k}7+2^k h_0 e^{-w_0}\right).
\]
The following upper bounds use $A(w_0)$ in place of $e^{w_0}$.
The script \texttt{check\_ww12.py} verifies the seven rational inequalities.
\[
\begin{array}{cc|rc|c}
w_0&w_1&k&h_0&\text{upper bound}\\\hline
11.5&13.5&8&3/2&0.656\\
13.5&15.5&10&3/2&0.656\\
15.5&17.5&12&3/2&0.672\\
17.5&18.5&14&3/2&0.662\\
18.5&19.5&16&3/2&0.681\\
19.5&20.5&18&1/2&0.677\\
20.5&21&19&1/2&0.679
\end{array}
\]
Every upper bound is below $24/35$.

\step{The cutoff $q^2/5$}
If $v_2(n)\ne2$, the residue classes of \namedref{Table}{tab:two} give
$R\le2$ reduced classes modulo $m\ge2n$ with $R/\ph(m)=1/(2q)$.
Take $t=17/12$. For $y\ge m^t$, \eqref{eq:bt} and
$\log y/\log(y/m)\le t/(t-1)$ yield
$\calM_n(y)/q\le t/(5(t-1))=17/25$.
Otherwise, counting at most $1+y/m$ integers in each class gives
\[
 \frac{\calM_n(y)}q\le\frac{2Rw}q+
       \frac{Rt\log m}{\sqrt5\,m^{1-t/2}},
\]
since $\log y<2w$ and $y/q=\sqrt{y/5}$.
The first term is at most $4Rw(1+w)e^{-w}<0.006R$ by
\eqref{eq:basic} and monotonicity for $w\ge\log(10^5)$.
For the second term, $1-t/2=7/24$, and the derivative of
$(\log m)m^{-7/24}$ has sign $1-(7/24)\log m$, which is negative
for $m\ge200\,000$. Substituting $R\le2$ and
$\log(200\,000)<12.21$ at that endpoint gives a bound less than
$0.441$, by the rational comparison
\[
 \left(\frac{2\cdot17\cdot12.21}{12\cdot0.441}\right)^{24}
        <5^{12}(200\,000)^7 .
\]
The two terms sum to less than $0.012+0.441<17/25$.

\step{Passage to excess}
By \eqref{eq:basic},
$\log(4n)/q\le2(1+\log n)\log(4n)/n<338/10^5$.
The middle expression decreases for $n\ge10^5$, and at that
endpoint $\log n<12$, $\log(4n)<13$. Also
$\log2>0.693$ from the first three terms of
$2\sum_{j\ge0}(1/3)^{2j+1}/(2j+1)$. For each cutoff subtract the stated first-copy bound
and the loss $338/10^5$ from $0.693$. In the same order the resulting
margins are
\[
 \frac{53}{25000}>\frac1{500},\qquad
 \frac{1367}{350000}>\frac1{300},\qquad
 \frac{481}{50000}>\frac1{110}.
\]
Equation~\eqref{eq:obstruction} proves the assertions.
\end{proof}

\subsection{An exact bound for signed rational ratios}\label{sec:clipped12}
Fix $Y=2\,500\,000\,000$. The variables $a,b$ in this subsection are
integers with $1\le |b|<a\le32$ and $(a,b)=1$.
There are $2\sum_{a=2}^{32}\ph(a)=646$ such ratios. We put
$B_n=\Phi_n(a,b)$ and retain $q=\ph(n)$.

\begin{theorem}[A quadratic threshold with a fixed ceiling]\label{th:clipped12}
Unconditionally, for each of these pairs and all $n>2$,
\begin{equation}\label{eq:clip19}
                  P(B_n)\ge\min\{(19/36)q^2,Y\}.
\end{equation}
The coefficient $19/36$ is optimal. Except for $(a,b,n)=(2,-1,3)$
and $(2,1,6)$ there is a prime of order $n$ satisfying
$p\ge\min\{(19/36)q^2,Y\}$. For $n\ge37$ there is always a prime of
order $n$ strictly exceeding $\min(q^2,Y)$. Among all $n>2$ this
strict bound has the twenty exceptions in Table~\ref{tab:strict18}.
\end{theorem}
\begin{table}[htbp]
\centering\small
\caption{Exceptions to the strict primitive-prime bound $p>\min(\ph(n)^2,Y)$.
Each row gives two triples with the same totient and cyclotomic value.}
\label{tab:strict18}
\(\begin{array}{c|c|c|c|l}
 a& (b,n)&(b',n')&q&\Phi_n(a,b)=\Phi_{n'}(a,b')\\\hline
 2&(-1,3)&(1,6)&2&3\\
 2&(-1,5)&(1,10)&4&11\\
 2&(-1,9)&(1,18)&6&3\cdot19\\
 2&(1,11)&(-1,22)&10&23\cdot89\\
 2&(1,12)&(-1,12)&4&13\\
 2&(1,20)&(-1,20)&8&5\cdot41\\
 2&(1,28)&(-1,28)&12&29\cdot113\\
 2&(1,36)&(-1,36)&12&37\cdot109\\
 3&(1,5)&(-1,10)&4&11^2\\
 3&(-2,5)&(2,10)&4&5\cdot11
\end{array}\)
\end{table}
\begin{proof}
Let $y=\min(q^2,Y)$ and let $\ell_2(v)=1+\lfloor\log_2 v\rfloor$
for a positive integer $v$. Thus $\log_2 v<\ell_2(v)$.
For $b>0$ and a primitive $n$th root $\xi$,
$|a-b\xi|^2=(a-b)^2+2ab(1-\Re \xi)\ge|2-\xi|^2$.
For negative $b$, the map $\xi\mapsto-\xi$ sends primitive $n$th
roots bijectively to primitive $m$th roots, where $m=2n$ for odd
$n$, $m=n/2$ for $n\equiv2\bmod4$ and $m=n$ for $4\mid n$.
For odd $n$ the image has $n$th power $-1$ and its square has order
$n$. For even $n$ the image is $\xi^{1+n/2}$ and its order follows by
taking the gcd with $n$. In all cases $m>2$ and $\ph(m)=q$,
so the map, which is injective, has image all primitive $m$th roots.
Multiplying the pointwise inequality over primitive roots gives
$B_n\ge\Phi_n(2,1)$ for $b>0$ and $B_n\ge\Phi_m(2,1)$ for $b<0$.
Here cyclotomic values are positive because the factors occur in
complex-conjugate pairs. Consequently \eqref{ex17:base} gives $B_n>2^{q-2}$ for either sign.
Define
\[
 C_n(y)=\sum_{\substack{p\le y\\p\equiv1\bmod n}}\ell_2(p),\qquad
 E_n^{\rm bit}(a,b;y)=\sum_{\substack{p\le y,\ p\nmid ab\\\ord_p(a/b)=n}}
                         (v_p(B_n)-1)\ell_2(p).
\]
If $n>12$ and every prime divisor of $B_n$ of order $n$ lies below or at $y$, then
\begin{equation}\label{grid12:cap}
   q-2<\log_2 B_n\le\ell_2(n)+C_n(y)+E_n^{\rm bit}(a,b;y).
\end{equation}
Indeed \namedref{Lemma}{lem:initial14} shows that the imprimitive
part divides $n$, and all remaining prime divisors satisfy
$p\equiv1\bmod n$. The signed pair qualifies since $(a+b)^2$
and $ab$ are nonzero and any prime dividing both would divide both
$a$ and $b$. Every first copy costs at most $\ell_2(p)$, and the
remaining copies give the last sum in \eqref{grid12:cap}.

\step{The complete list of repetitions up to $Y$}
Take an odd $p\nmid ab$ and put $d=\ord_p(a/b)>2$ and $j=(p-1)/d$.
The factors $\Phi_t(a,b)$ for proper divisors $t\mid d$ are units
at $p$, as each divides $a^t-b^t$. Hence $v_p(B_d)=v_p(a^d-b^d)$.
The geometric cofactor $(a^{p-1}-b^{p-1})/(a^d-b^d)$ is congruent
to $j b^{d(j-1)}$ modulo $p$. Both factors are units, giving
$v_p(B_d)=v_p(a^{p-1}-b^{p-1})$.
The quotient $f_p(c)=(c^{p-1}-1)/p\bmod p$ for $p\nmid c$
satisfies $f_p(-c)=f_p(c)$ and $f_p(uv)=f_p(u)+f_p(v)\bmod p$.
Indeed $(uv)^{p-1}\equiv (1+pf_p(u))(1+pf_p(v))\pmod{p^2}$.
The condition $v_p(B_d)\ge2$ is equivalent to $f_p(a)=f_p(|b|)$.
Thus every
odd prime $p\le32$ is retained, and an odd prime $32<p\le Y$ can
be discarded if the 32 residues $f_p(1),\ldots,f_p(32)$ are
distinct. The prime two has no order $n>2$.
The two sieve programs \texttt{ratio\_cpu.cpp} and \texttt{ratio\_gpu.py}
cross off odd multiples of each prime $\le\sqrt Y$ starting at its
square. This is exhaustive because every odd composite has a prime
factor at most its square root. They compute the residues modulo $p^2$
by Montgomery arithmetic and by a two-digit base-$p$ calculation,
respectively. We give both reductions to specify the exhaustiveness
and integer ranges of the computation.

For the CPU calculation set $M_0=p^2$ and $R_0=2^{64}$. The residue
$x$ is stored as $xR_0\bmod M_0$. Starting with $u=1$, six iterations
$u\gets u(2-M_0u)\bmod R_0$ give $M_0^{-1}\bmod R_0$, because
the initially even error $1-M_0u$ squares in each step. For a product
$c$ of two stored residues, take $z=-cM_0^{-1}\bmod R_0$ in
$[0,R_0)$. Then $(c+zM_0)/R_0$ is an integer congruent to
$cR_0^{-1}\bmod M_0$. Its numerator is less than
$M_0^2+R_0M_0<3R_0^2/4$ because $M_0<R_0/2$, so the numerator
fits in 128 bits and one subtraction of $M_0$ suffices for the
quotient. The final multiplication by ordinary $1$ returns the
power to its ordinary residue. Every composite argument through 32
uses the additive identity for $f_p$ with a factor $2,3$ or $5$.
An occupied bit for a residue modulo $64$ triggers comparison of
the full quotient with earlier entries.

The GPU calculation represents a residue by $u+pv$, $0\le u,v<p$.
Squaring and multiplying by $k\le32$ give the respective digit pairs
\[
\begin{aligned}
 &(u^2\bmod p,\ (2uv+\lfloor u^2/p\rfloor)\bmod p),\\
 &(uk\bmod p,\ (vk+\lfloor uk/p\rfloor)\bmod p).
\end{aligned}
\]
Both follow by expansion modulo $p^2$. Starting at $(1,0)$, square
at every binary digit of $p-1$ and multiply for a set digit, from
most to least significant. The final low digit must be one and the
high digit is $f_p(k)$. The bounds $2(p-1)^2+p<2^{64}$ and
$32(p-1)+32<2^{64}$ cover all carries and products for $p\le Y$.
The second program tests equality of all pairs of quotients.

Both ordered output files count $121\,443\,370$ odd
primes and contain the same $473$ candidates. For each candidate,
\texttt{certify.py} recomputes the powers $c^{p-1}\bmod p^2$
for $1\le c\le32$ prime to $p$, checks all admissible signs and
reduces the initial exponent $p-1$ by its prime factors to obtain
the order. Specifically, for each prime $r\mid p-1$ it replaces the
current multiple $D$ of the order by $D/r$ while $r\mid D$ and
$(a/b)^{D/r}\equiv1\pmod p$. The order always divides the new $D$.
When a division by $r$ fails, it also fails at every later multiple
of the order dividing the current $D$, because each later test
exponent $D'/r$ divides $D/r$. At termination a proper multiple of
the order would still admit a division by a prime factor of its
quotient by the order. This proves exactness. The first
power $p^{e+1}$ for which $a^d\not\equiv b^d\pmod{p^{e+1}}$
then gives $v_p(B_d)=e$ for $d>2$; for $d=1,2$ the file simply records
$v_p(a^d-b^d)$. The test terminates since $a>|b|$. The resulting $1646$ records (including orders
one and two) in \texttt{ratio\_repetitions.csv} have maximum exponent
four. Taking the records with $d=n$ and $p\le y$ gives the full
value of $E_n^{\rm bit}(a,b;y)$, independently of any smaller
cutoff used in previous searches.

\step{All indices from one million onwards}
For $10^6\le n\le Y$, at most nine distinct primes divide $n$
since the product of the first ten is $6\,469\,693\,230>Y$.
Thus $n/q$ is at most the product of $p/(p-1)$ over the first
nine primes, which is less than seven. There are at most $Y/n\le2500$
integers in $(1,Y]$ that are $1\bmod n$, and each has bit length
at most 32. For a fixed pair there are at most $473$ possible
repeated primitive primes up to $Y$, one per candidate in the
two ordered sieve outputs. Each has exponent at most four.
Consequently
\[
 \begin{aligned}
 \ell_2(n)+C_n(y)+E_n^{\rm bit}(a,b;y)
 &\le32(1+2500+3\cdot473)\\
 &=125\,440<10^6/7-2<q-2 .
 \end{aligned}
\]
This contradicts \eqref{grid12:cap} if no such prime exists.

For $n>Y$ a primitive prime satisfies $p\ge n+1>Y$. To see that
one exists, note that
\[
 \frac{q^2}{n}=\prod_{p^j\parallel n}p^{j-2}(p-1)^2\ge\frac12 .
\]
Only the factor for $p=2$, $j=1$ can be less than one.
Hence the bound $B_n>2^{q-2}$ gives $B_n>2^{\sqrt{n/2}-2}>n$,
whereas the imprimitive part is at most $n$ by
\namedref{Lemma}{lem:initial14}. For the second strict inequality,
$2^{\sqrt{Y/2}-2}>2^{32}>Y$ and the logarithm of
$2^{\sqrt{x/2}-2}/x$ has derivative
$((\log2)\sqrt{x/2}/2-1)/x>0$ for $x\ge Y$.

\step{Stronger lower bounds at larger numerators}
For the finite interval $3\le n<10^6$, we use
\[
 \log_2 B_n>\Lambda_a(q),\qquad
 \Lambda_a(q)=
 \begin{cases}
 q-2 & (a=2),\\
 \lfloor158q/100\rfloor-5 &(a=3),\\
 2q-8 &(a\ge4).
 \end{cases}
\]
The first line was proved above. The sign change in
the preceding argument preserves the totient, so it suffices
to prove the other two bounds for $b>0$ and all indices $n>2$.
If $b/a\le r<1$, M\"obius inversion gives
\[
 \frac{B_n}{a^q}
   =\prod_{i\mid n}\bigl(1-(b/a)^i\bigr)^{\mu(n/i)}
   \ge\prod_{i\ge1}(1-r^i).
\]
We dropped reciprocal factors at least one and included all
missing factors at most one. The required numerical bounds follow
by clearing denominators in
\[
 \prod_{i=1}^j(1-r^i)
 \left(1-\frac{r^{j+1}}{1-r}\right)>2^{-k},
 \qquad(r,j,k)=(2/3,5,5),\ (3/4,7,8).
\]
Indeed the omitted product is bounded below by one minus the
sum of the omitted powers, first for finite products and then
by passage to the limit. For $a=3$ take $r=2/3$ and use
$3^{100}>2^{158}$. If $a\ge4$ and $ab<12$, then $b\le2$
and $b/a\le1/2$, giving $B_n>a^q/4$ by the finite product
bound used in \eqref{ex17:base}.
If $ab\ge12$, then for every primitive $n$th root $\xi$,
\[
 |a-b\xi|^2\ge1+24(1-\Re\xi)=|4-3\xi|^2 .
\]
Thus $B_n\ge\Phi_n(4,3)>4^q/2^8$ by the estimate for $r=3/4$.

\step{Upper bounds specific to the two signs}
The program \texttt{expanded.cpp} uses the same sieve as
\texttt{caps.cpp} to compute $C_n(y)$ up to $y$ for every $3\le n<10^6$.
The sieve marks the composite odd integers from each odd prime
square up to $Y$. Among the numbers $1+nt>1$, the first odd
candidate and the step are $1+n,n$ for even $n$ and $1+2n,2n$
for odd $n$. The omitted even candidates are at least four.
Thus the sieve visits every prime in the required class once.
The script \texttt{clipped.py} checks that the additional column at $\min(q^2/2,Y)$
lies between zero and $C_n(y)$.
For $a=2$ and $n<400\,000$ the program \texttt{two\_signs.cpp}
restricts the sum $C_n(y)$ further to $2^n\equiv b^n\bmod p$.
Every prime of order $n$ passes that restriction. A proper order
may also pass, which is harmless for an upper bound. For $b=-1$
the target is $1$ for even $n$ and $p-1$ otherwise. Binary powering
uses only squaring and doubling reduced residues, both safe in
unsigned 64 bits since $Y^2<2^{64}$. The bit sums have at most
$y/n\le\min(n,Y/n)\le\sqrt Y=50\,000$ terms since $q<n$.
Each term is at most 32, so the sum is at most $1\,600\,000$.
Call the resulting upper sum $C'_n(a,b;y)$, equal to $C_n(y)$ when
the extra restriction was not applied.

\step{The finite certificate}
The script \texttt{clipped.py} checks that both input tables
have exactly the prescribed rows, in order, and recomputes $q$
from $\ph(1)=1$ by the recursion
$\ph(pt)=p\ph(t)$ for $p\mid t$, $\ph(pt)=(p-1)\ph(t)$ otherwise,
taking $p$ to be the least prime factor of $n=pt$.
For $n>12$ it accepts a triple whenever
\[
           \ell_2(n)+C'_n(a,b;y)+E_n^{\rm bit}(a,b;y)\le \Lambda_a(q).
\]
Indeed, in the absence of a large primitive prime, the left
side would be at least $\log_2 B_n>\Lambda_a(q)$. For a group of
ratios having the same lower bound the script may first test
upper bounds for the two maxima of $C'_n$ and $E_n^{\rm bit}$.
This can only make the sufficient test harder to pass.
For every remaining triple evaluate the integer
\[
 B_n=\frac{\prod_{d\mid n,\ \mu(n/d)=1}(a^d-b^d)}
              {\prod_{d\mid n,\ \mu(n/d)=-1}(a^d-b^d)}
\]
by exact division. The routine starts with the term of index $n$
and positive sign. For each new prime $r\mid n$, it appends a copy
of all current terms with index divided by $r$ and sign reversed.
Thus the indices are $n/t$ for the squarefree divisors $t$ of $n$,
each once with sign $\mu(t)$. Next form
\[
            Z_n(y)=n\prod_{1\le t\le(y-1)/n}(1+nt).
\]
Repeatedly divide the current cofactor by its gcd with $Z_n(y)$ until
the gcd is one. Every imprimitive prime divides $n$, and every
primitive prime at most $y$ occurs as one of the factors $1+nt$.
Conversely every prime divisor of $Z_n(y)$ either divides $n$ or is at
most $y$. Consequently the remaining cofactor is a unit exactly
when there is no primitive prime above $y$. Composite factors in
this product do not affect the conclusion.

A second check of each direct test starts from $a^n-b^n$ itself.
Every prime factor of this integer is coprime to $ab$.
For each prime $r\mid n$ repeatedly strip the gcd with
$a^{n/r}-b^{n/r}$. This removes exactly the prime factors of
proper order, since each proper divisor of $n$ divides $n/r$ for
at least one such $r$. Strip the gcd with $Z_n(y)$ as above. The
unit-cofactor decisions agreed in all $38\,582$ cases.

The test covers $646\cdot999\,997=645\,998\,062$ triples.
The counts requiring cofactor calculations for $a=2$, $a=3$ and
$4\le a\le32$ are $49$, $4\,584$ and $33\,949$, respectively, giving
$38\,582$ in total. Both direct tests identify the same twenty
exceptions, all with $n\le36$.
For each exceptional value, trial division determines $P(B_n)$.
Testing its residue order as above shows that only the two triples
in the theorem have an imprimitive largest prime. For all triples outside the table the strict bound implies the
claimed weak bound since $19/36<1$. At each listed triple $q^2<Y$,
and the first row has only the imprimitive prime $3$.
Comparing $36P(B_n)$ with $19q^2$ gives equality at $(2,-1,9)$ and $(2,1,18)$,
and strict inequality at the other exceptional triples. For
example, $\Phi_{18}(2,1)=57=3\cdot19$, $q=6$ and $Y>19$.
This proves both the stated bound and optimality.

The finite calculation can be replayed from the directory
\texttt{verification} with \texttt{python3 clipped.py}. The program
imports \texttt{certify.py} and checks both compressed progression
tables, the two candidate lists and the exceptional factorizations.
Regenerating the prime streams and progression tables from their
source programs is the separate exhaustive check that precedes this
replay. The table-based replay alone checks the deductions from those
input files.
\end{proof}

\begin{corollary}[The uncapped initial interval]\label{prop:grid12}
For the same $646$ ratios, $P(B_n)>q^2/4$ for $3\le n\le100\,000$.
Except at $(2,-1,3)$ and $(2,1,6)$ a prime above the threshold has
exact order $n$.
\end{corollary}
\begin{proof}
Throughout this interval $q<n\le100\,000$, so $q^2/4<Y$.
Both terms in the minimum in \eqref{eq:clip19} exceed $q^2/4$.
\end{proof}

\begin{corollary}[A longer interval at base two]\label{cor:ww12}
The computation of Dorais and Klyve \cite[Table~1 and
Section~6.1]{DK} gives $P(\Phi_n(2,1))>\ph(n)^2/d$ for every $n>2$
in the ranges below.
\[
\begin{array}{ccc}
 d & \text{restriction}&\ph(n)\text{ at most}\\\hline
 8 &\text{all } n &231\,516\,738\\
 7 &\text{all } n &216\,564\,078\\
 5 &v_2(n)\ne2 &183\,030\,052
\end{array}
\]
Except for $n=6$ a prime above the threshold can be taken of exact
order $n$.
\end{corollary}
\begin{proof}
For $n<10^5$ apply \namedref{Corollary}{prop:grid12} to $(2,1)$.
Above this initial range, the limits in the table are
$\lfloor\sqrt{d(6.7\cdot10^{15})-1}\rfloor$, so $q^2/d<6.7\cdot10^{15}$.
The combined searches summarized by Dorais and Klyve
\cite[Sections~2, 5 and 6.1]{DK} leave only $1093$ and $3511$
as base-two Wieferich primes below the stated bound. Both have
order at most $3510$ by Fermat's theorem.
Hence $\mathcal E_n(q^2/d)=0$ for $n\ge10^5$ in these ranges, and
\namedref{Proposition}{prop:obstruction} supplies the required prime.
\end{proof}

The numerical value of $Y$ in \namedref{Theorem}{th:clipped12} is fixed.
The theorem gives a quadratic lower bound over its uncapped range.
As $n$ grows with the pair fixed, the minimum eventually stabilizes
at $Y$. Controlling higher powers at a cutoff that grows like
$\ph(n)^2$ for arbitrarily large $n$ remains a separate pointwise
problem.

\section{Simple ideals and the rational primes below them}\label{sec:bridge12}
A prime ideal can have large norm even when the rational prime below it
is small. To pass from ideal norms to rational primes, we will count
both the allowed residue classes and the embeddings that can contribute
above a given prime. We use the total-mass estimate and the
full-valuation Frobenius argument of \cite[Lemma~2.3 and
Section~3]{PM26}, giving their proofs here in the notation needed
for the restriction to simple ideals. The dependence on the
allowed classes and on the number of embeddings in each fibre
will enter the coefficient in \namedref{Theorem}{bridge:prime}.

In this section $\gamma$ denotes an arbitrary nonzero algebraic number
of infinite multiplicative order. Fix an integer $d_{\max}\ge1$ and write
\[
 K=\QQ(\gamma),\qquad d=[K:\QQ]\le d_{\max},\qquad h_\gamma=h_K(\gamma).
\]
For a nonzero prime ideal $\pp$ of $\OO_K$ let $p$ be the rational
prime below it, let $\FF_p$ be the field with $p$ elements and put
$f_\pp=[\OO_K/\pp:\FF_p]$. Thus $\Nm\pp=p^{f_\pp}$. For a local unit
$\gamma$ let $\bar\gamma$ denote its residue at the prime in question.
Write $\ord(\bar\gamma)$ for the order in
$(\OO_K/\pp)^\times$. For a root of unity $\xi$ in characteristic zero,
$\ord(\xi)$ is its multiplicative order in the same sense.
For integers $n\ge1$ put
\begin{align*}
 \mathcal I_n&=\{\pp:v_\pp(\gamma)=0,\ \ord(\bar\gamma)=n\},
 &a_\pp&=v_\pp(\gamma^n-1)\quad(\pp\in\mathcal I_n),\\
 A_n&=\frac1d\sum_{\pp\in\mathcal I_n}a_\pp\log\Nm\pp,
 &S_n&=\frac1d\sum_{\substack{\pp\in\mathcal I_n\\a_\pp=1}}\log\Nm\pp .
\end{align*}
These sets of ideals are finite since $\gamma^n-1\ne0$.
For $\pp\in\mathcal I_n$ one has $n\mid p^{f_\pp}-1$, in particular
$p\nmid n$. Write $A_n[\cdot]$ and $S_n[\cdot]$ for the sums restricted
by the condition in brackets. Simplicity means $a_\pp=1$ in $K$.
Several ideals over the same $p$ can contribute with different valuations.

\subsection{Eliminating excess in bounded degree}
\begin{theorem}\label{bridge:mass}
Unconditionally and uniformly in $\gamma$ as $n\to\infty$,
\[
 A_n=\ph(n)h_\gamma+
 O_{d_{\max}}\bigl(h_\gamma\,2^{\omega(n)}\log(2n)\bigr)
     =(1+o_{d_{\max}}(1))\ph(n)h_\gamma .
\]
Under \eqref{V} the same asymptotic equivalence holds for $S_n$.
For a fixed field $K$, suppose instead that for each $0<\eta<1$
\begin{equation}\label{bridge:abc}
 (1-\eta)h_K(x)\le N_K^{(1)}(x)+O_{\eta,K}(1)
 \qquad(x\in K\setminus\{0,1\}).
\end{equation}
Then $S_n\sim\ph(n)h_\gamma$ uniformly over the generators $\gamma$
of $K$ of infinite multiplicative order, both on every sequence
with bounded $\rho(n)$ and on a common set of natural density one.
\end{theorem}
\begin{proof}
\step{The full mass}
Put $\Phi_n(X)=\Phi_n(X,1)$, recall $t_+=\max(0,t)$, and set
$\log^+t=\max(0,\log t)$ for $t>0$. We use $h_K(1)=0$.
The product formula gives $h_K(u)=h_K(u^{-1})$ for $u\ne0$, whence
\[
 d h_K(\Phi_n(\gamma))=
 \sum_{\sigma:K\hookrightarrow\mathbb C}\log^+|\Phi_n(\sigma\gamma)|^{-1}
 +\sum_\pp v_\pp(\Phi_n(\gamma))_+\log\Nm\pp .
\]
We record the three estimates separately. By \cite[Lemma~4.2]{BGH}
we have $h_\gamma\gg_{d_{\max}}1$. Items~1 and~2 of
\cite[Proposition~8.1]{BGH} give, for $n\ge3$,
\begin{align*}
 |h_K(\Phi_n(\gamma))-\ph(n)h_\gamma|
    &\le 2^{\omega(n)}\log(\pi n),\\
 \log^+|\Phi_n(\sigma\gamma)|^{-1}
    &\le 10^{14}d^5 h_\gamma\,2^{\omega(n)}\log n .
\end{align*}
The second estimate applies to each conjugate separately, since its
degree and height agree with those of $\gamma$ and it has infinite
order. Dividing the sum over embeddings by $d$ therefore costs
at most the same upper bound. At a prime of
$\mathcal I_n$ the factors of proper index dividing $n$ are units, so
$v_\pp(\Phi_n(\gamma))=a_\pp$. These are exactly the primitive
divisors of $\gamma^n-1$, since a unit has order $n$ precisely when
$n$ is the least positive exponent giving residue one.
By \cite[Proposition~8.2(3)]{BGH}, for $n\ge2^{d+1}$ the positive
valuations at all other primes are at most $v_\pp(n)$. They
contribute at most $d^{-1}\sum_\pp v_\pp(n)\log\Nm\pp=\log n$
after normalization. Indeed $(n)$ has norm $n^d$. Consequently
\[
 \left|A_n-\ph(n)h_\gamma\right|
 \le 2^{\omega(n)}\log(\pi n)+
 10^{14}d^5h_\gamma\,2^{\omega(n)}\log n+\log n
 \qquad(n\ge2^{d_{\max}+1}).
\]
The first and last terms are absorbed using the height lower bound.
This proves the estimate for $A_n$. Its error is negligible by
$2^{\omega(n)}\le\tau(n)$ and \eqref{eq:basic}. The relative error is
$O_{d_{\max}}((1+\log n)^2/\sqrt n)$.

\step{A defect for each twist}
For any $r\mid n$ put $k=n/r$, $F=K(\zeta_r)$ with $\zeta_r$
a primitive $r$th root of unity, and $f=[F:\QQ]\le d\ph(r)$.
For each primitive $r$th root $\xi$ put $x=\xi\gamma^k$ and define
\[
 \calD_F(x)=\frac1f\sum_{\mathfrak q}
      (v_{\mathfrak q}(1-x)-1)_+\log\Nm\mathfrak q ,
\]
summing over nonzero prime ideals of $\OO_F$. Since $\gamma$ has
infinite order, $x\ne0,1$. The supports $v_{\mathfrak q}(x)\ne0$
and $v_{\mathfrak q}(1-x)>0$ are disjoint. The first is the support
of $\gamma$, with normalized weight at most
$h_F(\gamma)+h_F(\gamma^{-1})=2h_\gamma$. The weight of the second
support, counted once, therefore exceeds or equals
$N_F^{(1)}(x)-2h_\gamma$. Counted with multiplicity it is at most
$h_F(1-x)\le k h_\gamma+\log2$, since $h_F(x)=k h_\gamma$.
In fact the total weight of positive valuations of $1-x$ is bounded
by the height of its reciprocal. The archimedean estimate
$|1-\sigma x|\le2\max(1,|\sigma x|)$ and the nonarchimedean
triangle inequality give the bound on $h_F(1-x)$. Thus
\[
 \calD_F(x)
 =\frac1f\sum_{\mathfrak q}v_{\mathfrak q}(1-x)_+\log\Nm\mathfrak q
 -\frac1f\sum_{v_{\mathfrak q}(1-x)>0}\log\Nm\mathfrak q
 \le kh_\gamma+\log2-N_F^{(1)}(x)+2h_\gamma .
\]
Applying \eqref{V} gives
\begin{equation}\label{bridge:defect}
 \calD_F(x)\le\eta k h_\gamma+2h_\gamma+\log2+
 C_\eta f(1+\log\rd(F)).
\end{equation}

Take $\pp\in\mathcal I_n$. For each $\mathfrak q\mid\pp$ write
$e(\mathfrak q/\pp)$ and $f(\mathfrak q/\pp)$ for its relative
ramification index and residue degree. Since $p\nmid n$, the $r$th
roots of unity reduce distinctly at $\mathfrak q$, and $\gamma^k$
has order $r$ in the residue field. Exactly one root $\xi$ gives
positive valuation in
$1-\gamma^n=\prod_{\xi^r=1}(1-\xi\gamma^k)$, and it is primitive.
That valuation is $e(\mathfrak q/\pp)a_\pp$. If $a_\pp\ge2$, then
$2(e(\mathfrak q/\pp)a_\pp-1)\ge e(\mathfrak q/\pp)a_\pp$.
Write $e_{\mathfrak q}=e(\mathfrak q/\pp)$ and
$f_{\mathfrak q}=f(\mathfrak q/\pp)$. For each such $\pp$ the
contributions above it to twice the total defect are at least
\[
 \frac{2}{f}\sum_{\mathfrak q\mid\pp}
   (e_{\mathfrak q} a_\pp-1) f_{\mathfrak q}\log\Nm\pp
 \ \ge\ \frac{[F:K]}{f}\,a_\pp\log\Nm\pp
 =\frac{a_\pp}d\log\Nm\pp,
\]
using $\log\Nm\mathfrak q=f_{\mathfrak q}\log\Nm\pp$ and
$\sum_{\mathfrak q\mid\pp}e_{\mathfrak q} f_{\mathfrak q}=[F:K]$
by \cite[Theorem~3.34]{MilneANT}. Each $\mathfrak q$ occurs only
over its contraction $\pp$. Summing over $a_\pp\ge2$ gives
\begin{equation}\label{bridge:excess}
 0\le A_n-S_n\le 2\sum_{\ord(\xi)=r}\calD_F(\xi\gamma^k).
\end{equation}

\step{Discriminants with the base field varying}
Let $a_0>0$ be the leading coefficient of the primitive minimal
polynomial $P_\gamma$ of $\gamma$ over $\ZZ$. We justify the denominator
term in the Mahler measure formula. At a rational prime $p$ take
the absolute value $|p|_p=1/p$ on an algebraic closure of $\QQ_p$.
The maximum of the absolute values of the coefficients is
multiplicative on polynomials. Indeed, scale each polynomial by a
coefficient of maximum modulus so that its reduction is nonzero.
The product still has nonzero reduction. Apply this to
$P_\gamma(X)=a_0\prod_\sigma(X-\sigma\gamma)$ over that closure.
Primitivity gives
\[
 1=|a_0|_p\prod_{\sigma:K\hookrightarrow\overline{\QQ}_p}
                      \max(1,|\sigma\gamma|_p).
\]
For $\pp\mid p$ put $e_\pp=e(\pp/p)$. Each of the $e_\pp f_\pp$
embeddings belonging to $\pp$ has
$|\sigma\gamma|_p=p^{-v_\pp(\gamma)/e_\pp}$ by the decomposition
into completions \cite[Proposition~8.2]{MilneANT}. Taking logarithms
and summing over $p$ recovers the finite part of $d h_\gamma$,
namely $\log a_0$. Hence
\[
 d h_\gamma=\log a_0+\sum_{\sigma:K\hookrightarrow\mathbb C}
                  \log^+|\sigma\gamma|\ge\log a_0.
\]
The polynomial $a_0^{d-1}P_\gamma(X/a_0)$ is monic and integral, so
$w=a_0\gamma$ is integral. Subadditivity of height for products
gives $h_K(w)\le\log a_0+h_\gamma\le(d+1)h_\gamma$.
The field discriminant divides the discriminant of the power
basis of $w$. For the conjugates $w_i$ of $w$, apply
$|w_i-w_j|\le2\max(1,|w_i|)\max(1,|w_j|)$ in the squared
Vandermonde product and divide its logarithm by $d$ to get
\[
 \log\rd(K)\le (d-1)(\log 2+2h_K(w)).
\]
The monic minimal polynomial of $\zeta_r$ over $K$ divides
$X^r-1$ in $\OO_K[X]$. Differentiating shows that its derivative
at $\zeta_r$ divides $r\zeta_r^{r-1}$. The relative discriminant
divides the discriminant of the relative power basis, which is
the relative norm of that derivative up to sign. Indeed, the
product of the derivative over the distinct conjugates equals the
squared Vandermonde product up to sign. The change-of-basis
argument of \namedref{Lemma}{lem:field} applies locally at each
prime. For the relative discriminant ideal $\mathfrak d_{F/K}$
this proves $\Nm\mathfrak d_{F/K}\le r^f$. The tower formula gives
\[
 \log\rd(F)=\log\rd(K)+f^{-1}\log\Nm\mathfrak d_{F/K}
                  \le \log\rd(K)+\log r .
\]

Now choose $r$ by \eqref{eq:rk}. Summing \eqref{bridge:defect}
in \eqref{bridge:excess} and using $f\le d\ph(r)$ gives
\[
 A_n-S_n\le 2\eta k\ph(r)h_\gamma+
        O_{d_{\max},\eta}\big(r^2(h_\gamma+\log(2r))\big).
\]
Since $r^2\le\sqrt n$, $h_\gamma\gg_{d_{\max}}1$ and
$\ph(n)\ge n/(2(1+\log n))$ by \eqref{eq:basic}, the error divided
by $\ph(n)h_\gamma$ is $O_{d_{\max},\eta}((1+\log n)^2/\sqrt n)$.
By \eqref{eq:ratio}, $k\ph(r)/\ph(n)\to1$, independently of $\gamma$.
The upper limit of the normalized excess, after taking the supremum
over the permitted $\gamma$, is therefore at most $2\eta$ for every
fixed $0<\eta<1$. Letting $\eta$ decrease to zero proves the assertion.

\step{A fixed field}
For \eqref{bridge:abc} take $r=1$ and $F=K$. The same argument
gives $A_n-S_n\le 2\eta n h_\gamma+4h_\gamma+O_{\eta,K}(1)$.
Taking the supremum over the generators in the statement, put
$\delta_n=\sup_\gamma (A_n-S_n)/(n h_\gamma)$. Since $h_\gamma$
is bounded below, $\limsup_n\delta_n\le2\eta$ for every $\eta>0$
sufficiently small, so $\delta_n\to0$. On $\rho(n)\le J$ the
relative loss is at most $J\delta_n$. Discard the indices with
$\delta_n>0$ and $\rho(n)>\delta_n^{-1/2}$. For every fixed $J$
these lie eventually in $\rho(n)>J$, of upper density $O(1/J)$
by \eqref{eq:rho}. Thus the discarded set has density zero and
on its complement the relative loss is at most $\sqrt{\delta_n}$.
\end{proof}

\subsection{The allowed classes and the mass above a single prime}
For a sign $\epsilon\in\{1,-1\}$ define
\[
 E_\epsilon=\{\ord(\xi):\xi\text{ a root of unity and }
            \xi\gamma^\epsilon\text{ conjugate over }\QQ\text{ to }\gamma\}.
\]
For each of the $d$ conjugates and each sign there is at most
one such $\xi$, and $1\in E_1$. Put
\begin{align*}
 T&=\lcm(E_1\cup E_{-1}),\qquad b_\gamma=[K:\QQ(\gamma^T)],\\
 m&=n/(n,T),\qquad \nu_n=\ph(n)/\ph(m),\qquad
 u_n=\min(1,\nu_n/b_\gamma),\\
 \mathcal C_n&=\{s\in(\ZZ/n\ZZ)^\times:\ n/(n,s-\epsilon)\in E_\epsilon
                  \text{ for some }\epsilon\in\{1,-1\}\}.
\end{align*}
Here and below $(n,s-\epsilon)$ is independent of the chosen
representative of $s$. For each $j\in E_1\cup E_{-1}$ the
corresponding root of unity lies in the compositum of $K$ and a
conjugate field, so $\ph(j)\le d^2$. Since $\ph(j)^2\ge j/2$
by the prime-power formula, $T$ is bounded in terms of $d_{\max}$
alone. The reduction from units modulo $n$ to units modulo $m$ is surjective. Lift a given unit at each prime power of $m$ to a unit at the
corresponding prime power of $n$, and prescribe $1$ at the other
prime powers of $n$. The Chinese remainder theorem combines these choices into a unit modulo $n$. Each fibre is a coset of the kernel of this surjection, of size $\ph(n)/\ph(m)=\nu_n$.
Also $\nu_n\le n/m\le T$ by Euler's product. The class condition
implies $n\mid T(s-\epsilon)$ and hence $s\equiv\epsilon\bmod m$.
Thus $1\le|\mathcal C_n|\le2\nu_n\le2T$, with
$|\mathcal C_n|\le\nu_n$ if $E_{-1}$ is empty.

\begin{lemma}\label{bridge:classes}
Unconditionally and uniformly for degree at most $d_{\max}$,
\[
 A_n[p\bmod n\notin\mathcal C_n]\ll_{d_{\max}} n^{1/2+o_{d_{\max}}(1)}h_\gamma,
 \qquad S_n[p=p_0]\le u_n\log p_0
\]
for every rational prime $p_0$ and all sufficiently large $n$.
\end{lemma}
\begin{proof}
\step{Lifting Frobenius through the entire valuation}
Let $L'$ be the normal closure of $K$, so $[L':\QQ]\le d!$ by
its faithful action on the conjugates of $\gamma$. For each
$\pp\in\mathcal I_n$ choose a prime $\mathfrak w$ of $L'$ above it
and an element $\sigma$ of the decomposition group acting by $p$th
power on its residue field. This is possible even at ramified primes
by the decomposition-group exact sequence
\cite[Theorem~7.58(a) and Proposition~8.10]{MilneANT}. Explicitly,
let $D_{\mathfrak w}$ be the stabilizer of $\mathfrak w$ in
$\operatorname{Gal}(L'/\QQ)$, let $k_{\mathfrak w}=\OO_{L'}/\mathfrak w$,
and let $I_{\mathfrak w}$ consist of elements acting trivially on
$k_{\mathfrak w}$. The sequence
\[
 1\longrightarrow I_{\mathfrak w}\longrightarrow D_{\mathfrak w}
 \longrightarrow\operatorname{Gal}(k_{\mathfrak w}/\FF_p)
 \longrightarrow1
\]
is exact, since the finite residue field extension is separable.
Any lift of its arithmetic Frobenius suffices. Put
$\gamma'=\sigma\gamma$ and
$a=v_{\mathfrak w}(\gamma^n-1)=e(\mathfrak w/\pp)a_\pp$.
All congruences here are in the local ring at $\mathfrak w$.
We have $\gamma'\equiv\gamma^p\bmod\mathfrak w$ and
$(\gamma')^n\equiv(\gamma^p)^n\equiv1\bmod\mathfrak w^a$,
the first by invariance of $\mathfrak w$ and the second by raising
to $p$. The cofactor of $\gamma'-\gamma^p$ in
$(\gamma')^n-(\gamma^p)^n$ reduces to $n(\gamma^p)^{n-1}$,
a unit since $p\nmid n$. For the least nonnegative residue
$s$ of $p$ modulo $n$ we conclude that
\[
                \gamma'\equiv\gamma^p\equiv\gamma^s\pmod{\mathfrak w^a}.
\]

\step{Counting the possible residues}
We have $s^{f_\pp}\equiv1\bmod n$ and $f_\pp\le d$.
For an integer $j\ge1$, the number of solutions of $s^j=1$
modulo each odd prime power is at most $j$ by cyclicity.
Modulo a power of two it is at most $2j$, since the unit group is
a product of a cyclic group and a group of order at most two.
The Chinese remainder theorem therefore gives at most
$2\sum_{j=1}^{d} j^{\omega(n)}=n^{o_{d_{\max}}(1)}$ possible residues.
Indeed, $n\ge(\omega(n)+1)!$ implies
$\omega(n)=O(\log n/\log\log n)$ by taking logarithms of the
largest half of the factors. There are at most $d$ choices of
$\gamma'$. Group the selected ideals by $(s,\gamma')$.

\step{A short relation}
For each group, among the $(1+\lfloor\sqrt n\rfloor)^2>n$ pairs
of integers in $[0,\lfloor\sqrt n\rfloor]^2$ two have equal
first coordinate plus $s$ times second coordinate modulo $n$.
Subtracting gives $(u,v)\ne(0,0)$ with $|u|,|v|\le\sqrt n$ and
$u+sv\equiv0\bmod n$. For every member of the group the same
element $w=\gamma^u(\gamma')^v-1$ vanishes modulo $\mathfrak w^a$,
since both bases are units there. In fact
$\gamma^u(\gamma')^v\equiv\gamma^{u+sv}\equiv1\bmod\mathfrak w^a$
even for negative exponents, because inverses of congruent units are congruent
and $u+sv$ is a multiple of $n$.
If $w\ne0$, distinct chosen ideals below give distinct $\mathfrak w$.
Using $a\ge a_\pp$, $\Nm\mathfrak w\ge\Nm\pp$ and
$h_{L'}(\gamma')=h_\gamma$, we obtain
\begin{align*}
 \sum_{\pp\ \mathrm{in\ group}}a_\pp\log\Nm\pp
 &\le\sum_{\mathfrak w} v_{\mathfrak w}(w)_+\log\Nm\mathfrak w\\
 &\le [L':\QQ]h_{L'}(w)\le d!(2\sqrt n\,h_\gamma+\log 2).
\end{align*}
If $w=0$, then $|u|h_\gamma=|v|h_\gamma$ by
$\gamma^u=(\gamma')^{-v}$. Hence $|u|=|v|\ne0$, and
$\gamma'=\xi\gamma^\epsilon$ with $\epsilon=-u/v\in\{1,-1\}$
and $\xi^v=1$. Since $n\le p^d-1$ and $T$ is bounded in terms of
$d_{\max}$, eventually $p>T$ uniformly. Thus reduction preserves
the order of $\xi$, which divides $T$, and its residue equals
$\bar\gamma^{s-\epsilon}$. It follows that
$\ord(\xi)=n/(n,s-\epsilon)$, since $\bar\gamma$ has order $n$,
putting $s$ in $\mathcal C_n$.
Only the nonzero cases can contribute to the first bound in the
lemma. Summing them and using $h_\gamma\gg_{d_{\max}}1$ proves it.

\step{Counting embeddings above one rational prime}
Suppose $\pp\in\mathcal I_n$ lies over $p_0$, since otherwise the
sum is empty. Then $p_0\nmid n$ and $p_0>T$ for large $n$.
Fix a place of $L'$ above $p_0$ and group the $d$ embeddings of
$K$ into $L'$ by restriction to $\QQ(\gamma^T)$.
There are $d/b_\gamma$ groups of size $b_\gamma$ by separability.
Within a group the images of $\gamma$ are distinct, since $\gamma$
generates $K$, and the ratios to any one of them are $T$th roots
of unity. Either none is a unit or all are units with pairwise
distinct reductions, because $p_0\nmid T$. In the second case
the reductions have a common $T$th power.

On primitive $n$th roots in $\overline{\FF}_{p_0}$ the map
$x\mapsto x^T$ has image the primitive $m$th roots and fibres of
size $\nu_n$. Indeed, for a fixed primitive $n$th root $\zeta$,
$\zeta^T$ has order $m$ and $\zeta^i$ maps to $(\zeta^T)^i$.
Now reduce the unit exponents from $n$ to $m$. Thus at most
$\min(b_\gamma,\nu_n)$ embeddings per group give order $n$.

The number of embeddings inducing a given $\pp$ is
$[K_\pp:\QQ_{p_0}]=e(\pp/p_0)f_\pp$. To see this, embed $L'$
in $\overline{\QQ}_{p_0}$ using the fixed place. For the completion
$K_\pp$ of $K$ at $\pp$, the product decomposition is
\[
 K\otimes_\QQ\QQ_{p_0}\simeq\prod_{\pp\mid p_0}K_\pp
 \qquad\text{by \cite[Proposition~8.2]{MilneANT}.}
\]
Each factor gives as many embeddings as its degree, and all images
lie in the chosen copy of $L'$ by normality. The residue order for
each such embedding equals the order at $\pp$. Consequently
\[
 \sum_{\substack{\pp\in\mathcal I_n\\\pp\mid p_0}} f_\pp
 \le \frac{d}{b_\gamma}\min(b_\gamma,\nu_n).
\]
Restricting to simple ideals and multiplying by $\log p_0/d$
proves the second assertion.
\end{proof}

\begin{theorem}[A rational prime below a simple ideal]\label{bridge:prime}
Under \eqref{V}, for all sufficiently large $n$ there exists
$\pp\in\mathcal I_n$ with $a_\pp=1$ whose underlying rational prime
satisfies, uniformly in degree at most $d_{\max}$,
\[
 p\ge\left(\frac{5}{16u_n|\mathcal C_n|}-o_{d_{\max}}(1)\right)
       \ph(n)^2 h_\gamma .
\]
In particular one may use
$(5/32-o_{d_{\max}}(1))\ph(n)\ph(m)h_\gamma$.
If $E_{-1}$ is empty, $5/32$ in the latter bound becomes $5/16$.
Under \eqref{bridge:abc} for a fixed $K$ all conclusions hold
uniformly for its generators of infinite order, with $o_{K,J}(1)$
on $\rho(n)\le J$ for fixed $J\ge1$ and $o_K(1)$ on a common
density-one set.
\end{theorem}
\begin{proof}
By \namedref{Lemma}{bridge:classes} and \eqref{eq:basic} only
$o_{d_{\max}}(\ph(n)h_\gamma)$ of the simple mass is outside
$\mathcal C_n$, since $S_n[\cdot]\le A_n[\cdot]$.
For $X=t\ph(n)^2h_\gamma$ with $t>0$ fixed, the other bound of
that lemma gives
\[
 S_n[p\le X,\ p\bmod n\in\mathcal C_n]
 \le u_n\sum_{\substack{p\le X\\p\bmod n\in\mathcal C_n}}\log p
 \le \left(\frac{16}5 t u_n|\mathcal C_n|+o_{d_{\max},t}(1)\right)
           \ph(n)h_\gamma .
\]
The second inequality is \eqref{eq:progress} with modulus $n$
and $\lambda=|\mathcal C_n|$. Its proof uses only a fixed lower
bound on the height, here $h_\gamma\gg_{d_{\max}}1$.

The pair $(u_n,|\mathcal C_n|)$ takes only finitely many values
in terms of $d_{\max}$ because $\nu_n\le T$ and $b_\gamma\le d$.
For each choice let $t$ be a fixed arbitrarily small distance below
$5/(16u_n|\mathcal C_n|)$. More precisely, choose $\delta>0$
smaller than the minimum of these finitely many positive coefficients
and subtract it from each coefficient to obtain the corresponding $t$.
Then \namedref{Theorem}{bridge:mass} and the two estimates above yield
\[
 \frac{S_n[p>X]}{\ph(n)h_\gamma}
 \ge 1-\frac{16}5 t u_n|\mathcal C_n|-o_{d_{\max},\delta}(1)
 =\frac{16}5\delta u_n|\mathcal C_n|-o_{d_{\max},\delta}(1).
\]
This is eventually positive uniformly, since
$u_n|\mathcal C_n|\ge1/d_{\max}$. Letting $\delta$ decrease to zero
gives the first assertion. The other constants
follow from $u_n\le1$, $|\mathcal C_n|\le2\nu_n$ (or $\nu_n$ if
$E_{-1}$ is empty) and $\ph(n)/\nu_n=\ph(m)$. The boundedness of
$\nu_n$ preserves the uniform error after rescaling.
For a fixed field use the corresponding conclusions of
\namedref{Theorem}{bridge:mass} on the very same sets of indices.
\end{proof}

\subsection{A fixed algebraic number and almost all indices}
\begin{corollary}\label{bridge:density}
For fixed $\gamma$ and each $\eps>0$, put
$X_1(n)=n^2(\log n)^{1-\kappa-\eps}$ as in Section~\ref{sec:intro}.
Unconditionally, for almost all $n$,
\[
 \frac1d\sum_{\substack{\pp\in\mathcal I_n\\p\le X_1(n)}}\log\Nm\pp
     =o(\ph(n)).
\]
Under \eqref{bridge:abc}, $S_n[p>X_1(n)]\sim\ph(n)h_\gamma$
for almost all $n$.
\end{corollary}
\begin{proof}
The displayed sum outside $\mathcal C_n$ is bounded by the
corresponding part of $A_n$, hence is $o(\ph(n))$ by
\namedref{Lemma}{bridge:classes} since $h_\gamma$ is fixed.
Write $n=am$ with $a=(n,T)$ among the finitely many divisors of $T$.
For each fixed $a$ let $\mathcal Q_m$ consist of the primes
$p\equiv\pm1\bmod m$ with at least one ideal above $p$ in
$\mathcal I_{am}$. This includes every contributing prime in
$\mathcal C_n$. Each $p$ belongs to at most $d$ different sets
$\mathcal Q_m$, since there are at most $d$ ideals above it and
each gives at most one order. For each assignment the total
contribution is at most $\log p$ by $\sum_{\pp\mid p} f_\pp\le d$.

On $D<m\le2D$ put $L=\log D$, $H=\log L$, $s=H^{2/3}$ and
$U=8D^2L^{1-\kappa}e^{-s}$. For all large $D$ we have
$D^{3/2}\le U\le D^{5/2}$ and $X_1(am)\le U$, since $a$ is
bounded and $L^{-\eps}e^s\to0$. By
\namedref{Lemma}{ord12:sieve} with $J=d$,
\[
 \sum_{\substack{D<m\le2D\\\omega(m)\ge H-s}}
          \sum_{\substack{p\in\mathcal Q_m\\p\le U}}\log p
 \ll d\, U L^{\kappa-1} z^s\ll_d D^2e^{-s/2},
\]
where $\log z<1/2$. The omitted indices number
$O(De^{-s^2/(2H)})$. Except for $O_d(De^{-s/4})$ more indices
the inner sum is at most $De^{-s/4}$. By \eqref{eq:rho} only
$O(De^{-s/8})$ indices have $\rho(m)>e^{s/8}$. Else the sum is
at most $\ph(m)e^{-s/8}\le\ph(n)e^{-s/8}$ since $m\mid n$.
All three exceptional counts are $o(D)$. For any $\delta>0$,
the number of excluded $m$ in each sufficiently large block is at
most $\delta D$. Summing the geometric progression of block lengths
up to $x/a$ costs at most $2\delta x/a$, plus a bounded initial
range. Since $n=am$ maps each excluded $m$ to a single $n$ for
each $a\mid T$, summing over the fixed divisors of $T$ and then
letting $\delta$ tend to zero proves the first assertion. On the intersection with the density-one set of
\namedref{Theorem}{bridge:mass}, the mass subtracted from $S_n$
is bounded by the displayed sum in the statement, proving the second.
\end{proof}

\subsection{Exact transfer through irreducible radicals}
Here we include the base in the notation $A_n(\gamma),S_n(\gamma)$,
always normalizing by the degree of the field generated by that base.

\begin{proposition}\label{bridge:radicals}
Let $j\ge1$ be an integer, $\lambda^j=\gamma$, and suppose
$X^j-\gamma$ is irreducible over $K$. Put $g=(n,j)$, $m'=n/g$
and $\nu'=\ph(n)/\ph(m')$. For every set $\mathcal S$ of
rational primes not dividing $j$,
\[
 \begin{aligned}
 A_n(\lambda)[p\in\mathcal S]&=\frac{\nu'}j A_{m'}(\gamma)[p\in\mathcal S],\\
 S_n(\lambda)[p\in\mathcal S]&=\frac{\nu'}j S_{m'}(\gamma)[p\in\mathcal S].
 \end{aligned}
\]
For each equality the rational primes contributing on the two sides
coincide.
\end{proposition}
\begin{proof}
Put $K'=K(\lambda)=\QQ(\lambda)$, of degree $jd$ over $\QQ$.
At any prime above $p\in\mathcal S$, $\lambda$ is a unit exactly
when $\gamma$ is, and order $n$ upstairs forces order $m'$ downstairs
by the order of a $j$th power. Fix $\pp$ downstairs of order $m'$.
Then $p\nmid m'$ and $p\nmid j$, so $p\nmid n=gm'$.

Over the local ring $\OO_{K,\pp}$ the polynomial $X^j-\gamma$
is monic with unit discriminant $\pm j^j\gamma^{j-1}$.
Let $R=\OO_{K,\pp}$ and let $R'$ be its integral closure in $K'$.
Both $R'$ and $R[\lambda]$ are free $R$-modules of rank $j$, since
$R$ is a discrete valuation ring. A matrix taking an integral
basis to the power basis has determinant whose square multiplies
the integral-basis discriminant to give the unit above. Its
determinant is therefore a unit and $R'=R[\lambda]$. With
$k_\pp=\OO_K/\pp$, write $X^j-\bar\gamma=\prod_i g_i(X)$ as a
product of monic irreducible polynomials over $k_\pp$. Reduction
and the Chinese remainder theorem give
\[
 R'/\pp R'\simeq k_\pp[X]/(X^j-\bar\gamma)
             \simeq\prod_i k_\pp[X]/(g_i)
\]
as in \cite[Theorem~3.41 and Remark~3.43]{MilneANT}. Indeed the reduction is separable since its
derivative is $jX^{j-1}$ and $\bar\gamma\ne0$. Thus all relative
ramification indices are one.
A factor of degree $f$ represents one prime of relative residue
degree $f$, and its $f$ roots, conjugate under residue Frobenius,
have equal order.

In the algebraic closure of the residue field the $j$th power map
on primitive $n$th roots has exactly $\nu'$ preimages of
$\bar\gamma$ by the unit-group argument in
\namedref{Lemma}{bridge:classes}. Hence the sum of the relative
residue degrees at order $n$ is $\nu'$. For each such prime
$\mathfrak P$,
\[
 v_{\mathfrak P}(\lambda^n-1)
 =v_{\mathfrak P}((\lambda^n)^{j/g}-1)
 =v_{\mathfrak P}(\gamma^{m'}-1)=v_\pp(\gamma^{m'}-1).
\]
For the first equality the geometric cofactor
$\sum_{i=0}^{j/g-1}(\lambda^n)^i$ reduces to $j/g$, a unit since
$p\nmid j$. The second equality follows from
$(\lambda^n)^{j/g}=(\lambda^j)^{n/g}=\gamma^{m'}$, and the last
uses relative ramification index one. For this $\pp$ the normalized
contribution from its primes of order $n$ is thus
\[
 \frac{1}{jd}
 \sum_{\substack{\mathfrak P\mid\pp\\\ord(\bar\lambda)=n}}
    v_{\mathfrak P}(\lambda^n-1)\log\Nm\mathfrak P
 =\frac{\nu'}{j}\cdot\frac{v_\pp(\gamma^{m'}-1)\log\Nm\pp}{d},
\]
since $\log\Nm\mathfrak P=f(\mathfrak P/\pp)\log\Nm\pp$.
Sum over the ideals of order $m'$ whose underlying prime lies
in $\mathcal S$. The valuation is preserved, so restricting to
valuation one retains either all or none of the selected primes
above each $\pp$. Applying the identities
to singleton sets gives the support assertions.
\end{proof}

\begin{example}
Let $\gamma=2$, $j=3$, $\lambda=\sqrt[3]{2}$ and $n=9$.
Then $m'=3$, $\nu'=3$ and $7$ is simple downstairs since
$2^3-1=7$. The polynomial $X^3-2$ is irreducible over $\QQ$
by Eisenstein at $2$, and modulo $7$ since the nonzero cubes
there are $\pm1$. The unique prime above $7$ has norm $343$,
order $9$ and exponent one. Its underlying prime is $7<9$.

For the base $\lambda$ all conjugates are $\lambda$ times cube
roots of unity, and none is a root of unity times $\lambda^{-1}$
by absolute values. Thus $E_1=\{1,3\}$, $E_{-1}=\varnothing$ and
$T=b_\lambda=3$. At indices prime to three, $\nu_n=1$,
$|\mathcal C_n|=1$ and $u_n=1/3$. The factor three in the
coefficient of \namedref{Theorem}{bridge:prime} cancels the
division by three in $h_\lambda=(\log 2)/3$.
\end{example}

Finally let $\gamma=a/b$ with $1\le|b|<a\le32$ and $(a,b)=1$,
still assuming irreducibility as in \namedref{Proposition}{bridge:radicals}.
If $3\le m'\le100\,000$, $(a,b,m')$ is neither $(2,-1,3)$ nor
$(2,1,6)$, and $j\le\ph(m')^2/4$, then
\namedref{Corollary}{prop:grid12} supplies a rational prime
$p>\ph(m')^2/4$ of order $m'$ downstairs. Since $p>j$, the
transfer gives an ideal of order $n$ for $\lambda$ above $p$.
Likewise, with $Y=2\,500\,000\,000$, $m'\ge37$ and
$j\le\min(\ph(m')^2,Y)$, \namedref{Theorem}{th:clipped12} gives
an ideal of order $n$ above a rational prime larger than
$\min(\ph(m')^2,Y)$. These applications use the support of $A_n$
and impose no simplicity condition. For fixed $j$ and base, primes
dividing $j$ have bounded residue orders wherever defined, so the
restriction $p\nmid j$ is automatic for large $n$.

\section*{Code and reproducibility}
The source code, finite certificates, recorded outputs and instructions
for reproducing the computations in Appendix~\ref{sec:examples} are
available on Zenodo at
\href{https://doi.org/10.5281/zenodo.25197779}{DOI~10.5281/zenodo.25197779}.
The independent
CPU and GPU sieves tested every odd prime up to $2\,500\,000\,000$.
Both produced the same ordered list of $473$ candidates among
$121\,443\,370$ primes. The finite checks and the analytic extension
beyond the enumerated range are distinguished in the proof of
\namedref{Theorem}{th:clipped12}. The analytic proofs for
unbounded indices and pairs use the estimates proved in the text.

\section*{Use of artificial intelligence}
OpenAI ChatGPT and Codex were used to develop and check arguments, search the literature, prepare computational checks and draft the manuscript.


\begin{thebibliography}{99}

\bibitem{AlpArchive}
L. Alp\"oge and a collaborator,
\href{https://alpo.ge/statements_only.tar.gz}{\texttt{statements\_only.tar.gz}},
7 December 2026. The announced inequalities used here occur in
\texttt{AbcInequalityFields.lean} and \texttt{AbcInequalityRelative.lean}.

\bibitem{BGH}
Y. Bilu, S. Gun and H. Hong,
\href{https://doi.org/10.4064/aa211116-13-11}{\emph{Uniform explicit Stewart theorem on prime factors of linear recurrences}},
Acta Arith. \textbf{206} (2022), 223--243.
Numbering refers to \href{https://arxiv.org/abs/2108.09857}{arXiv:2108.09857}.

\bibitem{splitBill}
P. Billingsley, \emph{Probability and Measure}, 3rd ed.,
Wiley Series in Probability and Mathematical Statistics,
John Wiley \& Sons, New York, 1995, Section~30.

\bibitem{boxBS}
T. F. Bloom and O. Sisask,
\href{https://doi.org/10.2140/ent.2023.2.15}{\emph{The Kelley--Meka bounds for sets free of three-term arithmetic progressions}},
Essent. Number Theory \textbf{2} (2023), 15--44.

\bibitem{CD}
Y.-G. Chen and Y. Ding,
\href{https://doi.org/10.1090/proc/13201}{\emph{Non-Wieferich primes in arithmetic progressions}},
Proc. Amer. Math. Soc. \textbf{145} (2017), 1833--1836.

\bibitem{AlpNotes}
Claude, Codex and Gemini,
\href{https://www.math.uwaterloo.ca/~mrubinst/alpoge_41_statements/}{\emph{Alp\"oge's 41 Lean files described}},
draft 0.5, 7 December 2026, Sections I, II and V, items 5--6.

\bibitem{ElkiesExplicit}
Claude Fable 5.2 (Anthropic),
\href{https://hexagonmath.org/pdf/2612.00908v1}{\emph{An explicit form of Elkies's radical inequality for algebraic points of curves, with applications of Alp\"oge's announced $abc$ inequalities to effective Mordell and Vojta's inequality}},
HexagonMath 2612.00908v1, 9 December 2026, pp.~14--15.

\bibitem{CTsplit}
D. Cureton and J. Thorner,
\href{https://hexagonmath.org/pdf/2610.00200v2}{\emph{A quasi-Riemann hypothesis for Dedekind zeta functions}},
HexagonMath 2610.00200v2, preprint, 2026.

\bibitem{Ding}
Y. Ding, \href{https://doi.org/10.1016/j.crma.2019.05.007}{\emph{Non-Wieferich primes under the abc conjecture}},
C. R. Math. Acad. Sci. Paris \textbf{357} (2019), 483--486.

\bibitem{DK}
F. G. Dorais and D. Klyve,
\href{https://cs.uwaterloo.ca/journals/JIS/VOL14/Klyve/klyve3.pdf}{\emph{A Wieferich prime search up to $6.7\times10^{15}$}},
J. Integer Seq. \textbf{14} (2011), Article 11.9.2.

\bibitem{splitEK}
P. Erd\H os and M. Kac,
\href{https://www.renyi.hu/~p_erdos/1940-12.pdf}{\emph{The Gaussian law of errors in the theory of additive number theoretic functions}},
Amer. J. Math. \textbf{62} (1940), 738--742.

\bibitem{boxFord}
K. Ford,
\href{https://www.ford126.web.illinois.edu/wwwpapers/hxyz.pdf}{\emph{The distribution of integers with a divisor in a given interval}},
Ann. of Math. (2) \textbf{168} (2008), 367--433.

\bibitem{FSW}
C. Frei, E. Sofos and M. Widmer,
\href{https://arxiv.org/abs/2610.18491}{\emph{Some applications of the quasi-Riemann hypothesis to class groups and small generators of number fields}},
arXiv:2610.18491, 2026.

\bibitem{FukGeom}
L. Fukshansky,
\href{https://www1.cmc.edu/pages/faculty/lenny/papers/GNT_lecture_notes.pdf}{\emph{Geometric Number Theory}},
lecture notes, Claremont McKenna College, Theorem~1.5.2.

\bibitem{GM}
L. Greni\'e and G. Molteni,
\href{https://doi.org/10.1090/mcom3031}{\emph{Explicit versions of the prime ideal theorem for Dedekind zeta functions under GRH}},
Math. Comp. \textbf{85} (2016), 889--906.
\href{https://arxiv.org/abs/1312.4463}{Preprint arXiv:1312.4463}.

\bibitem{Husplit}
B. Hu,
\href{https://hexagonmath.org/pdf/2610.00216v2}{\emph{A seven-eighths zero-free half-plane for unitary Weil $L$-functions}},
HexagonMath 2610.00216v2, preprint, 2026.

\bibitem{Iw}
H. Iwaniec, \href{https://doi.org/10.2969/jmsj/03410095}{\emph{On the Brun--Titchmarsh theorem}},
J. Math. Soc. Japan \textbf{34} (1982), 95--123.

\bibitem{Jaswal}
M. Jaswal, \href{https://hexagonmath.org/pdf/2612.00638v1}{\emph{The largest prime factor of $a^n-b^n$ exceeds $n^{3/2-\eps}$ for almost all $n$}},
HexagonMath 2612.00638v1, preprint, December 2026.

\bibitem{boxKM}
Z. Kelley and R. Meka,
\href{https://arxiv.org/abs/2302.05537}{\emph{Strong bounds for 3-progressions}},
arXiv:2302.05537v6, 2024.

\bibitem{Kurlberg}
P. Kurlberg,
\href{https://doi.org/10.4064/aa110-2-4}{\emph{On the order of unimodular matrices modulo integers}},
Acta Arith. \textbf{110} (2003), 141--151.
\href{https://arxiv.org/abs/math/0202053}{Preprint arXiv:math/0202053}.

\bibitem{uncMR}
M. Matolcsi and I. Z. Ruzsa,
\href{https://doi.org/10.1007/978-0-387-68361-4_16}{\emph{Sumsets and the convex hull}},
in \emph{Additive Number Theory}, Springer, New York, 2010, 221--227.
Numbering follows \href{https://arxiv.org/abs/0810.1485}{arXiv:0810.1485}.

\bibitem{Mertens1874}
F. Mertens, \href{https://doi.org/10.1515/crll.1874.78.46}{\emph{Ein Beitrag zur analytischen Zahlentheorie}},
J. Reine Angew. Math. \textbf{78} (1874), 46--62.

\bibitem{MilneANT}
J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic Number Theory}},
course notes, version 3.08, 19 July 2020.

\bibitem{MV}
H. L. Montgomery and R. C. Vaughan,
\href{https://doi.org/10.1112/S0025579300004708}{\emph{The large sieve}},
Mathematika \textbf{20} (1973), 119--134.

\bibitem{MS}
M. R. Murty and F. S\'eguin,
\href{https://doi.org/10.1016/j.jnt.2019.02.016}{\emph{Prime divisors of sparse values of cyclotomic polynomials and Wieferich primes}},
J. Number Theory \textbf{201} (2019), 1--22.

\bibitem{MW}
M. R. Murty and S. Wong,
\href{https://mrammurty-ai.github.io/murty-wong.pdf}{\emph{The ABC conjecture and prime divisors of the Lucas and Lehmer sequences}},
in \emph{Number Theory for the Millennium, III} (Urbana, IL, 2000),
A K Peters, Natick, MA, 2002, 43--54.

\bibitem{splitDLMF}
National Institute of Standards and Technology,
\emph{Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/2.5.E2}{equation~(2.5.2)} and
\href{https://dlmf.nist.gov/5.11.E2}{equation~(5.11.2)}.

\bibitem{OAI}
OpenAI, \href{\gitbase/docs/383.md}{\emph{Diophantine problems}}, family 383,
repository \texttt{openai/math}, revision \texttt{2c4c41bc28c6}, December 2026.
\href{\gitbase/OAI/NumberTheory/Vojta/Unbounded/RelativeTruncatedHeight.lean}{Relative truncated height inequality (Theorem A)}
and \href{\gitbase/OAI/NumberTheory/Vojta/Unbounded/SharpHigherAbc.lean}{sharp higher $abc$ (Theorem B)}.
Definitions for
\href{\gitbase/ComparatorChallenges/UnboundedVojta.lean}{counting and relative cost}
and \href{\gitbase/ComparatorChallenges/SharpHigherABC.lean}{tuple height and radical}.

\bibitem{CheckedLF}
OpenAI, \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Vojta/Unbounded/LinearForms}{\emph{Linear forms over number fields and the finite obstruction}},
repository \texttt{openai/math}, revision \texttt{0a7d702ba75d},
December 2026. The links in Appendix~\ref{app:lists} use this revision.

\bibitem{PM26}
S. Pineda Montoya, \href{https://doi.org/10.5281/zenodo.25166648}{\emph{Large rational primes below primitive divisors of algebraic powers}},
HexagonMath 2612.01833v1, preprint, 2026.

\bibitem{RabWitt}
J. Rabinoff, \href{https://arxiv.org/abs/1409.7445}{\emph{The theory of Witt vectors}},
arXiv:1409.7445v1, 2014, Theorems~2.6 and~2.13.

\bibitem{SannaIndex}
C. Sanna,
\href{https://doi.org/10.1007/s11139-023-00811-4}{\emph{On the index of appearance of a Lucas sequence}},
Ramanujan J. \textbf{63} (2024), 1199--1223.
\href{https://arxiv.org/abs/2212.06127}{Preprint arXiv:2212.06127}.

\bibitem{SelbergICM}
A. Selberg, \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1950.1/ICM1950.1.ocr.pdf\#page=294}{\emph{The general sieve-method and its place in prime number theory}},
in \emph{Proceedings of the International Congress of Mathematicians}
(Cambridge, MA, 1950), Vol.~I, Amer. Math. Soc., Providence, RI, 1952, 286--292.

\bibitem{St77}
C. L. Stewart,
\href{https://doi.org/10.1112/plms/s3-35.3.425}{\emph{On divisors of Fermat, Fibonacci, Lucas, and Lehmer numbers}},
Proc. London Math. Soc. (3) \textbf{35} (1977), 425--447.
\href{https://uwaterloo.ca/pure-mathematics/sites/default/files/uploads/documents/proc-lond-math-soc-1977.pdf\#page=6}{Author's copy, p.~430}.

\bibitem{St13}
C. L. Stewart, \href{https://doi.org/10.1007/s11511-013-0105-y}{\emph{On divisors of Lucas and Lehmer numbers}},
Acta Math. \textbf{211} (2013), 291--314.
For the numbering of Theorem~1 and equation~(7) see
\href{https://arxiv.org/abs/1008.1274}{arXiv:1008.1274v1}.

\bibitem{HeightLib}
M. Stoll and R. Stephan,
\href{https://github.com/leanprover-community/mathlib4/blob/d13f23b723b8a846827a245b89c10fc7d3f11612/Mathlib/NumberTheory/Height/NumberField.lean}{\emph{Heights over number fields}},
\texttt{Mathlib.NumberTheory.Height.NumberField},
revision \texttt{d13f23b723b8}, lemma \texttt{NumberField.mulHeight\_eq}.

\bibitem{SuthDisc}
A. V. Sutherland,
\href{https://math.mit.edu/classes/18.785/2019fa/LectureNotes12.pdf}{\emph{The different and the discriminant}},
MIT 18.785, Number Theory I, Lecture~12, 16 October 2019.

\bibitem{SuthLat}
A. V. Sutherland, \href{https://math.mit.edu/classes/18.785/2019fa/LectureNotes14.pdf}{\emph{The geometry of numbers}},
18.785 Number Theory I, Lecture~14, MIT, Fall 2019, Theorem~14.12.

\bibitem{SuthABC}
A. V. Sutherland,
\href{https://math.mit.edu/~drew/abc/}{\emph{The abc conjecture}},
MIT verification report of 12 December 2026, section \texttt{SharpHigherABC},
revision \texttt{0a7d702ba75d} of \texttt{openai/math}.

\bibitem{ERHcheck}
A.~V. Sutherland,
\href{https://math.mit.edu/~drew/erh/}{\emph{The extended Riemann hypothesis}},
MIT verification report, 12 December 2026.
\href{https://github.com/openai/math/blob/0a7d702ba75d/lean/ComparatorChallenges/ExtendedRiemannHypothesis.lean}{Formal target},
OpenAI, family 384, revision \texttt{0a7d702ba75d}.

\bibitem{Xie}
W. Xie,
\href{https://arxiv.org/abs/2611.00075v1}{\emph{Primary components and large prime factors of cyclotomic values}},
arXiv:2611.00075v1, 2026.
\end{thebibliography}
\end{document}